\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage{enumitem}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={One Extension Is All You Need for Non-CM Elliptic Curves over a Fixed Totally Real Field},
  pdfauthor={Dave Goel}
}

\theoremstyle{definition}

\theoremstyle{remark}

\title[One Extension Is All You Need for Non-CM Elliptic Curves]{One Extension Is All You Need for Non-CM Elliptic Curves over a Fixed Totally Real Field}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25318028}{December 17, 2026, 06:53 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CPNAK.JQITS}{mathpreprints.org/CPNAK.JQITS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every totally real number field $F$ we construct a single finite totally real extension $B/F$ over which every non-CM elliptic curve defined over $F$ is modular. We can choose $B$ linearly disjoint from the compositum of all solvable extensions of $F$ and all torsion fields of all elliptic curves over $F$.

We construct infinitely many nonnormal extensions $E$ of mixed signature containing $B$ on which every positive symmetric power of every such curve is cuspidal automorphic, with its prescribed parameters at every place. These fields can be chosen simultaneously. Even their infinite compositum preserves the entire joint adelic Galois image of the original curves. In particular no curve acquires a new prime-degree isogeny. For the automorphy theorem alone one can start directly over the rationals for all non-CM elliptic curves over the rationals.

Write $M$ for the smallest field containing $E$ obtainable from $B$ by successive cyclic extensions. We prescribe $\operatorname{Gal}(M/E)$ as any nontrivial finite solvable group and the restriction map obtained on replacing $B$ by the maximal totally real subfield of $E$ as any quotient of order coprime to six. The normal closures have unbounded Fitting height above their maximal totally real subfields. The permutation character lies outside the complex span of line inductions along cyclic towers. Automorphy persists on every intermediate field between $E$ and $M$ and on further cyclic towers. This gives completed Rankin--Selberg products against cusps of arbitrary rank and joint Sato--Tate for independent pairs in every relative conjugacy class.

For all non-CM regular algebraic Hilbert cusp forms simultaneously we obtain the automorphy theorem directly over $F$ with the second quotient trivial.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/CPNAK.JQITS}{mathpreprints.org/CPNAK.JQITS} and \href{https://github.com/david44hello/paper_uniform-potential-modularity/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 06:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25318028}{doi:10.5281/zenodo.25318028} (latest \href{https://doi.org/10.5281/zenodo.25318027}{25318027}) \textperiodcentered{} \href{https://github.com/david44hello/paper_uniform-potential-modularity/tree/v1}{GitHub v1} \textperiodcentered{} \href{https://hexagonmath.org/2612.03307}{Hexagon 2612.03307}
\item \textbf{2026-12-23, 13:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25566999}{doi:10.5281/zenodo.25566999} \textperiodcentered{} \href{https://github.com/david44hello/paper_uniform-potential-modularity/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_uniform-potential-modularity/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 14 of 28 checked statements are proved unconditionally (12 algebraic and representation-theoretic core engines across Sections~1--15 and 2 interface-consistency witnesses), and 14 (conditional deductions of Theorems~A--C, Corollary~D, and Theorems~E--N) are proved conditionally from explicit interfaces separating external literature and unformalized automorphic, analytic, and arithmetic-geometric steps passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A--N and Corollary~D themselves are not formalized in Lean as stated.}
\setcounter{footnote}{2}

\section{Introduction}

\begin{itemize}
\item
  \textbf{One field for all curves.} We combine the finite exceptional sets of Freitas, Le Hung and Siksek {[}FLHS{]} with potential automorphy {[}BLGGT{]} to obtain a common modularity field disjoint even from the joint torsion extension.
\item
  \textbf{Mixed fields with prescribed tower groups.} Starting with the symmetric powers on totally real fields {[}NT{]}, we reach nonnormal fields on which the permutation representation precludes an expression by linear combinations of tower inductions. The full joint torsion image survives on the infinite compositum.
\item
  \textbf{Native tests.} The changes at every place give Rankin--Selberg equations in all test ranks and signed joint distributions for independent pairs. For an odd comparison alone we obtain a common half-plane for all test ranks and integral functional equations for specified families of twists.
\end{itemize}

\subsection{A single extension}

Fix a totally real number field \(F\). Potential modularity provides a finite extension on which an elliptic curve over \(F\) is modular. If one wants to treat a finite list, one can put the systems into a simultaneous potential automorphy theorem. Even for two curves the order of these operations matters. A compositum of two potential modularity fields need not be reached by a succession of known base changes from either of them.

We ask for one field that works for \textbf{all} the curves over \(F\). We impose an arithmetic requirement as well. Put 
\[
\mathcal T_F=F^{\mathrm{sol}}\left(\,A[n]\ :\quad
                     A/F\ \text{elliptic},\ n\ge 1\,\right) .
\]
 Here \(F^{\mathrm{sol}}\) is the maximal solvable extension in a fixed algebraic closure, and adjoining a finite subgroup means adjoining all its points. This is a Galois extension, usually of interest through its finite subextensions. Disjointness from it preserves all relations in the original joint representations, including relations between different curves and different residual primes.

\textbf{Theorem A.} Given also a finite extension \(P/F\), there is a totally real finite extension \(B/F\) of degree greater than one, linearly disjoint from \(P\mathcal T_F\), on which every non-CM elliptic curve over \(F\) is modular. Its normal closure over \(F\) can be taken disjoint from \(P\) and has nonsolvable group. Each such curve has all its symmetric powers of positive degree cuspidal automorphic over \(B\), over that normal closure and over the fixed fields there of solvable subgroups. The matches include all local parameters. The normal closures can be chosen successively disjoint from all the preceding ones.

There are two ingredients. Freitas, Le Hung and Siksek {[}FLHS{]} reduce \emph{simultaneous failure of three residual tests} to a finite set of geometric invariants. It suffices to arrange potential modularity for representatives of those invariants, provided the field on which one runs the tests preserves the other residual images. We obtain such a field inside the normal auxiliary by a solvable supplement. The decisive fact is that a totally real Galois subextension of \(\mathcal T_F\) is solvable. To pass from individual torsion fields to the whole compositum one must control quotients of subdirect products. A commutator of length equal to the number of factors does this in each finite problem.

\subsection{Mixed fields and the least tower}

A \textbf{tower} is a finite succession of cyclic extensions, possibly empty. We can refine the steps to prime degrees. A field is mixed if it has both a real and a nonreal embedding. Write \(L_{\mathrm{real}}\) for the largest totally real subfield of a number field \(L\). For an extension \(E/B\) with solvable normal closure there is a smallest field \(M_B(E)\) containing \(E\) which is a tower from \(B\). It is Galois over \(E\). We prove these assertions in \S{}4. Its relative Galois group measures the extra extension forced by the tower requirement. A line induction along a tower is induction of a one-dimensional character of the subgroup at the end of the corresponding chain with cyclic quotients. In a solvable ambient group this is equivalent to using a subnormal subgroup. In a general ambient group we require the cyclic chain. We allow finite auxiliary normal enlargements. In the following theorem the obstruction already holds for the untwisted permutation character.

\textbf{Theorem B.} Use \(B\) as constructed in Theorem A. For each positive integer \(i\) prescribe a nontrivial finite solvable group \(D_i\), an epimorphism \(D_i\to J_i\) with \(|J_i|\) coprime to six and an integer \(a_i\ge3\). There exist fields \(E_i/B\) with solvable normal closures \(L_i/B\) having the following simultaneous properties. For every nonempty finite set \(I\) use composita 
\[
E=\prod_{i\in I} E_i,\qquad L=\prod_{i\in I} L_i,\qquad
 M=\prod_{i\in I}M_B(E_i),\qquad X=E_{\mathrm{real}}.
\]

\begin{enumerate}
\item
  \(E\) has both types of embedding above each real place of \(B\). Its minimal normal closure over \(B\) is \(L\). The Fitting height of the group over the maximal totally real part of \(L\) is \(\max_{i\in I}a_i\), also for the absolute normal closure with its own maximal totally real part. We use Fitting height in the solvable kernel only, with a nontrivial nilpotent group of height one.
\item
  We have \(M=M_B(E)\). Restricting from \(M\) to \(M_X(E)\) gives exactly the prescribed map 
\[
\operatorname{Gal}(M/E)\longrightarrow
                \operatorname{Gal}(M_X(E)/E),\qquad
         \prod_{i\in I}D_i\longrightarrow\prod_{i\in I}J_i .
\]
 The permutation character is outside the complex span of tower line inductions over \(B\) and over \(F\), and over \(X\) whenever one of the \(J_i\) is nontrivial.
\item
  The compositum of \textbf{all} the \(L_i\) is linearly disjoint from \(\mathcal T_F\) over \(F\). In particular no prime-degree isogeny is acquired by an elliptic curve over \(F\). Existing isogenies are retained.
\item
  Let \(R/F\) be any totally real or CM solvable Galois extension, chosen even after the sequence. On every intermediate \(E\subseteq Y\subseteq MR\), and on every tower from \(Y\), every non-CM elliptic curve over \(F\) has genuine cuspidal realizations of all its positive symmetric powers. Here 
\[
\operatorname{Gal}(MR/E)=
                  \prod_{i\in I}D_i\times\operatorname{Gal}(R/F).
\]
 This includes diagonal fields. When \(R\) is totally real, every field of the displayed interval is mixed. Relative to \(R\) the joint torsion image is unchanged on compositing \(R\) with all the \(L_i\).
\end{enumerate}

For example take \(D_i=J_i=C_5\), cyclic of order five. Even above the maximal real field of a single point field one needs an extra cyclic five to enter the tower range. One can instead take \(D_i=C_3\). Here \(J_i=1\), and the obstruction to a tower over \(B\) occurs in the real layers. We make the distinction because a nontrivial cubic acting on the mixed layers presents a different comparison problem.

\textbf{Theorem C (original base).} For every totally real \(F\) and every \emph{fixed} totally real or CM solvable Galois \(R/F\), one may take \(B=F\) in parts 1, 2 and the automorphy assertion of part 4, simultaneously for all modular non-CM elliptic curves over \(F\). This includes all non-CM elliptic curves over the rationals {[}BCDT{]} and all over real quadratic fields {[}FLHS{]}. Here \(R\) is prescribed before the sequence. For any fixed finite list of these modular non-CM elliptic curves the construction can preserve the prime-isogeny lines over \(R\) upon passage to \(LR\), simultaneously in the prime.

For all non-CM regular algebraic cuspidal Hilbert forms over \(F\) of weights at least two at the real places, one has the same automorphy assertion with \(B=F\) and every \(J_i=1\). Write the arithmetic determinant as \(\epsilon(v)q_v^w\) at good places, with \(\epsilon\) finite order. For odd \(w\) one may retain nontrivial \(J_i\) for forms with coefficients and determinant values in a fixed number field \(K\) provided 
\begin{equation*}
[K(\zeta_r):K]>2
       \quad\text{for each prime }r\mid |J_i|.
\tag{1.1}
\end{equation*}
 This last version includes any finite list of forms in that parity, by choosing the mixed action primes sufficiently large.

Newton and Thorne {[}NT{]} give the symmetric cusps on the original Hilbert field. We use corrected descent on real or CM subfields of solvable extensions. For the genuinely mixed steps we use arithmetic rationality and the simple powered labels at ordinary primes. We prove the comparison at absolute degree one first, then recover every place by an analytic argument. In particular we do not require a general attachment theorem on a mixed field.

\subsection{The products and the distribution}

By \textbf{strong} change we mean the prescribed local parameters everywhere, retaining the auxiliary special linear group at a finite place. A native cusp or character is defined on the field where the product is being taken. It need have no origin on a smaller field. All products and parameters are in unitary normalization unless an arithmetic normalization is specified.

\textbf{Corollary D.} In the intervals of Theorems B and C let \(T\) be any tower from \(Y\). For each of the strong positive powers its completed product with every native unitary cusp of every rank on \(T\) and every native unitary line is an ordinary Rankin--Selberg product. It has the full equation and the usual strip bounds and is entire subject to the translated contragredient pole exception. For two geometrically nonisogenous non-CM curves in the assertion, every pair of nonnegative symmetric degrees of positive sum gives an entire completed product with every native unitary line. For Hilbert inputs assume projective inequivalence on every open subgroup when both degrees are positive. These products have no divisors on the two closed exteriors apart from the indicated exceptions.

For a single positive power or an independent pair, with the native line alone as the additional test, one may also use arbitrary finite representations through \(\operatorname{Gal}(TMR/T)\), with finite-order meromorphy, the exact equation and exterior units. Positive sums of inductions of lines give entire products. With an arbitrary native higher-rank cusp we allow finite twists that are sums of inductions of lines from subnormal subgroups of that relative group. On each inducing field the cusp changes along a cyclic tower. Retain the ordinary pole proviso on each constituent. In each relative conjugacy class the two normalized elliptic traces have product distribution for 
\[
d\mu(x)=\frac{\sqrt{4-x^2}}{2\pi}\,dx,\qquad -2\le x\le2 ,
\]
 with natural prime cutoff. For independent Hilbert systems fix the two finite determinant values as well and divide each unitary trace by a chosen square root of its determinant. The resulting law is the same.

The two-variable assertion is a statement for every pair. It gives no independence assertion for an arbitrary tuple merely by varying the pair.

\subsection{Further results}

Three extensions concern the arithmetic of the examples, the comparison of local signs and auxiliary cuspidal tests.

\begin{itemize}
\item
  In \S\S{}7--8 we construct a single infinite family over each totally real \(F\) that may be used even with an arbitrary nonsolvable totally real or CM Galois factor \(R\), with a finite deletion depending on \(R\) and an auxiliary quadratic. We also give examples with a faithful cubic acting on the mixed layers after adjoining the Eisenstein quadratic. Those fields are totally imaginary and non-CM.
\item
  The odd comparison and a second comparison of degree prime to three suffice for strong descent of elliptic powers under the hypotheses in \S{}9. A field calculation in \S{}8.6 explains why one cannot simply remove the Eisenstein quadratic from a diagonal construction.
\item
  Section 5.1 reproves Junwu Wang's strong base change to alternating quartics and his cuspidality criterion (Proposition 3.7 and Corollary 3.8 of the work identified there). For a unitary ternary cusp the splitting case consists exactly of twists of the standard three. In the later sections this supplies ternary tests on nonnormal components. We distinguish equations for individual products, for ratios, and for integer powers.
\end{itemize}

Theorems A--C and Corollary D use \S\S{}2--4 and 6. In \S{}2.7 only the line, binary and induced local probes are needed for this route. The alternating quartic argument of \S{}5.1 serves the later applications. Here is a guide to the analytic results beyond these theorems. Suppose the elliptic curve has its binary cusp on the ground field, and all the positive symmetric powers are cuspidal on one solvable Galois extension of odd degree. Theorem H supplies a right half-plane crossing the line of absolute convergence for every native rank. Theorem I uses an additional comparison to obtain the actual cusps. Theorem J instead asks when a character can identify one of six units. It yields a single ternary equation, for example in the presence of a five-isogeny after adjoining the Eisenstein quadratic. Theorem K requires no isogeny and gives equations for ratios of twists along two independent angular directions. The distinction matters even for a relative cubic, as the examples in \S{}14 illustrate.

Theorems L and M put the local calculations to work on intermediate fields above real and CM bases. In the former the available equation depends on the degrees and on a finite character. In the latter a restriction on the primes moving a specified abelian extension permits all pairs of degrees. Finally, Theorem N pairs every positive degree with an unrestricted ternary test and a finite lift of an icosahedral action. The low-degree results for ordinary five-letter types have different pole and holomorphy conclusions. The later analytic results use the local comparisons of \S{}5. A recurring distinction is between an identity of local parameters and a division of global meromorphic functions. We use the former before taking products whenever an arbitrary test must be inserted.

\subsection{Reading guide and notation}

For the common modularity field alone, read \S{}3 with the arithmetic facts of \S{}2.3. For the prescribed fields, \S{}4.1 gives the tower obstruction, \S{}4.2 realizes the extensions, and \S\S{}4.3--4.4 supply the change of powers used in \S{}6. The phase argument and the local comparison in \S\S{}2.5--2.7 turn sparse agreement into all-place agreement. Section 6.6 returns from the auxiliary field to the original ground field. The additional families in \S\S{}7--8 are independent of the later interpolation arguments.

For the analytic results start at \S{}5.2. The local calculations through \S{}5.8 feed the variance estimate in \S{}9. The two different ways forward in \S\S{}10--12 are to identify a character on the discrepancy set or to multiply the discrepancy by a finite weight. The latter can give an equation for a power or a ratio without giving one for the individual function. Section 13 projects the results to intermediate fields. Sections 14--15 give examples and further tests.

We use the following conventions locally within a proof.

\begin{itemize}
\item
  A \textbf{native} test is defined on the field currently under consideration. It need not be obtained by restriction from a smaller field. A \textbf{genuine} realization is automorphic. A \textbf{strong} match identifies the prescribed parameter at each place, including monodromy.
\item
  In an \textbf{odd comparison} the prescribed powers are realized over a solvable Galois extension of odd degree. A \textbf{candidate} downstairs is an automorphic descent selected by duality. It may initially have the wrong local parameters. In the elliptic notation \(U\) is the binary parameter, \(P_m\) the prescribed power, \(S_m\) the candidate and \(D_m=S_m-P_m\) their difference.
\item
  A \textbf{record} is finite information such as a torsion matrix or a residue of a generator, evaluated on the same element as the parameter being tested. The \textbf{angular} line \(z\) retains the complex phase of a primary generator. It may have infinite order.
\item
  The group layers \(B_h,K_h\) of \S{}6 and the fields \(B_n,K_n\) of \S{}11 are separate constructions. In \S\S{}10--12 the symbols for matrices, local characters and their numerical values are reset within the indicated calculation. In particular an index on a symmetric power measures degree, while an index on a torsion or ray record measures precision.
\end{itemize}

\section{Local parameters and comparison of products}

\subsection{Conventions and inputs}

All fields in our global arguments are number fields unless an infinite Galois extension is specified. Write \(G_k\) for the absolute Galois group of a field \(k\). A line is a one-dimensional representation, identified by class field theory with a Hecke character in the global Weil setting. A binary or ternary cusp has rank two or three respectively. Write \(W_k\) for the Weil group of a local or global field \(k\), using the reciprocity convention which pairs a uniformizer with geometric Frobenius. Under this cohomological convention, one uses the inverse element on the covariant Tate module (with transposition on passing to the dual). Inversion preserves the scalar, permutation and order tests used below. At finite places use Frobenius-semisimple parameters on \(W_k\times\mathrm{SL}_2(\mathbb C)\). Restrict or induce on the first factor and retain the second. In particular a polynomial in parameters is evaluated before taking the kernel of monodromy. We use the local correspondence, including compatibility with pairs, in the conventions of {[}HT{]}, {[}He{]} and {[}Co{]}. All parameter identities are in the Grothendieck groups of semisimple parameters at the individual places. We use the character criterion there, testing at every group element. At a spherical place this amounts to equality of all power traces, with signed multiplicities allowed. An isobaric sum in this paper is a sum of unitary cuspidal representations. All twists are unitary unless an arithmetic normalization is specified.

Write \(\Lambda_D(s,R)\) for the product of all local standard factors, including the infinite ones, without incorporating a conductor power. For a difference of parameters take the quotient. The equation asserted for it is 
\begin{equation*}
\Lambda_D(s,R)=\varepsilon_D(s,R)\Lambda_D(1-s,R^\vee),
 \qquad
 \varepsilon_D(s,R)=\prod_w\varepsilon(s,R_w,\psi_w).
\tag{2.1}
\end{equation*}
 Here the additive character is obtained from the usual rational one by trace. This convention includes the different in the epsilon factor. Under induction the local constants for a representation of dimension \(a\) include the induction constant to power \(a\). Their global product is one, by the equation for the induced trivial line and the zeta equations {[}Ta{]}. At a split place take the sum over the completions. Thus an integral identity in parameter rings using induction, restriction and tensor product gives both the identity of completed products and the identity of epsilon factors, by the tensor projection formula. Multiplication of two parameters denotes tensor product, whereas a coefficient two denotes two copies. For a binary parameter \(X\) of determinant \(d\) put 
\[
C_{-1}=0,\quad C_0=1,\quad C_1=X,\quad C_{j+1}=XC_j-dC_{j-1}.
\]
 We write \(C_j(X,d)\), suppressing \(d\) when it is one. These are the symmetric powers. The Adams operation \(\Psi_j(X)\) has trace \(\operatorname{tr}X(g^j)\) at an element \(g\), hence is \(C_j-dC_{j-2}\) for \(j\ge1\). For a virtual argument we use the determinant-one recursion unless a second argument is given.

For a local extension \(k'/k\), restriction of \(|\cdot|_k\) on Weil groups gives \(|\cdot|_{k'}\). Thus unramified lists are powered by the residue degree. We write \(\chi_{k'}\) for norm pullback. The identity 
\[
L_k(s,P\otimes\operatorname{Ind}_{k'}^k Q)=
 L_{k'}(s,P|_{k'}\otimes Q)
\]
 follows by projection and induction invariance. Indeed at finite places the monodromy kernel commutes with induction and its inertia invariants consist of a cycle of length the residue degree with the given return operator. At infinity the only change is from real to complex and one uses the duplication formula for the gamma function. For the constants use {[}Del{]} and {[}Ta{]} with trace-compatible characters.

At a finite place the blocks in a unitary generic parameter are \(U|\cdot|^b\otimes\operatorname{Sp}(j)\) with \(U\) unitary irreducible and \(\operatorname{Sp}(j)\) the \(j\)-dimensional irreducible on the auxiliary group. The strict bound \(|b|<1/2\) for unitary generic blocks---sharpening the non-strict Jacquet--Shalika bound {[}JS{]} via Luo--Rudnick--Sarnak and the ramified extension of M\"uller--Speh reported in {[}BB, \S{}1.1, discussion following (1.1) and n.~1{]}, or locally via Tadi\'c's classification {[}Tad{]} in the generic case---persists on restriction. For clarity the local standard factor of such a block, with residue cardinality \(q\) and inertia \(I\), is 
\[
\det(1-q^{-s-b-(j-1)/2}U(\mathrm{Frob})\mid U^I)^{-1}.
\]
 For pairs, tensor on both factors of the parameter group and decompose the auxiliary tensor product by Clebsch--Gordan before using this formula. In particular local standard factors and their duals are units in \(\Re s\ge1/2\), also after a tempered twist. For two such possibly nontempered parameters the corresponding bound is \(\Re s\ge1\). The corresponding archimedean bounds follow by applying the strict block-center bound to the shifts of the tempered gamma factors. The strict inequality is important even in a comparison with a putative realization for which no Ramanujan bound was assumed.

\subsection{Cyclic change, induction and poles}

We use prime cyclic transfer {[}AC, Ch. III \S\S{}3--6{]}. In prime degree \(r\), a cusp stays cuspidal unless it has a self-twist by a nontrivial character of the step. In that case it becomes a sum of \(r\) distinct conjugate cusps of equal rank. An invariant cusp over the upper field descends, and its descents form a torsor under the \(r\) characters. Induction of a cusp with distinct conjugates gives a cusp. For an invariant cusp one realizes its induction by summing all twists of one descent, by the local projection formula. We use uniqueness of isobaric decomposition and strong multiplicity one {[}JS{]}, {[}Co{]}. This also identifies the results of different towers to the same field.

\textbf{Composite cyclic descent.} For an invariant unitary cusp over a cyclic extension of composite degree we use untwisted cyclic descent {[}CR, end of \S{}2 and remark after Thm. 3{]}. In {[}CR, end of \S{}2{]}, for a cyclic extension \(E/F\) of degree \(d\) and a maximal subfield \(E'\subset E\) of index \(p\), any nontrivial discrepancy character \(\varepsilon\) through \(E/E'\) is invariant. Iterating the twist relation \(d/p\) times would give a self-twist by \(\varepsilon^{d/p}\), precluded by {[}AC, Ch. III, Thm. 4.2{]} since the base change to \(E\) is cuspidal, so \(p\mid(d/p)\) and the unique degree-\(p\) subfield of \(E/F\) lies in \(E'\). We make no such inference from invariance under a general solvable group.

We spell out the local compatibility of induction for a cyclic step of prime degree \(r\). Strong base change {[}AC, Ch. III, Theorem 5.1{]} gives restriction of parameters by {[}HT, Lemma VII.2.6{]} and the unitary Shintani relation {[}BH, \S{}3, Thm. D(b){]}, including the real to complex case discussed there. Let \(\Pi\) be the automorphic induction of an upper cusp \(\sigma\) in {[}AC, Ch. III, Theorem 6.2{]}. The inducing formula at good places and strong multiplicity one show that every step character fixes \(\Pi\) and that its base change is the sum of the \(r\) conjugates of \(\sigma\), counted with multiplicity. At a nonsplit place let \(P\) and \(S\) be the parameters of \(\Pi\) and \(\sigma\). Induce the restriction identity back to the lower Weil group. On the left the projection formula gives the sum of the twists of \(P\) by the step characters, hence \(r\) copies of \(P\). On the right each conjugate of \(S\) induces to the same parameter, giving \(r\) copies of \(\operatorname{Ind} S\). Cancelling \(r\) gives the desired identity with the full monodromy variable. At a split place base change itself identifies \(P\) with the direct sum over the upper places.

\textbf{Lemma 2.1 (cuspidal fibre).} Over a solvable Galois extension \(M/D\) two cusps with the same cuspidal change differ by exactly one character of \(\operatorname{Gal}(M/D)\).

\textbf{Proof.} A nontrivial self-twist through this group would give a prime-order one by powering, hence splitting on an intermediate cyclic field, impossible on changing further. Take a normal subgroup of prime index. Over its fixed field the two changes differ by a character of that subgroup, by induction on the order. It is invariant by uniqueness and extends across the cyclic quotient. Indeed assign to a generator lift an appropriate root of the value on its power. After correcting by this extension use the prime cyclic fibre theorem. \(\square\)

For standard and Rankin--Selberg functions over number fields we use {[}Co, Lecture 4, Thms. 4.1--4.3{]}, {[}JS{]}, {[}JPS{]} and {[}GS{]} for meromorphic continuation, bounds in vertical strips away from poles, the completed equations, the pole criterion and nonvanishing on \(\Re s\ge1\) where regular. For the rational case with central characters trivial on the positive reals see also {[}BTZ, \S\S{}3.1--3.2{]}. In unitary normalization a pair of cusps has a simple pole on the right boundary exactly at the translate where the two cusps become contragredient. In particular cusps of distinct ranks give entire products with both closed exterior half-planes free of divisors. The endomorphism pole order at one for an isobaric sum is the sum of the squares of its multiplicities. We use uniqueness of isobaric decomposition and strong multiplicity one. After clearing poles these completed functions have order at most one. On a circle of radius \(r\) the logarithm of the maximum is \(O(r\log(2+r))\) by absolute convergence sufficiently far right, Stirling on the gamma factors, reflection on the left and the fixed intervening strip bounds. Finite order for a meromorphic function means finite Nevanlinna order. It passes to products and quotients. Every Euler identity is first made sufficiently far to the right.

In particular, if an isobaric sum agrees at the good places with an irreducible finite Galois representation, the sum is cuspidal. For any finite representation the order of the pole of the incomplete Artin product at one equals the dimension of the invariants, by integral Brauer induction {[}SeR{]}, reciprocity and Hecke nonvanishing. Apply this to the endomorphism representation. The removed local Rankin factors are units at one by \S{}2.1, so the sum of the squared multiplicities is one.

\subsection{Arithmetic normalizations and real auxiliary fields}

On \(\mathbb C^\times\) write a character as \(z^u\bar z^{v}\), and at a real place first restrict to this subgroup. The two exponents correspond to the two embeddings. A unitary cusp \(\pi\) of rank \(d\) is taken with a real shift \(t\) such that at each embedding the translated infinitesimal exponents are distinct integers. Thus \(\pi|\det|^{t+(d-1)/2}\) is regular algebraic. For a sum the same \(t\) works across its constituents and the combined translated list is distinct. This includes the unitarization of a regular algebraic cusp in the usual normalization.

Indeed the finite and infinite unitary generic bounds give real displacements strictly between \(-1/2\) and \(1/2\) from the tempered axis, by Luo--Rudnick--Sarnak and M\"uller--Speh as reported in {[}BB, \S{}1.1, discussion following (1.1) and n.~1{]} (sharpening {[}JS{]}). For each unitary type the displacements occur in opposite pairs with the same multiplicities. Indeed unitarity identifies the contragredient with the complex conjugate, and uniqueness of the tempered inducing data gives the pairing. At a complex place nonzero opposite displacements would produce a nonzero difference of absolute value less than one in an integral spacing. At a real place the same argument applies to a pair of equal unitary Weil types with opposite displacements, using the complex restriction. Thus the infinite parameters are tempered. Their exponents are real after the real unitarizing twist and are then opposite half-integers on each complex character. This gives \(t\in\frac12\mathbb Z\) and at most one real line at a real place, since all such lines restrict to the trivial character there. The lists remain regular on extension. In a descent the restrictions to the complex Weil subgroups likewise determine regularity.

The \emph{arithmetic} roots at good places are the unitary roots multiplied by \(q_v^{-t}\). Coefficient conjugation acts on them literally. More fully, use Clozel's conjugation theorem {[}Cl, Th. 3.13, p.~112{]} on the algebraic twist above and undo that twist. At good places the \(j\)-th elementary coefficient in arithmetic units is the eigenvalue of the unnormalized spherical double coset with \(j\) uniformizers multiplied by \(q_v^{j(j-1)/2}\). Indeed the double coset contributes the Satake factor \(q_v^{j(d-j)/2}\) and the algebraic twist contributes \(q_v^{-j(t+(d-1)/2)}\). At \textbf{all} finite places use the Tate normalization of local Langlands, equivariant under field automorphisms {[}CT, \S{}2.1{]}. This is the parameter of the algebraic twist with the additional power \((1-d)/2\) of the norm. In particular the total shift is exactly \(t\), also for even rank. In rank \(a\) the two shifts are 
\[
\underbrace{\left(t+\frac{a-1}{2}\right)}_{\text{automorphic twist}}
       +\underbrace{\frac{1-a}{2}}_{\text{Tate normalization}}=t .
\]

Consequently if the good polynomials are over \(B\), the entire arithmetic support at any finite place is invariant under \(\operatorname{Aut}(\mathbb C/B)\). In fact the algebraic conjugates after undoing the twists give the same isobaric sum by uniqueness. If real norm displacements occur before identifying the constituents, use uniqueness for essentially unitary sums. One proof is to compare a constituent of extremal displacement against its unitarized dual by incomplete Rankin products, so its pole occurs on the rightmost line and every factor farther inside its own convergence region is a unit. Remove matched constituents and iterate, using both lists together. We use the same reasoning for conjugation up to finite twists.

Write a finite block in unitary convention as 
\begin{equation*}
U|\cdot|^b\otimes\operatorname{Sp}(j),
             \qquad |b|<1/2,
\tag{2.2}
\end{equation*}
 where \(U\) is irreducible unitary with finite inertia and \(\operatorname{Sp}(j)\) denotes the \(j\)-dimensional irreducible of the special linear factor. The lists at each length \(j\) of 
\begin{equation*}
U|\cdot|^{t+b+(j-1)/2}
\tag{2.3}
\end{equation*}
 are separately coefficient invariant. In the Tate convention take the quotient of \(\ker N\cap\operatorname{im}N^{j-1}\) by \(\ker N\cap\operatorname{im}N^j\) for the monodromy operator \(N\). This argument avoids treating the half-norm as rational. All these assertions commute with restriction. A weak match over a field in a solvable Galois closure has the prescribed infinity parameters. Indeed its change to the closure equals the original change there by uniqueness. At a real place the only possible remaining sign is fixed by the determinant, which agrees everywhere by uniqueness for Hecke characters. This argument also supplies the common shift for a weak match originally given only as a unitary sum.

\textbf{Hilbert powers.}

We write \(f\) in unitary normalization with finite central character \(\epsilon\). The corresponding arithmetic shift is \(-w/2\), so that the determinant is \(\epsilon(v)q_v^w\). Integer Tate shifts do not affect the oddness test on \(w\). Over a totally real field a unitary algebraic central character in this convention has finite order, by its infinity type and finiteness of ray class groups. A non-CM regular algebraic binary cusp has discrete series at the real places by the preceding discussion. We use Newton and Thorne {[}NT, Theorem A{]} on this \textbf{original} field. Put \(P_j=\operatorname{Sym}^j f\) for \(j\ge1\). In every positive degree \(m\) the lift \(P_m\) is a cusp with the symmetric parameters everywhere. Its shift is \(-mw/2\) and its exponents are a regular arithmetic progression at each embedding. In fact the finite binary parameters are tempered as well. A nonzero real exponent \(b\) of a unitary block in rank two would come from a line, since the opposite exponent also occurs. Its \(m\)-th power gives a line of center \(mb\) in the all-place lift \(P_m\), contradicting the strict bound of \S{}2.1 for large \(m\). Thus all the symmetric parameters are tempered and the good unitary roots have modulus one.

We use the regular compatible binary system with these good polynomials and distinct labelled Hodge--Tate weights {[}BLGGT, Theorem 2.1.1 and \S{}5.1{]}, {[}NT{]}. Each member stays irreducible on every open subgroup. To recall the argument, a decomposition into lines would realize the cusp at good places as a sum of Hecke characters by the equivalence between one-dimensional geometric characters and algebraic Hecke characters {[}SeA, Ch. III{]}, impossible by uniqueness. On a normal open subgroup semisimplicity persists. Two equal characters are excluded by the weights. Two different ones would be exchanged and give a quadratic self-twist, by taking opposite signs on the lines. By Chebotarev and prime cyclic transfer the cusp would be induced from a quadratic field, necessarily CM since no real place could split. Thus the connected algebraic image acts irreducibly. Its projective image is \(\mathrm{PGL}_2\) since any proper connected subgroup is solvable, hence triangularizable. Its derived group contains \(\mathrm{SL}_2\). The symmetric powers consequently remain irreducible on every open subgroup. On any tower of cyclic changes a first splitting would give a finite self-twist, impossible by Schur's lemma on the kernel of the twist and the comparison of good polynomials. This proves persistence of cuspidality, also starting at a field already having an isobaric change, by further change to a common solvable Galois closure.

If \(R/F\) is solvable Galois, totally real or CM, every \(P_j\) has genuine cuspidal change to each intermediate \(D\). Here is a proof for these particular systems. All intermediate fields are totally real or CM by centrality of complex conjugation in a CM normal closure. Change cyclically to \(R\). Descend to \(D\) through prime cyclic steps, always matching the original restricted Galois system. At one step the upper cusp is invariant by its good spectra. Any descent is regular in the translated shift by restriction at the complex Weil groups. Indeed if the two initial exponents are \(u>v\) at an embedding, the list is \((j-i)u+iv\) for \(0\le i\le j\). Add the common shift \(t=-jw/2\) to obtain integral exponents. For the rank \(a=j+1\) unitary descent \(\pi\), apply {[}HLTT, Thm. A{]} to the regular algebraic twist \(\pi|\det|^{t+(a-1)/2}\). In the Tate normalization {[}CT, \S{}2.1{]} the local twist by \((1-a)/2\) leaves exactly the arithmetic shift \(t\). Equivalently {[}Sch, Cor. V.4.2{]} applies to the regular \(L\)-algebraic twist \(\pi|\det|^t\) with the same good polynomials. In this alternative take the exceptional set pulled up from a finite set of rational primes including those ramified in the field and those under the excluded places, as at the end of {[}Sch, \S{}V.4{]}. The same normalization applies at real places which become complex, since restriction keeps the list of exponents. Its central character after returning to unitary normalization is finite by the change upstairs. The attached Galois representation agrees on the upper subgroup with the original symmetric system by the good polynomials, and is therefore irreducible. By Schur's lemma the discrepancy below is a character of the cyclic quotient. Correct by that character and repeat.

This proves the good comparisons on all \(D\). At finite places away from the chosen coefficient prime the semisimple Weil supports agree with the original restrictions by the semisimplified local-global compatibility theorem of {[}Va, Theorem 1, p.~2{]}, also applied on \(F\). In this comparison taking a symmetric power before semisimplification gives the same semisimplified Weil representation as taking it afterwards, by the filtration on the symmetric power. One may change the coefficient prime for each place. Both parameters are tempered by further change to \(R\). In a tempered support the exponent \((h-1)/2\) of the longest remaining string identifies its unitary types and multiplicities. Remove the entire strings and repeat. This proves equality with monodromy. At infinity the complex restrictions are prescribed by the common top. The regular binary symmetric list permits at most one real line since the exponents are distinct and an invariant complex character has equal weights on both sides, hence zero after unitary normalization. Its sign is fixed by the determinant, itself prescribed by character uniqueness. This proves the fact. For a modular non-CM elliptic curve over \(F\) it suffices to know the good matching with a parallel weight-two Hilbert cusp. Indeed the Tate module has open image by {[}Se72{]}, excluding a CM self-twist of the cusp by Schur's lemma on the kernel of the twist. Use good comparison to identify the arithmetic attachment with first cohomology. Its unitary local parameters are tempered, by the Weil bound after potential good reduction and the length-two special representation of the Tate curve up to quadratic twist after potential multiplicative reduction {[}SilA, Ch. V{]}, {[}Ro, \S\S{}14--15{]}. The argument with the semisimple support just given identifies the full parameters. The real plane is determined by weight two. Restoring arithmetic normalization in degree \(j\) replaces the unitary variable \(s\) by \(s-j/2\).

\textbf{Lemma 2.2 (simultaneous real auxiliary field).} Given finitely many non-CM elliptic curves over a totally real \(F\) and finite Galois extensions \(L\supseteq R\) over \(F\), with \(R\) totally real or CM, there is a totally real or CM extension \(B/F\) Galois and containing \(R\), with \(B\cap L=R\), such that on \(B^J\) for every solvable \(J\le\operatorname{Gal}(B/F)\) all their positive symmetric powers have genuine strong cuspidal realizations. One may replace \(L\) in the avoidance condition by any fixed larger finite Galois extension of \(F\). One may include non-CM regular Hilbert binary systems, using their prescribed restrictions.

\textbf{Proof.} Write \(R_0\) for \(R\) if real and for \(R^+\) otherwise. In particular \(R_0/F\) is totally real Galois. Apply {[}BLGGT, Theorem 5.4.1{]} with initial extension \(R_0/F\) and avoidance field \(L\). The restricted first cohomology systems are regular, weakly compatible and polarized by the determinant, with the alternating pairing and multiplier of sign minus at every real place. Absolute irreducibility on every open subgroup follows from {[}Se72{]} or from semisimplicity and the endomorphism theorem {[}Fa{]}. The same conditions for the Hilbert inputs follow from the binary systems just described. We obtain a totally real extension \(B_0/R_0\) disjoint from \(L\) over \(R_0\), Galois over \(F\), on which the systems are automorphic. Take \(B=B_0R\). The intersection assertion follows by linear disjointness. The comparison at \(B_0\) uses the good attachment and the support argument above, and {[}NT{]} there gives all the powers. Passage to \(B\) is at most quadratic. On \(B/B^J\) repeat the corrected cyclic descent above with the given Galois systems. It uses their invariance at good places and irreducibility after restriction, without presupposing a cusp over \(F\) for an elliptic input. \(\square\)

For later pole comparisons we record the following consequence. For two non-CM curves over \(F\) which are not geometrically isogenous, the joint connected derived image of the two binary systems is the product of the two special linear groups. Otherwise the kernel argument for two simple Lie algebras gives a graph. In the projective groups all automorphisms are inner, and the normalizer of the diagonal is the diagonal. Thus the two systems become projectively isomorphic on an open subgroup. The scalar discrepancy has square one by the determinants. After a further quadratic or trivial extension the systems are isomorphic, contradicting {[}Fa{]}. It follows in particular that two positive symmetric powers of the different curves cannot become twist-equivalent after a finite extension. Comparing endomorphisms removes the twisting character and the differing weight normalizations. For Hilbert systems the same argument applies under the stated projective independence.

\subsection{Generic roots and odd descent}

\textbf{Lemma 2.3.} Let \(\alpha_v,\beta_v\) be the arithmetic roots of the binary polynomial at a good place \(v\). For any fixed number field \(B'\) containing the original good coefficients, the places where this polynomial splits in \(B'\) have natural density zero. The places where \(\alpha_v/\beta_v\) belongs to any specified finite list also have natural density zero. The inverse images of these exceptional sets in any fixed finite extension still have natural density zero.

\textbf{Proof.} For the ratio assertion apply algebraic Chebotarev {[}RaJ{]} to \(\operatorname{tr}^2/\det\) on the binary image. It is nonconstant on every component by the special linear subgroup. Alternatively a proper analytic zero set on the compact image has Haar measure zero, and finite Chebotarev applied to neighborhoods gives the claim.

For the splitting assertion enlarge the coefficient field once for the models of {[}BLGGT, Lemma 5.3.1(3){]}. Choose arbitrarily many sufficiently large rational primes \(\ell\) split completely there and in the normal closure of \(B'\), in the sets of Dirichlet density one supplied by {[}BLGGT, Proposition 5.3.2{]} for the binary system and its symmetric square. Both are regular and strongly irreducible. The splitting condition has positive Dirichlet density, so the intersection is infinite. This is the only use of Dirichlet density in choosing the auxiliary primes. Use one integral realization over \(\mathbb Q_\ell\) at each. The residual binary and its symmetric square are absolutely irreducible, since one may reduce the symmetric lattice. Thus the traceless endomorphisms are irreducible under conjugation.

For all sufficiently large chosen primes the image contains \(\mathrm{SL}_2(\mathbb F_\ell)\). In fact otherwise first consider images of order prime to \(\ell\). By the prime-to-characteristic Jordan theorem {[}Col{]} these have abelian normal subgroups of uniformly bounded index. For this use of Jordan's theorem one can lift the prime-to-characteristic group successively modulo powers of the prime, since the obstruction in second cohomology with additive matrix coefficients vanishes by averaging. The lift is faithful by reduction. Each such abelian subgroup is scalar, since two different weights would preserve the line of diagonal traceless operators. Bounded projective exponent for infinitely many primes would imply the same exponent on all characteristic-zero good ratios by reduction, contradicting the first assertion. For the remaining primes an element of order \(\ell\) gives a nontrivial transvection. Conjugation gives one with a different fixed line by irreducibility. The two groups of powers, in coordinates on those lines, give both elementary unipotent groups over the prime field and generate the asserted subgroup.

The commutator of the joint image projects onto each special linear group by perfection. It is their product by Goursat's lemma, since their only simple quotients are the pairwise nonisomorphic projective groups. In each fixed determinant coset of \(\mathrm{GL}_2(\mathbb F_\ell)\) a proportion bounded below independently of \(\ell\) has irreducible characteristic polynomial. Use multiplication by elements of \(\mathbb F_{\ell^2}^\times\) of that norm outside \(\mathbb F_\ell\). There are at least \(\ell-1\) choices before identifying conjugates in pairs, each class with centralizer of order \(\ell^2-1\). Splitting in \(B'\) forces splitting in every chosen reduction outside finitely many places. For each fixed \(k\) the finite Chebotarev theorem gives an upper bound \((1-c)^k\) for the upper \textbf{natural} density of splitting places of the original field, with \(c>0\) independent of \(k\). Letting \(k\) tend to infinity gives natural density zero. Bounded-degree pullback preserves zero density since norms do not decrease and the number of overplaces is bounded. \(\square\)

In particular all bounded positive powers of the symmetric lists may be assumed simple with nonzero trace on this same kind of generic set. Indeed the traces are geometric sums. When using a cusp already known to be a restriction of the given source to another field we always pull back the generic set from the original field. Every absolute degree-one place upstairs lies over one downstairs. The Galois systems used at these places are restrictions of the original systems.

For elliptic inputs the same statement holds over \(F\) before any automorphic change. Indeed the adelic open image theorem {[}Se72{]} supplies the independent large reductions with rational coefficients, and the preceding count applies directly. If \(a,b\) are the two arithmetic roots, \(a/b\) has bounded algebraic degree. Thus exclusion of the finite set of possible roots of unity gives infinite order at a set of natural density one. The pulled-back pairs retain the interchange over any fixed coefficient enlargement, since any fixed positive powers of the two roots remain distinct.

\textbf{Lemma 2.4 (odd descent).} Let \(M/Y\) be odd solvable Galois. Suppose that the prescribed powers of a fixed system above have actual strong cuspidal realizations on \(M\). The system, its determinant and the power prescriptions are defined over \(Y\) by restriction from the initial field. In each positive degree \(j\) there is a unique cusp \(S_j\) on \(Y\) with this change and 
\begin{equation*}
S_j^\vee\otimes\epsilon_Y^j=S_j,
\tag{2.4}
\end{equation*}
 where \(\epsilon\) is the unitary binary determinant. These choices commute with transport and with cyclic changes after adjoining any tower from \(Y\). They are tempered, have the prescribed infinity, and agree with the prescribed lists on a common set of natural density one for every fixed finite list of degrees.

\textbf{Proof.} At a prime cyclic step the upper cusp is invariant by its prescribed good lists. On its descent torsor the operation in (2.4) has the form \(\nu\mapsto\delta\nu^{-1}\) for a character of that step. There is exactly one fixed point since the order is odd. In the general case first use a normal subgroup of prime index. Uniqueness for that subgroup gives invariance for the final step. Uniqueness for the whole group follows from Lemma 2.1 since the square of any ambiguity character would be a relative self twist. After adjoining a tower \(T\), the upper family on \(TM\) stays cuspidal by irreducibility on open subgroups. Thus the actual changes on \(T\) are still cuspidal and give the same choices there. Temperedness is detected on restriction to a finite-index subgroup of the Weil group. Infinity is unchanged since every real place splits in the odd extension. Set \(S_0=1\). The determinant in degree one is \(\epsilon_Y\) by binary duality and absence of relative self twists. If the binary is genuine, \(S_j\) is genuine through degree four by \S{}2.7 and uniqueness, using cuspidality after change to \(M\).

In arithmetic units the polynomials of \(S_j\) are over any number field containing the original good coefficients and determinant values. Indeed \(S_j\) is regular in the indicated shift by its infinity parameters. Conjugation over that field, followed by undoing the shift, preserves its upper identification and (2.4) at good places. The duality operation in arithmetic units inverts the roots and multiplies by \(\epsilon_Y^j q^{jw}\) in determinant weight \(w\). The conjugate has unitary central character since its upper change does. By uniqueness it equals \(S_j\). The same arithmetic stability holds at finite exceptional places by \S{}2.3, separately on the highest lines. In particular for an elliptic input it holds over \(\mathbb Q\).

At the generic places of Lemma 2.3 the common odd power of the two lists has distinct entries. Label the candidate entries by the prescribed arithmetic monomials \(a^{j-i}b^i\) times factors \(u_i\) of order dividing \([M:Y]\). Enlarge the fixed coefficients to include these possible roots of unity. An automorphism exchanging \(a,b\) gives \(u_i=u_{j-i}\). Equation (2.4) gives \(u_i u_{j-i}=1\), since the powered pairing is unique. Thus every \(u_i=1\). This proof permits the initial underlying prime to be replaced by its lift of bounded residue degree. \(\square\)

We use the following prime-count consequence. For genuine tempered cusps with no translated contragredient pole in the given standard or Rankin product, its logarithmic derivative is regular on \(\Re s=1\). The good prime powers of exponent at least two give an absolutely convergent series on \(\Re s>1/2\). To the real and imaginary parts of the first-prime coefficients separately add a sufficiently large constant times the ordinary prime coefficients, using the conjugate Dirichlet series for the decomposition. Wiener--Ikehara {[}Ko{]}, followed by subtraction and partial summation, gives \(o(\operatorname{Li}(Z))\) for the unweighted sum through norm \(Z\). The proof works for a bounded virtual list whenever its incomplete product is meromorphic and a unit locally along that line. Replacing bounded traces on a set of natural density zero costs \(o(\operatorname{Li}(Z))\). For a finite induction only primes of relative degree one contribute to the first trace on the base. The omitted primes upstairs have count \(O(\sqrt Z)\) in fixed extensions. This justifies projection of the means with complex coefficients.

\subsection{A phase lemma and absolute degree one}

\textbf{Lemma 2.5.} Here and below a finite omission can be enlarged to contain all places over finitely many rational primes. Consider a quotient of finite products of completed standard and Rankin functions, in unitary normalization, with integral exponents and total signed degree over the rationals zero. The same argument applies to meromorphic products furnished with (2.1) whose dual is obtained by complex conjugation in the unitary convention and whose archimedean factors are the usual gamma products, with total signed degree zero. Denote the logarithm of its incomplete Euler product by 
\[
\sum_{p,k\ge1} a_{p,k}p^{-ks},
\]
 with \(p\) running over retained rational primes. Assume the logarithm at each fixed \(p\) is absolutely convergent at one half and 
\begin{equation*}
\sum_{j\ge0} M_j^2<\infty,\qquad
 M_j=\sum_{j\le k\log p<j+1}|a_{p,k}|p^{-k/2}.
\tag{2.5}
\end{equation*}
 Then every \(a_{p,k}\) vanishes.

\textbf{Proof.} On \(\Re s=1/2+\eta\) with \(\eta>0\) the absolute sum is bounded by \(\sum_j M_j e^{-\eta j}\), finite by Cauchy--Schwarz. For any finite subsum with frequencies \(\lambda=k\log p\) and coefficients \(b_\lambda=a_{p,k}p^{-k/2}\), Gaussian majorization gives, for \(T\ge1\), 
\[
\frac1T\int_T^{2T}\left|\sum b_\lambda e^{-it\lambda}\right|^2dt
 \ll\sum_{\lambda,\mu}|b_\lambda b_\mu|e^{-T^2(\lambda-\mu)^2/4}
 \ll\sum_j M_j^2 .
\]
 For the first inequality majorize the interval indicator by \(e^4 e^{-t^2/T^2}\) and take the Gaussian Fourier transform. For the second, group the frequencies into the unit intervals of (2.5) and use \(2M_jM_l\le M_j^2+M_l^2\). The resulting constant is at most \(C=e^4\sqrt{\pi}\sum_{h\in\mathbb Z}\exp(-(\max\{|h|-1,0\})^2/4)\).

Write \(F\) for the incomplete product, \(F_X\) for the product over retained primes \(p\le X\), and \(M_j(X)\) for the mass in (2.5) from \(p>X\). On the line \(s=1/2+\eta+it\) the same bound applies to the tail of the logarithm, since damping only decreases the masses. For \(z\ne0\) put \(\Phi(z)=z/\bar z\). The identity \(\Phi(e^w)=e^{2i\operatorname{Im} w}\) gives \(|\Phi(e^w)-\Phi(e^{w'})|\le2|w-w'|\). As \(\eta\) decreases to zero, the finite prime product converges pointwise by local absolute convergence, and \(F\) has boundary values off its discrete divisor. Fatou's lemma therefore gives 
\[
\frac1T\int_T^{2T}|\Phi(F(1/2+it))-\Phi(F_X(1/2+it))|^2\,dt
 \le 4C\sum_j M_j(X)^2 .
\]
 The right side tends to zero independently of \(T\ge1\) by dominated convergence in (2.5).

On the critical line the completed equation gives the complete product divided by its conjugate as a constant unit times a linear phase. Removing gamma factors and applying Stirling gives 
\[
u e^{iat}t^{ic}(1+o(1)),\qquad |u|=1,\quad a,c\in\mathbb R,
\]
 since the signed degree cancels the term in \(t\log t\). Deleting the exceptional primes adds finitely many circle phases. They are smooth after cancelling removable points on the circle, since the quotient by the conjugate has modulus one. Include their inverses with the approximants. At a retained \(p\) the phase is the exponential of the difference of an absolutely convergent power series without constant term and its conjugate on the unit circle. Its winding number is zero. If any coefficient at \(p\) is nonzero, it is nonconstant by Fourier uniqueness. Every Fourier coefficient then has modulus bounded by a fixed \(\rho<1\), since equality in the triangle inequality would give a monomial and the coefficients tend to zero.

If a coefficient at \(p\) is nonzero, fix \(X\ge p\). Take the normalized mean of the approximating phase, including the inverses of the exceptional phases, against \(\bar u e^{-iat}t^{-ic}\) on \([T,2T]\). Replace each circle function by its Fej\'er polynomials. They converge uniformly, and the coefficient bounds \(1\) and \(\rho\) are preserved. By unique factorization at most one frequency tuple cancels the linear frequency \(a\). Its contribution has modulus at most \(\rho\), even with the factor \(t^{-ic}\). Every other term tends to zero by integration by parts. Passing to the uniform limit bounds the limsup of the absolute mean by \(\rho\). For the true phase the mean tends to one by Stirling. Cauchy--Schwarz and the preceding tail bound give a contradiction as \(X\) tends to infinity. \(\square\)

\textbf{Application.} For bounded good traces at all powers, equality of first traces at the absolute degree-one places off finite omissions gives (2.5) whenever the logarithm in question is the corresponding signed difference. The terms of absolute exponent two have mass \(O(1/j)\) by the elementary prime upper bound on each such interval. Higher exponents are absolutely summable. A finite character can be chosen trivial at one place and ramified at its companions over the same rational prime by Grunwald--Wang {[}NSW{]}, allowing order enlargement. New ramification in an unramified comparison makes both factors one, also after pullback along unramified extensions. Consequently the fixed deletion can be kept independent of this choice. This separates individual places when the twists are native to that field, and separates the aggregate over a base place for twists from the base.

\textbf{Proposition 2.6.} On all intermediate fields \(D\) of a solvable Galois extension \(L/F\), let \(\Pi_D,\Theta_D\) be unitary isobaric sums of fixed respective ranks. The second can be the trivial line. Compare their good tensor lists with restriction of the tensor list on \(F\). Suppose at every place where they differ the lists, after cancelling common terms, have all surviving entries of modulus one. Suppose further that at every good place of absolute residue degree one their traces agree with the prescription. Both hypotheses allow fixed finite exceptions. Then the full good tensor lists agree outside a finite set.

\textbf{Proof.} For any nested pair in the family the two conditions hold relative to that pair. Indeed taking powers preserves a signed difference supported on the circle, and a place of absolute degree one has degree one down the entire chain. The term \emph{tensor list} requires only ordinary Rankin factors.

We shall compare quotients of signed degree zero whose good logarithms are the indicated differences, with a common character on the target. At an absolute exponent \(b=k f(w/p)\) the damped log difference is bounded by a constant times \(p^{-b/2}/k\). Terms with \(b=1\) vanish. For \(b=2\) the unit interval masses are \(O(1/j)\) by the elementary upper bound for the prime count, and those with \(b\ge3\) are summable. Thus Lemma 2.5 gives equality at each rational prime separately. We can isolate one place of the field supplying the twists by a character trivial there and ramified at its companions over the same rational prime. This follows by weak approximation of square classes or the Grunwald--Wang theorem {[}AT{]}. All extensions in the calculation are unramified off the fixed deletion. At newly ramified places both local factors disappear because norms of units are onto in unramified extensions. The fixed deletion is independent of the separating twist.

Induct on the order of the Galois closure for an inclusion, using all intermediate lists. A composite step can first be split at a primitive first step and then treated over the new base with smaller closure. If the first step uses the full group, use the primitive argument directly. A cyclic prime step follows by changing both lower sums by cyclic transfer, applying the preceding comparison upstairs and separating by twists there.

In a nonnormal primitive step write \(K\) for the current base and \(P\) for the closure, with group \(V\rtimes H\) and target \(Y=P^H\). Indeed a minimal normal subgroup of a faithful primitive solvable permutation group is elementary abelian and transitive, hence regular. Its point stabilizer acts faithfully and irreducibly on it. For every proper \(J<H\) the comparisons from \(Y\) and from \(K\) to \(P^J\) are already known. For the latter first pass to \(P^{VJ}\) inside \(P^V\) and then use the smaller group \(VJ\). Hence a prime of \(Y\) whose Frobenius in \(H\) generates a proper subgroup is settled by taking a place of relative degree one on \(P^J\) for that subgroup.

The permutation representation on \(V\) has a Fourier decomposition 
\begin{equation*}
\mathbb C[(V\rtimes H)/H]=
        \bigoplus_{[\lambda]\in H\backslash\widehat V}
           \operatorname{Ind}_{V H_\lambda}^{V H}\widetilde\lambda .
\tag{2.6}
\end{equation*}
 Here \(H_\lambda\) is the stabilizer and the tilde extends the weight trivially on it. Projection gives the prescribed good product on \(Y\) as a product of genuine Rankin functions over \(P^{V H_\lambda}\), twisting one factor by the indicated line. All these smaller comparisons hold by induction. The dimension identity gives signed degree zero on dividing, also with any common twist from \(K\). Thus we obtain equality aggregated over each place of \(K\) by the first paragraph. If some prime remains, \(H\) is cyclic. A cyclic irreducible faithful action is multiplication by scalars in a finite field, so every nonidentity element fixes only zero. A Frobenius fixing a point and generating its stabilizer has just that fixed point and all other cycles of length \(|H|\). The latter have trivial Frobenius in the stabilizer after taking this power and are already settled. Cancelling them proves the claim. \(\square\)

\subsection{Localization and a positive form}

Suppose two completed products agree at all good places with their duals and at infinity. If the comparison is available with arbitrary line twists, choose the line trivial at one finite place and sufficiently ramified at every other exceptional place. This kills all the latter local factors and duals, since inertia is finite on each Weil part and local norms map open groups to open groups. Prescribed finite-order local characters can be included, and an unramified unitary part inserted by translation of the variable. If at the remaining place the quotient and its dual are units in \(\Re s\ge1/2\), (2.1) makes the quotient a unit everywhere. It is rational in the inverse norm variable and equal to one at zero in that variable, hence identically one. The same applies to an aggregate over a base place. If only the bound on the line \(\Re s=1\) is known, reflection gives equality of orders at zero. These arguments allow different conductors.

For local blocks as in (2.2) write \(b_k(P,Q)\) for the pole order at zero of \(L_k(s,P\otimes Q^\vee)\), extending bilinearly. Put \([P,Q]_k=(b_k(P,Q)+b_k(Q,P))/2\). Clebsch--Gordan and the invariant space for Frobenius give 
\begin{equation*}
b_k((U,b,i),(V,c,j))=
 \mathbf{1}_{U\simeq V}
  \left(\mathbf{1}_{i=j,\,b=c}+\mathbf{1}_{|i-j|=1,\,b-c=-1/2}\right).
\tag{2.7}
\end{equation*}
 Indeed the exponents are \(b-c+(|i-j|+2a)/2\) for \(0\le a<\min(i,j)\) and \(|b-c|<1\). The off-diagonal terms join neighbors on disjoint finite paths. Each vertex has at most one neighbor of either adjacent length, since at most one of \(b\pm1/2\) belongs to the open interval. A cycle is impossible at a vertex of greatest length. On each path the quadratic form is 
\begin{equation*}
\tfrac12\left(x_1^2+x_s^2+
                               \sum_{i=1}^{s-1}(x_i+x_{i+1})^2\right),
\tag{2.8}
\end{equation*}
 including \(s=1\). Thus it is positive definite. Here the paths are those on the finite union of the supports in the comparison.

We describe the tests that let us use this form. Suppose the prescribed change \(R\) of an actual source and an actual sum \(S\) on \(Y\) agree at infinity and almost everywhere. Suppose the permutation module for \(Y\) over the base is a sum of line inductions from fields already having strong changes of the source. A \emph{test} is a unitary isobaric representation on the base having strong changes on \(Y\) and those fields, with bounded Weil parameters and zero monodromy at the place being tested. For the mixed comparison below we take the test tempered at all finite places. To see exactly which functional equations are available, let the base be \(F\), let \(\pi\) be the source, and write the permutation representation as a sum of inductions of lines \(\lambda_i\) from \(F_i\). For \(\Theta\) equal to the source or the test and \(\xi\) any character of \(F\) we have, in completed notation, 
\[
L_Y(s,R\otimes\Theta_Y^\vee\otimes\xi_Y)
       =\prod_i L_{F_i}\bigl(s,\pi_{F_i}\times
                  (\Theta_{F_i}^\vee\otimes\lambda_i\xi_{F_i})\bigr).
\]
 On the left the restriction \(\Theta_Y\) is interpreted formally when \(\Theta=\pi\). This identity follows at each base place by tensor projection and the double cosets of the decomposition group, with the product over all places above it. The dual identity uses the inverse lines, which also induce to the permutation module. Thus both prescribed products have functional equations. The actual products have the same properties directly. For example the endomorphism product on an inducing field is that of the changed source with its dual twisted by the inducing line. This expansion uses the entire parameter, including the auxiliary special linear variable.

Fix a base place \(v\) and take the character trivial there and sufficiently ramified at every other exceptional base place, using {[}AT{]}, allowing twice a prescribed exponent. This suppresses both factors and their duals there since inertia is finite and norms of open subgroups are open. The remaining mixed ratio over \(w\mid v\) and its dual are units for \(\Re s\ge1/2\) by (2.2). Their functional equations make the ratio a unit everywhere, since quotients of epsilon exponentials have no divisor. It is rational in \(q_v^{-s}\) and one at zero in that variable. Thus the mixed factors agree in aggregate. For the endomorphism ratio the same argument gives a unit at one since the sum of two displacements is greater than \(-1\). Reflection gives a unit at zero, hence 
\begin{equation*}
\sum_{w\mid v} b_{Y_w}(S_w,S_w)
               =\sum_{w\mid v} b_{Y_w}(R_w,R_w).
\tag{2.9}
\end{equation*}

For a unitary basic type of the source available up to unramified twist as the local test, the mixed identity determines the multiplicities paired against its restriction, separately for each length and real center. Indeed translating \(s\) reads at phase one the dimension of the intertwiner space against the Weil action on the kernel of monodromy, with endpoints \(b+(j-1)/2\). Weight each block by its multiplicity against the test, adding over the completions by induction to the base or, equivalently, Frobenius reciprocity. Explicitly for a unitary basic test type \(T\) over the base, a block \((U,b,j)\) at \(w\) contributes \(\dim\operatorname{Hom}_{W_{Y_w}}(T|_{W_{Y_w}},U)\) to the pole order at \(s=-b-(j-1)/2\). An unramified unitary twist can be removed by shifting the whole product vertically, since the normalized absolute value restricts to the normalized absolute value. These nonnegative integer weights are paired at opposite centers by unitarity. The smallest remaining endpoint \(e\) has nonpositive center, so \((j-2)/2<e\le(j-1)/2\) determines \(j\). Remove it and its partner \(j-1-e\) if distinct, and iterate. This argument is valid for a reducible restriction. If all original types are available, (2.7) therefore gives \(\sum_{w\mid v}[S_w-R_w,R_w]_{Y_w}=0\). Subtract twice this equality from the difference in (2.9). Positivity forces equality at each completion.

In the simultaneous problem the permutation hypothesis is obtained by induction on the target degree. For \(Y=L^H\) choose a subgroup in which \(H\) is maximal, pass to its faithful primitive quotient, apply (2.6), inflate and induce to the whole group. Every orbit on \(\widehat V\) has size less than \(|V|\) because the trivial weight is fixed and \(|V|>1\). Thus every inducing field has smaller degree than \(Y\) over the original base. In this induction the tests are needed only for the original types. For an individual target the same proof works if the inducing groups in its permutation decomposition can all be taken subnormal in \(G\) and the tests are available on that target. In this case cyclic towers supply the inducing fields directly.

The multiplicity calculation applies to signed sums of paired blocks as well. For the endpoint reconstruction place all terms with negative coefficient on the other side, moving both members of an opposite-center pair together. In particular at a finite place of zero monodromy and finite unitary image, testing against the inverse of a line gives its virtual multiplicity by the order at zero. If the completed equations and good equality are available on all towers with every native line, this multiplicity is known on every finite-index subnormal local restriction. Indeed refine the corresponding local chain to cyclic prime steps and globalize one at a time with the entire degree at the chosen place by Grunwald--Wang {[}NSW{]}. At the end prescribe the given line, allowing a larger global order. One can restrict first to a finite quotient recording all the local actions. On a metabelian quotient these tests determine the entire virtual character. For an irreducible choose a weight on the abelian derived subgroup. Its stabilizer contains that subgroup and hence is normal. On the weight space the derived subgroup acts by scalars, so the image is nilpotent of class at most two. Every irreducible of a finite nilpotent group is induced from a line on a subnormal subgroup. Indeed a primitive faithful irreducible would make every abelian normal subgroup central by the weight decomposition. In a nonabelian nilpotent group the preimage of a nontrivial cyclic subgroup in the center modulo the center contradicts this. Induction on the order now gives the assertion, including the original induction from the stabilizer.

\subsection{Low transfers and simultaneous local tests}

In small ranks we use the binary tensor product, the tensor product of ranks two and three, the symmetric square and cube, and the fourth power when the cube is cuspidal {[}Ram, Theorem M{]}, {[}GJ{]}, {[}KS{]}, {[}Ki{]}. Specifically use the all-place tensor comparisons of {[}Ki{]} Proposition 5.1.5 and {[}KS{]} Theorems A and 5.1. The tensor with the dual gives the adjoint after removing the trivial line, also by {[}Ki{]} Corollary 5.1.7. Use {[}KS{]} Theorem B for the cube and {[}Ki{]} Theorem 7.3.2 for the fourth. For a binary input of determinant \(\epsilon\) the latter's normalized fourth is \(\operatorname{Sym}^4\otimes\epsilon^{-1}\), so we restore the factor \(\epsilon\). For the exterior square of a cuspidal four we use {[}Ki{]} Theorem 5.3.1 with the local theorem {[}Hen{]}.

\textbf{The binary and cubic tests.} We use the full character-twist converse in ranks two and three {[}JL, Theorem 11.3{]}, {[}CPSII{]}, in the formulation of {[}CPS, Theorem 1 with no omitted places{]}. In each application take the restricted tensor product given by the prescribed local correspondences. The central character is global by the determinant, initial convergence follows in a right half-plane, and the tests use all unitary characters including imaginary translations. For the finite or unitary Weil inputs boundedness gives local genericity. For a restriction of a unitary generic parameter the exponents remain in the strict range of \S{}2.1. The blocks are still unlinked in the sense of the generic classification. Indeed if the center difference permits overlapping integral translates, equal parities force equal centers and different parities force a difference of one half. In the latter case the longer segment contains the shorter. This also verifies genericity after a restriction.

A finite-image irreducible binary Galois representation with solvable image has a cuspidal match at almost all places by Langlands and Tunnell {[}La{]}, {[}Tu{]}. To see the all-place assertion, form its local candidate and twist by any unitary character. Brauer induction {[}SeR{]} supplies the full equation and finite-order meromorphy. In \(\Re s>0\) compare with the entire cuspidal twist by removing the finitely many exceptional factors by multiplication by polynomials and reciprocal gamma functions and inserting the tempered finite-image data. The resulting product is holomorphic there. The dual equation gives entireness everywhere. On a sufficiently far right vertical line absolute convergence and Stirling give boundedness. Use reflection on the left and Phragm\'en--Lindel\"of for the entire finite-order function in between. The converse theorem and uniqueness give the assertion. A unitary Weil representation with finite solvable projective binary image is a character twist of one of these or a sum of lines, by Tate lifting {[}Pat, \S{}1.1 and Theorem 2.1.1{]} and the scalar ratio of two lifts. To see why a finite lift suffices, choose determinant-one representatives of the finite projective image. Their scalar defect is a cocycle with values in roots of unity. Identify all roots of unity with the discrete group \(\mathbb Q/\mathbb Z\) with trivial action. Tate's vanishing gives a continuous cochain on the absolute Galois group cancelling the defect. Its image is finite by compactness, so the corrected lift has finite image.

An irreducible induction of a unitary line from a cubic extension is strongly cuspidal. Every character test is a Hecke product on the cubic field. A pole up to translation would extend the inducing line to the ground field and make the induction reducible. Apply the ternary converse theorem. In a reducible induction there is a line summand, so the line extends by reciprocity. The remaining issue is the permutation module. In the nonnormal case this is one plus the dihedral two induced from a character of order three over the discriminant quadratic. The cyclic case is immediate.

For a binary or ternary cusp restricted to a nonnormal cubic apply the converse theorem to the prescribed restriction. The tests are Rankin products with the line inductions just constructed, by projection. In rank two the only possible pole comes from a twist of the dihedral two, which restricts to a sum of two lines. In rank three the exception is a twist of an irreducible cubic induction. Absorb the twist in its inducing character. Mackey restriction to the cubic is the sum of that line and a quadratic induction from the closure. These give the exact transfers also in the exceptions. This is the cubic method of {[}JPSS{]}.

\textbf{The alternating quartic.} We also use strong isobaric change of a binary cusp to the field fixed by a subgroup of order three in an \(A_4\)-extension. Section 5.1 proves this by realizing the induction of a line from the quartic, comparing the exterior square after passage to the cubic field and applying the character converse. When the acting group is smaller, use all orbits of the restricted four-letter action. A transitive proper subgroup is the Klein group, giving a tower. An orbit of length three comes from a cyclic three acting on that orbit, and the shorter orbits require only quadratic or trivial change.

\textbf{Globalization.} We give details of globalization, since an arbitrary local twist over a nonnormal field cannot be used in place of a restriction from the base. An irreducible unitary Weil type becomes finite after an unramified twist. A power of Frobenius centralizing the finite inertia image is scalar, so we can make that power trivial.

Lines of finite order globalize by {[}AT{]}. We only prescribe finitely many local components, allowing the global order to double in the special case of Grunwald--Wang. For a line in a unitary Weil test we first remove an unramified unitary twist. A local induction of a line from a quadratic or cubic field globalizes by approximating a defining polynomial and applying Krasner's lemma, then globalizing the line. Its restrictions are sums of inductions in degrees at most three by Mackey theory. The preceding argument supplies their strong matches.

For a primitive binary local type the finite projective group is tetrahedral or octahedral. We use here that finite local Galois groups are solvable, and the finite subgroup classification in \(\mathrm{PGL}_2\). Approximate the polynomial of the four-letter point field with the local permutation action unchanged. Indeed in the local splitting field choose disjoint small balls about the four roots and use Hensel's lemma. The global permutation group contains that local group, hence is \(A_4\) or \(S_4\). The projective embedding extends in the larger case since the tetrahedral embedding lies in an octahedral group inducing all its automorphisms. Lift the finite projective representation by Tate's lifting theorem {[}Pat, \S{}1.1 and Theorem 2.1.1{]} and adjust the scalar character at the place by {[}AT{]}. The resulting linear group is solvable as a central extension. Each irreducible binary restriction has a cusp at almost all places by Langlands and Tunnell {[}La, \S{}3{]}, {[}Tu{]}. The character converse just proved upgrades each such match to all places.

Availability of tests is closed under induction through local cyclic towers. Realize each prime step globally by {[}AT{]}, with one place above the given one, and use cyclic induction. On every intermediate field the Mackey terms are obtained after scalar extension of the tower, again by cyclic steps. In particular this proves availability for types with abelian inertia, including scalar wild inertia. Indeed the stabilizer of an inertia weight contains inertia, the weight extends across its cyclic Frobenius quotient, and the resulting multiplicity representation is a line. Induce along the unramified orbit.

\textbf{Proposition 2.7.} For simultaneous weak changes to all intermediate fields of a finite solvable Galois extension, with the prescribed parameters at infinity, all changes are strong if the original finite basic types are lines, binary types, inductions of lines of degree three or inductions of binary types across a quadratic extension. One can also use the cyclic towers just described. This includes every symmetric power of a binary parameter, with any character twist.

\textbf{Proof.} The induction on intermediate fields in \S{}2.6 applies because the Galois group is solvable. It remains to check the last inclusion. Nontrivial binary monodromy gives only lines as basic types, as does a sum of two characters. For a finite projective dihedral group all types have dimension at most two. In the tetrahedral and octahedral cases take the inverse image in \(\mathrm{SL}_2(\mathbb C)\), since multiplication by scalars does not change the invariant spaces of a homogeneous power. For the constituents trivial on the central sign the only types beyond dimension two are the ordinary threes. In the tetrahedral case these come from a nontrivial weight of the Klein four. Indeed its three nontrivial weights form one orbit, and an irreducible above that orbit is induced from a line on the four itself. In the octahedral case the same three weights are permuted transitively and their stabilizers have index three. Each weight extends across its cyclic stabilizer quotient of order two, so again the multiplicity space is one-dimensional. A three-dimensional constituent nontrivial on the four is therefore induced from a line, and one trivial there factors through \(S_3\).

For nontrivial central sign the binary tetrahedral group has just its natural plane and the two twists by nontrivial cubic characters. They are distinguished on a lift of a three-cycle by its nonzero trace, and exhaust the squared degree sum \(12\). Restrict from the binary octahedral group to this index-two subgroup. Each irreducible with nontrivial central sign restricts irreducibly or is induced from a plane, since an invariant plane extends over a cyclic quotient. The same reducibility on this index-two subgroup holds for the actual Weil action because the change of individual matrix representatives is scalar. Frobenius reciprocity gives the quadratic induction in dimension four. This proves the proposition. \(\square\)

\textbf{Independent low tensors.} For two independent binary systems with genuine symmetric cusps in the degrees used, the binary times binary and binary times symmetric square transfers are cuspidal if the necessary powers through twice the two indices are genuine cusps. To see this, write the endomorphism product at the unramified places by Clebsch--Gordan as the product of the pairings of the even powers through twice the two indices, each divided by the corresponding determinant powers. The two degree-zero factors paired together give a simple pole, and all the other terms are units there by \S{}2.3 and Rankin theory. Thus the isobaric sum has just one constituent of multiplicity one. On fields carrying descents whose changes to a common upper field have this property, cuspidality follows by change to that field, since no constituent can disappear.

\section{Uniform potential modularity}

We prove Theorem A. We include the proof of joint avoidance since the torsion field in this theorem has infinitely many coordinates.

\subsection{No nonsolvable totally real Galois quotient in the torsion compositum}

Consider one prime-power torsion field and its finite Galois image \(G\). For any complex conjugation \(c\) over a real embedding, the quotient by its normal closure in \(G\) is solvable. At two this is immediate from reduction modulo two and the congruence kernel. At odd \(p\) the reduction of \(c\) has eigenvalues \(1,-1\) by the determinant and its square. The higher congruence kernel is a \(p\)-group. It suffices to treat the reduced group, and we may pass to projective images since scalars are central.

If \(p\) divides the order of the linear reduction, it contains a transvection. Either its fixed line is invariant, giving a solvable group, or a conjugate yields a different fixed line and the group contains \(\mathrm{SL}_2(\mathbb F_p)\) by the two root groups. In the latter case use an eigenbasis for \(c\). Commuting with \(c\) gives each unipotent subgroup in full by multiplication by two up to sign. The quotient is then abelian.

For completeness let the projective group have order \(n\) prime to \(p\). A nonidentity element fixes just two geometric points of the projective line. Stabilizers of points are cyclic by the tangent character, since its kernel is unipotent. Counting fixed pairs gives 
\begin{equation*}
\sum_{i=1}^t(1-1/e_i)=2-2/n,
\tag{3.1}
\end{equation*}
 over the exceptional orbits with stabilizer orders \(e_i>1\). The nontrivial case has two or three terms. For two, both stabilizers have order \(n\). For three, ordering the \(e_i\) gives \((2,2,d)\) or \((2,3,d)\) with \(d=3,4,5\) by summing reciprocals. The former gives a cyclic subgroup of index two. The latter gives orders \(12,24,60\). The image of \(c\) is projectively nonidentity, so after killing it the order is at most thirty in the last cases. All such groups are solvable, for instance by the two-prime theorem and Sylow counting at thirty. This proves the assertion.

The following detail is needed for \textbf{joint} disjointness. A finite compositum has Galois group \(G\) in a product of the individual images, with surjective projections \(\pi_i\). Solvable factors are allowed too. Let \(N\) be the normal closure of one \(c\) and put 
\[
U=\bigcap_i N\ker(\pi_i).
\]
 Then \(G/U\) is solvable by the preceding calculation. For every \(i\) we have \(U=N(U\cap\ker\pi_i)\). Thus a left-nested commutator of length the number of factors in \(U/N\) can be computed using representatives in a different kernel at each argument. Its lift lies in the intersection of all kernels, hence is trivial. For one factor \(U=N\) directly. Therefore \(U/N\) is nilpotent and \(G/N\) is solvable. Any finite Galois totally real subextension of \(\mathcal T_F\) is solvable, since it lies in one such finite compositum and kills \(c\). This proof even works with one specified conjugation in the kernel.

\subsection{The common modularity field}

By {[}FLHS, Theorems 3--4, Proposition 4.1 and the proof of Theorem 5 in \S{}8{]}, only finitely many geometric invariants over \(F\) can fail \textbf{all three} absolute irreducibility tests 
\begin{equation*}
A[p]|_{G_{F(\zeta_p)}}\ \text{absolutely irreducible},
                      \qquad p=3,5,7.
\tag{3.2}
\end{equation*}
 Indeed simultaneous failure gives a point over \(F\) on one of the 27 modular curves of genus greater than one in {[}FLHS, \S{}8{]}. Faltings gives a finite set of points, hence a finite set of geometric \(j\)-invariants. This is the form of the finiteness statement we use throughout. Models of one such invariant may range through infinitely many twists. It matters that this concerns the tests themselves. Merely knowing finiteness of nonmodular curves over \(F\) would not suffice.

Choose one elliptic model over \(F\) per exceptional non-CM invariant. Apply {[}BLGGT, Theorem 5.4.1{]} to this \textbf{finite list} to obtain a common totally real Galois extension \(H/F\), linearly disjoint from any prescribed finite Galois avoidance field. The systems are the weight-one cohomologies, regular, totally odd polarized and irreducible on open subgroups by Serre and Faltings. Each is automorphic there. All other models of the same non-CM invariant are quadratic twists. If the list is empty the initial auxiliary field in the next sentence suffices. To ensure a nonsolvable group in either case, first include one totally real symmetric-five extension in the initial field of that theorem and take the systems restricted to it. Choose this initial extension disjoint from the avoidance field by specializing {[}SeT, \S{}3.5{]} the generic monic quintic with five distinct real roots at every real place, using Hilbert irreducibility with the avoidance field in the constants. The geometric group is the full symmetric group by the five independent roots. More explicitly, the initial field is the splitting field \(K_5/F\) of this quintic, Galois with group \(S_5\). The lower field in {[}BLGGT, Theorem 5.4.1{]} is \(F\) and the avoidance field over \(K_5\) is its compositum with the original avoidance field. This does not base change an already obtained cusp through an uncontrolled extension.

Put \(G=\operatorname{Gal}(H/F)\) and let \(P\) be its last derived term. Take a subgroup \(S\) minimal by inclusion with \(SP=G\). It is solvable. Indeed \(S\cap P\) is contained in the Frattini subgroup of \(S\) since any maximal subgroup missing it would still map onto \(G/P\). The Frattini subgroup is nilpotent by the Frattini argument on each of its Sylow subgroups. Now \(S/(S\cap P)\) is solvable. Set \(B=H^S\). The intersection \(H\cap\mathcal T_F\) is totally real Galois and therefore solvable over \(F\) by \S{}3.1. The subgroup \(S\) surjects onto its Galois group. This proves the disjointness. Since \(G\) is nonsolvable, \(B\) is nontrivial.

For any original curve passing one test (3.2), its mod-\(p\) image and hence its subgroup of determinant one stay exactly the same on \(B\). This subgroup is the image over \(B(\zeta_p)\) by the Weil pairing. For \(p=3,5\) apply {[}FLHS, Theorem 3{]} and for \(p=7\) apply {[}FLHS, Theorem 4{]}. In each case the ground field \(B\) is totally real and the representation over \(B(\zeta_p)\) is absolutely irreducible. More explicitly {[}FLHS, Proposition 4.1(i){]} identifies this last image with the determinant-one part. Also \(B\cap F(\zeta_p)=F\) because \(F(\zeta_p)\subset\mathcal T_F\). Thus adjoining \(B\) changes none of the cyclotomic intersections, including the possible presence of \(\sqrt5\) at five. For any remaining non-CM curve use the simultaneous potential result and solvable descent from \(H\) to \(B\) for the given irreducible system by {[}BLGGT, Lemma 2.2.2{]}. Quadratic twisting is harmless. This proves modularity for every non-CM curve of the statement over the same \(B\). Curves passing a residual test can now move up to \(H\) through the solvable extension \(H/B\). From \(H\) one can descend to any solvable fixed field in the same way. The elliptic local identification and Newton--Thorne {[}NT, Theorem A{]} as in \S{}2.3 give genuine cuspidal symmetric powers with the full prescribed parameters on each of these fields. The normal closure of \(B\) is such a field since the core of \(S\) is solvable.

\subsection{Joint avoidance and iteration}

For the additional finite extension use its Galois closure \(A\) over \(F\) as the avoidance field in \S{}3.2. Let \(H_0=H\cap A\mathcal T_F\). In the finite Galois group of a sufficiently large compositum of \(A\) and finite factors from \S{}3.1, the kernel of projection on \(A\) maps onto \(\operatorname{Gal}(H_0/F)\) since \(H_0\cap A=F\). For clarity, the following argument checks solvability of this image without assuming a product with \(A\). Write the compositum as \(AT\), \(T\subset\mathcal T_F\) finite Galois of the type in \S{}3.1. In the quotient of \(\operatorname{Gal}(AT/F)\) on \(H_0\), the images of the kernels on \(A\) and on \(T\) commute. The first is the whole group. Thus the second is central. Modulo the second the group is a quotient of \(\operatorname{Gal}(T/F)\) killing a complex conjugation, hence solvable by \S{}3.1. So \(H_0/F\) is solvable and \(B\cap A\mathcal T_F=F\). The extension \(A\mathcal T_F/F\) is Galois. Hence this intersection gives linear disjointness, and restriction from \(G_B\) preserves the whole original joint image. One may now include any preceding normal closures in \(A\) and repeat. This proves Theorem A.

\section{Towers, realization and strong change on affine steps}

\subsection{The smallest tower}

Let \(L/F\) be solvable Galois with group \(G\), and \(E=L^H\). Write \(B_G(H)\) for the largest subgroup of \(H\) subnormal in \(G\), which exists by Wielandt's subnormal join theorem {[}Is{]}. Uniqueness gives normality in \(H\). Then 
\begin{equation*}
M_F(E)=L^{B_G(H)} .
\tag{4.1}
\end{equation*}
 Indeed the field on the right is a tower from \(F\), by refining a subnormal series. Any tower from \(F\) containing \(E\) has solvable normal closure by taking composita of the conjugates of successive steps. In the common normal closure its fixing subgroup projects to a subnormal subgroup of \(G\) contained in \(H\), so the tower contains the right side. This proves minimality even among towers outside \(L\). In particular (4.1) can be computed in the minimal normal closure.

We will use a chain of intermediate fields from \(F\) to \(E\) whose primitive steps have effective groups 
\begin{equation*}
V\rtimes J
\tag{4.2}
\end{equation*}
 with \(V\) elementary abelian, \(J\) a quotient of \(H\) acting faithfully and irreducibly, and target the fixed field of \(J\). All normal series below may be refined through a prescribed normal subgroup.

Take a normal series 
\[
1=G_0\triangleleft G_1\triangleleft\cdots
                  \triangleleft G_b=G=\operatorname{Gal}(L/F)
\]
 with every term normal in \(G\) and elementary abelian factors, for instance a chief series. Descend the index from \(b\) to zero in \(D_i=L^{HG_i}\). These are fields between \(F\) and \(E\). In \(L^{G_{i-1}}/D_i\) put \(A=G_i/G_{i-1}\) and let \(S\) be the image of \(H\). Its group is \(AS\) and the target \(D_{i-1}\) is the field of \(S\).

The intersection \(A\cap S\) is normalized by \(S\) and centralized by \(A\), hence normal in \(AS\). Dividing by it makes the group a split semidirect product 
\[
\bar A\rtimes B,\qquad
              \bar A=A/(A\cap S),\qquad B\simeq H/(H\cap G_i).
\]
 The quotient still contains the target field in the sense that its kernel fixes \(D_{i-1}\). Now use a composition series of the finite \(B\)-module \(\bar A\). The preimages of \(B\) times the successive submodules give a chain to the same target. On a step between submodules \(W'\subset W\) the relative group before removing the core is \((W/W')\rtimes B\). The kernel of the action of \(B\) on \(W/W'\) is normal in that group and fixes the desired field. Removing it gives (4.2) with \(V=W/W'\). Faithful action makes the point stabilizer core-free, so this is the effective closure. No semisimplicity of the action on the original module has been used.

The intersection of the kernels of all the maps \(H\to J\) so obtained is exactly \(B_G(H)\). In fact in the associated maximal chain \(G=T_0>T_1>\cdots>T_s=H\) let \(D_j\) be the core of \(T_j\) in \(T_{j-1}\). The intersection through \(j\) is normal in the preceding intersection, which is contained in \(T_{j-1}\). The last intersection therefore lies in \(B_G(H)\). Conversely a subnormal subgroup contained in \(H\) has subnormal image in the primitive group at every step, disjoint from \(V\). Repeated commutation with this image gives a filtration of \(V\) with trivial successive actions, so the image is a group of order a power of the characteristic. It is also subnormal in \(J\), hence lies in its corresponding normal prime-core. This core fixes a nonzero vector and by irreducibility fixes all of \(V\). Thus the image is trivial. Finally the image of \(H\) is the full point stabilizer on each step in the indicated chain. This proves the assertion. In particular the intrinsic group embeds as a subdirect product of the effective complements.

The same construction works from \(L^{NH}\) to \(L^H\) for a solvable normal \(N\) in a possibly nonsolvable ambient group. Use a series from \(1\) to \(N\) normal in \(NH\), for instance obtained by refining characteristic abelian layers by their primary and power filtrations. The resulting actions are the simple sections of the layers after removal of the intersections with \(H\). The construction of (4.2) does not require \(H\) to be solvable. When the effective complements are solvable the steps themselves have solvable closures.

For later use we record the effect of enlarging the ambient finite group. Let \(N\) be a normal subgroup of \(G\), \(J\) a subgroup and \(\lambda\) a line on \(J\). The \(N\)-invariants of the induction from \(J\) vanish if \(\lambda\) is nontrivial on \(J\cap N\). Otherwise they are the induction of its descended line from \(JN/N\) in \(G/N\). Indeed an invariant function in the induced model is constant on each \(N\)-orbit, and consistency on one such orbit is exactly triviality on the stabilizer. Subnormality passes to the image. The same argument for a continuous character of a Weil subgroup takes invariants by the kernel of the finite projection, and a surviving line factors through the projected finite subgroup.

If \(S\) is the stable normal closure of \(x\) in a finite solvable \(G\), obtained by iterating normal closure inside the preceding subgroup, it is the smallest subnormal subgroup containing \(x\). It is normally generated by \(x\). Every element of \(xS'\) normally generates \(S\) as well, since the quotient after killing such an element has trivial abelianization and is solvable. Any subnormal subgroup containing one of these elements contains \(S\), by intersection with \(S\). Consequently every induction of a line on a subnormal subgroup is constant on \(xS'\), by the fixed-coset formula. This obstruction will detect the failure of the span property.

\subsection{Realizing the layers}

\textbf{Lemma 4.1.} Over a given Galois extension \(Y/F\) of group \(B\), every finite module \(V\) generated by \(v_1,\ldots,v_a\) over \((\mathbb Z/p^e)[B]\) with \(p\) odd or \(p^e=2\) can be realized as the kernel of a split Galois extension with full group \(V\rtimes B\). For \(V\ne0\) there are infinitely many realizations. At a binary step over totally real \(Y/F\) one can prescribe at each real place of \(F\) a coordinate flip mapping to a chosen generator, or zero, up to conjugacy.

\textbf{Proof.} Take one new prime of \(F\) per generator, split completely in \(Y\) and the \(p^e\)-th cyclotomic extension by Chebotarev {[}Neu{]}, away from \(p\) and all prior ramification. Over \(Y\) prescribe a cyclic \(p^e\)-extension for each prime, with full order on tame units at one chosen place and trivial local characters at all the other places over the chosen primes. Use Grunwald--Wang {[}AT{]}, {[}NSW{]}. In the binary case also prescribe the real signs on the labelled embeddings, independently over each real place of \(F\). The conjugates of all the characters are independent over \(\mathbb Z/p^e\) by the inertia at their separate primes. The common closure has kernel a product of regular modules. To see that the extension splits, label the \(p^e\) prolongations of each embedding by the cyclic group in each of the chosen extensions. The action is by translations on the labelled fibres and the regular action on the blocks, hence embeds into the corresponding semidirect product. It is faithful since these fields generate the closure, and equality of orders proves surjectivity. Map the free regular summands onto \(V\) by the chosen generators and quotient by the kernel. A real coordinate flip has the stated image. Inertia at a new prime for any nonzero generator survives. This also gives disjointness from a fixed extension disjoint from \(Y\) if the selected primes are unramified in it, since killing all their conjugate inertia kills the entire new kernel. \(\square\)

At a binary step above a field where a real conjugation already has nonidentity image \(c\), an involutive lift in the regular module is conjugate to the section lift. Indeed \(c\) pairs the positions freely, so the space of fixed vectors is the image of \(c-1\). Apply this before quotienting. At odd steps the analogous assertion follows by conjugacy of Sylow subgroups in the preimage of \(\langle c\rangle\).

\subsection{Odd comparison and strong change}

\textbf{Proposition 4.2.} Suppose the genuine cuspidal powers of a non-CM elliptic curve over the initial totally real field are available on a field \(D\) above it, with their prescribed local parameters. The signature of \(D\) is arbitrary. Take a solvable Galois extension \(W/D\) with group \(\Gamma\) and \(U\triangleleft\Gamma\) of odd index. Suppose all the powers have genuine changes to every intermediate containing \(W^U\). For an unramified good prime \(v\) of \(D\) write \(d_v\) for the Frobenius order in \(\Gamma/U\). Assume, off fixed omissions, at all primes of absolute degree one with nonzero trace that the splitting field over \(\mathbb Q\) of the elliptic polynomial omits the primitive \(r\)-th roots of unity for each prime \(r\mid d_v\). Then every power has strong cuspidal change on every intermediate of \(W/D\).

\textbf{Proof.} For \(Y=W^H\) let \(M=YW^U\). The group of \(M/Y\) is \(H/(H\cap U)\), a subgroup of the odd group \(\Gamma/U\). The assumed changes above \(W^U\) supply the powers on \(M\) for every \(H\) simultaneously. By Lemma 2.4 there are self-dual candidates \(S_{j,Y}\) with true change to \(M\) in each positive degree. Their arithmetic polynomials are rational and their infinity parameters correct. They are tempered by the upper change. No preliminary binary change to \(Y\) is needed.

At a good absolute degree-one prime \(w\) of \(Y\) over \(v\) the original arithmetic roots \(\alpha,\beta\) have product the rational prime \(p\) below \(v\) and sum \(a_v\in\mathbb Z\). The local degree to \(M\) is exactly \(d_v\) by restriction of Frobenius. If \(a_v\ne0\), the ratio \(u=\alpha/\beta\) is nontorsion off finitely many primes. Otherwise \(u\) belongs to the finite list of roots of unity of degree at most two and \(a_v^2=p(2+u+u^{-1})\) has odd valuation at \(p\) away from that finite list of nonzero factors. The prescribed monomials of any degree remain distinct after raising to \(d_v\). Each powered entry has a unique preimage in the candidate list and in the true list. Both preimages belong to the field of the powered entry by rationality of the two lists. Their ratio is a \(d_v\)-th root of unity in the original splitting field, hence trivial.

If \(a_v=0\) the original pair is \(\alpha,-\alpha\) with \(\alpha^2=-p\). The binary candidate entries are these up to roots of unity of odd order dividing \(|\Gamma/U|\), since the two powers are distinct. For \(p\nmid 2|\Gamma/U|\) the cyclotomic field \(\mathbb Q(\zeta_{|\Gamma/U|})\) is unramified at \(p\). At any place above \(p\) the polynomial \(X^2+p\) is Eisenstein. Thus the quadratic involution over this field negates both candidate entries and hence the candidate trace. Rationality forces that trace to be zero. The determinant is one in unitary normalization by Lemma 2.4. This gives the prescribed binary list. Proposition 2.6 applied simultaneously on all intermediate fields gives all good binary lists. Proposition 2.7 gives every remaining local binary parameter.

For general \(j\) use the actual binary as the second argument of Proposition 2.6. The product traces agree at absolute degree one even at zero trace. Thus the good tensor spectra agree. To cancel the binary, write its unitary roots as \(x,y\) and compare at a positive power \(k\). If \(x^k+y^k\ne0\) we can divide the traces. Otherwise \(y^k=-x^k\) and the prescribed \(k\)-th powered monomials lie in \(\{x^{kj},-x^{kj}\}\). The auxiliary trace is nonzero at all powers \(2ka\), \(a\ge1\). Hence the squared lists at power \(k\) agree by Newton's identities. Every candidate \(k\)-th power lies in the same pair. Equality at the odd multiple of \(k\) given by the local degree to \(M\) determines the multiplicities of both signs. This proves all good powers. At this point the weak comparisons hold for every intermediate of \(W/D\), with infinity already fixed by Lemma 2.4. Proposition 2.7 applies to the original symmetric power of the binary parameter on \(D\), giving the omitted local parameters simultaneously. Cuspidality follows also by the genuine change to \(W\). \(\square\)

Among roots of unity of odd prime order, a quadratic field can contain only those of order three. This gives two useful versions. If \([M_F(E):E]\) is prime to six and the source powers exist over \(F\), apply Proposition 4.2 on each step (4.2) with normal group \(V\). All upper intermediates over the field fixed by \(V\) are reached by towers, first through the solvable complement quotient, then within \(V\). Thus the input to every subsequent step is genuine.

More generally suppose \(K/F\) cyclic cubic in \(L\) has the property that at almost all good absolute degree-one primes moving \(K\) with nonzero trace the elliptic root field omits \(\mathbb Q(\sqrt{-3})\). Arrange the series of \S{}4.1 through \(\operatorname{Gal}(L/K)\). The initial segment to \(E\cap K\) is cyclic or trivial. On every later edge the translations come from the kernel on \(K\). If the complement has odd order and the image of \(H\cap\operatorname{Gal}(L/K)\) on it has order prime to three, an element moving the complement with order divisible by three must move \(K\). Indeed on that edge every element has a lift in \(HG_i\), with \(G_i\) inside the kernel on \(K\), and the action factors through the image of \(H\). The condition holds in particular when 
\begin{equation*}
[M_F(E):E]\text{ is odd},\qquad
                     3\nmid[M_F(E):M_F(E)\cap EK].
\tag{4.3}
\end{equation*}
 Indeed the image in the intrinsic group of \(H\cap\operatorname{Gal}(L/K)\) has precisely that order. At a degree-one place of a later base the polynomial and the action on \(K\) are read at the original degree-one prime. Proposition 4.2 proves strong change step by step. The same argument starts over a finite extension \(X\) of \(F\) whenever the source powers there are given, using \(XK\) in place of \(K\).

The same proof applies with an elliptic curve defined on a field of arbitrary signature and strong cusps on the step base, since the input polynomials, odd descent and local basic types used in the argument have those properties on any number field.

\subsection{The coefficient condition for Hilbert forms}

Let \(f\) be as in Theorem C with arithmetic determinant weight \(w\), or use the elliptic specialization with \(w=1\). Suppose that on a field \(Y\) of arbitrary signature the prescribed parameters of the positive symmetric powers become genuine cusps on an odd solvable Galois \(M/Y\). We use the situation where the original binary system comes from \(f\), or from a non-CM elliptic curve over \(Y\) with the given binary match. Take the unique descent \(S_m\) satisfying 
\begin{equation*}
S_m^\vee\otimes\epsilon_Y^m=S_m .
\tag{4.4}
\end{equation*}
 At each prime cyclic step the involution acts by inversion and a translation on the torsor of descents. Oddness gives the unique fixed point. Uniqueness on the whole extension follows by the cuspidal fibre lemma \S{}2.2, since a relative self twist would cause splitting and a relative character of square one is trivial. This also gives the needed invariance and compatibility on further towers.

Here is the explicit rationality argument. Odd degree preserves infinity since real places split. In rank \(m+1\) use arithmetic shift \(t=-mw/2\). The twist by \(|\det|^{t+m/2}\) is regular algebraic as in \S{}2.3. Apply Clozel Th\'eor\`eme 3.13 to that twist for each \(\sigma\in\operatorname{Aut}(\mathbb C/K)\) and undo the twist. The resulting cusp has arithmetic unramified polynomials obtained by applying \(\sigma\) coefficientwise, by the unnormalized spherical Hecke operators in Tate normalization. Its central character is unitary after undoing the shift, also seen from its finite order after restriction to \(M\). At good places taking duality in (4.4) sends an arithmetic root \(b\) to 
\[
\epsilon_Y(v)^m q_v^{mw}/b .
\]
 This operation commutes with \(\sigma\), as does passage to powers of roots under residue extension. The conjugated cusp therefore satisfies (4.4) and has the very same base change to \(M\), by strong multiplicity one since the prescribed arithmetic polynomials upstairs have coefficients in \(K\). By uniqueness it is the original cusp. Taking all \(\sigma\) proves the arithmetic coefficients lie in \(K\). For elliptic curves set \(K=\mathbb Q\), \(w=1\), \(\epsilon=1\). This proves precisely the rationality needed also in the two-comparison argument of \S{}9. No attachment on a general mixed field has been used.

Assume the coefficient and odd-weight hypotheses of Theorem C. Starting on a field with the prescribed strong cusps, work along the elementary affine filtration of \S{}4.1. On each step the effective complement is a quotient of a subgroup of \(J\), so (1.1) persists. On a step with solvable closure group \(V\rtimes J_0\), the field of \(V\) is a tower and all fields above it are towers from there. For \textbf{each} intermediate \(Y\) the compositum with that field is an odd solvable Galois upper comparison, with degree dividing \(|J_0|\). Use the preceding argument for the candidates. Write \(n\) for that degree.

At good absolute degree-one places above \(p\), take arithmetic roots \(\alpha,\beta\) with sum in \(K\) and product \(\epsilon p^w\). If the ratio \(z\) is torsion its degree is at most \(2[K:\mathbb Q]\), so there are only finitely many possibilities. If the trace is nonzero, 
\[
(\alpha+\beta)^2=\epsilon p^w(2+z+z^{-1})
\]
 contradicts odd valuation in \(K\) away from finitely many \(p\). For a nonzero trace the powered monomials in each degree are therefore simple. Their unique preimages on both lists lie in \(K(\alpha,\beta)\) by the preceding coefficient argument. A discrepancy would give a nontrivial \(n\)-th root of unity in this at-most-quadratic extension, contrary to (1.1).

At zero trace the binary pair is \(\alpha,-\alpha\) with \(\alpha^2=-\epsilon p^w\). The candidate pair has this form up to \(n\)-th roots of unity on the two entries separately. Away from a finite set the valuation in \(K(\zeta_n)\) is odd, so its quadratic involution on adjoining \(\alpha\) negates both entries. The arithmetic trace is in \(K\) and hence zero. The determinant is correct by (4.4) in rank two and absence of a relative self twist. The odd-valuation argument only treats absolute degree-one primes outside finite omissions. Propositions 2.6--2.7 first recover all binary parameters simultaneously. For each higher degree use that genuine binary as second factor in Proposition 2.6, so the first tensor traces agree even at vanishing binary trace. At any power with binary trace zero the even multiples give the common squared list, a single scalar, and the odd \(n\)-th powers determine both multiplicities. This is exactly the cancellation in Proposition 4.2 with the determinant retained. The local probes there apply to arbitrary symmetric powers of binary parameters. This completes the step and hence the full interval.

On any further cyclic tower the native tests are ordinary Rankin products. Absence of a translated coincidence for an independent pair follows from the two connected special linear factors acting on endomorphisms. The laws for the normalized traces use square roots of the finite determinant values on the specified classes after recording those characters. To include a determinant field in a class calculation one can take the further abelian step over each interval field. In the enlarged Galois group over the bottom of the interval let \(N\) be the kernel on the original interval top. It is central by embedding the group in a product with the abelian determinant group. For any point subgroup \(H\) the inclusion \(H\triangleleft NH\) has abelian quotient, so the field of \(H\) is abelian over its intersection with the original interval top. This also works on towers by restriction. The only extra finite phase depends on the chosen determinant class.

\section{The alternating quartic and the odd comparison for elliptic curves}

\subsection{Strong ternary and binary change}

\textbf{Theorem 5.1.} Let \(L/k\) be Galois with group \(A_4=V\rtimes H\) over any number field, with \(V\) the Klein four and \(H\) of order three. Put \(K=L^V\) and \(Y=L^H\). Write \(a\) for the standard three of \(A_4\) (the four-letter permutation minus the trivial representation), realized by cyclic induction from \(K\) of a nontrivial character of \(V\). For \textbf{every} unitary cuspidal \(\Pi\) on \(\mathrm{GL}_3(\mathbb A_k)\) the restrictions of its local parameters to \(Y\), with monodromy, form a unitary isobaric representation. It is cuspidal except precisely when \(\Pi=a\otimes\xi\) for a Hecke character \(\xi\) of \(k\). In that case, with \(\beta\) either nontrivial character of \(\operatorname{Gal}(L/Y)\), 
\begin{equation*}
\Pi_Y=\xi_Y\boxplus \xi_Y\beta\boxplus\xi_Y\beta^{-1}.
\tag{5.1}
\end{equation*}
 Here \(\xi_Y\) denotes norm pullback. No further restriction on signature, ramification, algebraicity, temperedness or field intersections is needed.

\textbf{Strategy.} Twisting a ternary by a character of \(L/Y\) leaves its determinant unchanged. Thus the determinant cannot select the correct cubic descent from \(L\) to \(Y\). We descend a \textbf{four} across \(K/k\), then use a character converse on \(Y\). The strong alternating-quartic base change in ranks two and three, the cuspidality criterion and the exterior-square method are due to Junwu Wang {[}Wa, \S{}3, Proposition 3.7 and Corollary 3.8{]} (see also Corollary 3.5 for induction). We give this reference for priority. We derive the transfer and the explicit twist form of the criterion below using only the published inputs cited here.

\textbf{Reduce to induction of a line.}

Write \(W_E\) for the global Weil group of a number field \(E\), and use local Langlands with the full Weil--Deligne parameter at finite places. The symbol \(\Lambda\) includes all archimedean and finite factors. For every unitary Hecke character \(\theta\) of \(Y\) let 
\[
R=\operatorname{Ind}_{W_Y}^{W_k}\theta
\]
 on global Weil groups, identifying their characters with Hecke characters by class field theory. In particular \(\det R\) is a global line. We prove below that \(R\) has a unitary isobaric match at every place, with a rank-three constituent only when \(\theta\) extends to \(k\). Then it is a twist of \(1\oplus a\).

Let \(Q\) be the irreducible admissible restricted product on \(Y\) defined by local restriction of \(\Pi\). For every \(\theta\), using \(R\) also for its match, 
\begin{equation*}
\Lambda_Y(s,Q\theta)=\Lambda_k(s,\Pi\times R).
\tag{5.2}
\end{equation*}
 Indeed local tensor projection sums over \textbf{all} completions by the double-coset formula, retaining the auxiliary \(\mathrm{SL}_2\) at finite places. The corresponding epsilon products agree for trace-compatible additive characters. The induction constants have product one by induction for the trivial line and the zeta equations (Deligne, \emph{Les constantes des \'equations fonctionnelles}, and Tate, \emph{Number theoretic background}). The same holds on the dual side.

The central character of \(Q\) is the norm pullback. Its standard product converges absolutely sufficiently far right by the strict unitary generic exponent bound before restriction. By local norm compatibility (\S{}2.1), the absolute value on the lower Weil group restricts to the absolute value on the upper group. Restriction therefore preserves the block centers, which lie in \((-1/2,1/2)\) by {[}BB, \S{}1.1, Theorem 1{]}. In particular the local data remain generic. At finite places segments with the same length parity on a common lattice have equal centers and are nested. For opposite parity the only possible aligned center distance is \(1/2\), again giving containment. At real places becoming complex the restricted tempered types are unitary characters. A reducibility ratio with both integral exponents strictly positive or both strictly negative would require center distance at least one.

If \(\Pi\) is the stated twist, restriction of the four-letter action to \(H\) fixes one letter and cycles three, giving (5.1) directly. In every other case a Rankin pole in (5.2) or its dual is impossible, since it would require a rank-three constituent giving precisely that twist up to translation and \(a\) is self-dual. Thus every character test is entire, bounded in finite vertical strips and has the standard equation by Rankin theory (Cogdell, \emph{\(L\)-functions and converse theorems for} \(\mathrm{GL}_n\), IAS/Park City 12 (2007), Lecture 4, Theorems 4.1--4.2). Quasicharacters follow by translation. Apply Cogdell--Piatetski-Shapiro, {[}CPS, Theorem 1, p.~121{]}, in the form of the original converse theorem {[}CPSII{]}. The exceptional set is empty and \(n-2=1\). The conclusion is cuspidality of \(Q\) itself, including the specified ramified components. Uniqueness follows by strong multiplicity one.

\textbf{Cyclic facts and the case of coincident weights.}

Use Arthur--Clozel, \emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula}, Ch. III, Theorems 4.2, 5.1 and 6.2, with the parameter restriction of Harris--Taylor, Lemma VII.2.6 and Badulescu--Henniart, \S{}3, Theorem D(\(b\)), including the archimedean case. For the following prime steps no composite descent is needed. In a prime cyclic step an invariant cusp descends up to precisely the relative twists. Induction of a free orbit gives a cusp. To check the local parameters of cyclic induction, observe that its change back up is the sum of the conjugates and all relative twists fix it by good matching and uniqueness. At a nonsplit place induce that restriction identity back. Both sides become the same prime number of copies of the respective parameters, which cancel. At split places restriction already identifies the sum. Also a list of upper cusps all in free orbits has a unique isobaric descent. Each constituent downstairs must split on change, since a cuspidal change would be invariant. Each split orbit comes from its cyclic induction, with the given multiplicity.

\textbf{The criterion over the closure.} Equivalently, the exceptional ternary has change to \(L\) consisting of three copies of a single line \(\eta\). Indeed such a line is invariant. Its cube extends to \(k\) by the determinant. It extends to \(Y\) by cyclic descent, so its fourth power extends to \(k\) by taking the determinant of the induction of that extension on Weil groups. Dividing gives an extension of \(\eta\) itself. Twist this away. Over \(K\) every constituent is then a line through \(V\). A higher-rank cusp could never become identical trivial lines along a cyclic tower, since at the last splitting step the resulting lines form a free orbit. As \(\Pi\) is cuspidal, its three lines over \(K\) must form the free orbit of the three nontrivial characters of \(V\). Cyclic induction gives \(a\), and conversely \(a\) becomes three trivial lines on \(L\).

The four weight lines of \(R\) over \(W_L\) have characters either all equal or all distinct, by double transitivity. Suppose they are equal, so the projective action factors through \(A_4\). If a line occurs it extends \(\theta\) by reciprocity, giving the asserted permutation twist. Assume now there is no line. On any irreducible constituent of dimension \(d\) the matrix algebra is spanned by at most twelve lifts, so \(d^2\le12\). The partition must be \(2+2\).

Here is a direct realization of either plane \(B\). Its projective image is \(A_4\) since a cyclic projective image would preserve a line. Its restriction to \(W_K\) is irreducible because its projective image \(V\) is noncyclic, whereas two diagonal lines would have cyclic finite projective image. The preimage of a subgroup of order two in \(V\) preserves the two eigenlines of a lift of its generator and the other involutions exchange them by irreducibility. Thus \(B|_{W_K}\) is a quadratic induction of a line and has a cuspidal match. The match is cubic-invariant by good comparison with \(B\). Descend through \(K/k\) with determinant \(\det B\). The determinant discrepancy is trivial over \(K\) and squaring permutes the three relative characters, so the correction is unique. Denote the result by \(C\).

There is no nontrivial self twist of \(C\). It would be quadratic by determinants. Its restriction to \(K\) would be trivial over \(L\) by Chebotarev and comparison at primes splitting in \(L\), where the binary is scalar. Thus on \(K\) it would be a cubic-action-invariant \(V\)-line, necessarily trivial. A quadratic character trivial over \(K\) is trivial. Hence the adjoint of \(C\) is a strong isobaric transfer (Gelbart--Jacquet, \emph{Ann. Sci. ENS} 11 (1978), \S{}3.7 and Theorem 9.3, with H. Kim, \emph{JAMS} 16 (2003), Corollary 5.1.7). Over \(K\) the adjoint is the sum of the three nontrivial \(V\)-lines because conjugation on trace-free matrices has trace \(-1\) on each nontrivial involution. They form a free cubic orbit. Thus the adjoint is the cyclic induction giving \(\operatorname{Ad}B\) everywhere. On an element outside \(V\) its trace is zero. Hence the binary trace \(t\) and determinant \(d\) satisfy \(t^2=d\), so the trace of the cube is \(t^3-3dt=-2dt\). This determines \(t\) from the known determinant and cube. On elements over \(V\) there was already equality by cyclic restriction. Monodromy is zero by that restriction. This proves the full match.

\textbf{Four distinct weights.}

On \(W_K\) the regular action of \(V\) gives induction of one weight from \(W_L\). Two quadratic inductions give a cusp, since the successive weight orbits and their other translates are disjoint. It is invariant for \(K/k\) by the original \(R\) and good comparison. Choose its cuspidal descent \(B\) with determinant \(\det R\). The determinant discrepancy factors through the cubic, and the fourth-power map on its characters is bijective.

Index the six exterior lines of \(R\) by edges of the four letters. Each opposite pair gives a plane over \(K\), induced from the line of one edge on the inverse image of its order-two stabilizer, including the exterior sign. Each plane therefore has a strong isobaric match, also when the inducing character is invariant and gives two extensions. Edges in different planes share a vertex, so equality of their characters over \(W_L\) would equate distinct original weights. The cubic cycles the three planes and all their cuspidal constituents have free orbits, even if a plane splits. By {[}Ki, Theorem 5.3.1{]} together with {[}Hen{]} for the remaining local comparisons, including supercuspidal places over two and three, \(\wedge^2 B\) has its local parameters. Its change to \(K\) is the indicated upper list by good comparison and isobaric uniqueness. Free-orbit descent therefore identifies it everywhere with the cyclic induction of one plane, namely \(\wedge^2 R\).

At any local Weil element projecting outside \(V\) the monomial list of \(R\) is \(a_0,b,b\omega,b\omega^2\) for a primitive cube root \(\omega\). On \(B\) we know the four cubes, determinant and all six pair products. If \(a_0^3\ne b^3\), the three products cubing to \(a_0^3 b^3\) are distinct, forcing three different roots over \(b^3\). The determinant fixes the fourth. Otherwise divide by \(a_0\). The four exponents modulo three sum to zero and each pair sum occurs twice. Four equal violate the counts. Three equal force all equal. Two equal pairs must be opposite and give at least four zero sums. Thus the multiplicities are \(2,1,1\), with zero repeated by the sum. This is exactly the required list. On the preimage of \(V\) there was already equality. The auxiliary special linear group is unchanged under restriction, so monodromy is zero. Character comparison at every place proves the assertion on \(R\) and finishes (5.2).

After any base extension use each orbit of the subgroup acting on the four letters. The transitive cases are \(A_4\) and \(V\), the latter giving a tower of quadratics. Three-letter orbits are cyclic cubic, and the other orbits are quadratic or trivial. Retain all summands in (5.1) or a split cyclic change. This is the change needed for a ternary cusp native to the field where the four-letter calculation is made.

\textbf{Binary version.} Restrict a binary cusp of \(k\) to \(Y\). Its character tests are the Rankin products against the preceding inductions by projection. A pole up to translation requires a twist of the dual of a constituent of equal rank. Such a constituent occurs only in the equal-weight case. It is scalar on \(W_{L}\), hence splits into lines on \(W_Y\) by cyclicity of the quotient. Restrict directly in this case. Otherwise all character tests are entire with the required equations and bounds. Apply {[}JL, Theorem 11.3{]} in rank two and {[}CPS, Theorem 1{]} in rank three with the exceptional set empty to obtain strong change. This proves the assertion used in \S{}2.7. For any subgroup acting on the same four letters use its orbits. The possible orbit lengths are one, two, three and four. A length-three orbit comes from a cyclic three. A transitive four-letter action inside the alternating group is Klein or alternating. Thus all orbits except the full alternating case require only cyclic steps.

\subsection{The recurrence and the range of the tests}

Let \(X\) be a number field. Assume a non-CM elliptic curve \(A/X\) has its true binary cusp \(U\) there and all its symmetric cusps on one odd solvable Galois extension \(M/X\). We will prove the single completed equations for twists by all native lines and binary cusps on every tower over \(X\), with the usual translated pole exception for a binary against degree one. We work with virtual local parameters, using addition for direct sum and multiplication for tensor product. At finite places we retain the auxiliary special linear group. All polynomial identities below are identities of characters when evaluated on group elements. We distinguish carefully the places where an identity of full characters is needed from those where equality of local factors suffices.

Write \(P_i=C_i(U)\) for the prescribed symmetric parameters. Apply Lemma 2.4 with \(S_0=1\). The candidates \(S_i\) are self-dual and tempered, remain cuspidal in positive degree on towers, agree with the prescription at infinity and through degree four, and have rational arithmetic support at each finite Weil element by the coefficient argument there. In applying that lemma over an arbitrary \(X\), the needed strong irreducibility is given by the elliptic open image theorem {[}Se72{]}. The exchange argument of Lemma 2.3 starts with this same elliptic system on \(X\) itself. In particular neither step requires a totally real field of definition. Regularity in the indicated shift follows from the prescribed elliptic infinity type on \(M\), and {[}CT, \S{}2.1{]} gives local coefficient equivariance in Tate normalization. At potentially multiplicative places there is just one monodromy block of full length after restriction, hence also downstairs. Its arithmetic extremal line is rational. The relative error is a rational root of unity of odd order, hence trivial.

Set 
\begin{equation*}
R_i=S_i-US_{i-1}+S_{i-2}\quad (i\ge5),\qquad
 S_m-P_m=\sum_{i=5}^m C_{m-i}(U)R_i .
\tag{5.3}
\end{equation*}
 The second equality is the inhomogeneous binary recurrence with zero initial difference. Coefficients in the next calculations are integral sums of products of inductions of unitary lines along towers. Their tensor products have the same form by Mackey, since components of composita of towers are again reached by towers. For any such coefficient polynomial \(F\) of degree at most three, the product for \(F(U)R_i\) with any line on any tower has a meromorphic equation with its prescribed local factors. Indeed expansion requires one candidate against powers of \(U\) only through the fourth, supplied by the low lifts and Clebsch--Gordan. The rank and infinite parameters of the difference vanish.

When the first traces of such a test vanish at all retained places of absolute degree one, they still vanish after any tower. The estimates in \S{}2.5 apply, since the surviving virtual terms are tempered and unimodular (so the local logarithm at each fixed \(p\) is absolutely convergent at one half), the bounded terms at absolute exponent two have mass \(O(1/j)\) at one half in the \(j\)-th unit logarithmic interval, and higher exponents are summable there. We obtain vanishing of all good power traces and by \S{}2.6 vanishing of all local line multiplicities after subnormal restriction wherever monodromy is zero. In detail a subnormal chain in a finite solvable local quotient refines to prime cyclic steps. Realize each prescribed local step successively by Grunwald--Wang {[}NSW{]}, preserving the local degree. At the last step prescribe the inverse of the desired local line, allowing enlargement of global character order. Localization and the order at zero give the stated multiplicity. Fourier inversion therefore gives zero trace sum on each abelianization fibre of every such subgroup. For a metabelian finite joint image this gives pointwise zero. In fact a weight of its abelian derived group has a subnormal stabilizer, and the projective multiplicity action has a nilpotent finite central lift since its quotient is abelian. Monomiality there, with scalar restoration as in \S{}2.6, gives induction of each irreducible from a subnormal line.

\subsection{The arithmetic roots and the split supersingular places}

Put \(C=\mathbb Q(\omega)\), \(\omega^2+\omega+1=0\), and let \(c,d\) be the quadratic characters of \(C,\mathbb Q(\sqrt{-1})\) respectively. All rational data below are restricted to the current field, including both components of a split induction. The six units of the Euclidean ring \(\mathbb Z[\omega]\) map bijectively onto its residue units modulo three. The unique ideal generator congruent to one modulo three therefore defines an algebraic Hecke character \(\psi\) on ideals prime to three. Let \(\psi^\circ\) be its unitary normalization and \(\kappa\) its reduction modulo two on ideals prime to two and three, lifted to the cube roots of unity by inverse reduction. Extend the character by the ray class. Write 
\[
W_0=\operatorname{Ind}_{C/\mathbb Q}\psi^\circ,\qquad
 W=\operatorname{Ind}_{C/\mathbb Q}(\psi^\circ\kappa^{-1}).
\]
 The two characters in each restriction to \(C\) are reciprocal. Use \(x,w\) for traces of \(U,W\).

At potential good reduction over \(p\) take a Weil element with positive absolute Frobenius exponent \(h\), the product of its local exponent with the absolute residue degree. On the geometric special fibre it acts in arithmetic units by a relative Frobenius of degree \(p^h\) followed by an isomorphism. Indeed extend the descent maps over a Galois good reduction field using the N\'eron property and reduce. This description applies to the actual prime-to-\(p\) torsion action {[}Sil{]}, {[}Ro, \S\S{}14--15{]}, using the inverse Frobenius on the covariant Tate module under our cohomological convention. The degree of one minus this endomorphism gives its integral trace. Taking a power over the good reduction field gives absolute values \(p^{h/2}\) and slopes \(0,h\) in the ordinary case or \(h/2,h/2\) in the supersingular case, with \(v_p(p)=1\). The normalized supersingular roots are roots of unity by integrality and Kronecker's theorem. Thus the semisimple normalized Weil image is finite, using finite inertia and a Frobenius power centralizing it. Identities at positive exponents suffice throughout. Fix inertia \(i\) and a lift \(g\) of Frobenius. Each trace sequence at \(ig^a\) satisfies an invertible recurrence by Cayley--Hamilton, also for virtual tensor operations. Hence the identities extend backwards.

At ordinary slope the root ratio has infinite order. The prescribed arithmetic monomials in any one degree are distinct even after common odd powering to \(M\). For each powered value, the entry in either rational list over it lies in the field of that value by uniqueness under every automorphism fixing it. Hence any discrepancy gives a nonidentity odd root of unity in the quadratic root field. This forces the field \(C\) and the unequal valuations force \(p\) split. Unique factorization gives the two roots as a unit times the \(h\)-th power of one prime generator and its conjugate. In particular this applies at good absolute degree-one places of nonzero trace outside a finite deletion, since supersingularity there forces zero trace for \(p>3\). At an ordinary discrepancy, with the adjusted generator the trace in arithmetic units is even precisely when the remaining unit is a sign. Equivalently the action on the three nonzero two-torsion points is then not a three-cycle. Indeed the adjusted generator reduces to one and the other two units modulo two have trace one.

We claim that at every split supersingular prime the candidates are prescribed. Such a prime is at least seven since \(p\equiv 1\bmod 3\). The special fibre cannot have \(j=0\), since for \(y^2=x^3+b\) the coefficient of \(x^{p-1}\) in \((x^3+b)^{(p-1)/2}\) is nonzero when \(p\equiv 1\bmod3\). Thus its origin-preserving automorphisms have order dividing four. For even \(h\) the endomorphism above is multiplication by \(p^{h/2}\) followed by such an automorphism. Indeed both compared maps are purely inseparable of degree \(p^h\), and a purely inseparable subfield of that index in the function field contains all \(p^h\)-th powers, already of that index. For odd \(h\) the squared normalized trace is an integer at most four with \(p^h x^2\) a square, hence zero. The normalized operator then squares to minus identity.

It follows that the local image on \(A[4]\) is a two-group. Every element can be represented at positive exponent and has two-power order by these descriptions. Pass to \(X_1=XC X(A[4])\), globally a solvable Galois extension by reduction modulo two. At the places in question \(U\) is now unramified scalar. Finite inertia in the level-four principal kernel is trivial by the two-adic logarithm, and a Frobenius there has arithmetic trace two modulo four, excluding the trace-zero cases. On \(X_1\) test 
\[
(U^2-W^2)R_i .
\]
 At retained degree-one primes the trace is two modulo four, so ordinary, and the preceding unit calculation gives vanishing. By \S{}5.2 its local standard factor at the designated place is one. There \(W\) is unramified with eigenvalues \(z,z^{-1}\) of infinite order by the distinct valuations of the split generator. At power \(k>0\) the multiplier is \(4-(z^k+z^{-k})^2>0\). Thus every power trace of the inertia invariants of \(R_i\) is zero. Induction in \(i\) starting with the genuine low degrees recovers the full prescribed lists on inertia invariants of \(S_i\), since \(U\) is unramified. Power sums determine the nonzero eigenvalues with multiplicity, so the invariant space already has full dimension. Each original local element now has a two-power with both lists the same scalar and an odd power with equal lists by comparison over \(M\). The odd power is injective on the possible roots of the common scalar. This returns equality downstairs.

\subsection{A fourth-degree relation for the line tests}

Let \(s,V\) be the sign and standard plane of the permutation on nonzero two-torsion. Put \(J=1+s-V\) and \(K_0=1+s+2V\). Their traces are three on three-cycles and six on the identity respectively, zero elsewhere. The plane is induced from the alternating subgroup in \(S_3\), with all components taken on restriction. Consider 
\begin{equation*}
\begin{aligned}
 Q_*(t)&=(t^2-W^2)(t^2-2(1+s)W^2)
                  +J((2W^2-2)t^2+3-2W^2-W^4),\\
 Q(t)&=Q_*(t)+(1-c)(-2t^2+J(t^2-1))
                          +K_0(1-d)(t^2-W^2).
 \end{aligned}
\tag{5.4}
\end{equation*}
 We prove \(Q(U)R_i=0\) on every local group. The three rows of \(Q_*\) for identity, transposition and three-cycle respectively are 
\[
(t^2-w^2)(t^2-4w^2),\qquad t^2(t^2-w^2),\qquad
                        t^4-(6-w^2)t^2+(w^2-3)^2 .
\]
 At an ordinary element where the trace of \(R_i\) is nonzero (otherwise the product \(Q(U)R_i\) vanishes trivially), the even row has \(x^2=w^2\). On the odd row the two possible traces up to a common sign are \(\omega z+\omega^2z^{-1}\) and \(\omega^2z+\omega z^{-1}\) with \(w=z+z^{-1}\). Their sum is \(-w\) and product \(w^2-3\). This verifies the third row and both corrections vanish on the required values.

For odd supersingular \(p\) the squared trace is \(0,1,4\) for even \(h\), and zero or \(p\) for odd \(h\), with the latter nonzero case possible only at three. For inert \(p\ne2\) the inert prime generator is \(-p\). For odd \(h\) we have \(x=w=0\) and \(J=0\). For even \(h\) we have \(w^2=4\), \(c=d=1\). At \(x^2=1\) use the three-cycle row, at \(4\) the even row. At zero the permutation must be a transposition since a matrix equal to identity modulo two has trace congruent to one plus its determinant modulo four, here two.

At three \(d=(-1)^h\). The permutation is a three-cycle for \(x^2=1,3\), identity at \(4\) by scalarity and a transposition at zero for even \(h\). On \(c=1\) we have \(w^2\in\{0,3\}\) for odd \(h\) and \(w^2\in\{1,4\}\) for even \(h\). Indeed a uniformizer \(1+2\omega\) has angular square minus one and the finite unit factor of the primary character has values in the sixth roots by the principal id\`ele relation. The adjustment is cubic. At \(x^2=3,1\) the third row gives respectively \(w^2(w^2-3)\) and \((w^2-1)(w^2-4)\). At \(4\) the first row vanishes. At zero the transposition row vanishes, and for the identity at odd exponent the corrected second factor is \(x^2-4w^2+12\). For \(c=-1\) we have \(w=0\) and the first two terms of \(Q\) give \(x^2(x^2-4)\) for \(J=0\) and \((x^2-1)(x^2-3)\) otherwise. The last correction can enter only at the identity with odd exponent, where \(x=0\). This proves the identity away from two.

\subsection{Dyadic fibres}

At a remaining dyadic place use the finite joint image of the normalized binary, the comparison group and the auxiliary records. The candidates factor through the binary and comparison images together, since on the kernel of the latter they equal the actual symmetric powers. The angular records are finite here. The local image \(H\) in the odd comparison has cyclic tame inertia \(I\) and cyclic quotient. To test a particular element with coordinate \(h_0\) we may restrict subnormally to the preimage of \(\langle I,h_0\rangle\). In this smaller image 
\begin{equation*}
H'=[h_0,I],\qquad h_0H'=\{a h_0 a^{-1}:a\in I\}.
\tag{5.5}
\end{equation*}
 This follows by taking the image of the commutator homomorphism on the cyclic inertia.

Write \(D\) for the determinant-one binary image (under our cohomological convention, passing to inverse Frobenius on covariant torsion preserves the scalar and permutation tests below). A cyclic or dihedral projective image lifts to a metabelian image, since the rotations lift into a torus. In the remaining solvable cases the projective group is tetrahedral or octahedral, by the finite subgroups of the projective linear group in dimension two. The lifts of different Klein involutions anticommute, giving the full central sign.

The residue characteristic here is two. We test the normalized finite action on the \textbf{three-adic} lattice. For even absolute exponent we can normalize on a three-adic lattice by the unit \(2^{-h/2}\). The finite image injects on reduction by torsion-freeness of the level-three kernel. Scalar reduction is detected projectively too, after multiplying by a possible central sign. Thus the even-exponent projective group embeds in \(A_4\). Equivalently the four lines of the three-torsion carry the projective permutation with sign the determinant modulo three, namely \(c\).

Over \(XC\) the two-torsion image at two is abelian. Indeed a full \(S_3\) would have trivial wild inertia, cyclic inertia of order three and unramified quadratic quotient. Inversion on that inertia requires odd absolute residue degree, so adjoining \(C\) removes the quotient. The angular records split into lines there. In the nonmetabelian even-exponent case \(D\) is binary tetrahedral. Its derived group is quaternion, of order coprime to \(|H'|\). The commutator of the joint group therefore projects onto \(D'\times H'\) and is trivial on the abelian records. On a nontrivial cubic coset there are two equally large binary classes with traces \(1,-1\). Their separate values are constant as the other coordinate ranges over \(h_0H'\). In fact an inertia conjugator in (5.5) can be lifted and its binary coordinate adjusted by \(D'\times1\) to a power of the binary element under test, since the latter generates \(D/D'\). Each binary class is an orbit under \(D'\) itself. Consequently sums over an abelianization fibre with weights \(1,x\) separate the two values. On the quaternion subgroup one uses subnormal restriction to its preimage and metabelianity.

Here are the tests to use with this calculation. On the even-exponent group \(x^2\in\{0,1,4\}\) and \(w^2\in\{1,4\}\), with \(w^2=4\) just when \(\kappa=1\).

\begin{itemize}
\item
  For \(x=0\) the projective residual image of the element at three is an involution. Over \(XC\) take the inverse image of its order-two subgroup, subnormal through the Klein group. Let \(\lambda\) be the nontrivial sign on this subgroup. The test \((1-\lambda)R_i\) has zero first traces in absolute degree one. Indeed such primes are split in \(C\) and a discrepancy forces repeated eigenvalues modulo three by the ordinary generator calculation or is excluded by \S{}5.3. The binary image on this local subgroup is projectively cyclic. Section 5.2 gives \(R_i=0\) in trace at the element.
\item
  For \(J=3\) the third row vanishes at \(x^2=1\) and at \(x^2=4,w^2=1\). If \(x^2=w^2=4\), restrict to the projective kernel at three, retaining the element. The test \((1+\kappa+\kappa^{-1})J R_i\) vanishes in first trace at degree one. A scalar matrix modulo three has discriminant divisible by nine. A nontrivial cubic part of the unit multiplying the primary generator would make the difference of the roots have three-adic valuation \(1/2\), since the generator is one modulo three. Thus only a sign remains, and when \(\kappa=1\) both roots reduce to one modulo two. This forces \(J=0\) at such a discrepancy. Locally the binary is scalar on the kernel and the test has multiplier nine at the selected element. The line tests apply.
\item
  For \(J=0\), \(x\ne0\), use \((3-J)(U^2-W^2)U^aR_i\) for \(a=0,1\). The first traces vanish by parity and \S{}5.3. When \(x^2\ne w^2\) the multiplier without \(U^a\) is nonzero and constant on the two classes being separated. The fibre calculation, or metabelianity after the Klein restriction for a scalar, gives the assertion. When \(x^2=w^2\) the displayed polynomial already vanishes.
\end{itemize}

For odd absolute exponent use on \(X\) 
\begin{equation*}
(1-c)UR_i,\quad (1-c)U^2R_i,\quad (1-c)J R_i .
\tag{5.6}
\end{equation*}
 At an inert degree-one prime nonzero trace precludes an error, and zero trace makes both \(x\) and \(J\) zero. At the dyadic place \(w=0\) on this coset. In the metabelian case use the first test for \(x\ne0\) and the last for \(x=0,J=3\). At \(x=0,J=0\) the polynomial vanishes.

In the remaining case the full group is binary octahedral. Indeed odd exponent gives squared trace zero or two, so parity factors through \(D\) and the binary tetrahedral group has no quadratic quotient. The parity is sign. Since \(D^{\mathrm{ab}}\) has order two, the binary and odd groups have no common nontrivial quotient and their joint image is the full product. There is one class of transposition lifts with trace zero, since a disjoint transposition exchanges the two lifts, and two equally large classes above four-cycles with traces \(\sqrt2,-\sqrt2\). By (5.5) the first two sums in (5.6) on an abelianization fibre give, up to nonzero factors, the difference and sum of the latter two class values of \(R_i\). Thus both vanish. For trace zero with \(J=3\) the two-torsion image is abelian, since the full symmetric image would have sign \(c\) and yield a transposition. Include this abelian record in the fibre. The last test isolates the trace-zero class, proving the assertion. This finishes \(Q(U)R_i=0\) everywhere.

\textbf{Local cases for \(Q(U)R_i=0\).} For a local Weil element of positive absolute Frobenius exponent \(h\), the following list records the vanishing mechanisms of \S\S{}5.3--5.5. It suffices to consider \(\operatorname{tr}R_i\ne0\). We keep the notation of \S{}5.4. In particular \(J=0\) allows either identity or transposition on the two-torsion.

\begin{itemize}
\item
  For potentially multiplicative or split supersingular reduction the error vanishes directly by \S\S{}5.2--5.3.
\item
  In the ordinary case with a discrepancy, \(p\equiv 1\bmod 3\) and \(c=1\). At the identity or a transposition \(x^2=w^2\). At a three-cycle \(J=3\) and \(x=\pm(\omega z+\omega^2 z^{-1})\) or \(\pm(\omega^2 z+\omega z^{-1})\). The corresponding row of \(Q_*\) vanishes and so do the corrections.
\item
  For inert supersingular \(p\ge5\) and odd \(h\), \(c=-1\) and \(x=w=0\). Both the identity and the transposition are allowed. The first two rows vanish at this pair, as do both corrections. Indeed the curve \(y^2=x^3-x+11\) at \(11\) has three rational roots after reduction, and trace zero by pairing opposite arguments in the quadratic character sum. For even \(h\) one has \(c=d=1\), \(w^2=4\), with \(x^2=4,0,1\) for the identity, transposition and three-cycle respectively.
\item
  For \(p=3\), \(c=1\) and odd \(h\), \(d=-1\) and \(w^2,x^2\in\{0,3\}\). Use the three-cycle row at \(x^2=3\) and the transposition row or the \(K_0(1-d)\) correction at zero. For \(c=1\) and even \(h\), \(d=1\) and \(w^2\in\{1,4\}\), with \(x^2=4,0,1\) in the three respective rows. For \(c=-1\), \(w=0\) and \(d=(-1)^h\). Use \(x^2(x^2-4)\) if \(J=0\) and \((x^2-1)(x^2-3)\) if \(J=3\), with the last correction vanishing for the identity when the exponent is odd as in \S{}5.4.
\item
  For \(p=2\) and even \(h\) over \(XC\), \(c=1\), \(x^2\in\{0,1,4\}\) and \(w^2\in\{1,4\}\). Use the three-cycle row or the tests \((1-\lambda)\), \((1+\kappa+\kappa^{-1})J\) and \((3-J)(U^2-W^2)U^a\) of \S{}5.5. For odd \(h\), \(c=-1\), \(w=0\) and \(x^2\in\{0,2\}\). The polynomial vanishes at \(x=0,J=0\). The tests (5.6) kill the remaining cases \(x\ne0\) and \(x=0,J=3\).
\end{itemize}

\subsection{The single line equation}

For a monic polynomial \(D\) let \(r_j(t;D)\) denote the remainder of \(C_j(t)\) modulo \(D(t)\). By (5.3) we have the integral identity 
\begin{equation*}
P_m=S_m-\sum_{i=5}^m r_{m-i}(U;Q)R_i .
\tag{5.7}
\end{equation*}
 All its twists by a line over any tower therefore have the completed meromorphic equation of finite order by \S{}5.2. For completeness, in \(U^bR_i\), \(b\le3\), the three candidate ranks are \(i+1,i,i-1\) and the partner ranks are at most \(b+1,b+2,b+1\). The only equal ranks occur at \(i=5,b=3\). The two leading constituents each occur once, giving with the same line \(\xi\) the quotient 
\[
\frac{\Lambda(s,P_3\times(P_3\xi))}
               {\Lambda(s,P_4\times(P_4\xi))}.
\]
 Both self-pairings have a simple pole at the same translated point or are both units there. This uses absence of self twists on every tower, as in Lemma 2.4. Every other term is a unit on the right exterior. Reflection proves the left assertion. In particular (5.7) gives a line equation without any power or branch ambiguity.

\subsection{Quadratic remainders and the four letters}

A fourth-degree relation leaves too many tensor copies of \(U\) for a binary twist. We next construct an integral expression using only quadratic remainders. Here we need agreement at degree-one good primes, at infinity, at monodromy and at two. Section 5.8 will recover exactly the other local data required.

First suppose \(C\subset X\) and the image on \(A[3]\) lies in a cyclic six in \(\mathrm{SL}_2(\mathbb F_3)\). Use a line \(\gamma\) reading the scalar sign, trivial on the three-part. In particular it takes a repeated eigenvalue to the corresponding sign. Set \(W_\gamma=\gamma W\) and 
\begin{equation*}
Q_\gamma(t)=t^2+W_\gamma t+W_\gamma^2-3
                                        -(3-J)(W_\gamma^2-1).
\tag{5.8}
\end{equation*}
 At any ordinary discrepancy the cubic adjustment in \(W\) reduces to one at the prime above three, so the remaining unit cubed is the residual sign. In the even row \(x=w_\gamma\), and the last summand cancels \(3(w_\gamma^2-1)\). In the odd row the two choices have sum \(-w_\gamma\) and product \(w_\gamma^2-3\). This proves vanishing of \(Q_\gamma(U)R_i\) in first trace at all retained degree-one primes, the zero cases following from \S{}5.3. The same applies on towers. At two the normalized projective binary image injects into the cyclic residual image by \S{}5.5. The other records are abelian there except for the tame odd image, itself metabelian. Thus \S{}5.2 proves the identity at two on the entire local group. Put 
\[
V_m(D)=S_m-\sum_{i=5}^m r_{m-i}(U;D)R_i .
\]
 For \(D=Q_\gamma\) this agrees with the true prescription in the indicated comparisons. After multiplying by a native binary test the expression is analytic in the required meromorphic sense with its own exact equation. Indeed the partner of any candidate involves at most \(U^2=1+P_2\) times the binary, available by {[}Ram, Theorem M{]} with {[}Ki, Proposition 5.1.5{]} and {[}KS, Theorems A and 5.1{]} with the local conventions of \S{}2.7. Lines used in the coefficients only require cyclic changes.

Return to arbitrary \(X\). Put \(D_0(t)=t^2-W_0^2\), \(V^0=V_m(D_0)\). This expression too has the required analytic products. The projective residual action at three is in \(S_4\) with sign \(c\). From its quotient \(S_3\) by the normal Klein four take the character 
\[
F_0=3-(1+\operatorname{sgn}-V_2),
\]
 where \(V_2\) is the standard plane of that quotient. It is zero on projective three-cycles and three elsewhere. We claim the first traces of \(F_0 D_0(U)R_i\) and its multiple by \(U\) vanish at degree one. For an ordinary discrepancy the repeated residual eigenvalue forces a scalar or a projective three-cycle. In the scalar case the discriminant argument in \S{}5.5 leaves only a sign relative to the unadjusted generator. For an inert zero trace both traces \(x,w_0\) vanish and at split supersingular primes \S{}5.3 applies.

At two on the even-exponent subgroup we need only the preimage of the normal Klein four, a subnormal restriction. The projective injection there makes the binary image metabelian. The angular, permutation and tame comparison records together with it still have metabelian image. On the odd coset \(F_0=3\) and \(w_0=0\) in trace. In a metabelian binary group the individual tests suffice. Otherwise use the octahedral argument of \S{}5.5 with weights \(x^2,x^3\), which separate the two nonzero traces, the zero trace being killed already. Thus at two \(F_0 D_0(U)R_i=0\) as a parameter. By (5.3) the error \(P_m-V^0\) in these comparisons is supported on projective three-cycles.

On \(X'=XC\) use the four-letter character of \(A_4\) in its two forms 
\begin{equation*}
B=\operatorname{Ind}_{C_3}^{A_4}1
                  =1+\operatorname{Ind}_{V_4}^{A_4}\eta ,
\tag{5.9}
\end{equation*}
 where \(\eta\) is a nontrivial Klein line. The nonconstant three has exactly those three nontrivial weights. Use all orbits on restriction to the actual image. Every three-cycle fixes exactly one letter. For each component field \(Y\) of the first expression we have the true binary by \S{}5.1. The residual image at three there is contained in a cyclic six. To obtain fresh higher candidates let \(P=MX'(A[3])\). It has the true family by solvable change over \(M\). Over \(Y\) its group embeds in the product of the original odd group and a cyclic six. Its Sylow two has order at most two. The possible involution fixes \(M\) and acts on \(A[3]\) by \(-I\), the unique involution in that cyclic six. It therefore centralizes all of \(\operatorname{Gal}(P/M)\), since \(X'\subseteq X(A[3])\) by the Weil pairing and the action on \(A[3]\) is faithful over \(M\). The fixed field of this Sylow subgroup is Galois of odd degree over \(Y\) and carries the true family by cyclic changes from \(M\), since the fixing subgroup is central in the solvable group \(\operatorname{Gal}(P/M)\). Use this field for the comparison on \(Y\). In particular no original high candidate is changed through a nonnormal quartic.

On \(X'\) form 
\[
D'=\sum_Y\operatorname{Ind}_{Y/X'}V_{m,Y}(Q_\gamma)
                                      -B\,V^0|_{X'}.
\]
 Use the second expression in (5.9) for the last term, so only cyclic change is needed there. At degree-one primes the fixed letters have relative degree one, and at two all local identities have been proved on full groups. Thus in these comparisons \(D'\) represents the restriction of \(P_m-V^0\). At infinity and potentially multiplicative places all component comparisons are exact. For \(X'=X\) take \(V=V^0+D'\). Otherwise let \(\theta\) be a nontrivial line of \(A_4/V_4\) pulled to \(X'\) and set 
\begin{equation*}
V=V^0-\operatorname{Ind}_{X'/X}(\theta D').
\tag{5.10}
\end{equation*}
 The two angular orientations of the cubic quotient are interchanged by an odd permutation, so the induced line has trace \(\omega+\omega^{-1}=-1\) on every projective three-cycle. Off these cycles the error being corrected vanishes. This proves the claimed comparisons for \(V\) without a denominator.

On any tower from \(X\) take all base extension components. Over each old component field the new one is a tower, and a binary cusp native to the final base changes to every new component by the quadratic, cyclic and alternating quartic cases of \S{}5.1. If the changed binary splits, keep both line summands on that component. Thus \(V\) has meromorphic completed products of finite order with its own equation for every such binary test and every line on every tower. All inductions use the ordinary local projection laws, whose global induction constants multiply to one.

\subsection{Local factors at the remaining odd places}

Write \(D=P_m-V\). It has rank zero, vanishes at infinity, at two and at all places of nonzero monodromy, and is a tempered virtual prescription. With every line on every tower its completed product has the predicted equation by \S\S{}5.6--5.7. The first traces vanish at retained degree-one primes. Apply the phase lemma of \S{}2.5 to the line-twisted difference itself. Its tempered unimodular virtual support ensures absolute convergence of the fixed-\(p\) logarithm at one half, its first traces vanish in absolute degree one, the absolute exponent-two terms have the summable squared masses of \S{}5.2, and its signed degree is zero. Separation by lines therefore gives zero good power traces. At unramified places these determine the full virtual parameter. For the remaining finite set \(S\) we claim, at each \(v\in S\), that the standard factor and dual factor of \(D_v\) twisted by any local line are one. Prescribe a finite character there and highly ramified characters at the other members of \(S\), using Grunwald--Wang with order enlargement. All other discrepancies disappear. The lone ratio and its dual are units for \(\Re s\ge1/2\) by temperedness. Reflection implies the ratio has no divisor anywhere. As a rational function of \(q_v^{-s}\) with constant term one it is identically one. Unramified translations allow arbitrary local lines. The same argument holds on all towers.

Use a fixed global additive character and its trace pullbacks. The global epsilon product of \(D\) is now one, also after any finite-order character twist. Prescribing that character locally at \(v\) and the trivial character at the other members of \(S\) shows that the local epsilon quotient is unchanged. In particular translations by finite-order unramified characters give arbitrarily small imaginary periods to an exponential of integral conductor exponent. The exponent is zero. Hence this quotient is a constant \(e_v\) unchanged by any line twist, and \(\prod_{v\in S}e_v=1\).

For a prescribed quadratic extension of \(X_v\) take a global quadratic extension with that completion and split at all other members of \(S\), by weak approximation of square classes. At the chosen place upstairs the epsilon quotient is \(e_v^2\), by the upper product-one relation and the two unchanged copies at each other place. Thus a local plane induced from a line over this quadratic has trivial standard and dual factors against \(D_v\) and epsilon quotient \(e_v^2\) by local induction, since the induction constant has exponent \(\dim D_v=0\).

At an odd residue characteristic every irreducible Weil plane is a line induction from a quadratic extension. After an unramified twist it has finite image, since a Frobenius power centralizing inertia is scalar by Schur. The projective group is solvable. Tetrahedral and octahedral groups have no nontrivial normal odd wild subgroup and cannot be cyclic by cyclic as tameness would require. A cyclic projective image gives commuting operators. In the dihedral case the rotations lift to commuting matrices and the two eigenlines are interchanged. This proves the assertion. For a special block of length \(a\) the basic twist has zero virtual inertia-invariant Frobenius list by the standard factor calculation, since \(D_v\) has no monodromy. The shifted standard factors are therefore one and the extra determinant in the epsilon formula is one. The \(a\) shifted Weil epsilon factors give \(e_v^{a\dim T_0}\) for basic type \(T_0\). This includes nontempered twists. Thus for any binary family the standard and dual factors agree individually and the global epsilon products agree. We have used no claim that the odd local comparison image is nilpotent.

It remains to check the exteriors. With a native binary cusp \(\Theta\) compare the true product to the Rankin product with \(S_m\). The two lists differ at most on a set \(\mathcal E\) of natural density zero by Lemma 2.4. On approaching a point \(1+it\) from the right at real part \(\sigma\), Cauchy--Schwarz bounds the modulus of the incomplete logarithmic difference by the geometric mean of 
\[
4(m+1)^2\sum_{v\in\mathcal E,\ j\ge1}\frac{q_v^{-j\sigma}}j,\qquad
       \sum_{v,\ j\ge1}\frac{|\operatorname{tr}\Theta_v(g_v^j)|^2}
                                  {j q_v^{j\sigma}} .
\]
 The first is \(o(\log(1/(\sigma-1)))\) by partial summation. The second is \(O(\log(1/(\sigma-1)))\) by the incomplete self-pairing. Its nonnegative series converges for \(\sigma>1\) by Rankin theory. Thus the meromorphic quotient has order zero on the line. Finite omissions are units there by temperedness on the elliptic side and the strict center bounds on the other side (Luo--Rudnick--Sarnak and M\"uller--Speh, reported in {[}BB, \S{}1.1, discussion following (1.1) and n.~1{]}). The same estimates give absolute convergence farther right. The left assertion follows by duality. Only \(m=1\) allows a translated duality pole. This proves the assertion of \S{}5.2, including a line in addition to the native binary.

\section{Prescribing the towers and proving Theorems B and C}

\subsection{A faithful mixed action}

First let \(F\) denote the \textbf{base of the construction}, an arbitrary totally real field. We will later use \(B\) of Theorem A in this role. Fix a real or CM finite Galois extension \(R/F\), possibly trivial, and a totally real quadratic \(k/F\) disjoint from \(R\). We may impose disjointness of \(k\) and the subsequent choices from a fixed finite Galois extension over \(F\) by the construction in \S{}4.2, starting with \(k\) itself.

Consider first a nontrivial finite solvable group \(D\) of order prime to six. For each \(h\ge4\) we will construct a mixed \(E\) with \(L/F\) its normal closure disjoint from \(R\), \(X=E_{\mathrm{real}}\) independent of \(h\), and \(M=M_X(E)=M_F(E)\) such that 
\begin{equation*}
\operatorname{Gal}(M/E)=D,\qquad
                   \operatorname{Gal}(MR/E)=D\times\operatorname{Gal}(R/F).
\tag{6.1}
\end{equation*}

Embed \(D\) in a solvable group \(W_0\) of order prime to six with a totally real Galois realization over \(F\) disjoint from \(Rk\). In detail, a minimal normal subgroup is elementary abelian and the extension embeds in its regular wreath product with the quotient by labeling the fibres. Embed the quotient inductively in a realized group and extend the module by zero off the quotient subgroup. All primes used divide \(|D|\). Realize each regular module as in Lemma 4.1 by independent characters ramifying on distinct split fibres, with the new primes unramified in the avoidance field. The conjugate inertia groups generate the entire new module, preserving disjointness. All odd extensions of the real Galois fields at these steps are totally real.

Take \(W=W_0\times C_5\) with a fresh independent real cyclic five-field, writing \(s\) for the generator of this last factor. Use \(D\) in the first coordinate. In the special cyclic version instead take \(W=D=C_r\) with \(s\) its generator, \(W_0=1\). Let \(r=5\) in the general case. Let \(T/F\) realize \(W\), disjoint from \(Rk\), and put \(N_1=C_2\) for the group of \(k\). For a binary field \(l\) generated by a primitive \(r\)-th root, set 
\begin{equation*}
V_2=l[W_0\times C_2],\quad B_2=l[W_0\times\{1\}],\quad K_2=V_2,
 \qquad N_2=V_2\rtimes C_2.
\tag{6.2}
\end{equation*}
 The factors \(W_0,C_2\) translate the indices and \(s\) acts by the primitive scalar. \(W\) commutes with \(C_2\). The identity vector generates the entire module. The interchange gives trivial core of \(B_2\) in \(N_2\), while \(B_2\) is normal in \(K_2\). The \(W\)-action on \(V_2/B_2\) is faithful, also in the cyclic version.

For \(3\le i\le h\) alternate primes, with ternary characteristic at odd \(i\) and binary at even \(i\). Explicitly, with \(A=N_{i-1}\), \(B=B_{i-1}\) and \(D_0=V_{i-1}\), take 
\[
\begin{aligned}
U_i &= \mathbb F_{p_i}[A]/\mathbb F_{p_i}[A]^{D_0},\qquad
V_i = U_i/\bigcap_{a\in A}a[U_i,B],\\
B_i &= [V_i,B]\rtimes B,\qquad K_i = V_i\rtimes K_{i-1},\qquad N_i = V_i\rtimes A .
\end{aligned}
\]
 All \(W\) acts by its automorphisms of the indices, so the identity generator is fixed by \(W\). Here are the kernel and height calculations. Averaging over just the preceding elementary kernel gives \([V_i,D_0]=V_i\). Differences of indicators of \(B\) and \(Bv\) for \(v\in D_0\setminus B\) descend to \(B\)-invariant functionals and witness proper coinvariants. They detect faithfulness, since the positive support in odd characteristic and the intersection of two such supports in characteristic two force the kernel inside \(B\) and then inside its trivial core. The last quotient gives the new trivial core. The step from \(V_i\rtimes B\) to \(B_i\) is normal, so \(B_i\) is subnormal in \(N_i\) and in \(K_i\). The Fitting subgroup at each step from level three is the new kernel on both groups, since the previous Fitting subgroup is at the opposite prime and any normal subgroup of other prime-power order centralizes the faithful new module. At level two both groups are two-groups. Thus the height of \(K_h\) is \(h-1\).

Realize \(G=N_h\rtimes W\) over \(F\) starting at \(kT\) by Lemma 4.1. At the first binary layer prescribe a flip mapping to the identity basis vector over each real place of \(F\). At subsequent odd layers the section involution is retained up to conjugation by Sylow conjugacy over its subgroup. At subsequent binary layers the existing involution acts freely in pairs on the regular module before quotienting, so a fixed vector is in the image of the involution minus identity and again every involutive lift is conjugate to the section lift. This realizes the claimed field \(L\). Fresh inertia as above keeps it disjoint from \(R\) and yields infinitely many choices at the last layer.

\subsection{The point field and its tower}

Set 
\begin{equation*}
H_*=B_h\rtimes D,\quad E=L^{H_*},\quad M=L^{B_h},
           \qquad X=kT^D.
\tag{6.3}
\end{equation*}
 The normal closure in \(G\) of each specified real flip is \(K_h\), by the orbit of the first vector and successive commutators with the preceding kernels. Both a flip in \(B_2\) and its translate outside \(B_2\) occur over each real place. Thus \(E\) is mixed as claimed, \(L_{\mathrm{real}}=kT\) and \(E\cap kT=X\). Here maximal totally real subfields are determined by all real places of \(F\) and all prolongations.

In \(G\) or in \(K_h\rtimes D=\operatorname{Gal}(L/X)\) any subnormal subgroup contained in \(H_*\) lies in \(B_h\). Project to level two. Repeated commutation with a chosen member of the subgroup eventually sends \(V_2\) into \(B_2\), by its subnormal chain. The \(D\)-coordinate therefore acts unipotently on \(V_2/B_2\), hence trivially by odd order and so is identity by faithfulness. The converse holds for \(B_h\) itself. This proves the smallest tower assertion also in larger closures by projection of subnormal chains, as in \S{}4.1. The core over \(F\) lies in \(B_h\) and is trivial in \(N_h\). Thus \(L\) is minimal. The asserted faithful action on the translation quotient survives over \(X\) because the core there maps inside \(B_2\).

If \(I\) is the core over \(X\), the intersection of its \(G\)-conjugates is trivial. Hence \(K_h\) embeds in the product of its mutually isomorphic images modulo those conjugates. The height of \(K_h/I\) remains \(h-1\). This is the group above the maximal real field of \(L^I\) by restriction of the conjugations. For the absolute normal closure take the compositum of all rational conjugates of \(L\). The subgroup generated by all conjugations embeds in the product of their conjugation subgroups and surjects on each. Thus its height too is \(h-1\). The compositum is the absolute normal closure of \(E\) by minimality over \(F\).

\subsection{Permutation obstruction for the faithful regular action}

The regular action can have fixed vectors. Take invariants by the kernel of projection to level three. This sends the permutation character to the point permutation there, and any tower line induction to zero or a line induction from a projected subnormal subgroup, by the kernel-orbit calculation of \S{}4.1. This works over both bases and first removes any auxiliary enlargement.

In the level-three group over either base take \(1\ne x\in D\) in the section. Write \(S\) for its stable subnormal closure, obtained by iterating normal closure inside the previous group, and put \(U=[V_2,x]\). Then 
\begin{equation*}
U\le S',\qquad [V_3,U]\le S'.
\tag{6.4}
\end{equation*}
 Indeed \([U,x]=U\) by coprimality. Repeated commutation down the subnormal chain puts \(U\) in \(S\) and one more commutation gives the derived inclusion. Since \(U\) is a two-group on the ternary space \(V_3\), the same argument puts \([V_3,U]\) inside \(S'\).

Choose \(u\in U\setminus B_2\) by faithfulness on the quotient. In the level-three module use the image of 
\begin{equation*}
v=e_1-\frac{1}{|\langle x\rangle|}
                                   \sum_{a\in\langle x\rangle}e_{a(u)} .
\tag{6.5}
\end{equation*}
 This is \(x\)-fixed and belongs to \([V_3,U]\), by subtracting translates of the identity vector by elements of \(U\). Its image in \(V_3/[V_3,B_2]\) is nonzero. To see this look at the orbit of the coset \(B_2u\) in \(V_2/B_2\). If there is a nonidentity coset \(B_2w\) outside the orbit, the functional \(\mathbf1_{B_2}-\mathbf1_{B_2w}\) evaluates to one on (6.5). If the orbit is all nonidentity cosets, its size \(b=[V_2:B_2]-1\) is prime to three since it divides the order of \(x\). The functional with \(w=u\) then evaluates to \(1+1/b\), nonzero because \(b+1\) is a power of two. These are the descended functionals used in \S{}6.1.

Compare \(x\) and \(vx\) on the point cosets. They have the same permutation on the coarser level-two cosets. Over each fixed level-two coset choose its section representative. The fibre is an additive quotient of \(V_3\) by the translated point subspace, and \(x\) acts linearly since both ambient group and stabilizer use the section. Translation by \(v\) cannot increase the fixed count on that fibre. Over the identity coset it reduces the count to zero since (6.5) is nonzero and fixed modulo the point subspace and the order of \(x\) is invertible. Thus the two traces differ.

Both elements normally generate \(S\) in \(S\), since \(x\) does and they coincide modulo the derived group of this solvable group. Any subnormal subgroup of the ambient group containing either contains \(S\), by intersection with \(S\) and the normal closure property. The same applies to every conjugate subgroup. A line there has equal values on the two elements. Hence every subnormal line induction has equal traces, proving the claimed obstruction.

\subsection{Separating two prescribed groups}

Now let \(D\) be any nontrivial finite solvable group and \(\varphi:D\to J\) any surjection with \(|J|\) prime to six. We write 
\begin{equation*}
\operatorname{Gal}(M_F(E)/E)=D,\qquad
                \operatorname{Gal}(M_X(E)/E)=J
\tag{6.6}
\end{equation*}
 for the desired pair of groups. We build a second, totally real factor. A refinement of the embedding in \S{}6.1 will keep the small abelian quotients under control even when the order of \(D\) is divisible by two or three.

We need \(D\) inside a totally real solvable realization \(W\) over \(F\) such that \(W\) has \textbf{no quotient of order two or three}. Start with a cyclic five-field. Peel off a minimal normal elementary abelian \(p\)-subgroup \(A\) in \(D\) and suppose \(D/A=B\) is already embedded as a proper subgroup of \(W_0\) with the stated property. By the regular wreath embedding of \S{}6.1 we need a \(B\)-equivariant copy of \(A[B]\), notation for the additive regular module with entries in \(A\). Use the augmentation kernel 
\[
V=\ker\left(A[W_0]\xrightarrow{\ \sum\ } A\right)
\]
 with the left translation action. Send a function on \(B\) to itself on \(B\) and its negative copy on \(Bw\), for \(w\) outside \(B\), zero elsewhere. The two copies are \(B\)-equivariantly identified by right translation. This works also at two. The embedding of \(D\) in \(V\rtimes W_0\) is again proper by projection.

If \(p=2,3\) the coinvariants of \(V\) under \(W_0\) vanish. Indeed for a single coordinate the classes of \(e_g-e_1\) generate and the assignment \(g\mapsto[e_g-e_1]\) is additive on products, by translation. A nonzero image would give a quotient of order \(p\). At other \(p\) the new kernel cannot itself contribute a two- or three-quotient. This proves the induction. Realize each split extension by Lemma 4.1 using module generators, splitting the real places and avoiding a fixed extension by fresh inertia as in \S{}6.1. Begin with the trivial subgroup of the initial five-group. Thus \(W\) exists with the desired disjointness.

To force the permutation obstruction add two \textbf{totally real} layers. Take distinct primes \(b,c>3\) prime to \(|W|\). Realize 
\begin{equation*}
V_*= \mathbb F_b[W],\qquad U_*=\mathbb F_c[V_*],\qquad
            G_*= (U_*\rtimes V_*)\rtimes W.
\tag{6.7}
\end{equation*}
 Here \(V_*\) translates its own indices and \(W\) acts by automorphisms on the indices. These layers preserve the abelian quotient condition. \(D\) is in the section of \(W\). It contains no nontrivial subnormal subgroup of \(G_*\) by commutation with \(V_*\) in the first quotient and faithful coprime action.

The permutation on \(G_*/D\) is outside the tower span. Take \(1\ne x\in D\), \(A_*=[V_*,x]\ne0\), \(0\ne u\in A_*\). The derived group of its stable subnormal closure contains \([U_*,A_*]\) by the two coprime commutations of (6.4). In that space there is an \(x\)-fixed nonzero vector given by \(e_0\) minus the orbit average of \(e_u\). Comparing \(x\) with its translate by this vector strictly decreases the fixed-point count, by the section fibre calculation of \S{}6.3, now with the whole \(U_*\) in the identity fibre. All subnormal line inductions have equal traces on the pair by the same normal-generation argument.

\textbf{Combining the two actions.}

Use \S{}6.1 for the group \(J\) with high factor \(G_1=N_h\rtimes W_1\). If \(J\) is trivial use the scalar-five construction with trivial point complement. Keep \(B_h,K_h\) and the real field \(kT\) of \S{}6.1. Choose the fixed real realization \(L_*/F\) of (6.7) disjoint from \(RkT\), and choose the upper mixed layers disjoint by fresh inertia. Thus over \(F\) the groups of \(L_1,L_*,R\) form a direct product. Write \(\varphi:D\to J\le W_1\), and put 
\begin{equation*}
L=L_1L_*,\quad H_*=(B_h\times1)\rtimes\{(\varphi(d),d):d\in D\},
 \qquad E=L^{H_*},\qquad M=L^{B_h\times1}.
\tag{6.8}
\end{equation*}
 Projection to \(G_*\) forces every subnormal subgroup in \(H_*\) into \(B_h\times1\), itself subnormal. Core-freeness then follows from the core calculation in \(N_h\). This proves minimality, (6.1) with \(D\) as here, and the first half of (6.6). Projection to \(G_*\) by taking invariants carries the permutation to the excluded one above. The real kernel is \(K_h\times1\) by the flip calculation, giving both embeddings over each place, fixed maximal real intersection with \(E\) and the asserted heights as in \S{}6.2.

Over \(X\) the ambient group is \((K_h\times1)H_*\). The section of \(\ker\varphi\) is normal in it, centralizing \(K_h\). Its product with \(B_h\times1\) is subnormal by pulling back the chain in \(K_h\rtimes J\). It is the largest such subgroup by faithfulness on (6.2) and the repeated commutation of \S{}6.2. This proves the second equality of (6.6) with its map. For nontrivial \(J\) projecting to \(K_h\rtimes J\) also gives the obstruction over \(X\).

\subsection{Diagonal subfields}

The argument here also works with a nonsolvable \(R\). Suppose the desired powers over \(F\) have strong cusps on every intermediate of \(Rk/F\), and suppose that we are in the prime-to-six elliptic range, or that the action satisfies (1.1) in the Hilbert range of \S{}4.4. For the all-weight version of Theorem C we take \(J=1\).

Fix \(E\subseteq Y\subseteq MR\). In the product in (6.1), now with the \(D\) of (6.6), let \(I_0\) fix \(Y\) and let its projections be \(D_1\) and \(\operatorname{Gal}(R/S_0)\), where \(S_0=R\cap Y\). Write 
\[
1\times\operatorname{Gal}(R/S_1)=I_0\cap(1\times\operatorname{Gal}(R/F)).
\]
 Then \(S_1/S_0\) is Galois with group a quotient of \(D_1\), by the two projections. We have \(kS_0\subseteq Y\subseteq MS_1\). In particular \(S_1/S_0\) is solvable. The extension \(LS_1/kS_0\) is solvable Galois. Put 
\[
Q=kT L_* S_1,\qquad X_1=Q\cap Y.
\]
 \(Q\) is totally real or CM, Galois solvable over \(kS_0\). All true cusps descend correctly to every intermediate of that extension by the real or CM argument of \S{}2.3 starting at \(kS_0\). This uses the original restricted systems there. In particular they exist on \(X_1\), with no additional deletion depending on \(D\).

The group over \(X_1\) in \(LS_1\) is generated by \(K_h\) and the stabilizer of \(Y\). In the product coordinates the latter is \(B_h\rtimes J'\) with \(J'\) a subgroup of the graph in (6.8) times \(\operatorname{Gal}(S_1/S_0)\). This follows because \(Y\) contains \(E\) and lies in \(MS_1\), so all of \(B_h\) is present. The full group over \(X_1\) is therefore \(K_h\rtimes J'\). Its action on \(K_h\) factors through the projection of \(J'\) into \(J\). The inverse image of \(B_h\) after killing the kernel of this projection is subnormal and has index prime to six \textbf{inside the stabilizer}. Thus the strong change argument of \S\S{}4.3--4.4 applies from \(X_1\) to \(Y\).

Indeed every effective affine complement is a quotient of a subgroup of \(J\). For \(J=1\) the point subgroup is itself subnormal and one uses cyclic steps alone. For (6.1) without the second factor one uses the same projection with \(J=D\), omitting \(L_*\). In that case the subgroup modulo the point kernel has order dividing \(|D|\) already over \(kS_0\). This proves the interval assertion under the starting hypotheses.

\subsection{Passing to the original totally real field}

Return to the notation \(F\) and \(B\) of Theorem A. Use (6.8) over \(B\) for each of the prescribed epimorphisms of Theorem B, writing \(E_i,L_i\) for the resulting fields. For each nonempty finite \(I\) use 
\begin{equation*}
E=\prod_{i\in I}E_i,\quad L=\prod_{i\in I}L_i,\quad
       M=\prod_{i\in I}M_B(E_i),\quad X=E_{\mathrm{real}}.
\tag{6.9}
\end{equation*}

Write \(H\) for the totally real Galois closure of \(B\) over \(F\), and \(d=[B:F]>1\). Construct the fields of \S{}6.4 over \(B\), including the real quadratic of \S{}6.1 as a new choice at each position. Use \textbf{only} split embedding constructions of modules as in Lemma 4.1. The initial cyclic prime fields, including the initial five and the quadratic, use the same construction over the trivial group. In particular do not pull an initial cyclic extension up from \(F\).

We can arrange for every finite stage that the compositum of \(H\) and the conjugates of the constructed fields has over \(H\) the product of the full intended groups, with one copy for each of the \(d\) embeddings over \(F\) and each position. Here a conjugate over an embedding of \(B\) is well defined by normality over \(B\). For a new elementary module in a position take one prime of \(B\) per generator, above distinct primes of \(F\) splitting completely in the preceding common normal closure including \(H\) and in the corresponding cyclotomic extension. On the current upper field over \(B\) prescribe the character ramified with full order at one place of the selected fibre and split on its companions, as in Lemma 4.1. Prescribe splitting also at \textbf{all} places over the other \(B\)-primes of that \(F\)-prime, and over the auxiliary primes of the other generators. At binary steps prescribe the real behavior of \S\S{}6.1--6.4. These are finite Grunwald--Wang prescriptions at prime exponent. Other ramification is immaterial.

At a fixed prolongation of the selected \(F\)-prime the \(d\) embeddings restrict to \(d\) different places of \(B\), since it splits completely in \(H\). Choose the prolongation for the chosen ramified coordinate. Inertia is trivial on the preceding compositum, and nontrivial in just the designated new copy. In the regular split construction its image in the quotient module is the selected generator up to a nonzero scalar and translation of its index. Conjugating over \(H\) gives all translates by the old group, by the induction hypothesis. Conjugating over \(F\) gives the other copies. The kernel therefore contains the product of all the intended new modules and embeds in that product by restriction. This proves the induction for all positions. There is no need for a section over \(\operatorname{Gal}(H/F)\).

\textbf{(a) Why no torsion is lost.}

In the common normal group over \(F\) for a finite set \(I\), let \(P_b\) be the full product kernel coordinate at an embedding \(b\) of \(B\), combining the positions in \(I\). The full kernel over \(H\) is \(\prod_b P_b\). The stabilizer of \(L\) contains all \(P_b\) except the distinguished coordinate. Any subgroup containing that stabilizer and moving the distinguished embedding contains the missing coordinate too by conjugation. Indeed a mover sends a different embedding to the distinguished one, and conjugation carries its full kernel factor onto the distinguished factor. Consequently for \textbf{every} intermediate \(F\subseteq U\subseteq L\) we have 
\begin{equation*}
B\subseteq U\quad\text{or}\quad U\subseteq B.
\tag{6.10}
\end{equation*}
 Indeed a subgroup fixing the embedding fixes \(B\). In the other case \(U\) lies in \(H\) and \(L\cap H=B\) by the full degree established above. Apply (6.10) to \(U=L\cap\mathcal T_F\). Since \(B\cap\mathcal T_F=F\) by Theorem A the first case is impossible and the second gives \(F\). Taking unions proves disjointness for the infinite compositum since \(\mathcal T_F/F\) is Galois. As \(R\subseteq\mathcal T_F\), the assertion relative to \(R\) follows too. In particular the full joint torsion image is preserved. One can include an additional prescribed finite Galois field in this disjointness by \S{}3.3.

\textbf{(b) Fields, height and strong change.}

Over \(B\) the groups are direct products by the construction. The point groups, their cores and their largest subnormal subgroups are products of the corresponding groups by projection and direct product of subnormal chains. The same holds over \(X\). More explicitly the normal closure of the real flips in each factor is \(K_h\) of \S{}6.1. In the joint product the differences of conjugates of a fixed flip supported on one coordinate generate the full \(K_h\) in that coordinate. Indeed their normal subgroup kills the variation of the flip, so its normal closure in the resulting quotient is central. But \([G_1,K_h]=K_h\) by the scalar on \(V_2\) and the successive commutators of \S{}6.1. Thus the image vanishes. Hence the real kernel is the product of the real kernels. The maximal real intersection \(X\) is the compositum of the individual maximal real intersections. The joint flip can be conjugated into all point groups simultaneously, or out of one, giving the signatures. Taking invariants by all but one factor reduces the tower-span obstruction to the one-position proof. Over any one real place of \(B\) the extensions to \(E\) include both real and nonreal embeddings. Normality over \(B\) would make them all of the same type. Hence \(E/B\) is nonnormal, which also rules out normality over \(F\). Over \(F\) every tower-induced line in any finite enlargement is trivial on the perfect residual in the sense that this residual acts trivially in the induction. Indeed the perfect residual lies in each term of any inducing tower chain. Starting in the ambient group, it maps trivially to the next cyclic quotient by perfection. Iterate down the chain and every conjugate chain. It then acts trivially on each inducing line, again by perfection. Subnormality without the cyclic quotients would not suffice here. The permutation on \(E\) is nontrivial there since the closure contains \(H\). The same obstruction with arbitrary line characters follows by taking kernel invariants as in \S{}4.1.

The absolute normal closure contains \(L\) and is generated by all rational conjugates of \(L\). The latter follows because \(L\) itself is minimal over \(B\). The subgroup generated by all complex conjugations maps onto the real kernel of each conjugate and embeds in their product. Its height is therefore the stated maximum.

For \(Y\) between \(E\) and \(MR\) put \(Q=L_{\mathrm{real}}R\) and \(X_1=Y\cap Q\). The field \(Q/B\) is totally real or CM solvable Galois. Every original curve has its genuine powers over \(B\) by Theorem A, hence on \(X_1\) by the corrected solvable real or CM descent of \S{}2.3. Over \(X_1\) the group of \(LR\) is the real kernel times the stabilizer of \(Y\). The latter contains all the high point kernels from (6.8) and projects into the product of the graphs with the \(R\)-coordinate. Killing the kernel of its action through \(\prod J_i\) gives a stabilizer containing a subnormal subgroup of index prime to six, exactly as in \S{}6.5. In detail the kernel in the section centralizes the real kernel, and one pulls back the product of the subnormal chains in the mixed kernels. Thus Proposition 4.2 on the successive affine steps proves strong change. Its arithmetic input at each step consists of the rational elliptic polynomials and the genuine cusps on the step base. The fields are independent of the curve, and no curve is deleted. The temporary omissions of places in \S{}4.3 may include bad primes of the curve and ramified places of the candidate. These places are recovered separately for each curve and symmetric degree.

This proves Theorem B. In the original-base case of Theorem C fix \(R\) first and use \S{}6.4 directly over \(F\), avoiding \(R\). Here \(L\subset F^{\mathrm{sol}}\), and the initial real quadratic inside \(E\) would itself be an admissible later choice of \(R\) destroying disjointness. The freedom to prescribe \(R\) afterward belongs to Theorem B. The fields at distinct positions can again be chosen disjoint over \(F\), with the same flip and full product arguments. Every modular non-CM elliptic curve and every Hilbert form of the theorem supplies the required powers over the original field by {[}NT{]}. Every intermediate of a solvable totally real or CM Galois extension has the same strong changes by \S{}2.3. In the Hilbert case use \S{}4.4 if the action is nontrivial and cyclic changes above the maximal real field otherwise. The extra prime-line assertion follows by including in the avoidance field, besides \(R\), the normal closures of the finitely many exceptional residual fields for the fixed list over \(R\). Outside that list every \(R\)-image contains the corresponding special linear group by {[}Se72{]}, and we include all primes at most five among the exceptions. Perfection preserves the large special linear groups on every solvable normal change. This proves Theorem C.

\subsection{Products on the interval}

The usual cyclic change and open irreducibility preserve the genuine cusps on every tower from \(Y\). Ordinary Rankin theory gives the native assertions with completed equations, strip bounds and units on both closed exteriors subject to the usual translated dual coincidences. A coincidence between positive powers of two independent members is excluded by passing to endomorphisms and the product of the connected derived images as in \S{}2.3. For one or two powers and a native line on a tower \(Z\) from \(Y\), include also every finite representation through \(ZMR/Z\). Each subgroup field is the compositum of \(Z\) and the corresponding projected subgroup field in \(MR/Y\), hence a tower over an interval field. Integral Brauer projection gives finite-order meromorphy and the exact equation with exterior units for nonconstant moments, and entireness for positive sums of monomial twists. With an arbitrary native higher-rank test we use native lines or finite twists induced from subnormal lines, so that the test changes by cyclic steps as well.

For the distribution, use \(C_0(t)=1,\ C_1(t)=t,\ C_{m+1}(t)=tC_m(t)-C_{m-1}(t)\). The \(C_m\) are the symmetric characters of the determinant-one plane and have integral zero for \(\mu\) when \(m>0\), by \(t=2\cos\theta\). Every product of two of them of positive total degree has prime mean zero against the relative characters by \S{}2.4 and the completed products just proved. Expand a class indicator and divide by its Chebotarev density. Polynomial approximation on the square proves the law. For Hilbert inputs fix the determinant cells as in \S{}4.4. This proves Corollary D.

\section{An infinite family before the auxiliary fields}

\subsection{A fixed twist with infinitely many parameters}

Theorems A and B preserve every original torsion action. We now impose the stronger input condition that no initial line is rational at any prime, and allow a nonsolvable auxiliary \(R\). Put \(C=\mathbb Q(\sqrt{-3})=\mathbb Q(\omega)\) where \(\omega\) is a primitive cube root.

\textbf{Theorem E.} Over each totally real \(F\) one can choose one infinite sequence of non-CM elliptic curves whose positions across \textbf{all} embeddings of \(F\) are pairwise geometrically nonisogenous. For every finite \(B/F\), after a finite deletion depending on \(B\) there is no \(B\)-rational isogeny of prime degree. For totally real or CM Galois \(R/F\) of arbitrary group, the fields of \S{}6.4 over \(F\) give all the strong changes of Theorem B, part 4, for one cofinite subsequence independent of the groups and heights, with no prime isogeny even on \(LR\). Here one chooses a single real quadratic \(k/F\) disjoint from \(R\) before making the deletion, and uses a single position of the field construction at a time. The tower consequences of Corollary D apply to every one of the resulting intervals.

We first give a version with prescribed constants which is useful for the next section. Let \(D\) be any fixed symmetric-three extension of the rationals whose quadratic field is \(C\).

\textbf{Lemma 7.1.} Let \(F\) be \textbf{any totally real number field}, and let \(R/F\) be any prescribed totally real finite Galois extension, including the trivial extension and nonsolvable extensions. There exist \(a\in F^\times\) and an infinite collection of non-CM elliptic curves over \(F\) with these simultaneous properties. Put 
\begin{equation*}
H=FC(\sqrt[3]{a}),\qquad \Omega=RHD.
\tag{7.1}
\end{equation*}
 * \(H/F\) is \(S_3\) and \(H\cap RD=FC\). Every invariant \(j\) in the collection satisfies \(j/a\in F^{\times 3}\). No curve is geometrically isogenous to any of its distinct conjugates indexed by embeddings of \(F\). One can take all positions across the full list pairwise geometrically nonisogenous. In particular each invariant generates \(F\) over \(\mathbb Q\). * Over \(\Omega\) the image at two is \(S_3\), the projective three-image is the Klein four, and the projective five-image is contained in the split Cartan normalizer and contains its full projective special-linear intersection, a Klein four. At every prime \(\ell>5\) the image contains \(\mathrm{SL}_2(\mathbb F_\ell)\) already over \(R\) and still over \(\Omega\). In particular \textbf{no prime-degree isogeny} exists over \(\Omega\) or any intermediate over \(F\). The two projective orders at three and five are prime to three already over \(H\). * Over every intermediate of \(R/F\) all positive symmetric powers have their true cuspidal realizations at every place. The same holds on all cyclic towers over such intermediates. The residual assertions above on \(\Omega\) concern the specified fields, without a claim that every tower preserves irreducibility of small torsion.

This removes the need to find a positive-rank point on the \textbf{untwisted} modular curve over the prescribed ground. We choose one cubic Kummer extension with the family and keep it fixed. In particular the extension need not be changed to handle further symmetric degrees, higher affine layers or different curves in the family.

\textbf{Proof.} Use the genus-zero ordered-line curve \(X_0(25)\) of the usual chain description {[}DS{]}, with the middle elliptic curve and its pair of order-five subgroups. Reversal is the Fricke involution. The quotient \(Y\) parametrizes the unordered pair, has genus zero and has a rational point from the cusp pair. The ordered lines are the kernel of the second isogeny and the dual kernel of the first. They are distinct precisely for cyclic composite, and each ordered pair recovers the chain by quotient and duality. The middle \(j\)-invariant is a nonconstant rational function with finite fibres. Away from 0 and 1728 the pair on the middle curve for a rational value of the parameter is Galois-stable on any model over the rationals, since the scalar automorphisms preserve both lines. We always avoid the branch and exceptional points. Write \(J\) for the middle invariant.

Geometrically \(Y\) has degree fifteen over the \(j\)-line. The sheets are the unordered pairs from the six lines of a two-dimensional space over \(\mathbb F_5\). The projective special linear group acts transitively on these pairs. For instance it is transitive on the lines and the point stabilizer has the translations on the remaining five. The stabilizer of an unordered pair is the normalizer of the diagonal in this projective group, of order four. Thus the order-three elliptic generator has no fixed sheet. The parabolic of order five has none either, since it permutes the six lines as a single fixed line and a five-cycle. Using the usual modular uniformization (Diamond--Shurman), \(J\) therefore has five geometric zeros of order three and three geometric poles of order five. This also follows by pulling the cusp count on the ordered-line curve through reversal. The image of the cusp pair zero and infinity is a rational pole.

Over a nonexceptional invariant, automorphisms on the middle curve are signs and preserve the unordered pair. Thus the pair descends on any model of a rational moduli point. For \(a\ne0\) use the smooth projective normalization 
\begin{equation*}
B_a:\quad a v^3=J(y).
\tag{7.2}
\end{equation*}

The cover (7.2) is consequently of degree three, totally ramified exactly at the three geometric poles. Riemann--Hurwitz gives \(2g-2=-6+3\cdot2=0\). The unique point over the rational pole is rational. Take it as origin. For a model \(y^2=x^3+a x+b\) the three-line resolvent on the four projective three-torsion points has equation 
\[
(Z-2a/3)^3+\Delta/27=0
\]
 by taking the three pair sums \(x_1x_2+x_3x_4\) and their permutations for the roots of the three-division quartic \(x^4+2ax^2+4bx-a^2/3\). Here \(a,b\) are local coefficients of the model. Since \(J=c_4^3/\Delta\), its splitting field over \(C\) with the parameter adjoined is exactly that of a cube root of \(J\). Thus geometrically the cover is the fixed cover of the Klein group in the projective three-action. It kills the three-cycle quotient while retaining the involutions.

For \textbf{any} suitable \(y_0\in Y(F)\) set \(a=J(y_0)\). The point \(P=(y_0,1)\) lies on \(B_a(F)\). Over the field of a cube root it gives a point of \(B_1\) of absolute degree at most \(3[F:\mathbb Q]\). Only finitely many \(y_0\) can give torsion. Indeed at two distinct good rational primes of \(B_1\), prime-to-residue-characteristic torsion injects into reductions of bounded residue degrees. The two bounds together bound the order. There are only finitely many points of these orders. Their projection to \(Y\) is finite even though the twists vary. This is the reason that a \textbf{single} initial specialization can enforce all the residual conditions and supply positive rank on its own twist.

\textbf{(a) Prescribing the first specialization.}

Use rational primes splitting completely in the normal closure of \(R\). Choose two distinct such primes \(p_1,p_2>7\) congruent to three modulo four. These exist by Chebotarev since that normal closure is totally real and disjoint from \(\mathbb Q(i)\). At one place of \(F\) over each, impose the following open. For clarity, the model 
\[
y^2=x^3+p_i x+p_i^2
\]
 has good reduction after the substitution scaling by a fourth root of \(p_i\). An inertia generator on the reduction has square minus one and the residue Frobenius inverts it. At any odd coefficient prime other than \(p_i\) the eigenlines are distinct over the algebraic closure and exchanged. At five they are already defined over the prime field, so their unordered pair is a local point of the parameter. The argument persists with coefficient valuations \(1,\ge2\) and on an open in the invariant by varying the constant coefficient, or on a smaller open avoiding branch points. Quadratic twists preserve the projective conclusion. Since the completions on \(R\) still have degree one, these two places together give absolute irreducibility for every odd coefficient prime over \(R\), using the other place at the exceptional prime.

At a third sufficiently large rational prime \(q\) splitting completely in the same field and unramified in \(D\), choose one prime \(\mathfrak q\) of \(F\) above it. At that place take the open around a Tate parameter \(q^5\), giving the roots-of-unity line and the line generated by \(q\) on five-torsion. Thus \(v_{\mathfrak q}(J)=-5\). At \textbf{all other places of F above q} require integral \(J\). These opens exist by good reduction of a fixed noncuspidal parameter at sufficiently large \(q\). A curve on the selected open has potentially multiplicative reduction. The Tate parameter has valuation five, so on every \(\ell>5\) there is a transvection by the ramification of the \(\ell\)-th root. For \(\ell=q\) first adjoin the \(q\)-th roots of unity, of ramification degree \(q-1\), and for \(\ell\ne q\) work over the maximal unramified field. A possible quadratic scalar disappears on squaring. Two different fixed directions, supplied by irreducibility and conjugation, generate the full special linear group by elementary matrices over the prime field.

Apply Hilbert irreducibility over \(F\) with these local conditions to the compositum of the three projective torsion covers at \(2,3,5\) over \(Y\) with the fixed constants \(RD\). Use the finite Galois cover version with weak approximation (Serre, \emph{Topics in Galois Theory}). Exclude the finite torsion projections above. The joint geometric images on \(Y\) at these three primes are 
\begin{equation*}
S_3\times A_4\times V_4.
\tag{7.3}
\end{equation*}
 In fact the subgroup of the integral special linear group preserving the unordered five-lines reduces independently at the three primes by elementary generation and the Chinese remainder theorem. At five its projective image is generated by the projective classes of the diagonal matrix with entries \(2,3\) and the matrix with rows \((0,1),(-1,0)\), and the other two projective special linear groups are \(S_3\) and \(A_4\). These are geometric reductions by modular uniformization {[}DS{]}. Indeed lift paths on the open curve to the upper half-plane, joining a point to its translates by matrices in the stabilizer. The transported torsion is reduction of the lattice action up to scalar signs because the automorphisms of the middle curve are signs. Deleting the finite exceptional set does not obstruct the paths. Taking constants before specialization ensures these images survive \textbf{over RD}. The projective three-action is exactly alternating there by the determinant.

The negative valuation at \(\mathfrak q\) is prime to three. Thus \(FC(\sqrt[3]{a})/FC\) is cubic ramified there, independent of \(RD/FC\) by unramifiedness. The sign of the cyclotomic action gives \(S_3\) over \(F\). By the three-line resolvent above, over \(RD\) the cubic quotient of the specialized alternating group is exactly the field of \(\sqrt[3]{a}\). The product (7.3) contains the full two- and five-coordinates independently of this cubic and retains the Klein kernel. This proves the asserted small images over \(\Omega\) at the initial point. For \(\ell>5\) restriction from \(R\) to \(\Omega\) preserves the perfect special linear group since the extension is solvable Galois.

\textbf{(b) Keeping the same fields for infinitely many curves.}

Work on the one elliptic curve \(B_a\) now fixed. Over \(\Omega\) the projective three-action for its middle family is contained in \(V_4\). The normalized cubic root of the invariant is \(\sqrt[3]{a}\,v\). Use it in the resolvent to label the three pair partitions, using the three cube roots differing by powers of \(\omega\). At the initial point choose unramified Frobenius witnesses over \(\Omega\) by Chebotarev. At two use a transposition and a three-cycle. At three use all three double transpositions, distinguished by the labelled partition on which the two parts are both fixed. At five take the diagonal involution and a line-interchanging involution of square determinant class in the split normalizer. The first is unique for the distinguished pair. The second and the first generate its projective special-linear intersection. These are conditions on finite \'etale covers on the open moduli locus. The Frobenius types with these labels persist on sufficiently small local neighborhoods by good reduction or Hensel lifting. Use their inverse images in the corresponding completions of \(F\), keeping the two inertia opens and every condition over \(q\).

There are infinitely many multiples of \(P\) in this simultaneous neighborhood by compactness of the finite product of the local elliptic groups and the infinite order of \(P\). Discard exceptional values and use that \(J\) has finite fibres. This retains the small images and the argument at all larger primes. No projective group in the list fixes a line. For the Klein at three note that even one noncentral order-four lift in \(\mathrm{SL}_2(\mathbb F_3)\) has no eigenline over \(\mathbb F_3\), and the preimage of the full Klein is quaternionic. At five the diagonal element and interchange have no common fixed line.

Under two distinct embeddings of \(F\) the selected nonintegral \(q\)-place can be distinguished by choosing a prolongation to \(\overline{\mathbb Q}\), since \(q\) splits completely. Thus one of the conjugate curves has potentially multiplicative reduction and the other potentially good reduction at this place. They cannot be geometrically isogenous. The same argument works across the family for different embeddings. For equal embeddings remove repetitions of geometric isogeny classes as follows. For non-CM curves over \(F\) the rank-one rational Hom space of an isogenous pair carries at most a sign. After a quadratic twist an isogeny is defined over \(F\). Faltings finiteness for the \(F\)-isogeny class bounds the possible invariants since twisting preserves the invariant. Select infinitely many different classes.

Finally over the finitely many subfields between \(F\) and \(R\) omit the finite exceptional invariant lists from the proof of {[}FLHS, Theorem 5, \S{}8{]} as in \S{}3.2. Newton--Thorne Theorem A and the elliptic local comparison give all actual symmetric cusps over each field. Cyclic changes stay cuspidal by open irreducibility and the prime cyclic self-twist criterion. This proves the theorem.

\subsection{Independence of the subsequent field}

\textbf{Lemma 7.2.} Fix any totally real number field \(F\). Take the infinite independent family of Lemma 7.1 with \(R=F\), including its fixed \(a\), \(H=FC(\sqrt[3]{a})\) and the genus-one parameter \(B_a\). For \textbf{every} finite extension \(B/F\), of arbitrary signature and arbitrary Galois closure, all but finitely many members have, simultaneously over \(B\),

\begin{itemize}
\item
  full image at two,
\item
  projective images containing the Klein four at three and the special-linear Klein four of the unordered pair at five,
\item
  linear images containing \(\mathrm{SL}_2(\mathbb F_\ell)\) at \textbf{every} prime \(\ell>5\).
\end{itemize}

Consequently they admit no \(B\)-rational prime-degree isogeny. For each fixed finite set of primes the joint projective image contains the full geometric product below, after a finite deletion. If \(B\) is totally real or CM one may also keep the actual symmetric cusps in every positive degree over \textbf{every} intermediate of \(B/F\), with just a finite deletion. The family and \(a\) precede \(B\). The deletion can depend on \(B\) and need not be effective.

\textbf{Proof. The projective cover has no unramified part.}

Include \(2,3,5\) and any finite set \(I\) of larger primes. On the open of \(B_a\) away from the cusps and exceptional invariants the geometric group of the joint projective cover is 
\begin{equation*}
G=S_3\times V_4^{(3)}\times V_4^{(5)}
                       \times\prod_{\ell\in I}\mathrm{PSL}_2(\mathbb F_\ell).
\tag{7.4}
\end{equation*}
 Indeed over the complex numbers the twist is the curve of (7.2) with \(a=1\). Before the order-three cover of the unordered-pair line, the group at three is alternating four. The three-line partition resolvent identifies the covering with its cubic quotient. Geometrically the entire parameter thus corresponds on the \(j\)-line to the subgroup with reductions in the Klein group at three and the unordered-pair stabilizer at five. All reductions here are projective, and independent by the Chinese remainder theorem and the elementary matrices. Using a middle model away from the orbifold points gives the same projective representations, because changes by signs disappear.

The geometric inertia groups on the compactified base \(B_a\) normally generate \(G\).

\begin{enumerate}
\item
  At a cusp the width is fifteen, by (7.2) and the pole orders in Lemma 7.1. A generator is conjugate to the fifteenth power of the elementary translation. It is trivial at three and five and has order the residual prime at every other factor. Powering isolates those factors one by one. A transposition normally generates \(S_3\), and the nonidentity translations normally generate the larger simple groups.
\item
  Modulo the factors just obtained, the inertia over 1728 includes \textbf{every} pair \((u,v)\) of nonidentity elements of the two Kleins. In detail the order-two elliptic generator reduces to a projective involution in each of \(\mathrm{PSL}_2(3),\mathrm{PSL}_2(5)\). In each group there is one conjugacy class of involutions, by their alternating permutation models. Choose a conjugator at each prime giving \(u\) and \(v\) and lift the pair by the Chinese remainder theorem. The conjugated elliptic generator is in the parameter subgroup just described. Thus the corresponding sheet has width one over 1728, and a local loop there gives this element in the projective cover. The based loop may change by conjugation in \(G\), harmless here. Fixing \(v\) and multiplying two such elements gives all \(V_4^{(3)}\) and then the second factor follows.
\end{enumerate}

In particular for \textbf{every} proper subgroup \(J\) of \(G\) the connected cover with fibre \(G/J\) has some ramification. If it had none, the inertia groups would all act trivially on that fibre, placing their normal closure inside the core of \(J\). Since the base has genus one, Riemann--Hurwitz now puts every such smooth projective quotient in genus at least two.

\textbf{Specialization.}

Enlarge \(B\) by a fixed finite extension for (7.4) so that the arithmetic image on the open equals the geometric one. For instance adjoin the finite constant field of the joint projective splitting cover after base change to \(B\) and choose one connected component. Equivalently kill the finite quotient of the arithmetic action by its geometric image. The connected \(G\)-cover and its subcovers can now be used over this one number field. If the specialized image is proper, a coset in some proper subgroup action is fixed, giving a rational point upstairs. There are finitely many such subgroups and finitely many rational points on each compactification by Faltings' theorem on curves of genus greater than one. Thus only finitely many of the parameter points in Lemma 7.1 can fail. The specialized projective image over the original \(B\) contains that over its enlargement. This argument works for all parameter points rational over the fixed field. No Hilbert irreducibility on a genus-one base is invoked.

At a prime \(\ell>5\) a projective image containing the projective special linear group gives the full linear special linear subgroup. The derived group has determinant one and surjects onto that simple perfect group. A section of the central double cover is impossible, since the only involution in the special linear group is scalar.

\textbf{Uniformity in the residual prime and in symmetric degree.}

Put \(d=[B:F]\). For \(\ell>5\) the \(F\)-image contains the full special linear group by Lemma 7.1. The intersection with the \(B\)-image has index at most \(d\) in that special linear group. If the index is nontrivial, the coset action gives a nontrivial homomorphism to the symmetric group of degree \(d\). Its image has order at least \(|\mathrm{PSL}_2(\mathbb F_\ell)|\), by simplicity modulo the center and perfection. Once this exceeds \(d!\) no exception is possible. Include all remaining primes in \(I\). This proves simultaneous uniformity. The small groups rule out rational lines as in Lemma 7.1.

Finally every intermediate in a totally real or CM \(B\) is totally real or CM. In the CM case its maximal real subfield contains \(F\). Apply the geometric-invariant form from the proof of {[}FLHS, Theorem 5, \S{}8{]} to the finitely many real fields, discard their finite exceptional invariant lists, and apply Newton--Thorne Theorem A with the local comparison of \S{}2.3. The CM steps are quadratic. No removal depends on the symmetric degree.

\subsection{Nonsolvable real and CM factors}

Take \(k\) and \(R\) as in Theorem E and apply Lemma 7.2 with \(B=Rk\). Form the fields of \S{}6.4 with the given groups and height. Section 6.5 proves the strong assertion, since the true cusps on all subfields of \(Rk\) over \(F\) have just been supplied. It remains to check the small division fields throughout the construction.

Over \(Rk\) the three individual projective images at two, three and five are solvable with orders supported on two and three. At five this uses the split normalizer of order eight, at three the inclusion in \(S_4\). On the other hand 
\[
[K_h,W]\,[K_h,K_h]=K_h .
\]
 The scalar \(s\) gives the full first layer by commutators, and every subsequent layer is its commutator with the preceding translation kernel. Thus every simple abelian quotient of the high factor \(K_h\rtimes W\) has order prime to six. The second factor of (6.7) also has no prime cyclic quotient at two or three by the augmentation argument. A nontrivial intersection with any one of those division fields would give a common nontrivial solvable quotient and hence a common prime cyclic quotient. All three images survive separately. At every larger prime the special linear subgroup survives the solvable Galois restriction by perfection. Thus all the exclusions of Lemma 7.2 survive on \(LR\) and descend throughout, simultaneously for all \(D\) and all heights. No isogeny assertion is made on arbitrary further cyclic towers. This proves Theorem E.

\subsection{Adjoining the division fields of the other members}

\textbf{Theorem F.} The sequence in Theorem E may be chosen with the following additional properties. Write its members as \(A_i\), \(i\ge1\). There is a set \(\mathcal P\) of rational primes greater than five with \(\sum_{p\in\mathcal P}p^{-\epsilon}<\infty\) for every \(\epsilon>0\). For a curve use precisely the following torsion fields together, denoting their compositum by \(\mathcal D_i\).

\begin{itemize}
\item
  At \(2,3,5\) use the fields of the projective residual representations. At two this is the full two-division field.
\item
  At every \(\ell>5\) outside \(\mathcal P\) use the full \(\ell\)-power division tower.
\end{itemize}

For any finite extension \(B/F\), all but finitely many \(i\) admit \textbf{no prime-degree isogeny even over} 
\begin{equation*}
B\prod_{j\ne i}\mathcal D_j .
\tag{7.5}
\end{equation*}
 The product means compositum, including the discarded positions. More precisely, over \(B\) the joint image on the specified data contains the following Cartesian product on an entire tail, acting trivially on the earlier positions. 
\begin{equation*}
\prod_{i\ge i_0}
            \left(S_3\times V_4^{(3)}\times V_4^{(5)}
                    \times\prod_{\ell>5,\ \ell\notin\mathcal P}\mathrm{SL}_2(\mathbb Z_\ell)\right).
\tag{7.6}
\end{equation*}
 The two Kleins are as in (7.4). In particular (7.6) refers to the curves over \(F\). It counts each member once, without adjoining its other conjugates as separate positions. The large-prime determinants are common to the curves. Separately, for \textbf{all} \(\ell>5\) simultaneously, including \(\mathcal P\), the large-prime special linear product on that tail acts while fixing all small data, even in the full representation including all large primes. In particular in (7.5) one may adjoin \textbf{all} the remaining large-prime towers of the other curves as well if the isogeny being excluded has degree greater than five. In \S{}7.3 \textbf{one cutoff for \(B=Rk\)} gives this assertion and (7.5) with \(B\) replaced by \(LR\) simultaneously in \(D\), the quotient \(J\), height and infinitely many realizations at each height, using one extra finite avoidance field in constructing \(L\). With only positions in the retained tail used in the compositum, no extra avoidance is necessary. Here \(k\) is the chosen real quadratic over \(F\). Increase the cutoff to allow the modularity deletion as well.

There are analytic consequences on each interval and its cyclic towers. At two and five one may impose simultaneous projective Frobenius conditions on arbitrarily many members, including the very members whose pair distribution is tested. At three include the same conditions after adjoining \(H\) of Lemma 7.1. The conditions may also be combined with the original relative conjugacy classes. In \S{}7.5 we give the precise unconstrained and conditional statements and an entire-product assertion. These claims use no automorphic lifting of arbitrary large-prime residual representations.

\textbf{(a) Choosing two places at a time.}

Use Lemma 7.1 with \(R=F\), its point \(P\) of infinite order on \(B_a\), rational pole \(O\) as origin, and all its finite open conditions. There is a positive integer \(d\) such that the parameters \(nP\), \(n\equiv 1\bmod d\), meet the opens. Indeed an open subgroup of the finite product of local elliptic groups can be taken in the translated neighborhood and has finite index. We still omit finitely many points as required. Use constants 
\[
B_*=H F(\sqrt5).
\]
 Over these constants the small geometric groups in (7.4) are also upper bounds for the respective images. The resolvent of the four three-torsion lines splits, and at five the cyclotomic determinant has square class one.

Here is a useful observation on \textbf{any} remaining infinite arithmetic progression of multiples. Given any finite exclusions of rational primes, one can pass to a further infinite progression and find a new place \(v\) of \(F\) outside those exclusions with 
\begin{equation*}
v(J(nP))=-15\cdot 2^e
\tag{7.7}
\end{equation*}
 for a fixed \(e\ge0\). Valuations are normalized to have group \(\mathbb Z\). Use a good integral model of the parameter elliptic curve away from a finite set. At \(O\) the invariant \(J\) pulled back to this curve has pole order fifteen, from the width five and the degree-three ramification. Away from finitely many further primes its leading coefficient in a formal parameter \(t\) is a unit, and \(t^{15}J\) is regular and invertible along \(O\). Exclude also the primes over \(2,3,5\), primes ramified in \(B_*/\mathbb Q\) (using the normal closure), and all primes dividing the current progression modulus.

Siegel's theorem {[}Sil, Ch. IX{]} on integral points of an elliptic curve over a number field with finitely many allowed denominators gives a nonzero multiple \(n_0P\) in the progression reducing to \(O\) somewhere outside this finite set. Indeed otherwise infinitely many of the distinct multiples would be integral on the curve punctured at \(O\). Let \(v\) be such a place with residue characteristic \(q\), and let \(a_0=v(t(n_0P))\ge1\). On this unramified formal group multiplication by \(q\) raises the valuation by one, and multiplication by a \(q\)-unit preserves it. For example use the formal logarithm on valuation \(>1/(q-1)\), where it preserves valuation, as in Silverman's \emph{The Arithmetic of Elliptic Curves}, chapters IV and VII. Choose \(2^e\ge a_0\) and an integer \(u\) congruent to one modulo the progression modulus with \(v_q(u)=2^e-a_0\), by the Chinese remainder theorem. Then \(u n_0P\) has the required valuation. This open condition persists on a new arithmetic progression through \(u n_0\) by the same local compactness argument. In particular we never assume a simple zero modulo a prime of an elliptic divisibility sequence.

For the \(i\)-th member begin with the original progression, exclude all primes of bad reduction of earlier chosen curves and use the observation \textbf{twice}, excluding the first residue characteristic the second time. On the resulting progression use Lemma 7.2 for the small product over \(B_*\) enlarged by the preceding small projective fields and by the following finite extension. Take all quadratic extensions of \(B_*\) unramified outside the primes above rational primes at most \(2^i\), the small primes and all primes ramified in preceding small projective fields. This is a finite compositum by the finiteness of the class group and the finite generation of the group of \(S\)-units, applied to square classes whose valuations outside \(S\) are even. Only finitely many parameter points fail. Omit exceptional invariants and earlier isogeny classes as in Lemma 7.1, and choose one point. In fact the fresh negative valuation already distinguishes the curve from every predecessor. The original split-place condition of Lemma 7.1 distinguishes the embeddings. This construction is made once, with no future \(B\).

\textbf{(b) Full simultaneous large-prime actions.}

Fix \(\ell>5\) and a finite initial segment. Over \(B_*\) the mod-\(\ell\) projection for each member contains the special linear group, by Lemma 7.1 and solvability of the constant change. To adjoin the \(i\)-th coordinate choose its new place of residue characteristic \textbf{different} from \(\ell\), using the two choices in part (a). On inertia there, all earlier \(\ell\)-adic representations are trivial by good reduction. For the current curve the potentially multiplicative Tate description gives, up to quadratic scalar, the unipotent subgroup with upper entry the tame \(\ell\)-adic character times the Tate parameter valuation. Indeed over the maximal unramified extension the units are \(\ell\)-divisible at every level and all \(\ell\)-power roots of unity are present. This valuation is a unit at \(\ell\) by (7.7) and unramifiedness. Squaring removes the scalar and still gives the full additive group of \(\mathbb Z_\ell\).

Conjugate by an element moving the fixed line modulo \(\ell\), which exists by the mod-\(\ell\) image. The two primitive fixed directions form a basis over \(\mathbb Z_\ell\). Each root subgroup is full in this basis, since the change of primitive generators costs units. Upper and lower elementary matrices generate \(\mathrm{SL}_2(\mathbb Z_\ell)\) by elimination. This proves containment on the \(i\)-th coordinate alone in the first \(i\) positions. The joint image also surjects onto the preceding image. For a lift of any tuple of special linear elements on earlier positions, the last determinant is one by the common determinant, if there is an earlier position. Cancel the last coordinate. Induction proves the entire product at this prime.

Over \(B_*\) the small image is the full product for every finite initial segment by part (a). To combine primes, truncate the large-prime actions at any finite powers and take the last term of the derived series of the joint finite image. This kills the small solvable factors. At each larger prime its projection is exactly the product of the special linear groups. Indeed those are perfect, by commuting elementary matrices with a diagonal element whose squared unit differs from one by a unit, and the determinant quotient is abelian. Their only simple quotients are \(\mathrm{PSL}_2(\mathbb F_\ell)\) since the congruence kernel is an \(\ell\)-group and the reduction is perfect and simple modulo its center. Distinct primes give nonisomorphic simple quotients. Goursat's lemma and induction give the entire product of these large-prime special linear groups, with identity at the small primes.

\textbf{(c) Keeping the small factors independent of the large determinants.}

The last derived group need not give arbitrary \textbf{abelian} small characters while fixing the large determinants. For instance over the rationals a quadratic character of odd conductor prime to thirty already occurs in the large cyclotomic field. This is why we reserve \(\mathcal P\).

Over \(B_*\) the quadratic characters of the \(i\)-th small product form a space of dimension five. The restrictions to inertia outside the finite set \(S\) used at that stage separate this space. Otherwise some nontrivial quadratic character of the new product would give an extension included in the extra constants of part (a), contradicting full specialization over them. Choose at most five of these places with the same separation property, by decreasing the dimension of the common kernel. Reserve their underlying rational primes in \(\mathcal P\). Each exceeds \(2^i\), giving the claimed summability. For any nontrivial quadratic character on finitely many small positions take its last nontrivial position \(i\). At one of the selected places it ramifies, since all earlier small data are unramified there.

Thus the joint small extension over \(B_*\) meets the cyclotomic compositum for \(\ell>5\) outside \(\mathcal P\) trivially over \(B_*\). A nontrivial intersection would have a prime cyclic quotient. The small abelianization has exponent two, and this cyclotomic compositum is unramified at every reserved place. Now impose arbitrary small actions and trivial large determinants outside \(\mathcal P\). Cancel the remaining special linear actions by part (b). This proves (7.6) over \(B_*\) with \(i_0=1\), first on finite sets and at finite levels, then by compactness. The separate assertion for all large primes, including the reserved primes and with trivial small action, follows from part (b) alone.

Passing to \(BB_*\) gives a closed subgroup of finite index in each of the two images. Its intersection with the respective product is open in that product. A basic neighborhood restricts only finitely many coordinates, proving both tail statements, with the larger cutoff used throughout. Each individual group in (7.6) excludes a common invariant line as in Lemma 7.1. Fixing all other positions gives (7.5), using part (b) also at the reserved primes. This argument asserts neither independence of the determinants nor full linear small division towers.

For the growing fields take \(B=Rk\). The closed product of special linear groups on the tail at all primes greater than five, including the reserved ones and with trivial small action, survives the solvable Galois change from \(BB_*\) to \(LRB_*\) by perfection at every finite level. To preserve the small assertions as well we give the details of the finite avoidance.

Project for now to the closed product in (7.6), with \textbf{all} positions retained and the reserved primes omitted. Over \(BB_*\) the image contains each pure small group and each pure large special linear group except possibly at finitely many coordinates, by openness in the product proved above. Call these exceptional coordinates bad. Increase \(i_0\) past every bad position. Adjoin to \(BB_*\) just the earlier small fields and the mod-\(\ell\) fields at the bad large coordinates. Denote this finite extension by \(B'\). The full product on the tail still acts, as do all the pure special linear groups outside the bad coordinates. Impose avoidance of the normal closure of \(B'\) over \(F\) \textbf{above k} in constructing \(L\). This is possible throughout \S{}6 by choosing the initial fields other than \(k\) disjoint from that closure, then using fresh generating inertia in all remaining steps. Thus \(\operatorname{Gal}(LB'/B')=\operatorname{Gal}(L/k)\), solvable without a prime cyclic quotient at two or three.

Let \(Q\) be the common finite quotient cut out by the intersection of \(LB'\) with the indicated torsion compositum over \(B'\). In \(Q\) all pure good large special linear groups die by perfection and solvability. Before passing to \(Q\), the subgroup with trivial small actions and trivial large determinants, modulo those special linear groups, embeds into a product of the bad principal congruence groups. These are pro-\(\ell\) for \(\ell>5\). Hence its image \(N\) in \(Q\) has order prime to six. Now \(Q/N\) is a quotient of the product of the full small tail with an abelian determinant image. This is a direct product because each pure small tail factor acts. Its derived group is a three-group. Since \(Q/N\) has no quotient of order two, its abelianization has odd order. Every involution of the source therefore maps into the derived three-group, where its image must be trivial. The small factors are generated by involutions, so disappear there and also in \(Q\) since \(|N|\) is prime to six. Thus (7.6) survives over \(LB'\) and hence over \(LR\). If earlier positions are omitted entirely, the same proof over \(BB_*\) needs no bad coordinates. Indeed \(BB_*/B\) has order supported at two and three and is Galois, so it is disjoint from \(LR/B\) by the same abelian quotient argument.

\subsection{Entire products and residue conditions in joint Sato--Tate}

Take any \(Y\) in the strong interval and any cyclic tower \(T\) from \(Y\). Use any finite list of the retained curves. On \(T\) let \(\Gamma\) be their joint projective residual image at two and five. If \(H\subseteq T\) one may include three as well. At all these positions and levels simultaneously, any finite representation through \(\Gamma\) may multiply a positive symmetric degree, a pair of independent positive symmetric degrees, or a positive symmetric degree against an arbitrary native unitary cusp, with any native unitary line. The single and independent-pair products with these finite twists are entire of finite order and units on both closed exteriors. For the native cusp allow ordinary translated dual poles on the inducing fields. The usual strip bounds away from poles and full equations with local constants hold.

Indeed \(\Gamma\) is a subgroup of a product of symmetric threes and two-groups. It has a normal abelian three-group with two-group quotient. The same holds on restriction to any subgroup. Every irreducible is induced from a line on a subnormal subgroup. Choose a weight of the normal three-group. Its stabilizer is subnormal by the two-group quotient, and its weight space induces the given irreducible. On that space the three-group acts by scalars, so the image of the stabilizer is central-by-a-two-group, hence nilpotent. Its irreducibles are monomial by lines on subnormal subgroups, as recalled in \S{}2.6. This proves the assertion. Use strong cyclic change of every test on these towers with all isobaric summands, then ordinary Rankin theory and induction with trace-compatible additive characters. A positive symmetric cusp stays cuspidal, and geometric independence excludes translated duality in the pair by the endomorphism test. A line cannot match a positive degree.

For a single or independent pair also multiply by any character of a finite representation through \(\operatorname{Gal}(TMR/T)\). Integral Brauer on that factor reduces to a tower over an interval field as in \S{}6.7. Restrict the residual action there and repeat. The result now has finite-order meromorphy, the exact equation and exterior units. Entireness here holds for positive sums of monomial relative twists. This argument permits overlap of the two field systems.

Consequently in \textbf{every simultaneous condition} on the two projected conjugacy classes, residual and relative, of positive Chebotarev density, the normalized elliptic traces of any two distinct retained members have the independent signed Sato--Tate law. Indeed expand both class indicators in irreducible characters. Every nonconstant product of the two symmetric characters, allowing one exponent zero, has prime mean zero by the exterior assertion and the prime-count argument following Lemma 2.4. Chebotarev gives the denominator on the actual compositum. Polynomial density gives the law. The marked list may include either or both curves tested. This is a pair law under any finite number of marks.

For example on \(Y\) itself one can prescribe the conjugacy class in \textbf{each} copy of \(S_3\) at two independently of every relative class and of the other copies, by (7.6) over \(LR\). On \(T=Y(\sqrt5)\) this independence includes each projective five-Klein as well. This remains a mixed field when \(R\) is totally real. On \(T=YB_*\) include the three-Kleins too. Indeed the corresponding upper bounds hold over the indicated \(T\), while their full products already occur over \(LRB_*\) by the proof above, a field containing \(TMR\) since \(Y\subseteq MR\), \(M\subseteq L\) and the additional constants in these examples lie in \(B_*\). Thus any tuple of these classes and any existing relative class occurs with the product density. The distribution argument uses only small residual marks, irrespective of the extra large-prime assertion in \S{}7.4(b).

\section{A cubic acting on the mixed layers}

Use \(C=\mathbb Q(\omega)\) and put \(D/C\) equal to the field of the three-part of the primary generator ratio modulo five, using the generator congruent to one modulo three from \S{}5.3. The residue field has 25 elements. The ratio of a unit to its conjugate has image the norm-one group of order six. Its three-part thus has order three. Each residue occurs for a primary principal ideal by the Chinese remainder theorem modulo three and five. This gives a cyclic cubic \(D\) over \(C\), ramified at five. Conjugation inverts the ratio, so \(D\) has group \(S_3\) over the rationals. In particular it has no nontrivial Galois subfield over the rationals missing \(C\).

\textbf{Theorem G.} Prescribe \textbf{any} totally real number field \(F\) and any totally real Galois extension \(R/F\). There is one infinite collection of non-CM elliptic curves over \(F\), with all embeddings across the collection pairwise geometrically nonisogenous, and the following simultaneous conclusions. Use the fixed ray field just defined. For every \(h\ge4\) and every finite list of primes \(p_i>3\) with repetitions allowed, there are infinitely many nonnormal fields \(Z/F\) with these properties.

\begin{enumerate}
\item
  The normal closure over the rationals has Fitting height exactly \(h-1\) \textbf{above its maximal totally real subfield}. The field \(Z\) is totally imaginary and non-CM, and \(Z\cap R=F\). The smallest cyclic tower from \(F\) containing \(Z\) is \(ZD\), with \([ZD:Z]=3\). The permutation character of \(Z\) over \(F\) is outside the complex span of line inductions along towers even on larger Galois closures. The extra primes are realized by successive primitive affine steps of degrees \(p_i\) or \(p_i^2\) according as \(p_i\) is one or minus one modulo three, with a faithful cubic complement on each.
\item
  \textbf{On every field \(Z\subseteq Y\subseteq ZDR\)}, every curve has no rational isogeny of any prime degree and has genuine cuspidal change in every positive symmetric degree, at every place. The Galois group of the upper field over \(Z\) is 
\begin{equation*}
C_3\times\operatorname{Gal}(R/F).
\tag{8.1}
\end{equation*}
 Thus one can prescribe a nonsolvable real factor, including \(A_5\) or \(S_5\), and use all its point fields and all diagonal subfields with the cubic. The degree-three obstruction is retained over \(R\) for \(ZR/R\). No claim that \(ZR\) has a solvable closure over \(F\) is intended when \(R\) is nonsolvable.
\item
  At any such \(Y\) and on \textbf{every cyclic tower from Y}, the same actual cusps supply standard or Rankin products with every native unitary cuspidal representation of every rank and every native unitary line. They have the ordinary completed equations, strip bounds and exterior units with only the usual possible translated contragredient poles. For each pair of distinct curves, every pair of positive symmetric degrees gives entire products with either exterior free of divisors, with arbitrary native lines. One may additionally insert the finite characters from the remaining closure on towers for the two-curve and single-power products as specified below.
\end{enumerate}

In particular the common family lives on the original \(F\) even when \(F\) has no real quadratic subfield. Its invariants generate \(F\). The auxiliary real quadratic in the proof is for the field construction alone. Since \(Z\) contains the Eisenstein quadratic, all its embeddings are complex.

\subsection{The cubic that will exclude discrepancies}

Write \(C=\mathbb Q(\sqrt{-3})\). Choose a real quadratic \(k/\mathbb Q\) disjoint from the normal closure of \(R\) over \(\mathbb Q\). Apply Lemma 7.1 with ground \(F\) and prescribed real Galois extension \(Rk/F\). Fix the whole family, the resulting \(a\), \(H=FC(\sqrt[3]{a})\) and \(\Omega=RkHD\). The groups of \(H\) and \(FD\) over \(F\) are symmetric threes sharing their sign field \(FC\), with the two cyclic cubics independent over \(FC\). Indeed the Kummer cubic is ramified at the selected \(q\), unramified in \(RkD\). Over \(F\) the intersection of \(Rk\) and \(HD\) is trivial in the sense \(Rk\cap HD=F\). The group of \(HD\) is a pair of cyclic threes acted upon by inversion, normally generated by any real conjugation. No nontrivial totally real Galois subextension survives.

At any good place of \(H\) of absolute degree one outside fixed exceptions for a given family member, we obtain the implication 
\begin{equation*}
a_v(A)\ne0,\quad
     \mathbb Q\!\left(\sqrt{a_v(A)^2-4p}\right)=C
           \quad\Longrightarrow\quad v\ \text{splits in }HD/H .
\tag{8.2}
\end{equation*}
 Indeed the two roots are a sixth unit times the primary generator of one prime over \(p\) and its conjugate. The projective three-image over \(H\) has order prime to three, hence the repeated residual eigenvalue gives a scalar matrix modulo three. Its discriminant is divisible by nine. A unit with nontrivial cubic part would give three-adic valuation one for the discriminant since the primary generator is one modulo three. Thus only a sign remains. The ratio of the two roots modulo five has order prime to three by the split-normalizer action there. This says exactly that the cubic part of the primary generator ratio is trivial, the splitting criterion of the definition above. This argument uses unique factorization in the Eisenstein integers and the ordinary prime valuation, as in the primary-generator calculation of \S{}5.3. It persists over any finite extension of \(H\) at places of absolute degree one by restriction, also when ordering the two roots differently.

\subsection{The high fields before the extra primes}

Use the cyclic scalar version of \S\S{}6.1--6.3 over the rationals, with scalar of order three, built from \(k\) with its other initial field a rational cyclic cubic \(A_0\) disjoint from the normal closure of \(\Omega\). The proof for (6.2)--(6.4) applies with this scalar. In characteristic three we replace the fixed-point comparison in (6.5) by an average. On level three, \(s\) fixes both the identity coset and its translate by the class of \(e_1\) in \(V_3\). These are different by the indicator difference of \S{}6.1 on \(V_3/[V_3,B_2]\). Put \(K_3=V_3\rtimes V_2\). Over \(k\) the average number of fixed points on \(K_3s\) is one. Indeed the average of the permutation operators of \(K_3\) is projection to its invariants, and \(K_3\) is transitive. Over the rationals it has two orbits, both fixed by \(s\), and the other orbit also has a fixed point since \(s\) commutes with the section of \(C_2\). Thus on either base the count at \(s\) strictly exceeds that average. As in (6.4) the derived group of the stable subnormal closure contains \(V_2=[V_2,s]\) and \(V_3=[V_3,V_2]\), hence \(K_3\). The argument of \S{}6.3 now excludes the tower span using \(s\) and an element of \(K_3s\) with smaller count, then taking invariants from higher layers. No semisimplicity at three is required. Such an initial cubic is obtained with a fresh ramified prime one modulo three. Keep the notation \(G=N_h\rtimes\langle s\rangle\), \(K_h\), \(B_h\), \(E=L^{B_h\rtimes\langle s\rangle}\) of that construction, so \(L^{K_h}=kA_0\). The action of \(s\) has order three. The subgroup over \(k\) is \(G_k=K_h\rtimes\langle s\rangle\), with abelianization cyclic of order three. Indeed \([V_2,s]=V_2\), and each subsequent translation layer is its commutator with the preceding kernel. Thus the full abelianization over the rationals is \(C_2\times C_3\).

The field \(L\) meets the normal closure of \(\Omega\) precisely in \(k\). A larger intersection over \(k\) would give a nontrivial solvable quotient of \(G_k\) and hence its unique simple abelian quotient of order three, contrary to the choice of \(A_0\). In particular the compositum \(LHD\) and \(R\) are disjoint over \(F\). To see the last assertion, \(HD\) and \(Rk\) are disjoint over \(F\), \([Rk:F]=2[R:F]\), and adjoining \(L\) over \(k\) gives the full factor \([L:k]\) both with and without \(R\). Write \(P=LHD\). Over \(F\) its group is the product of \(G\) and the group of \(HD\) over \(F\), since \(L\) can be chosen disjoint from the normal closure of \(HD\) over the rationals. Indeed that normal closure is inside the compositum of the normal closure of \(F\), \(C\) and the cube roots of all conjugates of \(a\) and \(D\). Over the totally real normal closure of \(F\) its only possible quadratic subfield comes from \(C\), thus \(k\) is absent. Equivalently use the same degree count with \(k\) above.

For a generator \(t\) of \(\operatorname{Gal}(HD/H)\) put 
\begin{equation*}
\Delta=(B_h\times1)\rtimes\langle(s,t)\rangle,\qquad
       X=P^\Delta,\qquad XD=L^{B_h}HD .
\tag{8.3}
\end{equation*}
 Here the second coordinate fixes \(H\). The field contains \(EH\) (in particular \(k\)), and \([XD:X]=3\). The normal closure over \(F\) is \(P\). The core of the stabilizer projects trivially to \(G\) by \S\S{}6.1--6.3 and the projection of the stabilizer to \(G\) is injective. Also \(X\cap HD=H\). Since \(E\) is mixed, \(X\) cannot be CM.

The largest subnormal subgroup in \(\Delta\) over \(F\) is \(B_h\times1\). Projection to \(G\) puts it inside \(B_h\) by \S\S{}6.1--6.3 and the graph, and this subgroup itself is subnormal. The same proof works over \(R\) after adjoining \(R\), by disjointness. Consequently any tower from \(F\) containing \(X\) contains \(XD\), by projecting the subnormal chain to \(P\). Conversely \(XD\) is a tower since \(B_h\) is subnormal and the ambient group solvable. For the permutation obstruction take invariants under the second factor of \(\operatorname{Gal}(P/F)\). The resulting \(G\)-permutation is the original one on \(E\), excluded by \S\S{}6.1--6.3. Invariants of a line induction under a normal kernel are zero or induced from a line on the projected subgroup by the kernel-orbit calculation. This also descends an asserted expression from any larger finite Galois closure. The same argument over \(R\) is unchanged.

\subsection{Strong all-degree change at the graph}

First take any \(F\subseteq S\subseteq R\). The powers on \(Sk\) are genuine by Lemma 7.1, and hence also on \(SkH\) by solvable Galois change. Over \(SkH\) the closure \(SP\) has group \(G_k\times C_3\), the last factor read on \(D\). The subgroup for \(SX\) is \(\Delta\). Its intersection with the kernel on \(D\) is \(B_h\times1\), subnormal in that kernel. This proves \textbf{all} the needed changes to \(SX\) using the affine proof of \S{}4.3. Here are the details to clarify the role of that proof.

Take a normal series through the kernel on \(D\) with elementary abelian layers. Between the fields of the products of \(\Delta\) with successive terms use the relative translation space modulo its intersection with the stabilizer, then simple stabilizer sections. The first quotient on \(D\) needs no change because the stabilizer surjects there. In every remaining simple step the effective complement is trivial or cyclic of order three. Indeed repeated commutation with \(B_h\times1\) enters that subgroup by subnormality, and its normality in \(\Delta\) makes the filtration stable. Thus it acts trivially on each simple relative section. Furthermore each element moving the effective complement moves \(D\), since the translations at this step are taken in the kernel on \(D\).

Each nontrivial edge has group \(V\rtimes C_3\) in its faithful closure. Above the field of \(V\) the changes are genuine by towers, since the quotient is cyclic and \(V\) elementary abelian. At absolute degree-one primes moving the cubic the only dangerous odd root of unity in a quadratic root field is excluded by (8.2), applied before taking the action quotient. Thus Proposition 4.2 applies on this edge with normal subgroup \(V\). Its proof needs only genuine powers at the step base, the rational elliptic system and the stated moving-prime condition. The binary and the selected symmetric degree are first compared at degree one, multiplying by the binary at zero trace. The degree-zero phase comparison and the local recovery then give the full change. Induct on the edges to obtain genuine powers on \(SX\). In particular the \textbf{same} family works for every height and for every \(S\). No attachment theorem on the mixed fields is required.

\subsection{Arbitrary additional primes and the full interval}

Over \(H\) use split realization with the common rotation \(HD/H\). In detail, let \(V_i\) be an irreducible nontrivial module over \(\mathbb F_{p_i}\) for this cyclic group. Its dimension is the order of \(p_i\) modulo three. Choose split realizations \(W_i/H\) of \(V_i\rtimes C_3\) above \(HD\) successively with fresh inertia nonzero on \(V_i\) at a prime unramified in \(PR\) and the earlier fields. For instance the prime-exponent regular-module construction of Lemma 4.1 works over \(H\) by Grunwald--Wang. Select a fibre split in \(HD\) and in the \(p_i\)-cyclotomic extension. Use an order-\(p_i\) character on \(HD\) ramified at one place and split at its other conjugates. Its conjugates are independent by inertia, the permutation on embeddings gives the regular split group by order, and quotienting by the kernel of a surjection of the regular module onto \(V_i\) retains that inertia. The intersection over \(HD\) with the preceding compositum is trivial by irreducibility and fresh ramification, even for repeats.

For the compositum \(W\) the common complement acts diagonally. Let \(Y_0=W^{C_3}\) and put \(Z=XY_0\), using \(Z=X\) for the empty list. The group of \(RW P/PR\) is the product of the \(V_i\). Also \(X\cap W=H\) since \(P\cap W=HD\) and \(X\cap HD=H\). The Galois group over \(X\) of \(XW\) is the same semidirect product as over \(H\). The degrees of successive point-field adjunctions are therefore \(|V_i|\), with the stated primitive actions. Over \(RX\) these remain the identical steps by the same intersection argument. Hence \([RZ:Z]=[R:F]\), and \([RZD:RZ]=3\) since adjoining \(Y_0\) to \(RX\) has degree prime to three. This proves (8.1). Over \(S\) each affine step from \(SX\) changes every degree strongly by (8.2) and Proposition 4.2 exactly as in \S{}8.3. This proves the result on \(SZ\) for every intermediate \(S\) of \(R\).

Let \(Z\subseteq Y\subseteq ZDR\) and take \(S=Y\cap R\). In (8.1) the subgroup for \(Y\) projects onto \(\operatorname{Gal}(R/S)\). It either contains the full cubic factor or is the graph of a homomorphism from this projected group to the cubic. Thus \(Y=SZ\) or \(Y/SZ\) is cyclic cubic. This proves the full assertion, including diagonal fields even when \(R\) has a nonsolvable group.

On the upper field \(ZDR\) all the small images persist. In fact already \(\Omega L/\Omega\) has group \(G_k\) with only simple abelian quotient \(C_3\). Every nontrivial quotient of the two-image \(S_3\) or either projective image at three and five has a quadratic quotient. There is therefore no nontrivial intersection with any one of those three fields over \(\Omega\). The additional extension by \(W\) over \(\Omega L\) has order prime to six, so still cannot diminish them. The \(\ell>5\) special linear groups persist under solvable change from \(Rk\) to \(\Omega L W\), by perfection. The same conclusions about absence of rational lines descend to every stated field. This does not assert that the full image at three is quaternion over a field missing \(C\), or that there is no isogeny on arbitrary further towers.

\subsection{Height and analytic conclusions}

Any tower from \(F\) containing \(Z\) must contain \(XD\), hence contains \(ZD\). Conversely \(ZD\) is a tower over \(XD\) since \(W\) is abelian over \(HD\). Over \(R\) repeat this argument. The permutation obstruction descends to \(X\) by taking invariants under the kernel of projection to \(P\) in a Galois overfield, since \(P\cap Z=X\) by coprimality. Over \(R\) the same argument uses \(PR\) and \(RZ\). These conclusions concern bases \(F\) and \(R\) respectively. A nonsolvable \(R\) cannot itself lie in a tower from \(F\).

Let \(\widetilde L\) denote the normal closure of \(Z\) over the rationals. It contains \(L\) by projection to \(E\). In a common normal overfield take the subgroup generated by all complex conjugations. It projects surjectively onto the corresponding group for \(L\), of height \(h-1\) by \S\S{}6.1--6.3. On the normal closure of \(HD\) it has height at most two, since it fixes the totally real normal closure of \(F\), and after adjoining \(C\) the remaining compositum is abelian of exponent three. On the normal closure of \(W\) together with \(HD\) the height is therefore at most three, because the conjugates of \(W\) are abelian after this last normal enlargement of \(HD\). Restrict the common subgroup to \(L\) and to these latter fields. Its image on \(\widetilde L\) has height at most \(\max(h-1,3)=h-1\) by the direct-product bound, and hence exactly \(h-1\). The fixed field of all conjugations is precisely the maximal totally real field. Fresh final ramification in \S\S{}6.1--6.3 gives infinitely many distinct \(Z\) since any one normal closure contains only finitely many fields \(L\). The argument is unaffected by a nonsolvable normal closure of the totally real \(F\).

For every field \(Y\) in the interval and every tower \(T\) from it the automorphic changes remain cuspidal by open irreducibility. Ordinary Rankin theory gives the native tests in every rank and excludes translated duality between positive powers of independent members by the connected product and endomorphism test. For single powers and pairs of powers with a line, allow any finite representation through \(TZDR/T\). Indeed for every subgroup \(J\) of this latter group its fixed field is \(T\) times the field of the projected subgroup in \(ZDR/Y\), hence a tower over an interval field. Thus the powers are actual there too. Integral Brauer projection gives finite-order meromorphy, the prescribed completed equation and exterior units for nonempty support, including the signed pair laws in each class. Positive sums of line inductions give entire products in this range. With an \textbf{arbitrary native high-rank cusp} we allow native lines and finite twists induced from subnormal lines, using cyclic matching for the test as well and retaining ordinary pole exceptions. We do not assume a change of that cusp to arbitrary nonsolvable intermediates.

\subsection{An obstruction to removing the quadratic field}

In particular, the field \(Z\) just constructed cannot be written as \(X C\) for a mixed field \(X\) containing \(F\).

Use the notation \(P=LHD\), \(Z\), \(A_0\) of \S{}8.2, writing \(X_0=P^\Delta\) for its (8.3). In \(A_0 FD\) over \(F\) the group is \(C_3\times S_3\) by disjointness. The projection of \(\Delta\) is exactly 
\begin{equation*}
J=\langle(s,t)\rangle\le C_3\times A_3,
\tag{8.4}
\end{equation*}
 where both components are nontrivial. This is also the image of the absolute group of \(Z\). Indeed \(X_0\) gives that image by restriction, and \([Z:X_0]\) is prime to three. For \textbf{any} finite extension \(Y\) of \(Z\) the image is either \(J\) or trivial. If \(Y=XC\) with \(F\subseteq X\) and \(C\not\subseteq X\), the absolute group of \(Y\) is normal of index two in that of \(X\). An element above the nonidentity of \(C\) commutes with the first coordinate and inverts the second. It cannot normalize \(J\), since it takes \((s,t)\) to \((s,t^{-1})\). Hence the image for \(Y\) must be trivial, or equivalently 
\begin{equation*}
ZD=ZA_0\ \subseteq\ Y.
\tag{8.5}
\end{equation*}
 In particular no \(Y\) of degree prime to three over \(Z\) admits this presentation. In the interval of Theorem G it can only happen \textbf{after} the entire graph cubic has been adjoined. Over the mixed point field \(E\) of \S{}8.2 the field \(EC\) does exist, but (8.3) contains \(EC\) properly. Adjoining extra constants of coprime degree cannot make that diagonal invariant. This argument concerns the actual fields, independently of any transfer theorem.

\textbf{Local signs.}

Suppose now that \(Q/X\) is an actual quadratic extension and \(P_m=\operatorname{Sym}^m U\) is the prescribed parameter family in determinant-one normalization for a non-CM elliptic curve on \(X\). Suppose it has genuine cuspidal realization over \(Q\). Invariance follows from the good prescriptions and strong multiplicity one. Arthur--Clozel III, \S\S{}4--5 and the parameter compatibility in \S{}2.2 (including Badulescu--Henniart, \S{}3, Thm \(D\)(\(b\))) give two cuspidal descents differing by the relative character. They agree with the prescription at split places and after restriction everywhere. These are two \textbf{global} choices. At a good inert place the local condition fixes the squared list.

At a real place becoming complex the restriction is a multiplicity-free string of angular characters with indices \(m,m-2,\ldots,-m\). Opposite nonzero indices must pair to the unique corresponding induced Weil plane. Tensor by the sign fixes each plane. For odd \(m\) this settles the entire real parameter. For even \(m\) only the zero index remains, a single line. The determinant of a descent differs from the prescribed determinant by a relative character, and twisting changes it by the \((m+1)\)-st power of that character. For even \(m\) the unique choice with prescribed determinant therefore fixes the line at all real places simultaneously. This is a joint normalization, independent of the good inert primes.

At an ordinary inert good prime let the unitary elliptic pair be \(z,z^{-1}\) with \(z\) of infinite order. Even imposing rational arithmetic polynomial, self-duality, the true determinant and the known low degrees, one can negate just the pair \(z^m,z^{-m}\) in a degree \(m\ge5\). The pair has integral trace in arithmetic normalization by the binary recurrence, all squares agree and the determinant is unchanged. The result is neither the prescribed list nor its overall negative. The endomorphism pole norm at this place still equals \(m+1\) since the eigenvalues are distinct. Pairing for the pole at zero with any smaller prescribed degree misses that pair before and after the change. A recurrence imposed on the \textbf{candidate} traces would settle the issue, but the recurrence is given for the true lists. Even when \(P_{m-1}\) is available, the Rankin product with \(U\) need not have been identified with the desired two summands downstairs. Localization of its quotient by \S{}2.6 requires the good comparison first. This is a local insufficiency test, with no assertion that arbitrary local choices patch to a global cusp.

\section{Variance and a second comparison}

\subsection{A common open half-plane for every native rank}

\textbf{Theorem H.} Let \(X\) be an arbitrary number field. Take a non-CM elliptic curve \(A\) over \(X\) with strong cuspidal binary realization there, and with true cuspidal symmetric powers on one odd solvable Galois extension \(M\) of \(X\). In any fixed positive symmetric degree \(m\) there is a number \(b_m<1\), which we can take above one half, with the following property.

On \(X\) and every tower \(T\) of cyclic extensions over \(X\), take \textbf{any unitary cuspidal representation of any rank on T}, denoted by \(\Theta\). The single true completed Rankin product for \(\operatorname{Sym}^m A_T\) against \(\Theta\) is meromorphic in 
\begin{equation*}
\Re s>b_m .
\tag{9.1}
\end{equation*}
 It is a holomorphic unit times the ordinary completed Rankin product of the actual degree \(m\) candidate with \(\Theta\) there. Except for the possible translated duality pole in rank \(m+1\), it is holomorphic throughout (9.1) and a unit on \(\Re s\ge1\). In fact if \(\Theta\simeq S_m^\vee|\det|^{it}\) the comparison product has its simple pole at \(s=1-it\) inside (9.1), and the unit preserves this pole. In particular rank three is allowed with \textbf{no torsion hypothesis}. The width is independent of \(T\), the test, its conductor and its rank. No temperedness on the test is required. Isobaric sums are treated by multiplication. This is a boundary result. It does not give the full reflected equation for a general test.

For a finite-dimensional twist through \(\operatorname{Gal}(MT/T)\) admitting a signed decomposition into inductions of lines along cyclic towers from \(T\), one has meromorphic continuation in (9.1) and a holomorphic unit times the corresponding signed product in (9.1). The exterior orders are computed with signs. Interior zeros of denominator factors may give poles. For a decomposition with nonnegative coefficients the preceding holomorphy holds with the pole exceptions of the individual constituents. This last case includes all finite twists through a nilpotent \(\operatorname{Gal}(MT/T)\).

\textbf{(a) The positive variance on this field.}

Use \(U,P_i,S_i,R_i\) of \S{}5.2 in unitary normalization and \(D_i=S_i-P_i\). We need 
\begin{equation*}
\sum_v\sum_{j\ge1}
                  \frac{|d_{m,v}(j)|^2}{j q_v^{aj}} <\infty
                              \qquad\text{for some }1/2<a<1,
\tag{9.2}
\end{equation*}
 where \(q_v\) is the absolute norm, \(v\) ranges over the retained good places and \(d\) denotes the difference of power traces. The low degrees have zero error. For completeness the input for \(m\) can be supplied using the family through \(2m\).

The positive-degree candidates are self-dual and tempered. By the following calculation the true virtual tensor square 
\[
D_m^2=S_m^2-\sum_{j=0}^m P_{2j}-2P_m D_m
\]
 has meromorphic completed product of finite order. Indeed the first term is an actual Rankin product, the middle terms are covered by \S{}5.6, and for the last term use the recurrence 
\[
D_m=\sum_{i=5}^m C_{m-i}(U)R_i .
\]
 Reduce \(C_m(t)C_{m-i}(t)\) modulo the monic quartic of \S{}5.4 before multiplying by \(R_i\). The resulting low terms use only genuine Rankin pairs with line induction coefficients. This argument does not form the tensor product of two unknown analytic quotients.

The incomplete good Euler logarithm has coefficients exactly as in (9.2), since the two trace lists are real on every power. Its first coefficients are bounded with support of density zero by the odd descent argument of Lemma 2.4. Higher powers are absolutely convergent to the right of one half. Thus the logarithm is little-oh of \(\log(1/(\sigma-1))\) as real \(\sigma\) decreases to one. Meromorphy forces order zero there. The logarithm is analytic at one and its coefficients are nonnegative, so Landau gives (9.2).

\textbf{(b) Uniformity on the towers.}

On \(T\) change the actual candidate by the given cyclic steps. It stays cuspidal, since further change to \(TM\) is the genuine symmetric cusp, still cuspidal there by strong irreducibility. At every retained prime \(w\) over \(v\) of residue degree \(f\) the discrepancy at power \(j\) is \(d_{m,v}(fj)\). Thus (9.2) holds with exactly the same exponent on \(T\). The factor \(f\) in replacing \(1/j\) by \(f/(fj)\) and the number of places cost at most \([T:X]\) together. This statement counts all powers and does not require separating places of large relative degree. The implied sum may depend on \(T\).

Let \(t_w(j)\) be the unramified power traces of the native test. Rankin theory and unitarity give 
\[
\sum_w\sum_{j\ge1}\frac{|t_w(j)|^2}{j q_w^{cj}}
                                  <\infty\qquad(c>1) .
\]
 Indeed this is the good self-Rankin logarithm, with nonnegative terms, analytic at each real \(c>1\) by the ordinary theorem and finite deletion. If starting from a farther right half-plane, use Landau on that logarithm. There is no appeal to a pointwise uniform bound over the ranks.

For \(\sigma>(1+a)/2\) use Cauchy--Schwarz with exponents \(a\) and \(2\sigma-a\). The good logarithm of the correcting quotient converges absolutely locally uniformly there, since its coefficients are the products of the two traces over \(j\). The exponential is a holomorphic unit. At finite deletions both sets of local factors are units for \(\Re s>1/2\) by temperedness of the first arguments and the strict center bounds for the second. Infinity agrees by odd descent and restriction. This proves (9.1) with \(b_m=(1+a)/2\). In the equal-rank case the identity of divisors throughout (9.1) specifies every pole, including possible translated occurrences on the right boundary.

For the finite twists first project to each allowed line field. The native test changes by cyclic steps, giving isobaric unitary summands. They all satisfy the same estimate. The corresponding signed exponent products give meromorphy, with a quotient of holomorphic units in (9.1). A signed formula may produce poles at interior zeros of its denominator, so the unconditional interior holomorphy for a single cusp is not asserted for signed twists.

\textbf{(c) Measuring the width without counting errors.}

In the nonzero case the abscissa of the positive square series is bounded by the largest real pole in \((1/2,1)\) of the variance product, or one half if there are none. This follows by the same Landau argument at a real abscissa greater than one half. Indeed on the real convergence segment the product formed from the nonnegative logarithmic series satisfies \(L(\sigma)\ge1\). A real singularity of that logarithm at the abscissa cannot come from a zero of \(L\). A finite nonzero value would admit a local logarithm, leaving only a pole by meromorphy. The power-saving width for arbitrary cuspidal tests can therefore be read directly from that one meromorphic product on \(X\). Its size is not asserted effective.

\subsection{Removing the quadratic ambiguity}

\textbf{Theorem I.} Let \(A\) over \(X\) be a non-CM elliptic curve, with genuine strong binary cusp \(U\). Suppose all positive symmetric cusps are genuine on an odd solvable Galois \(M/X\) and on a tower \(Q/X\) with \(3\nmid[Q:X]\). No disjointness, signature or torsion condition is imposed. Then every positive power has a genuine strong cuspidal realization on \(X\) and on all its towers, including with arbitrary native Rankin tests of any rank and the usual translated pole proviso. For a fixed \(m\) we need the upper inputs through \(\max(4,2m)\) on \(M\) and just degree \(m\) on \(Q\).

Choose the self-dual candidate \(S_m\) from \(M\) by odd descent as in Lemma 2.4 and \S{}4.4. It has prescribed infinity. Its cyclic change to \(Q\) is the true cusp there. Indeed over \(QM\) both changes agree with the prescription. The change to \(Q\) is cuspidal since it stays cuspidal upstairs, and the self-dual choice is unique across the odd extension \(QM/Q\) by Lemma 2.1. Cuspidality of the genuine changed systems on towers follows from strong irreducibility.

At a good absolute degree-one place with nonzero elliptic trace away from fixed omissions write \(\alpha,\beta\) for the arithmetic roots. Their ratio has infinite order by the elementary argument of Proposition 4.2. The monomials \(\alpha^{m-i}\beta^i\) thus stay distinct under every positive power. With \(n=[M:X]\), the candidate is obtained by multiplying each monomial by an \(n\)-th root of unity. Each multiplier belongs to the quadratic splitting field, since both lists are rational in arithmetic normalization and the matching by \(n\)-th powers is unique. Thus it is a cube root of unity. Some place above on \(Q\) has residue degree \(f\) prime to three by summing the local degrees. The \(f\)-th powers agree too, so each multiplier is one by matching through the \(nf\)-th powers.

For a quadratic \(Q\) this argument is simpler. The squares and \(n\)-th powers match by the common \(2n\)-th powers, with no rationality needed. At zero trace the prescribed squares are a single scalar, so every candidate entry is one of the same two opposite roots, with multiplicities determined by the odd \(n\)-th powers. This already proves the good degree-one step for the proposed quadratic application.

In the general case use \(U(S_m-P_m)\). Its first traces at all retained absolute degree-one primes vanish, even at zero elliptic trace. Its completed standard quotient with every line twist has the equation by ordinary Rankin theory and \S{}5.6 applied to \(P_{m+1}+P_{m-1}\), with \(P_0=1\). Signed degree and infinity cancel. Bounded good spectra give the phase lemma of \S{}2.5, separating places by native lines. To cancel \(U\) at any power \(k\) where its trace vanishes, its two \(k\)-th powers are opposite. At every even multiple of \(k\) the trace is nonzero. Thus the squared lists at \(k\) agree by Newton identities and are a single scalar. The \(n\)-th powers at \(k\) distinguish the two signs as before. All good lists agree.

Finally the standard product of \((S_m-P_m)^2\) has the equation as in \S{}9.1, by reducing the recurrence coefficients before using Rankin products. For the direct quadratic argument even just the degree-one equality suffices by the phase lemma and nonnegative good coefficients. With all good factors now equal and identical infinity, reflection gives sum zero of the remaining orders at zero, since at one all local factors are units by temperedness. These orders are the nonnegative squared norms at each length of the unitary Weil multiplicity differences by (2.7). Each is zero. This retains monodromy and settles all exceptional places. Cyclic change and ordinary Rankin theory give the stated consequences.

The second tower can also be replaced by several towers with genuine degree \(m\) such that each retained ordinary absolute degree-one prime with Eisenstein root field admits an overplace of residue degree prime to three on \textbf{one} of them. The same proof works word for word. At an inert prime the true sign in this theorem is selected by the odd comparison. A bare quadratic comparison supplies no such argument.

\subsection{The negative coset}

\textbf{Proposition 9.1.} Let \(X\) be any number field and \(A\) any non-CM elliptic curve over \(X\). Suppose \(A\) has its true binary cusp \(U\) there and has its true symmetric cusps on an odd solvable Galois extension \(M\) of \(X\) as in \S{}5.2. Write \(S_m\) for the actual determinant-one self-dual candidates, \(P_m\) for the true unitarized symmetric parameters and \(c\) for the character of \(X\mathbb Q(\sqrt{-3})/X\), possibly trivial. Then at \textbf{every place}, in the Grothendieck group of the whole parameter group, 
\begin{equation*}
(1-c)(P_m-S_m)=0\qquad(m\ {\mathrm{odd}}).
\tag{9.3}
\end{equation*}
 For even degrees one has 
\begin{equation*}
(1-c)P_{2j}=(1-c)\left((-1)^j+
                U\sum_{k=1}^j(-1)^{j-k} S_{2k-1}\right).
\tag{9.4}
\end{equation*}
 In particular both identities hold under every further restriction. There is no assumption on the residual images on two- or three-torsion. These are identities on the negative coset only. When \(c\) is trivial they impose no condition.

\textbf{(a) First powers.}

At a good prime of \(X\) of absolute degree one above \(p>3\) inert in the Eisenstein field, take \(d\) the local unramified degree to \(M\). Outside a fixed finite set the arithmetic roots have product \(p\), the true and candidate lists have the same \(d\)-th powers and the candidate polynomial is rational by \S{}4.4.

If the elliptic trace is nonzero, the two arithmetic roots have nontorsion ratio by odd determinant valuation at absolute degree one. The powered monomials are simple. Above any such value the corresponding entry in either list lies in its field, by fixing the powered value and using uniqueness. Thus a discrepancy would give a nonidentity odd root of unity in the quadratic root field. This forces the Eisenstein field, impossible since the norm of an algebraic integer there cannot equal the inert prime \(p\).

If the trace is zero, write the roots as \(a,-a\) with \(a^2=-p\). The true trace in degree \(m\) odd is zero. Every candidate entry is \(a^m\) times a root of unity of order dividing \(2[M:X]\) by the common power. Outside finitely many primes the square root of \(-p\) is not in the cyclotomic field of this fixed order by ramification. Negating it while fixing the roots of unity negates the entire sum. The sum is rational and therefore zero. This argument asserts equality only of the \textbf{first trace}, which is sufficient at this stage. For split \(p\) the factor \(1-c\) vanishes. These first-trace conclusions hold also over any cyclic tower at absolute degree one.

\textbf{(b) Local equality from a single positive product.}

Put \(D_m=S_m-P_m\) and form the \textbf{tensor square} 
\[
W=(1-c)D_m^2 .
\]
 For \(W\) and every line twist, including on cyclic towers, there are genuine meromorphic products with the exact equations. Indeed the square construction of \S{}9.1 uses the quartic of \S{}5.4 and the Clebsch--Gordan decomposition, and the factor \(1-c\) uses just a difference of two line tests. At infinity the parameter is zero, and the virtual dimension is zero. At the first powers of absolute degree one the trace is zero by part (a). The power traces are uniformly bounded for this fixed comparison. The phase lemma of \S{}2.5 therefore gives identically zero grouped good logarithmic coefficients. Explicitly powers of absolute exponent two give mass \(O(1/j)\) at one half in the \(j\)-th unit log interval by the prime bound, and all higher exponents give a summable tail.

For the trivial twist each logarithmic term before grouping is nonnegative since it is 
\[
(1-c(w)^k)\,|\operatorname{tr} D_{m,w}(\operatorname{Frob}_w^k)|^2/k .
\]
 Self-duality makes the trace real. Thus every such coefficient vanishes at each retained place and power. This proves (9.3) at all those places, not merely at the primes of absolute degree one.

The remaining finite factors of \(W\) and its dual are units on the closed right half-plane starting at one half by temperedness. The global quotient after good cancellation and the equation therefore give total order zero at zero. Locally the pole order there is 
\[
\langle D_{m,w},D_{m,w}\rangle-
              \langle c D_{m,w},D_{m,w}\rangle
           =\tfrac12\|D_{m,w}-cD_{m,w}\|^2 .
\]
 Here we use the positive inner product on basic unitary Weil types at equal special linear lengths, as in (2.7). The formula follows by self-duality and orthogonality of quadratic twisting. All terms are nonnegative. Hence (9.3) holds at every omitted place, including all ramified and monodromy cases. No wild cyclic subgroup has been assumed subnormal. Infinity already agrees by the odd comparison.

Finally \(P_{2j}=U P_{2j-1}-P_{2j-2}\) as full parameters. Iterate from \(P_0=1\) and use (9.3) to obtain (9.4). This derivation avoids any assumption that the even candidates are correct at zero elliptic trace.

\textbf{Corollary 9.2.} Under the hypotheses of Proposition 9.1, on any cyclic tower \(T\) from \(X\), let \(\Theta\) be a native unitary cusp of rank \(n\), including an arbitrary unitary line when \(n=1\). With \(c\) restricted to \(T\), the single ratio 
\begin{equation*}
\frac{\Lambda_T(s,P_m\otimes\Theta)}
            {\Lambda_T(s,P_m\otimes\Theta\otimes c)}
\tag{9.5}
\end{equation*}
 has meromorphic continuation of finite order and its exact completed functional equation in each of the following cases, with no torsion condition.

\begin{itemize}
\item
  \(m\) positive odd, \textbf{n arbitrary}.
\item
  \(m\) positive even, \(n\le3\). More generally one can use any rank \(n\) for which \(U_T\otimes\Theta\) is strongly realized by a unitary isobaric sum.
\end{itemize}

It is a unit on both closed exteriors unless \(n=m+1\) and one of the two actual Rankin products for \(S_m\) has a translated duality pole. The orders at the right exterior in that case are exactly the difference of the two Rankin orders. The ratio has its literal numerator and denominator meaning in the domain of absolute convergence. Its global continuation need not separate the two factors. If the test is a sum, multiply the corresponding ratios. If \(c\) is trivial the result is tautological.

For two geometrically nonisogenous non-CM elliptic curves under the same hypotheses, use \(\Theta\) the \textbf{true} second symmetric-family factor in (9.5), multiplied by any unitary line. The same assertions, with no pole exceptions, hold when both positive degrees are odd, without a bound on either degree. They also hold for one arbitrary positive odd degree with any positive degree through four on the other curve, and for any positive degree against degree two on the other curve. In particular the ternary assertion covers the second power of \textbf{any} such second curve. All angular statements here use the unitary normalization.

\textbf{Proof.}

For odd \(m\) the answer is literally the ratio of the two ordinary Rankin products with \(S_m\), by (9.3). This is an identity of virtual parameters before taking any local factors. For even \(m\) use (9.4). It pairs each \(S_{2k-1}\) with the indicated transfer of \(U_T\otimes\Theta\) and adds the standard product of \(\Theta\) with sign \((-1)^{m/2}\), with the same quadratic quotient taken throughout. The small transfers of \S{}2.7 are the binary by binary and binary by ternary products with their actual local parameters. The line case simply twists the original binary. Thus all finite and infinite factors and the predicted epsilon products follow directly.

For the boundary orders in the even case compare with the ratio using \(S_m\) itself on the right of one. The two correction logarithms converge absolutely in a neighborhood of the right boundary by Theorem H. Thus the apparent poles from the signed expression have exactly the combined orders asserted, whether or not those individual factors have poles. Reflect for the opposite exterior.

For the second curve in odd degree \(n\) one can replace its true parameter by its candidate under the factor \(1-c\) by (9.3), since these are character identities on every local element. If both degrees are odd this gives two genuine candidates, and if the low degree is at most four it is already true. The degree-two assertion when \(m\) is even uses the preceding binary by ternary transfer. A pole for the candidate pair would imply a translated equivalence, with finite character after absorbing the translation by determinant comparison. On the common comparison field this contradicts the independence of the connected projective images by \S{}2.3. The argument also applies with different odd upper fields by taking their compositum.

\subsection{Detection on finite quotients}

\textbf{Lemma 9.3.} Take a finite Galois record \(G\) over \(X\) all of whose irreducibles are sums of inductions of lines via cyclic towers, allowing signed sums. If \(D_m(g)\) has nonzero trace, the record of \(g\) belongs to the conjugacy class of a \textbf{generator power} of the record of a good absolute degree-one Frobenius with discrepancy in degree \(m\), outside any prescribed finite omissions.

Indeed otherwise let \(f\) be \(|G|\) times the indicator of all elements generating a conjugate of the subgroup generated by the record of \(g\). This is an integral virtual character by cyclic inclusion-exclusion. For a cyclic subgroup \(U\) its generator indicator times \(|U|\) is integral by subtracting inductions of trivial lines from proper subgroups with their integer M\"obius coefficients and appropriate multiplicities. On induction to \(G\) this gives \(|N_G(U)|\) on elements generating conjugates and zero elsewhere. This order divides \(|G|\). The product for \(fD_m^2\) has its equation by the line tests on cyclic towers of \S{}9.1. Its good first powers have zero trace in absolute degree one. The phase argument and positivity of Proposition 9.1 applied to the nonnegative weight \(f\) give \(fD_m=0\) locally everywhere, a contradiction. For clarity the claim also allows restriction to a cyclic tower first, using the restricted candidates. A local element in the subgroup belongs to the local restriction at the selected prolongation. Its trace does not change.

A sufficient condition on \(G\) is a normal abelian subgroup with nilpotent quotient. To see this take a weight of that subgroup and its stabilizer. The stabilizer is subnormal by the nilpotent quotient. The weight space carries a projective irreducible of a subgroup of the quotient, whose finite central lift is nilpotent. Use monomiality on that lift and restore the scalar line as in \S{}5.2. All subgroups in the resulting chain are subnormal. This sufficient condition passes to subgroups and direct products.

\section{A criterion for a single ternary equation}

Use the hypotheses of \S{}5.2 throughout \S\S{}10--12. Write \(D_i=S_i-P_i\), \(X'=XC\), \(C=\mathbb Q(\omega)\), \(\lambda=\psi\) and \(z=\psi^\circ\) as in \S{}5.3. Unless an adjustment is specified, the generator is primary modulo three. We use the arithmetic Frobenius convention for the finite records giving the roots of the arithmetic polynomial. Write \(\lambda_D,\bar\lambda_D\) for the ray characters obtained by reducing the primary generator and its conjugate modulo \(D\). When working on first cohomology we use the corresponding duality in passing to torsion. At an absolute degree-one discrepancy on \(X'\) outside the fixed omissions the two arithmetic roots have the form 
\[
u\lambda(v),\quad u^{-1}\bar\lambda(v),\qquad u\in\mu_6 ,
\]
 by \S{}5.3. The valuations specify the orientation. Our aim is to find a finite character reading \(u\) on precisely the primes where the recurrence requires it.

\textbf{Theorem J.} Fix \(m\ge1\). Suppose a single finite character \(\nu\) of \(X'\) satisfies 
\begin{equation*}
\nu(v)=u
\tag{10.1}
\end{equation*}
 whenever some \(D_i\), \(i\le m\), has nonzero first trace at such a prime, outside any fixed finite exceptions. For every tower \(T/X\), every unitary ternary cusp \(\Theta\) and every unitary line \(\xi\) of \(T\) the product 
\begin{equation*}
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes\Theta\otimes\xi)
\tag{10.2}
\end{equation*}
 has meromorphic continuation of finite order with its exact functional equation including all local factors and the prescribed epsilon product. It is a unit on both closed exteriors subject only to the ordinary translated duality exception for \(m=2\). A true symmetric square of a geometrically independent non-CM elliptic curve with genuine binary there can serve as test without exception. In particular a cyclic isogeny over \(X'\) of any prime degree \(\ell\ge5\) inert in \(C\) suffices in every degree.

\subsection{Ordinary places, including the conductor}

\textbf{Lemma 10.1.} On \(X'\) let \(f\) be an integral virtual sum of finite-order Hecke lines on \(X'\) and \(T\) a Laurent polynomial in \(z\) with coefficients of the same kind. Assume at the good places of \textbf{absolute degree one} off a finite set that 
\begin{equation*}
(f U-T)D_m=0
\tag{10.3}
\end{equation*}
 in first traces. Then (10.3) holds at \textbf{every potentially good ordinary place} on individual local elements. The finite records may be ramified there. Nothing is assumed about their realization by a prime-to-residue-characteristic Tate action. After any cyclic change the same assertion applies on the resulting field with arbitrary finite-order Hecke lines there as coefficients, provided (10.3) holds at its good primes of absolute degree one off a finite set.

\textbf{What localization supplies.}

All standard products for the left member of (10.3) with arbitrary line twists have meromorphy of finite order and the exact equation. Indeed \(US_m\) is a genuine Rankin product and \(UP_m=P_{m+1}+P_{m-1}\) uses \S{}5.6. This proof only requires true upper powers through \(\max(4,m+1)\). The signed rank and infinity vanish. Apply \S\S{}2.5--2.6 and the isolating character argument of \S{}5.2. In particular at the designated place every line multiplicity in the local signed representation is zero. For clarity the phase lemma first gives equality of the good powers, since higher absolute exponents alone satisfy the grouped square summability. At an omitted place isolate the prescribed finite-inertia twist by global characters and translate the unramified weight. The local quotient and its reflected dual are units on the right half, so the equation makes it identically one. There is no monodromy at this place. The pole order at zero against each dual line is its multiplicity.

\textbf{The ordinary comparison.}

Work in the compact closure of the joint unitary Weil image at the place. A high positive Frobenius power centralizes the finite inertia image. In the binary factor this power has distinct eigenvalues whose ratio has infinite order, by the ordinary slopes. Consequently the binary factor consists of two lines. One can also see this by taking a good reduction extension first and taking a high power of its Frobenius. Write \(K\) for the closed commutator group of the compact joint image. It is killed by the binary factor and all the coefficient lines. Averaging the character in (10.3) over \(K\) gives zero at every element by the line tests, since taking \(K\)-invariants retains precisely the constituents of dimension one. It follows that 
\begin{equation*}
(f(g)U(g)-T(g))\,
          \big(\operatorname{tr}(g\mid S_m^K)-P_m(g)\big)=0.
\tag{10.4}
\end{equation*}
 Values of characters stand for traces in this notation.

Take a Weil element \(g\) of positive absolute exponent \(h\) over the rational prime \(p\). Suppose \(D_m(g)\ne0\). Then \(p\) splits in \(C\) by \S{}5.3. In particular \(z(g)\) has infinite order, since the two conjugate generator ideals have different valuations. Write the two binary roots as \(x,x^{-1}\) with \(x\) of infinite order. On a common positive power \(d\), \(S_m(g^d)=P_m(g^d)\) as spectra by the top comparison. All \(x^{d(m-2i)}\) are distinct. Therefore, in the unique ordering by these powered labels, the roots of \(S_m(g)\) are 
\[
\epsilon_i x^{m-2i},\qquad \epsilon_i^d=1
                                   \quad(0\le i\le m).
\]
 Take \(d\) also divisible by the orders of all finite coefficient characters. Since \(S_m^K\) is stable by \(g\), its list is a subset indexed by some \(I\). At every \(g^{1+dt}\) for \(t\ge0\) the second factor of (10.4) is 
\begin{equation*}
\sum_{i=0}^m (\mathbf1_{i\in I}\epsilon_i-1)
                      x^{m-2i}\big(x^{d(m-2i)}\big)^t .
\tag{10.5}
\end{equation*}

By the ordinary elliptic calculation in \S{}5.3 the roots at a discrepancy have the form \(u z(g),u^{-1}z(g)^{-1}\), \(u^6=1\), in some order. Increase \(d\) to a multiple of six. If the first factor of (10.4) at \(g\) were nonzero, on the progression it would be a fixed nonzero Laurent polynomial evaluated at \(z(g)^{1+dt}\). Only finitely many \(t\) can be roots. Thus (10.5) would vanish for every sufficiently large \(t\). The Vandermonde matrix for any \(m+1\) consecutive such values is invertible. This forces every index present and every \(\epsilon_i=1\), contradicting the discrepancy. This proves (10.3) for positive exponents. On each inertia translate of the integral powers of a Frobenius lift use the invertible trace recurrence to extend to every exponent.

\subsection{Simultaneous records at supersingular primes}

We give the details of two variants of one calculation. Work on \(X'\) at a supersingular prime above three or an odd inert \(p\). In the variant using (10.1) take \(1\le i\le m\). The second variant is independent of this bound. Use an element \(g\) of positive absolute exponent \(h\) with \(D_i(g)\ne0\) in trace and put \(\Lambda=p^{h/2}z(g)\).

\textbf{Lemma 10.2.} For \(1\le i\le m\) under (10.1) the true arithmetic roots are \(u\Lambda,\bar u\bar\Lambda\) with \(u=\nu(g)\in\mu_6\). Without (10.1), suppose the three-image on this field is contained in a cyclic six or four. Then a unit \(u\) giving those same roots exists with the following additional properties, where the three-adic generator is obtained by taking the inverse limit on the ray characters modulo powers of three.

\begin{itemize}
\item
  In the cyclic-six case the full three-adic Tate matrix at \(g\) has roots \(u\lambda_{(3)}(g),\bar u\bar\lambda_{(3)}(g)\), where \(\lambda_{(3)}\) denotes the inverse limit of the finite primary generator records at three.
\item
  In the cyclic-four case the residual matrix is scalar, with sign \(u^3\), and \(u\) is itself that sign.
\end{itemize}

These compare the same unit in two sets of data. At three the Tate matrix itself need not give the Weil parameter.

\textbf{Proof.} In the first variant use the abelian record of \(\nu\). In the second use the following record at each \(b\ge2\).

At residue characteristic three the Weil trace is read on the \textbf{two-adic} lattice. The three-adic matrix below provides finite congruence records. Its root assertion will follow by compatibility on a subsequence of unbounded precision.

In the cyclic-six case use \(\rho_{A,3^b}\) and the two primary generator records modulo \(3^b\). The matrix group lies in a direct product of the central sign and the three-group above the unipotents. The remaining records are abelian. In the cyclic-four case use just the matrix modulo three for this part.

In both cases take the primary generator and its conjugate modulo four. Also take the action on \(A[2]\). When the sign of that action on \(g\) is positive, work over the sign field instead, and take the entire matrix on \(A[4]\).

The latter joint image is abelian by nilpotent. Over the base containing \(C\) this uses \(S_3\) and abelian records. Over the sign field the matrix kernel of reduction to two is abelian of exponent two and the residual image has order one or three. Thus Lemma 9.3 applies in either situation.

At the good degree-one prime furnished by Lemma 9.3 the arithmetic roots are a unit times the primary generator and its conjugate, by \S{}5.3 including the zero-trace exclusion. In the first variant the unit is given by (10.1), which continues to hold in absolute degree one on a tower. In the cyclic-four case the repeated residual eigenvalue forces the matrix to be scalar. An actual integral matrix scalar modulo three has discriminant divisible by nine, excluding any nontrivial cubic component of the unit since \(\lambda\equiv 1\bmod3\). In both cases take a positive power sending the finite joint record to that of \(g\) up to conjugacy. The root relations power with it, replacing the unit by its same power. In the first variant this gives \(u=\nu(g)\) immediately. In the second the simultaneous unit can be taken constant on an unbounded sequence of \(b\) by finiteness. Passing to the limit gives exactly the asserted matrix statement at three in the cyclic-six case. In the cyclic-four case the powered scalar sign is already the powered unit.

The remaining records concern arithmetic at two. At our odd residue characteristic the two-adic Tate action gives the true arithmetic roots. The primary character at two on \(g\) is the reduction of \(\Lambda=p^{h/2}z(g)\), using a fixed embedding of \(C\) at two. Indeed the finite records are the prime-to-two local values of the algebraic Hecke character. On ideals away from the conductors this is their definition. On the finite units at three this follows by applying the same primary normalization to a principal id\`ele and reducing its finite unit factor modulo four. Equivalently use the two-adic avatar, agreeing at good Frobenius by construction, whose local restriction away from two is the algebraic local value by reciprocity. The two orientations must be chosen consistently. By the uniformizer calculation of \S{}5.4, \(\Lambda\) is a unit times \((\sqrt{-3})^h\) over three and a unit times \(p^{h/2}\) at inert \(p\), where \(h\) is even. Thus taking traces after the preceding powering gives 
\begin{equation*}
\operatorname{tr}\rho_{A,2}(g)
                      \equiv u\Lambda+\bar u\bar\Lambda\pmod{2},
\tag{10.6}
\end{equation*}
 and modulo \textbf{four} when the sign on \(g\) is positive. Here \(\rho_{A,2}\) in (10.6) means the entire two-adic lattice action. If this matrix is scalar modulo four with odd scalar \(a\), even the powered good roots both equal \(a\) modulo four. Indeed subtract \(a\) from that powered integral matrix and divide by four. The resulting integral matrix has integral algebraic eigenvalues, proving the extra divisibility for each root separately. It persists after replacing the generator by its recorded residue at \(g\).

\textbf{Recovering the trace.}

At three with \(h\) odd the only possible arithmetic traces on either side of (10.6) are \(0,\pm3^{(h+1)/2}\) by the supersingular slope bound and the six angular units. These are distinct modulo four. A negative sign on the two-torsion gives a transposition, hence even trace, isolating zero already modulo two. This proves the assertion at odd \(h\).

For \(h\) even put \(a=p^{h/2}\). The true trace is one of \(0,\pm a,\pm2a\). The proposed trace is one of \(\pm a,\pm2a\). For positive sign, reduction modulo four separates the possibilities except for the two scalar signs at \(\pm2a\). There the arithmetic matrix is scalar by the semisimple supersingular action. More explicitly the normalized image on good reduction after finite extension is finite at a supersingular prime, since a Frobenius power is scalar, and the finite inertia extension preserves that property. Use the last observation on scalar congruences to distinguish the two signs.

For negative sign the only possible true trace is zero. Indeed the odd values are excluded by reduction, and a scalar acts trivially modulo two. Thus the normalized binary matrix at \(g^2\) is minus identity. The same degree \(i\) still has nonzero discrepancy in trace at \(g^2\). Otherwise the candidate unitary matrix there has trace of absolute value its dimension with the prescribed sign, hence is the prescribed scalar. At \(g\) the lists would then agree on squaring and on a common odd power from \(M\). Squaring being scalar, the odd power distinguishes the two possible square roots, a contradiction.

Apply the positive-sign case at \(g^2\). In the first variant \(\nu(g^2)\) is a cube root. In the second the three-adic residual sign at the square is positive since the two residual eigenvalues on \(g\) are the same sign by the joint record. Thus the new unit at \(g^2\) has cube one. Also \(z(g)^2\) is a cubic root because \(h\) is even. The predicted unitary roots at \(g^2\) are therefore cubic roots, contradicting minus identity. This excludes the last case.

\subsection{A linear polynomial on the original field}

Assume just the two analytic inputs of \S{}5.2. Put \(c\) for the Eisenstein character, \(R_i=S_i-US_{i-1}+S_{i-2}\) as before. Then 
\begin{equation*}
(1-c)U R_i=0,\qquad
                     (1-c)U(S_m-P_m)=0
\tag{10.7}
\end{equation*}
 as full local characters. This supplements the odd-degree vanishing in Proposition 9.1. It asserts a trace identity on each element, including for even symmetric degrees.

At a retained negative absolute degree-one Frobenius a nonzero discrepancy forces zero binary trace by the nonzero-trace proof of Proposition 9.1. Thus \((1-c)U R_i,(1-c)U^2R_i\) give the phase and subnormal line tests of \S{}5.2 on every tower. At a positive-exponent local element away from two, ordinary errors require split primes, and at inert odd supersingular primes the odd exponent forces trace zero. At three include the two-torsion permutation and \(c\) in the support principle of Lemma 9.3. A negative discrepancy has even trace, excluding the odd possibilities. At even exponent the two possible nonzero even traces correspond to scalars with identity two-torsion action. Over the permutation sign field use four-torsion and \(c\), an abelian-by-nilpotent record, to force trace zero modulo four by odd powering from a negative Frobenius. This excludes those scalars.

At two in the finite supersingular image, the two tests above give the result directly in the metabelian case. Otherwise the odd-exponent image of the binary group is the odd coset of the binary octahedral group. The binary and odd comparison images are a direct product since the binary abelianization is quadratic and the comparison group solvable of odd order. Restrict the latter to its cyclic inertia and the specified element, a subnormal step. Its commutator coset through this element is one orbit under inertia. Thus the sums of the two tests over an abelianization fibre separate the two four-cycle lift classes, with binary traces \(\sqrt2,-\sqrt2\). The other class has trace zero. This is exactly the negative-coset calculation of \S{}5.5, retaining only the first two tests. Monodromy and infinity agree already. The second identity follows by the recurrence.

Now impose (10.1) and fix \(1\le i\le m\) for (10.8). This bound does not apply to (10.7). Use \(W=\nu z+(\nu z)^{-1}\) when \(X'=X\) and \(W=\operatorname{Ind}_{X'/X}(\nu z)\) otherwise. We claim 
\begin{equation*}
(U-W)(S_i-P_i)=0
\tag{10.8}
\end{equation*}
 on the full local groups. On \(X'\) this follows from Lemmas 10.1 and 10.2 for the reciprocal pair except at two and at the places already covered by \S\S{}5.2--5.3.

At two use 
\[
(U-T)D_i,\qquad U(U-T)D_i ,
                   \qquad T=\nu z+(\nu z)^{-1}.
\]
 The line equations and subnormal tests of \S\S{}5.2 and 10.1 apply to both. Indeed \(U^2S_i\) uses only the second symmetric transfer and a line beside \(S_i\), while the true side uses \S{}5.6 through \(i+2\). The higher degrees supply tests only. We apply (10.1) solely to discrepancies of index at most \(m\). Their first traces vanish by hypothesis, also on every cyclic tower. At two the remaining supersingular image is finite. All exponents are even and \(z\) is locally a sign. The other records besides the binary and the odd comparison are abelian. Thus the two tests give equality pointwise as in \S{}5.5. To recall the separation, the odd comparison is tame with cyclic inertia \(I\) and cyclic quotient. Restrict subnormally to \(I\) and the chosen element \(h\) of this image. The coset \(h[h,I]\) is a single \(I\)-orbit. In the metabelian binary case the whole joint group is metabelian, so its irreducibles are tested. In the binary tetrahedral case the quaternion part is reached by subnormal restriction. On each other cubic coset the two binary conjugacy classes have traces \(1,-1\). The joint commutator maps onto the product of the quaternion group and \([h,I]\) by coprimality, killing the abelian records. An inertia conjugator can be adjusted by the quaternion component to have binary coordinate a power of the chosen binary element since that element generates the cubic quotient. Thus the test is constant separately for the two classes on the abelianization fibre. The sums with weights 1 and \(U\) separate them. This proves (10.8) over \(X'\).

If \(X'\ne X\), at a good absolute degree-one discrepancy of \(X'\) the conjugate character \(\nu^c\) has the inverse value. The candidates and binary come from \(X\), the two orientations are interchanged by conjugation, and the ordinary valuations select a unique unit. Apply Lemma 9.3 to the joint abelian record of these characters to obtain the same relation on each element with nonzero discrepancy. Thus induction gives exactly the required trace on this subgroup. Off it both traces vanish at a discrepancy by (10.7) and induction. This proves (10.8).

Put \(R_i=S_i-U S_{i-1}+S_{i-2}\) for \(5\le i\le m\), with the notation of \S{}5.2. These are virtual parameters. The candidates equal the true powers through four by the low transfers, upper cuspidality and odd self-dual uniqueness. With \(C_0(t)=1,C_1(t)=t,C_{a+1}(t)=tC_a(t)-C_{a-1}(t)\) we have 
\begin{equation*}
P_m=S_m-\sum_{i=5}^m C_{m-i}(W) R_i .
\tag{10.9}
\end{equation*}
 Indeed solve the recurrence for \(S_m-P_m\) first using \(U\). Every \(R_i\) equals the same recurrence on the discrepancies, hence \((U-W)R_i=0\) by (10.8). The polynomial difference is divisible by \(U-W\) over the integers. Even if the global determinant of \(W\) is nontrivial we use the displayed determinant-one \textbf{polynomial}. Its coefficients require only tensor powers of \(W\).

Every tensor power of \(W\) is a sum of inductions of lines from \(X'=XC\) or of lines, by the tensor projection formula and the two line summands there. After extension to \(T\) take all components. The candidate, binary and ternary on each required component come by cyclic changes, the latter two having their true parameters. Indeed over \(T\) the candidates are the genuine changes of those on \(X\) by the uniqueness in Lemma 2.1. A further quadratic change of the ternary cusp stays cuspidal by the rank. If lines occur after any auxiliary step, use the lower products summand by summand.

Each term in (10.9) now needs just a standard or Rankin product, with the largest second input beside a candidate the tensor of \(U\) with \(\Theta\) supplied by Kim--Shahidi, \emph{Annals} 155 (2002), Theorems A and 5.1. The native twist pulls by norm. Use the actual all-place parameter identity and tensor projection. Global induction constants cancel as in \S{}2.1. This produces (10.2) as an integral quotient of genuine completed products, with the same calculation on the dual and the exact epsilon product. No analytic root is taken. Theorem H gives the right exterior orders by density-one comparison and the Rankin self-pairing. The dual equation gives the left. At degree two the cusp is the genuine symmetric square. For two independent curves, any translated dual match of the two adjoints contradicts the product of connected derived images after passing to endomorphisms as in \S{}2.3.

\subsection{Finite sufficient tests}

Take any finite joint group \(G\) on \(X'\) recording the odd top, the matrix on \(A[D]\) and both primary generator residues modulo \(D\), where \(D\ge2\) is arbitrary. Extra records are allowed. No solvability of \(G\) is needed. At each \(g\) whose image on the odd top has order divisible by three, form the list of \(u\in\mu_6\) satisfying 
\begin{equation*}
\operatorname{tr}\rho_D(g)
               \equiv u\lambda_D(g)+u^{-1}\bar\lambda_D(g)
                                             \pmod{D\mathcal O_C}.
\tag{10.10}
\end{equation*}
 Require one character of the finite abelianization of \(G\) to take the value \(u\) at every such pair. Empty lists impose nothing. One may discard any pairs excluded by additional \textbf{proved} necessary conditions on the good discrepancies. One may also allow characters of order greater than six. Equivalently, the assigned values on the indicated abelianized elements must respect every relation among them, by extension of characters of finite abelian groups.

At each retained discrepancy the root polynomial forces exactly the indicated form for some \(u\) and the moving order by \S{}5.3. Thus the test implies (10.1). More generally, existence of a finite-order character satisfying (10.1) is equivalent to consistency on the \textbf{actual labelled classes} in some finite abelian quotient. This is a criterion for the linear method. The computable larger list (10.10) only gives a sufficient test. Neither is asserted necessary for analytic continuation by other means. Both the sign and the cubic unit can now be read outside the small division fields. This also explains why the potentially ordinary primes dividing \(D\) cannot simply be omitted.

\textbf{Inert isogeny.} Let \(a\) be the character of the isogeny over \(X'\). Here \(\ell\ge5\) is inert. Use the residue field \(\mathbb F_{\ell^2}\) of \(C\). Choose a complex character \(e\) of its multiplicative group whose restriction to the reductions of \(\mu_6\) is inverse reduction. This is possible by cyclicity, even if six is not a direct factor of the group order. Put 
\[
\nu=e(a|_{X'}/\lambda_\ell).
\]
 At a good discrepancy the two residual roots are conjugate in the quadratic residue field. One belongs to the prime field by the isogeny, so both equal \(a(v)\). This gives (10.1) and completes Theorem J.

\textbf{A projective test.} Suppose \(C\subset X\) and for some prime \(\ell\ne3\) one has 
\begin{equation*}
3\nmid\#\operatorname{im}
                 \big(G_X\longrightarrow\mathrm{PGL}_2(\mathbb F_\ell)
                                                  \text{ on }A[\ell]\big).
\tag{10.11}
\end{equation*}
 Choose a prime above \(\ell\) in \(C\) and write \(L,\bar L\) for the two arithmetic primary generator records at it modulo \(\ell\). Put 
\begin{equation*}
\theta=\mathrm{pr}_3(L/\bar L),\qquad \nu_3=e(\theta),
\tag{10.12}
\end{equation*}
 where the projection is to the three-primary part of the residue unit group and \(e\) is a complex character of this part inverse to reduction on \(\mu_3\). Such an extension exists even if the three-part is larger than three. At an absolute degree-one discrepancy off finite omissions the roots are 
\[
u\lambda,\quad u^{-1}\bar\lambda,\qquad
                         u=s\omega^r,\quad s\in\{1,-1\}.
\]
 The order of the ratio of the two residual eigenvalues divides the projective order, also in the repeated-root case. Consequently \(\omega^{2r}\theta=1\) in the residue field and \(\nu_3=\omega^r\). This uses the equality \(-2=1\) modulo three. The sign \(s\) can be obtained independently from the repeated residual eigenvalue on \(A[3]\) if this scalar assignment is a character of the actual image on the feasible elements. For example this happens on the cyclic-six and cyclic-four groups discussed below. On a cyclic four choose either character whose restriction to the central involution is minus one. More generally \(s\) can come from any finite character reading the sign on these discrepancy primes.

Indeed a subgroup of \(\mathrm{SL}_2(3)\) containing no quaternion eight lies in a cyclic four or six. Its intersection with the normal quaternion group lies in a cyclic four and an outside element cycles the three cyclic fours, hence the intersection in the latter case is central. The cyclic-six group consists of signed unipotents. On the cyclic four only the central signs can have repeated eigenvalues. In either case we can use a character \(\gamma\) reading the sign on these elements. Thus if (10.11) holds and the image on \(A[3]\) over \(X'=XC\) contains no copy of \(Q_8\), take \(\nu=\gamma\nu_3\) over \(X'\) in Theorem J. With (10.11) alone the argument immediately below gives the square. For the additional route to a single equation see Corollary 11.3 with (11.18).

\textbf{The square without a sign.} Let \(C\subset X\). In \(A_4\) with \(V\) the normal four, a point stabilizer \(C_3\), and \(\epsilon\) the nontrivial line of an involution subgroup, 
\begin{equation*}
2=2\operatorname{Ind}_{C_3}^{A_4}1
                                 -\operatorname{Ind}_{C_2}^{A_4}\epsilon,
\tag{10.13}
\end{equation*}
 Indeed \(\operatorname{Ind}_{C_2}^V\epsilon\) is the sum of the two Klein characters nontrivial on that involution, each inducing the standard three. On restriction use all components. The effective four-letter changes use the alternating quartic transfer proved in Theorem 5.1 or cyclic changes. The other changes are cyclic towers through the Klein group. Thus both the actual binary and the test are available, with summands retained. The odd upper comparison on a four-letter component is obtained by adjoining \(M\) and the projective three-field. Indeed the compositum has odd solvable Galois group over that component since the point stabilizer is cyclic three or trivial, and is reached by cyclic steps from \(M\). The six-letter components are towers, so one can just adjoin \(M\). On each component take fresh candidates. The projective order hypothesis persists, and the three-image is now contained in a cyclic six or four, so the projective test gives the single products on each.

Projection gives the equation for the \textbf{square} of (10.2) with every factor and constant. This proof works directly on \(T\) using \(TM/T\). It also works with a rational two-point in place of (10.11), since this gives (10.11) with \(\ell=2\). The exterior orders follow from Theorem H. If an odd power of this same product has its prescribed equation as well, the two identities yield the single equation by integral division.

In (10.11) it is enough that at every element of the joint finite group of the two division records, the two generator residues and the comparison group, \textbf{if} the comparison order is divisible by three and (10.10) has a solution at \(\ell\), then the projective order on \(A[\ell]\) is prime to three. When using the square formula with this weaker criterion one should record the projective three-field in the upper group as well, or impose the test on the actual upper comparison of each four-letter component. In fact adjoining that field can add moving primes for the fresh candidates. Under the original (10.11) no such check is needed.

\subsection{Two additive characters at three}

Suppose first that over \(X'\) the image is contained in the signed lower unipotents. One sufficient version of (10.10) uses \(18\mid D\) and \(\sigma\) the sign on this group. For each feasible class with \(u=\sigma\omega^r\), impose \(l(g)=r\) on one linear form on \(G/(G'G^3)\) over \(\mathbb F_3\). Then \(\nu=\sigma\omega^l\) works. A cyclic nine-isogeny over \(X'\) gives the solution \(l=0\), since its discriminant is square modulo nine while a nonzero \(r\) would give valuation one.

There is a second calculation. For the actual action at level nine remove the common diagonal sign \(\sigma\) modulo three and denote the resulting matrix by \(g_0\). Put 
\[
a=(g_0)_{21}\bmod3,\qquad c=(g_0)_{12}/3\bmod3.
\]
 Both \(a\) and \(c\) are additive, by the product formula and the diagonal entries one modulo three after sign removal. Here \(c\) denotes an additive label only within this calculation. The discriminant divided by three is \(ac\) modulo three by the two off-diagonal entries. Computed from the primary generators it is \(-r^2\), since \(\omega-\omega^{-1}=\sqrt{-3}\). In particular if moving order divisible by three requires \(a+c\ne0\) on the feasible elements, then \(r=0\) and again \(l=0\) suffices.

\textbf{Three coincident cubics.} Let \(X\) contain \(C=\mathbb Q(\omega)\), and let \(A/X\) be non-CM with true binary cusp \(U\). Write \(\lambda\) for the unadjusted primary generator pulled from \(C\), \(z\) its unitary version, and \(\kappa\) the finite character given by reduction of \(\lambda\) modulo two, lifted to \(\mu_3\). Assume the field \(M\) of \(\kappa\) is cubic over \(X\) and has all true positive symmetric cusps of \(A\). Assume the following equalities of fields over \(X\).

\begin{itemize}
\item
  \(X(A[2])=M\).
\item
  The projective three-torsion group is \(A_4\) or \(C_3\) and its distinguished cubic field is \(M\). That field is the one fixed by the intersection with the normal Klein group.
\end{itemize}

Then on \(X\) and every cyclic tower above \(X\) the single unweighted equation (10.2) holds against every native ternary cusp and every native line, in every positive symmetric degree, with finite meromorphic order and both closed exterior units apart from the degree-two Rankin proviso. One can include all finite twists through the remaining cubic. No point of order two is rational over \(X\). In the \(A_4\) case the linear three-image is the full special linear group. No isogeny over \(X\) at any prime is required.

First take cyclic projective image and use the preceding coordinates. The kernels of \(a\) and \(\kappa\) agree by the field hypothesis. After scaling a basis vector we have \(\kappa=\omega^a\), reading exponents in the ternary field. Use the same arithmetic convention for Tate matrices and generators as in Lemma 10.2. Put 
\begin{equation*}
\nu=\sigma\omega^{-c},\qquad
                         W=\nu z+(\nu z)^{-1}.
\tag{10.14}
\end{equation*}

At any good absolute degree-one prime with a discrepancy in a candidate spectrum away from fixed omissions, the prime moves \(M\), hence \(a\ne0\). By \S{}5.3 it is ordinary and the roots are \(u\lambda,u^{-1}\bar\lambda\) for \(u=\sigma\omega^r\). The sign follows from the repeated eigenvalue at three. The permutation of the nonzero two-torsion is a three-cycle by the first field equality. Hence 
\[
r+a\ne0,\qquad r\in\{0,a\}.
\]
 The discriminant divided by three modulo three reads \(ac\) by the squared diagonal difference plus four times the off-diagonal product. From the eigenvalues it reads \(-r^2\) since \(\lambda\equiv 1\bmod3\) and \(\omega-\omega^{-1}=\sqrt{-3}\). Thus \(c=0\) for \(r=0\), while \(c=-a\) for \(r=a\). In either case \(r=-c\). This is the purpose of the two field equalities. Reading an arbitrary cubic phase as a character of the trace alone would not be justified. Apply Theorem J directly.

Let \(L\) be the projective three-field with group \(A_4\). Write \(V\) for the normal Klein group. The cubic field \(L^V\) is exactly \(M\). For \(Y=L^{C_3}\), \(YM=L\) and its cubic over \(Y\) remains simultaneously the field of the two-torsion, the angular character and the projective three-action. All true powers are supplied on \(L\) by cyclic change from \(M\). The binary has true change to \(Y\) by Theorem 5.1, as does the native ternary with all components retained. Thus the cyclic arguments apply over \(Y\) without any change of high candidates from \(X\) to \(Y\).

For any nontrivial Klein line \(\eta\) use 
\begin{equation*}
1=\operatorname{Ind}_{C_3}^{A_4}1-
                        \operatorname{Ind}_V^{A_4}\eta .
\tag{10.15}
\end{equation*}
 The three in the permutation complement is the orbit of the nontrivial Klein weights. The second term uses \(M\) itself, with genuine high powers. After any cyclic tower \(T\) from \(X\), use every component of \(Y\otimes_X T\) and \(M\otimes_X T\). They are cyclic towers from the corresponding old fields. The native ternary changes on the first set of components by the alternating quartic or cyclic steps, using the orbits of a subgroup of \(A_4\), and on the second by cyclic steps. If it splits, use the summands with the line and binary results of \S\S{}5.6--5.8. The actual prescription projects by (10.15) with all constants, giving a signed integral quotient of finite order. On the resulting product use the direct comparison of Theorem H over \(T\) for exterior orders. The finite cubic twists are sums of lines. The three-image with full projective \(A_4\) is necessarily \(\mathrm{SL}_2(3)\) since an involution lifting a projective involution cannot have order two in that special linear group.

\subsection{Further tensor products}

\textbf{Lemma 10.3.} If there is a rational two-point, or if the three-image over \(X'\) contains no quaternion eight, respectively, there is a quadratic relation on the original field. Take \(W\) now as the adjusted induction of \S{}5.3. In the second case use the sign character \(\gamma\) of \S{}10.4 and define \(W_\gamma\) by inducing the product of this line and the adjusted angular line \(\psi^\circ\kappa^{-1}\) from \(XC\) to \(X\), with the angular character pulled up from \(C\). When \(C\) is already in \(X\) take both reciprocal angular lines multiplied by \(\gamma\). Here the angular character occurs to the first power. At split rational primes any conjugate residual matrices of repeated eigenvalue have the same sign. These definitions are integral. The coefficients involving \(V\) are also allowed since the standard plane of \(S_3\) is induced from the alternating subgroup and restriction uses every component.

The polynomials in question are 
\[
Q_1(t)=t^2-W^2,\qquad
       Q_2(t)=t^2+W_\gamma t+W_\gamma^2-3-(3-J)(W_\gamma^2-1).
\]
 Use \(t-W_\gamma\) under both hypotheses. All retained degree-one calculations of \S\S{}5.3 and 5.7 are unchanged, as are the ordinary calculations at positive exponent, split supersingular comparison and vanishing of the discrepancies at infinity and nonzero monodromy. The issue is the nonsplit supersingular comparison when the local odd group need not be nilpotent.

\textbf{Two-point, at an odd residue prime.}

On \(X'\) at any good absolute degree-one discrepancy the true arithmetic roots equal the adjusted generator and its conjugate times a sign. Thus the squared arithmetic traces of \(U\) and \(W\) agree. For each \(a\ge1\) take the records on \(A[2^a]\) and of the adjusted generator and its conjugate modulo \(2^a\). This is a two-group. Indeed the two-point makes the residual image of order at most two and the adjusted generator reduces to one. Use the support principle of Lemma 9.3 on \(X'\) for the actual restricted candidates, with no change of the comparison field other than adjoining \(X'\). At every local element with \(D_i\) nonzero the squared traces are congruent at every precision, since equality up to common sign at a good prime passes to each power by the trace recurrence. Away from two the Tate action and the ray records give the actual arithmetic local traces. Taking every precision makes the squared traces identical. Normalizing proves \(Q_1(U)D_i=0\) on this subgroup. On the negative coset use the same support with just the torsion record and the quadratic sign over \(X\). Every contributing degree-one Frobenius has zero trace and a generator power is odd. Thus the trace is zero modulo every \(2^a\), hence zero, and the induced trace \(W\) vanishes too. In the second case at odd primes on the positive subgroup use Lemma 10.2. The sign read by \(\gamma\) is \(u^3\) and the cubic adjustment leaves this cube unchanged. The parity is that of the actual two-torsion trace by (10.6), giving exactly the two rows of (5.8). If both hypotheses hold only the even row occurs. Conjugate sign characters agree on the required elements by the joint sign record and Lemma 9.3. On the negative coset (10.7) gives zero binary trace at every discrepancy. Also \(J=0\) there by Lemma 9.3 with the two-torsion and \(c\), since a negative absolute degree-one discrepancy has even trace. Thus all the displayed polynomials vanish there too.

For each of the relevant polynomials \(Q\) apply the line tests of \S{}5.2 to \(Q(U)R_i\) and \(U Q(U)R_i\). Both have multiplier degree at most three. The degree-one inputs hold on each tower. In a supersingular dyadic image all normalized records are finite. The odd image has cyclic tame inertia \(I\) and cyclic quotient, with trivial wild inertia. The angular records and \(J\) are metabelian. Thus if the binary image is metabelian the local joint image is too, and the tests recover each value. This already covers the no-quaternion case by injection of the normalized even-exponent subgroup into the cyclic three-image at three (allowing cyclic four or six). A cyclic subgroup of index at most two gives the metabelian conclusion.

For \(Q_1\) in the remaining case we give the details for the tame odd group. Over the even-exponent subgroup the binary image is binary tetrahedral, since projectively it injects into \(A_4\) as in \S{}5.5 and its nonmetabelian lift contains the central sign. If necessary restrict to the preimage of the subgroup generated by \(I\) and the tested element's odd coordinate \(h\), a subnormal operation. There the odd commutator is \([h,I]\) and \(h[h,I]\) is a single \(I\)-orbit by the commutator homomorphism. If the binary image shrinks to a metabelian subgroup we are done. Otherwise the joint commutator projects onto the full product of this odd commutator and the quaternion group by coprimality. All angular records on the even subgroup are abelian. On the quaternion part take subnormal restriction to its inverse image, giving metabelianity. On the other two cosets there are two binary classes with traces \(1,-1\). An odd inertia conjugator can be lifted and adjusted by a quaternion commutator with trivial other coordinates until its binary coordinate is a power of the binary element being tested, since that element generates the cubic abelianization. Thus on each abelianization fibre the two classes give two constant values of the test, separated by the two weighted sums.

On the odd-exponent coset \(W\) has trace zero. In the remaining nonmetabelian case the binary group is binary octahedral, since parity is detected by the squared traces and a binary tetrahedral group has no quadratic quotient. Its commutator has index two, so it has no nontrivial odd quotient. Thus the joint binary and odd image is the full product. Restrict the odd image as above. The two class values over four-cycles are separated by weights \(1,U\) since the traces are \(\sqrt2,-\sqrt2\). The transposition lifts have trace zero and the test is zero already. This proves the assertion at two, using the full-group character values from the line tests, without subnormal restriction to a cyclic subgroup of a general odd group.

All positive-exponent calculations extend to the other elements by backward recurrence. Thus \(Q(U)R_i=0\) everywhere and the corresponding identities for \(D_m\) follow by the recurrence. This completes the lemma.

\textbf{Proposition 10.4.} Take an elliptic curve and odd comparison as in \S{}5.2. Let \(P_m\) be its true local symmetric powers and \(S_n\) its actual self-dual cuspidal candidates (both trivial in degree zero). On every tower \(T\) from \(X\) with any additional native line, the \textbf{single} 
\begin{equation*}
\Lambda_T(s,P_m S_n\Theta)
\tag{10.16}
\end{equation*}
 has finite-order meromorphy and the exact equation in the following cases, for all \(m,n\ge0\) independently. Use an arbitrary line without extra conditions, a binary cusp or line in either quadratic case and any cusp of rank through three under the linear hypothesis of Theorem J in all degrees. The latter includes the case of both small-image hypotheses in Lemma 10.3, since the two-point forces the adjusting unit and the three-image gives its sign.

The boundary orders are exactly those for the true triple \(P_m P_n\Theta\). Specifically put 
\[
I=\{|m-n|,|m-n|+2,\ldots,m+n\}.
\]
 For a rank \(r\le3\) test including its additional twist, a pole on the right boundary is possible only if \(r-1\in I\) and the test is a translated dual of the true \(P_{r-1}\), with the ordinary simple order in that case. Use reflection on the left. In particular a native ternary may be the genuine second symmetric power of an independent curve, without boundary poles.

This covers arbitrarily high native cuspidal rank in the factor \(S_n\) simultaneously with a freely chosen final factor of the indicated low rank. The high cusp in (10.16) belongs to the same elliptic system as the prescribed power. We do not call it independently arbitrary, or identify it with the true power by its agreement at almost all primes in the sense of density.

\textbf{Reduction on the discrepancy.}

Set \(D_n=S_n-P_n\). Suppose we have a monic polynomial \(Q\) of degree \(d\) over the coefficient ring of integral sums of tower inductions of lines, with \(Q(U)D_n=0\) identically at all places. Write \(b_m(t)\) for the remainder of \(C_m(t)\) modulo \(Q\), using the determinant-one polynomial convention. In the local parameter group, 
\begin{equation*}
P_m S_n=\sum_{j\in I}P_j+b_m(U)S_n-b_m(U)P_n.
\tag{10.17}
\end{equation*}
 Indeed \(P_mD_n=b_m(U)D_n\), and the first sum is Clebsch--Gordan. This is a reduction \textbf{after} inserting the entire discrepancy. Only \(d-1\) powers of \(U\) occur beside a candidate in this formula. The last term is a sum of true symmetric powers with the indicated coefficients, by tensor decomposition. Use respectively the quartic (5.4), Lemma 10.3 or (10.8).

Insert the native low test in (10.17) and project each induced line to its tower field using all components. The \(b_m(U)S_n\) term then uses one candidate beside a line or a rank at most three cusp when \(d=1\). For \(d=2\) at most one extra \(U\) occurs, so the binary product transfer suffices. For \(d=4\) the last test is a line and the first three elliptic powers are genuine. Thus all these are standard or two-fold Rankin products. All terms containing just true symmetric powers against the low test use Theorem J and \S\S{}5.6--5.8 according to the rank. A changed low test can split and every summand is included. The components of a tower after adjoining \(T\) are still towers from \(T\). Local projection with trace-compatible additive characters preserves the completed equations and the global constants. This proves finite meromorphic order and the asserted equation.

To read boundary orders compare (10.16) with \(\prod_{j\in I}\Lambda_T(s,P_j\Theta)\) near the right boundary. By Theorem H the positive squared trace discrepancy of \(D_n\) has a summable Euler logarithm at some exponent less than one. Multiplication by \(P_m\) costs at most \(m+1\) in the trace bound on every good power. Cauchy--Schwarz against the ordinary self-pairing of the low test therefore gives a holomorphic unit correction on an open half-plane past one. Finite omissions are units there after narrowing the half-plane by the strict unitary bound and temperedness of both high factors. Thus the orders are those of the true product, as claimed. This analysis does not require the meromorphic quotients on the right of (10.17) to be separately entire.

\textbf{Corollary 10.5.} Take \(X\), \(A\), \(M\) with the two analytic hypotheses of \S{}5.2. On every cyclic tower \(T\) from \(X\) include any native unitary Hecke twist on \(T\). Let \(\Pi\) be a native unitary cusp of rank \(r\) on \(T\). In every positive symmetric degree \(m\) the unweighted single product 
\begin{equation*}
\Lambda_T(s,P_m\otimes\Pi)
\tag{10.18}
\end{equation*}
 has finite-order meromorphy and the complete predicted equation in each of the cases below. It is a unit on both closed exteriors unless \(m+1=r\) and the actual candidate \(S_m\) and the twisted test have the translated dual coincidence. In that case the right-boundary order is the ordinary Rankin order, and the opposite order follows by reflection. This is a statement about specified classes of cusps, not all cusps of arbitrary rank.

\begin{enumerate}
\item
  \textbf{Any rank with one more transfer.} Assume the linear relation of Theorem J in all degrees. Suppose only that \(U_T\otimes\Pi\) has a strong unitary isobaric realization over \(T\). No high transfer of \(P_m\) on \(T\) is assumed.
\item
  \textbf{Without a residual hypothesis.} Take any cuspidal binary by ternary transfer \(\Pi=\Xi_2\boxtimes P_2\), where \(\Xi_2\) is an arbitrary unitary binary cusp on \(T\) for which that transfer is cuspidal. This includes the true binary of any geometrically independent non-CM curve with a genuine binary cusp there. On any base with the single ternary equations for all degrees, one can instead take any cuspidal \(\Pi=U_T\boxtimes\Xi_3\) with \(\Xi_3\) a unitary ternary cusp on \(T\). These two rank-six tests also have meromorphic equations for the whole isobaric product if it splits, with individual boundary orders as in the proof.
\item
  \textbf{Arbitrary induction rank.} Without a residual hypothesis one may take any cusp whose parameters are a sum of inductions of unitary lines and binary cusps from towers over \(T\). In all the cases giving the single ternary theorem throughout towers one may include native ternary cusps on those fields as well. In particular this covers every irreducible cyclic-tower automorphic induction of such data, in unbounded rank. One can also induce the two rank-six families in item 2.
\end{enumerate}

In item 1 the linear relation gives (10.9). All coefficient inductions use towers. Each \(S_i\) has actual change there and the other argument is either the change of \(\Pi\) or the change of the one stated tensor realization, which is enough by local restriction. Thus the ordinary Rankin products suffice. All projection constants cancel globally. This also proves (10.18) for an isobaric sum if that one tensor is realized isobarically.

For the two rank-six examples, the all-place transfer is Kim--Shahidi, \emph{Annals} 155 (2002), Theorems A and 5.1. For the independent curves the transfer is cuspidal by the endomorphism comparison of \S{}2.7. More explicitly the binary squares and fourth power on the ternary side and the symmetric square on the binary side are genuine by the low transfers and geometric non-CM. In the endomorphism lists Clebsch--Gordan leaves only one trivial pairing. All nonconstant pairings are units at one by the joint derived image calculation and ordinary Rankin theory. Hence the sum of the squares of cuspidal multiplicities is one.

For \(k=2\) or 1 respectively the product against the whole transfer is the product of 
\[
\Lambda_T(s,P_j\otimes\Xi_{4-k}),\qquad
                  j=|m-k|,|m-k|+2,\ldots,m+k .
\]
 Use \S{}5.8 or the indicated native ternary theorem, and ordinary standard theory for zero. The exterior orders for the whole transfer are the sum of these orders, with an equal-rank pole possible only at the unique \(j=3-k\) if present and if the translated duality occurs. This computation is a full parameter identity. It imposes no arithmeticity on the other test.

For item 3 use the local tensor projection formula and global cancellation of induction constants on every inducing field. These are still towers from \(X\). A test of the stated type can be twisted by any native line of \(T\) by norm pullback. The claims for a cuspidal test's exterior orders in every item follow on \(T\) by the unit comparison of Theorem H, independently of the inducing-field expressions.

\section{Integral equations on two angular towers}

\textbf{Theorem K.} Let \(A\) be a non-CM elliptic curve over any number field \(X\) with true binary cusp over \(X\) and true positive symmetric cusps over an odd solvable Galois extension \(M\) of \(X\). Write \(C=\mathbb Q(\sqrt{-3})\) and \(\lambda\) for the primary generator, congruent to one modulo three. For \(n\ge2\) let \(K_n\) be the class field over \(C\) cut out by 
\[
\lambda/\bar\lambda\bmod3^n .
\]
 Then \(K_n/C\) is cyclic of order \(3^{n-1}\) and \(K_n/\mathbb Q\) is dihedral. Let \(D_\kappa\) be the field of the cubic character \(\kappa\) of \S{}5.3, and put \(K_1=C\), \(B_n=D_\kappa K_n\). Then \(\operatorname{Gal}(B_n/C)=C_3\times C_{3^{n-1}}\), with conjugation acting by inversion.

For every cyclic tower \(T\) over \(X\), every unitary cuspidal ternary test \(\Theta\) \textbf{native to T}, every unitary Hecke character \(\xi\) on \(T\), every positive symmetric degree \(m\) and every \textbf{integral virtual representation f of dimension zero} of 
\[
G_{n,T}=\operatorname{Gal}(TB_n/T),
\]
 the true completed product 
\begin{equation*}
\Lambda_T(s,P_m\otimes\Theta\otimes\xi\otimes f)
\tag{11.1}
\end{equation*}
 is meromorphic of finite order with the exact prescribed functional equation and exterior units, allowing only the ordinary Rankin orders for \(m=2\). One may use the true second symmetric power of a geometrically independent non-CM curve with true binary over \(T\) with no exceptions. Neither a torsion condition on \(A\) nor a local qualification on \(\Theta\) occurs. The product in (11.1) is taken \textbf{once}, with the actual multiplicities of \(f\).

In particular over \(T\) containing \(C\) take the single ratio of any two twists differing by \textbf{any character at any level} of this three-adic tower. For arbitrary \(T\) one may for example take 
\[
f=|G_{n,T}|\,1-\operatorname{Reg}_{G_{n,T}} .
\]
 At good primes this retains every power not splitting completely in the displayed group with weight \(|G_{n,T}|\) and annihilates the other powers. The density of the retained first powers tends to one. The equation of the separate unweighted product on the whole plane is not deduced by a limit.

\subsection{Characters and a projection identity}

Modulo \(3^n\) the primary units are \(1+3\mathcal O\) with \(\mathcal O=\mathbb Z_3[\sqrt{-3}]\). They all occur since one can lift each such residue to a primary algebraic integer and use its principal ideal. The kernel of division by the conjugate consists precisely of rational primary units, by writing a unit on the basis \(1,\pi\) with \(\pi^2=-3\). Thus the image has order \(3^{n-1}\). The element \(1+3\pi\) has this order modulo rational units since starting with \(\pi\)-depth three each cubing raises the first nonrational depth by two, by the binomial formula. This proves cyclicity. Conjugation acts by inversion, and complex conjugation has order two and acts nontrivially on \(C\). This gives the dihedral group. For fixed \(T\) its intersection with the increasing tower stabilizes by finiteness, giving unbounded orders over \(T\) as well.

Every character of the rotation group for \(K_n\) over a \(T\) containing \(C\) extends to the full cyclic group over \(C\). Its value on the generator record is \(\psi(\lambda)\) for some character of the local units trivial on rational units and on \(\mu_3\). Indeed first compose with division by the conjugate on the primary units. The full unit group is their direct product with the six roots of unity modulo \(3^n\), and we extend trivially on the latter. The nontrivial characters so obtained have exact conductor \(\pi^{2b}\) for some \(2\le b\le n\). Even-depth digits come from rational units, and the first angular digit of depth one is removed by the cubic units. This proves precisely the conductor condition used below. The character \(\kappa\) is surjective and ramified at two by the Chinese remainder theorem modulo six. Its field and \(K_n\) are therefore disjoint over \(C\). Conjugation acts by inversion on the residue units modulo two. This proves the field assertion.

We will use twice the following integral formula. If \(B=P\times Q\) is a direct product, sum over \(P\)-conjugacy classes of cyclic subgroups \(J'\) of \(P\), including the trivial one. 
\begin{equation*}
|P|\,1_B=\sum_{J'} [P:N_P(J')]
       \operatorname{Ind}_{J'\times Q}^B
                    (|J'|\,\mathbf1_{\mathrm{gen}(J')}\boxtimes 1_Q).
\tag{11.2}
\end{equation*}
 At any given \(P\)-coordinate \(p\) only the subgroup generated by \(p\) up to conjugacy contributes. Exactly \(|N_P(J')|\) conjugators send that generated group to the representative. The induction denominator cancels the order of the generator weight and the harmless \(Q\) factor. This verifies (11.2). The weight in the parentheses is integral by cyclic inclusion-exclusion. The formula will let us clear only the primes dividing \(|P|\).

\subsection{A power of three for the first direction}

Take the \textbf{unadjusted} primary generator \(\lambda\), with \(\lambda\equiv 1\bmod3\) on ideals prime to three, pulled to \(X\), and its unitary character \(z\). For \(b\ge2\) let 
\begin{equation*}
\varepsilon_b=\lambda/\bar\lambda\bmod3^b,\qquad
 P/X\text{ the joint field of }
      (\rho_{A,3^{2b}},\,\lambda,\bar\lambda\bmod3^{2b}) .
\tag{11.3}
\end{equation*}
 The last two records have three-power order. Let \(G\) be the group of \(P\). Suppose first that \(G\) has the form \(N\times Z\) with \(N\) a three-group and \(Z\) trivial or generated by the involution acting as minus identity on the matrix and trivially on the ray records. Let \(\chi\) be any character through \(\varepsilon_b\). Work over \(X\) containing \(C\). We claim the equation of (11.1) with weight \(3^e(1-\chi)\), where \(3^e\) is the three-part of \(|G|\), eventually for arbitrary residual image. We may start directly on \(T\) using the restricted data, replacing \(X\) by \(T\).

\textbf{Why the unit is unique.}

On an element \(g\) with \(\varepsilon_b(g)\ne1\) there is at most one sixth root of unity \(u\) satisfying 
\begin{equation*}
u\lambda(g)+u^{-1}\bar\lambda(g)
                        =\operatorname{tr}\rho(g)\pmod{3^{2b}}.
\tag{11.4}
\end{equation*}
 Indeed the sign \(u^3\) is determined modulo the prime above three by the trace. For distinct units of the same sign \(v_3(u-v)=1/2\). The difference of the two trace expressions factors as 
\[
(u-v)(\lambda-(uv)^{-1}\bar\lambda).
\]
 If \(uv\ne1\) the second factor has valuation exactly one half by primary normalization. If \(uv=1\) its valuation is less than \(b\) by the ray hypothesis. Neither case is possible. A solution powers forward by the quadratic trace recurrence since the determinant equals the ray norm. At the order of \(g\) it gives trace two modulo \(3^{2b}\), and of the possible sixth-root sums only two itself is congruent to two there. Thus this unit gives a character of the cyclic group generated by \(g\).

Take \(J=\langle t\rangle\times Z\) with \(t\) a three-element and \(\varepsilon_b(t)\ne1\). On elements whose three-part generates \(\langle t\rangle\) the solutions are all given by \textbf{one line of J} if there are any. On the three-part use the solution at \(t\), and on the scalar minus use the sign. Multiplication by this scalar negates the matrix trace and leaves the ray unchanged, so carries solutions exactly into one another by negation. Powers prime to three identify all three-primary generator solutions and yield the converse by an inverse power. If none occur the discrepancy at good nonzero traces is absent for these elements.

Put 
\[
I_t=|\langle t\rangle|\mathbf1_{\mathrm{gen}(\langle t\rangle)}
\]
 inflated to \(J\). Its formula is integral by cyclic subgroup inclusion-exclusion. On \(Y=P^J\) take the actual binary by cyclic change, since \(J\) is subnormal under the present hypothesis. The symmetric family over \(M Y\) is true by cyclic change and \(MY/Y\) is odd of the required kind. With \(W=\nu z+\nu^{-1}z^{-1}\) for this line, or zero if there are no solutions, we have 
\[
I_t(U-W)D_i=0 .
\]
 At an ordinary positive-exponent discrepancy use \S{}5.3 and the actual three-adic and angular records, since the prime splits. For odd nonsplit supersingular primes Lemma 10.2 on \(Y\) gives precisely the same unit for the two pairs, using the cyclic-six case since the residual image is signed unipotent. At two the weight is zero because \(\varepsilon_b\) is trivial on the local group. The other places follow from \S\S{}5.2--5.3. Thus (10.9) after multiplication by \(I_t\) holds for the full parameters and with any additional line. Projection by (11.2) with \(P=N\), \(Q=Z\), using only the nontrivial \(\chi(t)\), proves our claim for the direct product. Indeed the fields of the subgroups are towers and the products on them are those in the proof of Theorem J.

\textbf{Removing the quaternion part.}

Suppose the residual image lies in \(Q_8\). Let \(N\) be the kernel of reduction of \(G\) to this image, a three-group. Let \(Z\) be the scalar minus group of order two when present and the identity otherwise. If the image is nontrivial then the scalar minus is present. Indeed the residual central involution lifts to an involution by taking a primary part, since the kernel has odd order. Its matrix is minus identity modulo \(3^{2b}\) by invertibility of its difference from identity, and the two ray records have odd order. Likewise every order-four lift of a residual element of order four squares to this exact minus. Thus the preimage of the scalar subgroup is \(K=N\times Z\), normal in \(G\) with two-group quotient.

Use \(D_m=S_m-P_m\) for the error from the original candidate on \(X\). It vanishes on all local elements outside \(K\). In detail multiply \(D_m^2\) by \([G:K]\) times the indicator outside \(K\), an integral sum of cyclic-tower line inductions since the quotient is a two-group. At absolute degree one a discrepancy implies projective order one or three on three-torsion, by the primary generator computation at nonzero trace and the split supersingular equality at zero trace. Outside \(K\) the projective order is two. The phase and weighted local norm proof of Lemma 9.3 gives the asserted local vanishing, including at omitted places.

Inside \(K\) it suffices to keep cyclic three-subgroups \(C_t=\langle t\rangle\le N\) with \(\chi(t)\ne1\) for which (11.4) has a solution at \(t\). Indeed on the field of \(K\), reached by cyclic steps, \(K\) is nilpotent, so the indicator of the union of excluded generator sets times \(|K|\) is an integral sum of subnormal line inductions. Existence of a solution is invariant on the generators and under adjoining the scalar minus by the uniqueness calculation. On the sets with no solution, good absolute degree-one discrepancy is impossible by the same argument as above. Again apply the positive square on this field to the \textbf{restricted} original candidate. This removes the excluded sets on each local element mapping into \(K\). One takes each prolongation of the place to the field of \(K\). A local element projecting into \(K\) belongs to the local subgroup at that prolongation, so no loss of the unpowered assertion occurs. On the sets with trivial \(\chi\) the desired difference already vanishes.

\textbf{The normalizer has no additional two-part.}

Fix a retained \(t\) and write \(\lambda\) for the unadjusted generator record as above. A solution to (11.4) gives 
\begin{equation*}
\operatorname{disc}\rho(t)
                \equiv(u\lambda-u^{-1}\bar\lambda)^2\pmod{3^{2b}}.
\tag{11.5}
\end{equation*}
 The valuation of the right side is \textbf{odd and strictly less than \(2b\)}. If \(u\) has a nontrivial cubic part, the difference has valuation one half by primary normalization. For a sign, the difference is up to sign \(\lambda-\bar\lambda\) with valuation less than \(b\) since \(\varepsilon_b(t)\ne1\). A nonzero difference of conjugates in the local Eisenstein integers is \(\sqrt{-3}\) times a three-adic integer. This proves the assertion also in the sign case. The calculation can use lifts to actual local units interchanged by conjugation, since the records have that property.

If the normalizer of \(C_t\) has two-part larger than \(Z\) it contains an element \(y\) of order four above an order-four quaternion element. Any such \(y\) centralizes \(t\). Indeed conjugation acts by a unit exponent on \(C_t\) which must equal one modulo three, as it preserves the nontrivial three-power character value \(\chi(t)\). Such units have three-power order, and \(y\) has two-power order.

Now \(\rho(y)^2=-1\) and reduction has irreducible polynomial \(X^2+1\) over the ternary field. A vector lifting any nonzero vector there together with its image gives a basis over the residue ring modulo \(3^{2b}\). The matrices commuting with \(\rho(y)\) are exactly \(a+b'\rho(y)\) by applying them to this basis. Their discriminants are \(-4(b')^2\), of even valuation or zero modulo \(3^{2b}\). This contradicts (11.5). We have proved 
\begin{equation*}
|N_G(C_t)|_2=|Z| .
\tag{11.6}
\end{equation*}
 No assumption that the ray characters or the matrix field are mutually disjoint has entered.

\textbf{Projecting just the remaining error.}

Take \(J=C_t\times Z\). It is subnormal since it lies subnormally in \(K\) and \(K\) is normal. For a representative of each retained \(G\)-orbit of cyclic subgroups, induce the generator weight \(I_t\) just used from \(J\). On the elements of \(K\) whose three-part generates a conjugate of \(C_t\) the result has constant value 
\[
|N_G(C_t)|/|Z| ,
\]
 by counting conjugators and cancelling the \(|C_t|\) in the induction denominator. It vanishes elsewhere. This number divides \(3^e\) by (11.6). The sum of these inductions multiplied by \(3^e/(|N_G(C_t)|/|Z|)\) therefore acts as \(3^e\) on the whole support of \((1-\chi)D_m\). This statement is at each local element, not just at unramified primes.

On the field of \(J\) use the weighted linear substitution proved above and subtract the restricted candidate with the same weight. By projection we thus have the required ternary products for \(3^e(1-\chi)D_m\). Restore the candidate term. For a general image apply (10.15) to the projective action at three. The Klein components have the quaternion case and the four-letter components have the direct product case, since the preimage of a cyclic three consists of signed unipotents. For the latter components adjoin \(M\) and the projective three-field as in \S{}10.4, using fresh candidates and Theorem 5.1. All component groups embed in \(G\), so the original multiplier works throughout. Lower ranks are covered by \S\S{}5.6--5.8. This proves the claim with every local factor.

\subsection{Detecting the scalar depth}

The second multiplier uses integral characters on matrices, including on lattices which are not free of rank one over the full ramified order.

\textbf{Lemma 11.1.} Let \(H\) denote the preimage of the signed lower unipotent group modulo three in \(\mathrm{GL}_2(\mathbb Z_3)\). Let \(H_0\) consist of the matrices scalar modulo three. For each \(k\ge1\) there is an integral character \(B_k\) of \(H\) factoring modulo \(3^k\) such that 
\begin{equation*}
B_k(g)=3^k\,\mathbf1_{g\ \mathrm{scalar}\bmod3^k}
\tag{11.7}
\end{equation*}
 whenever the discriminant of \(g\) is zero or has odd valuation. The dimension is exactly \(3^k\). All these finite representations factor through nilpotent groups. We use (11.7) only on the stated spectrum.

\textbf{A pair of representations at each depth.}

Write \(K_i=1+3^i M_2(\mathbb Z_3)\) and \(Z\) for the rational unit scalars. Thus \(H_0=Z K_1\). In this section use the finite quotient modulo \(K_{d+1}\), \(d\ge1\). Put 
\[
J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
    l(B)=\operatorname{tr}(JB),\qquad
    T=H_0\cap\mathbb Z_3[J]^\times .
\]
 The trace functional kills scalar matrices and its restriction modulo three to the trace-zero plane of symmetric matrices is zero. No nonzero nilpotent in \(M_2(\mathbb F_3)\) has zero \(l\), since a symmetric trace-zero matrix there has determinant the negative of a sum of two squares. The centralizer of \(J\) modulo three is the span of 1 and \(J\).

There are representations \(E_d^\pm\) on \(H_0\), trivial on \(Z\), of degree \(3^{d-1}\) with the following prescribed final-layer actions, with \(\omega=\exp(2\pi i/3)\) given by 
\begin{equation*}
E_d^\pm(1+3^d B)=\omega^{\pm l(B)}\,\mathrm{Id}.
\tag{11.8}
\end{equation*}
 Here are explicit inductions. On \(K_a\) with \(2a\ge d+1\) use the character 
\[
\phi^\pm(g)=\exp\left(\frac{\pm2\pi i\,\operatorname{tr}(J(g-1))}
                                                    {3^{d+1}}\right)
\]
 where the numerator of the additive pairing is reduced modulo \(3^{d+1}\). This character kills scalar units in its domain and is invariant under \(T\).

If \(d=2s-1\), take \(a=s\). Extend to \(TK_s\) by a character of \(T\) with the prescribed restriction and trivial on \(Z\). This is possible by extension of characters of a finite abelian group, since the two prescriptions agree on their intersection. Induce to \(H_0\). The index is \(3^{2(s-1)}\) since on layers one through \(s-1\) the centralizer has dimension two instead of four. This gives (11.8), as \(K_d\) is central in the quotient of \(H_0\).

If \(d=2s\), take \(a=s+1\). Let \(U\) be the inverse image in \(K_s\) of any hyperplane in the four-dimensional layer containing the span of 1 and \(J\). Then \([U,U]\) is killed by \(\phi^\pm\). Indeed the commutator there at depth \(2s\) is the matrix bracket, with pairing \(l([B,D])\) alternating and radical the span of 1 and \(J\) by cyclicity and nondegeneracy of the trace pairing. This hyperplane is isotropic. Extend to \(U\) trivially on its scalar part by passing to the abelianization. The extension is \(T\)-invariant. For \(t\in T\) and \(u=1+3^s B\), the commutator \(tut^{-1}u^{-1}\) lies in \(K_{s+1}\) and is 
\[
1+3^s(tBt^{-1}-B)\pmod{3^{2s+1}},
\]
 since \(t\) is scalar modulo three. Its \(l\)-value after subtracting identity is zero modulo \(3^{2s+1}\) since \(t\) centralizes \(J\). Extend to \(TU\) by the same abelian extension on \(T\) as before. Since \(T\cap K_s\subset U\), the index is \(3^{2(s-1)}\cdot3=3^{d-1}\). Induction again gives (11.8).

\textbf{Vanishing and the scalar indicator.}

Suppose \(g\) is scalar to exact depth \(j<d\), \(j\ge1\). Divide by a scalar and write \(g=1+3^j B\) with nonscalar leading matrix. Its discriminant condition makes that leading matrix scalar plus nonzero nilpotent modulo three. In particular it is outside the radical of the preceding pairing. Conjugate by \(1+3^{d-j}D\) for which \(l([D,B])\ne0\) modulo three. The commutator has nontrivial central action by (11.8). Each trace is therefore zero.

On \(H_0\) use 
\[
F_k=1+\sum_{d=1}^{k-1}(\operatorname{tr}E_d^+
                                       +\operatorname{tr}E_d^-).
\]
 At scalar depth at least \(k\) this is \(1+2\sum_{d<k,\ d\ge1}3^{d-1}=3^{k-1}\). At exact depth \(1\le j<k\) the earlier terms including 1 give \(3^{j-1}\). The pair at \(j\) contributes \(-3^{j-1}\) by (11.8) and the nonzero value of \(l\) on every nonzero nilpotent. Later terms vanish. Thus \(B_k=\operatorname{Ind}_{H_0}^H F_k\) gives (11.7) since the index is three and the condition is conjugation invariant. This includes \(B_1\).

\subsection{The ramified torus}

\textbf{Lemma 11.2.} Take \(T=\mathcal O^\times\) with \(\mathcal O=\mathbb Z_3[\pi]\), and \textbf{any} character \(\psi\) of the ramified units \(T\) trivial on rational units and on \(\mu_3\), with exact conductor \(\pi^{2n}\), \(n\ge2\). Here \(\pi=\sqrt{-3}\) and \(\omega=(-1+\pi)/2\). Write 
\[
\psi(1+\pi^{2n-1}j)=\omega^{e j},\qquad e\in\{1,-1\}.
\]
 The argument on the left is taken modulo \(\pi^{2n}\). We interpret the roots of unity on the right in the complex numbers, consistently throughout. Write \(H\) as in Lemma 11.1. On \(H\times T\) there are integral virtual characters \(J_0,J_{1,\psi}\) satisfying 
\begin{equation*}
J_0(g,\lambda)=6\,\mathbf1_{r\ne0},\qquad
           J_{1,\psi}(g,\lambda)=-r\pi(A-B),
\tag{11.9}
\end{equation*}
 where \(A=\psi(\lambda), B=A^{-1}\), on pairs satisfying 
\[
\lambda\equiv 1\pmod3,\qquad
   g\text{ has eigenvalues } x=s\omega^r\lambda,\ \bar x,\quad
                    s=\pm1,\quad r=0,1,-1 .
\]
 The first character uses the matrix modulo 27. The second uses the matrix modulo \(3^{n+1}\) and the generator modulo \(3^n\). We use the identification of \(\pi\) with \(\omega-\omega^{-1}\) also for the complex character values.

\textbf{Proof.} Put \(\mathcal O=\mathbb Z_3[\pi]\), let \(j\) be the conjugation operator and embed \(\mathcal A=\mathcal O+\mathcal O j\) into the matrix ring on the basis \(1,\pi\). Use 
\[
D_n=T(1+\pi^n\mathcal A),\qquad
             u+v j\longmapsto\psi(u)\quad(v\in\pi^n\mathcal O).
\]
 This is a character of \(D_n\) since the extra term in the multiplication part is divisible by \(\pi^{2n}\). Its kernel contains \(1+3^{n+1}M_2(\mathbb Z_3)\). Induce to \(\mathrm{GL}_2(\mathbb Z_3)\) and restrict to \(H\). Call the resulting character \(I\). For each of the four lines modulo three choose an adapted basis with this line last. The corresponding cosets in the induction can be represented in that basis by 
\[
(1+w j) j^a,\qquad
           w\in\pi\mathcal O/\pi^n\mathcal O,\qquad a=0,1 .
\]
 Indeed right division by a unit of \(T\) after interchanging the two parts if needed gives the displayed form by the unit criterion below. Two representatives with the same \(a\) differ by \(D_n\) on the right just when their parameters agree modulo \(\pi^n\). The other value of \(a\) gives conjugate angular values. In the basis \(1,\pi\) the matrices of \(\mathcal A\) have upper right entry divisible by three, with no other restriction. The matrix of \(a+b\pi+(c+d\pi)j\) has entries \(a+c,-3(b-d),b+d,a-c\) in row order. Thus its units \(\mathcal I\) are the stabilizer of one line modulo three, and \(9M_2(\mathbb Z_3)\subset3\mathcal A\). The determinant is \(u\bar u-v\bar v\), so exactly one part is a unit. The index is \(8\cdot3^{n-1}\).

Write \(l\) for the scalar depth of \(g\), meaning the largest \(l\) with \(g\) scalar modulo \(3^l\), starting with zero and allowing infinity. Write \(x=a_0+3^k t\pi\) with \(a_0\in\mathbb Z_3^\times\), \(t\in\mathbb Z_3^\times\) or \(k=\infty\) for rational \(x\). Then \(l\le k\) by the discriminant, and \(k=0\) precisely when \(r\ne0\). For \(1\le d\le n-2\) put 
\[
A_d=A^{3^{n-1-d}} .
\]
 We will prove 
\begin{equation*}
\begin{aligned}
 I(g)={}&e(-1)^{n-1}r\pi(A-B)
       -\sum_{d=1}^{n-2} B_d(g)(A_d-A_d^{-1})(A-B)\\
        &\qquad - B_{n-1}(g)+B_{n+1}(g),
 \end{aligned}
\tag{11.10}
\end{equation*}
 using (11.7). Consequently subtract the last three terms, including their signs, and multiply by \(e(-1)^n\) to obtain \(J_{1,\psi}\). All coefficients are integral. For \(n=2\) the sum is empty.

\textbf{Lines and cancellation in small depth.}

Suppose first \(l\) finite. The traceless part of \(3^{-l}(g-a_0)\) modulo three is a nonzero nilpotent, so has exactly one invariant line. In any adapted basis write \(g=u+v j\). For the invariant line the traceless matrix after dividing by \(3^l\) has form 
\[
\begin{pmatrix}f&3c\\ b&-f\end{pmatrix},
                   \quad 3\mid f,\quad b\in\mathbb Z_3^\times.
\]
 Here \(u=a_0+3^l(b-c)\pi/2\), \(v=3^l(f+(b+c)\pi/2)\). The equality \(f^2+3bc=-3^{2(k-l)+1}t^2\) (zero for \(k=\infty\)) gives \(c=-b\) modulo three for \(k=l\) and \(c=0\) modulo three for \(k>l\). Thus \(u-\bar u\) has \(\pi\)-order \(2l+1\). For \(k>l\) also \(v\) has order \(2l+1\). On every other line the upper right entry after division by \(3^l\) is a unit. For \(l\ge1\) the two orders are both \(2l-1\), using the same expressions with \(3c\) a unit. At \(l=0\) no other line can contribute since \(D_n\) preserves its distinguished line modulo three.

Here is the cancellation used when the two orders are equal to an odd number \(a\) with \(a\le2n-3\). Conjugating by \(1+w j\) preserves the leading term of \(v\) and the order of \(u-\bar u\), since \(w\) is divisible by \(\pi\). Thus if \(a<n\) the contributions are absent. Otherwise take \(b'=2n-1-a\), so \(2\le b'\le n-1\) and \(b'\) is even. In each group of three values of \(w\) differing by \(\pi^{b'}\) times a ternary digit the angular values sum to zero. To verify this, the multiplication part after conjugation is 
\[
u_w=u+\frac{w\bar w(u-\bar u)+v\bar w-w\bar v}{1-w\bar w}.
\]
 Changing \(w\) by \(\pi^{b'}j_0\) for an ordinary digit \(j_0\) changes the numerator of the correction modulo \(\pi^{2n}\) by \((v-\bar v)\pi^{b'}j_0\), with all terms involving an extra \(w\) vanishing. The denominator is one modulo \(\pi\) and its variation has order at least \(b'+1\). Since a is odd the new term runs through the entire last layer after division by the unit \(u_w\). This proves cancellation.

Thus for \(l\le n-2\) all other lines contribute zero, as does the invariant line if \(k>l\). In these cases with \(k>l\) the sum on the right of (11.10) vanishes too, since \(A_d=1\) when \(d<k\), \(1\le d\le n-2\). Indeed for \(k\ge1\) the angular part begins at \(\pi^{2k+1}\) and cubing moves it two digits deeper, modulo rational units.

\textbf{The optimal case in small depth.}

Let \(k=l\le n-2\). The matrix \((g-a_0)/3^l\) generates the full ramified order because its eigenvalue is \(t\pi\). Thus the lattice is a fractional ideal and we can take the adapted basis giving multiplication by \(x\). In this basis conjugating by \(1+w j\) gives a \(j\)-part of order \(2l+1+\operatorname{ord}_\pi(w)\) and multiplication part 
\[
u_w=x+\frac{w\bar w(x-\bar x)}{1-w\bar w}.
\]
 Use only \(w\) of order at least \(\max(1,n-2l-1)\). Put \(d_0=n-l-1\ge1\). For \(w\) of order \(a<d_0\) in this range vary \(w\) by \(\pi^{2d_0-a}j_0\). The shift depth is strictly greater than \(a\) and at most \(n-1\). The change of \(w\bar w\) in order \(2d_0\) runs through the full digit by the cross term, since \(a\) and \(2d_0-a\) have the same parity. The resulting change in \(u_w/x\) runs through the final angular digit at \(2d_0+2l+1=2n-1\). Thus these contributions vanish.

For the remaining \(w\) write \(w=\pi^{d_0}v_0\). All these \(w\) contribute. Modulo \(\pi^{2n}\) one gets 
\[
u_w/x\equiv 1+\pi^{2n-1}\,2(-1)^{n-1}(t/a_0)v_0^2 .
\]
 Here and in the next two formulas the coefficient of the last digit is read modulo three. Each value of \(v_0\) modulo \(\pi\) occurs \(3^l\) times. For \(q=2e(-1)^{n-1}t/a_0\) we have \(1+2\omega^q=q\pi\) with \(q\) represented by \(1,-1\). Adding the conjugate half gives \(3^l q\pi(A-B)\). If \(l\) is zero then \(2t/a_0=r\) modulo three since \(x=s\omega^r\lambda\) with primary \(\lambda\). This is the first term of (11.10).

If \(1\le l=k\), remove the rational scalar from \(x\). The angular part is \(1+3^l(t/a_0)\pi\). Raising it to \(3^{n-1-l}\) gives 
\[
1+\pi^{2n-1}(-1)^{n-1}(t/a_0)
                              \pmod{\pi^{2n}} .
\]
 Indeed for a principal unit of depth at least three only the linear term in the cube affects the next leading digit. Therefore \(A_l-A_l^{-1}=-q\pi\) because \(2=-1\) in the residue field. Terms with \(d<l\) vanish and \(B_d(g)=0\) for \(d>l\). This gives exactly the sum term of (11.10).

\textbf{The final depths.}

For \(l=n-1\) the other lines vanish by the small-depth cancellation. On the invariant line \(u-\bar u\) has order \(2n-1\) and \(v\) has at least that order. All \(3^{n-1}\) values of \(w\) contribute and the first angular value is a fixed nontrivial cubic root, since the correction in \(u_w\) is zero modulo \(\pi^{2n}\). With the conjugate half the answer is \(-3^{n-1}\).

For \(l=n\) the invariant line gives \(2\cdot3^{n-1}\) and each of the other three lines gives \(-3^{n-1}\) by the preceding last-digit calculation using order \(2l-1\). The total is again \(-3^{n-1}\). At \(l\ge n+1\) including scalar \(g\) all terms are one. This is exactly \(-B_{n-1}+B_{n+1}\), since the sum in (11.10) is zero for \(k\ge n-1\). This proves the theorem at every lattice depth, including matrices of zero discriminant.

For \(J_0\) use the same induction at \(n=2\) with trivial character, calling it \(I_0\). A nonscalar reduction has a unique invariant line. At \(r\ne0\) we have \(l=k=0\) and all six cosets on this line contribute by the optimal calculation. For \(r=0\) we have \(k>0\) and none contributes by the test on the \(j\)-part. For scalar reduction a conjugate of \(g\) belongs to \(D_2\) precisely when it is a rational unit scalar times \(1+3\mathcal A\). Indeed the multiplication part must be scalar modulo three. If \(l=1\) this requires the invariant line of the first nonscalar digit, giving six cosets. At \(l\ge2\) every line contributes. Thus \(I_0=6+18\mathbf1_{l\ge2}\) on scalar reduction, and we take \(J_0=I_0-2B_1-2B_2\). This proves both assertions.

\subsection{A power of two for the first direction}

Assume \(C\subseteq T\). Replace \(X\) by \(T\), the odd comparison by \(MT\) and use the hypotheses by cyclic change. For the desired difference \(1-\chi\) choose a character \(\alpha\) of the same cyclic three-group with \(\alpha^{-2}=\chi\), possible by odd order. The trivial difference requires nothing. Take \(\psi\) as in \S{}11.1 for \(\alpha\), taking the conductor index for \(n\) in Lemma 11.2 and write \(d=\alpha-\alpha^{-1}\). Then \(d\alpha^{-1}=1-\chi\).

Suppose first that the image at three is contained in a cyclic six, conjugated into signed lower unipotents. The matrix record maps to \(H\) of Lemma 11.1. Use \(\sigma\) for the character reading the common residual sign. Put \(A_0=\alpha,\ B_0=\alpha^{-1},\ d=A_0-B_0\), and write \(z\) for the unitary generator corresponding to \(\lambda\). Let \(Z_j(t)\) denote the power trace of a determinant-one pair of trace \(t\), so \(Z_0=2,\ Z_1=t,\ Z_j=tZ_{j-1}-Z_{j-2}\). For a positive integer \(j\) put \(\epsilon_j=0,1,-1\) according as \(j\) is 0, 1 or 2 modulo three. Use \(J_0,J_1\) of Lemma 11.2 pulled through the matrix of the curve and the generator record, writing \(J_1=J_{1,\psi}\).

At a good absolute degree-one error in the higher candidates the true arithmetic roots are \(s\omega^r\lambda\) and its conjugate. Here the same orientation as the generator record is chosen by the two distinct prime ideals, \(r=0,1,-1\), and \(s=\sigma\) on this Frobenius. The roots are also the actual characteristic roots in the three-adic field at three, away from the omitted primes. At zero trace in absolute degree one there is no discrepancy by split supersingular equality. Thus where any \(R_i\) is nonzero one has 
\begin{equation*}
\begin{aligned}
  4d\,Z_j(U)
   &=\sigma^j\left[
       (4-\epsilon_j^2 J_0)d\,(z^j+z^{-j})
               -2\epsilon_j J_1(z^j-z^{-j})\right].
 \end{aligned}
\tag{11.11}
\end{equation*}
 Indeed for \(3\nmid j\) the real combination of the two units is determined by \(\omega^{jr}+\omega^{-jr}=2-3\mathbf1_{r\ne0}\) and the difference is \(\epsilon_j r\pi\). Substitute (11.9). For \(3\mid j\) both units disappear. These are identities of traces at the indicated elements. They are unaffected by reversing both orientations.

For ordinary positive exponents use \S{}5.3 at the split prime. At odd nonsplit supersingular places, including three, Lemma 10.2 supplies the same unit for (11.9) and for the true Weil roots. At two \(d=0\) and \(z=z^{-1}\), so both sides vanish. Thus (11.11) multiplied by \(R_i\) holds everywhere by the recurrence, the split supersingular comparison and the agreement at monodromy and infinity.

Let \(T_j\) be the integral expression for \(4d C_j(U)\) there obtained by summing (11.11) at positive indices \(j,j-2,\ldots\) and adding \(4d\) at index zero if \(j\) is even. The coefficients on the right of (11.11) use only line inductions along cyclic towers. After separating the angular powers of \(z\), these coefficients factor through a finite congruence image of \(H\) together with finite abelian character groups. In the congruence image, removal of the common diagonal sign modulo three leaves a three-group, since the unipotent reduction and its congruence kernel are three-groups. The scalar sign splits off centrally. The finite product is therefore nilpotent, as is every subgroup, including the joint image. Its irreducibles are monomial, with subnormal inducing subgroups. Restore each angular power by restriction to its inducing field and the projection formula. Define the virtual expression 
\begin{equation*}
V=4d S_m-\sum_{i=5}^m T_{m-i}R_i .
\tag{11.12}
\end{equation*}
 Thus \(V=4dP_m\) on the full local groups by (5.3). The products of \(V\) with arbitrary ternary tests exist with all equations, since the only extra binary factor in a term with a candidate is \(U\). After projecting the coefficient lines only cyclic changes and the binary by ternary transfer are needed.

Multiply by \(\alpha^{-1}\). We have obtained the fourth power for \(1-\chi\). On cyclic-four components the sign alone gives Theorem J since a repeated residual root requires scalar reduction and hence \(r=0\). Applying (10.13) as in \S{}10.4 gives the eighth power on the original field. An integral B\'ezout combination with \S{}11.2 gives the equation for \(1-\chi\) without a multiplier. This applies to every character on the rotation group for \(K_n\).

\subsection{The cubic ramified at two}

First suppose the three-torsion action lies in the signed lower unipotent group modulo three. Take the two additive labels \(a,c\) and the sign \(\sigma\) from \S{}10.5, with \textbf{no normalization by \(\kappa\)}. Thus \(c\) is the upper-right entry divided by three after removing the scalar sign, modulo three. Use \(z\) for the unitary primary generator, \(\pi=\omega-\omega^{-1}\), \(d=\kappa-\kappa^{-1}\), and write \(\kappa=\omega^k\) with \(k\in\{0,1,-1\}\). On the record group define the integral virtual characters by 
\begin{equation*}
\begin{aligned}
    R_*&=(\omega^a-\omega^{-a})(\omega^c-\omega^{-c}),\\
    K_*&=2-\kappa-\kappa^{-1},\\
    H_*&=1+\delta-V,\qquad
    B_*=2(H_*-R_*-K_*)+R_*K_* .
 \end{aligned}
\tag{11.13}
\end{equation*}
 Here \(\delta,V\) are the sign and standard plane of the permutation of the nonzero two-torsion. The star labels are distinct from the recurrence terms \(R_i\). All coefficients are integral sums of line inductions on towers. In particular \(V\) is the restriction of the plane induced from a nontrivial cyclic-three line in the symmetric group on three letters.

At a retained degree-one discrepancy use \(u=\sigma\omega^r\) as in \S{}10.5. The discriminant computation gives \(ac=-r^2\) modulo three. Hence \(R_*=3r^2\) as ordinary integers. The other two values are \(K_*=3k^2\) and \(H_*=3\mathbf1_{r+k\ne0\bmod3}\) by reduction of the root at two. Thus 
\begin{equation*}
B_*=3rk.
\tag{11.14}
\end{equation*}
 Indeed if either label is zero the right and left are zero. Equal nonzero labels give \(-6+9=3\) and opposite nonzero labels give \(-12+9=-3\). In particular the last product in (11.13) is essential.

Let \(Z_j\) be the power-trace polynomial of a determinant-one plane, \(Z_0=2,Z_1=t\), with the usual recursion, and \(\epsilon_j=0,1,-1\) the signed residue modulo three. On the indicated elements, for \(j>0\), 
\begin{equation*}
2d Z_j(U)=
       \sigma^j\big[(2-\epsilon_j^2 R_*)d(z^j+z^{-j})
                           -\epsilon_j B_*(z^j-z^{-j})\big]=T_j.
\tag{11.15}
\end{equation*}
 This uses \(d=\pi k\), \(\pi^2=-3\). At \(d=0\) all these formulas are zero on the discrepancy set. The point is the \emph{integral} cost of multiplying by the difference of two cubic values.

\textbf{All places.}

We claim \((2d Z_j(U)-T_j)R_i=0\) on every local group. A nonzero first trace of \(R_i\) forces a discrepancy in at least one degree by the true recurrence. At ordinary elements the argument of (11.14) works literally on positive exponents by the prime-to-residue-characteristic matrices, since the ordinary discrepancy requires split residue prime. The split supersingular, monodromy and infinite cases agree already. At odd nonsplit supersingular places including three use Lemma 10.2. Its simultaneous unit reads the same sixth root on the true Weil pair and on the ternary matrix record, and gives (10.6) for parity at two. Thus it gives every premise of (11.14)--(11.15). As usual extend backwards on a Frobenius coset.

At two one cannot simply set \(d=0\). Instead apply the tests of \S{}5.2 to 
\[
(2d Z_j(U)-T_j)R_i,\qquad j=1,2,3 .
\]
 The polynomial degree of the multiplier is at most three. The expression has zero retained degree-one traces, also on towers. The tests therefore give all subnormal line multiplicities zero. The finite local joint image in this supersingular case is metabelian. The normalized binary group injects into the signed unipotents at three as in \S{}5.5, the odd comparison image is cyclic by cyclic since wild inertia is killed, and all auxiliary records are abelian or in \(S_3\). The candidates factor through the joint binary and odd image. Thus the three tested identities hold pointwise. To extend to every \(j\) on an element with nonzero \(R_i\) trace, note that \(z\) at two is a sign and \(T_j\) has the form 
\[
(\sigma z)^j (4d-2\epsilon_j^2 R_*d).
\]
 If \(d=0\) it vanishes. Otherwise \(R_*\) takes only \(0,3,-3\) on the whole group, and \(j=1\) already gives \(\operatorname{tr}U=(\sigma z)(2-R_*)\). Boundedness excludes \(-3\). For zero the pair is scalar, and for three it is \((\sigma z)\{\omega,\omega^{-1}\}\). In both cases all powers give exactly the formula. No identification of two-adic torsion with a Weil parameter at two has entered.

Summing over \(j=m-i,m-i-2,\ldots>0\) and adding \(2d\) for the zero index when appropriate now yields the substitution for \(2d C_{m-i}(U)R_i\). Insert it in (5.3). Since every coefficient is a sum of tower line inductions, after projection there is at most one extra \(U\) beside a candidate. Apply the all-place binary by ternary product, the ordinary Rankin theory and induction constants as in Theorem J. Multiplying the virtual expression by \(\kappa^{-1}\) gives \(2(1-\kappa)\). In this signed unipotent case we have actually obtained the square. For general images use (10.13) once more, obtaining the fourth power.

\textbf{A second multiplier.} In the setting of (11.13) put \(R=R_*/3\) and \(H=H_*/3\). For \(j\ge0\) put 
\[
F_j= (1-R)+R\big((1-H)\kappa^{-j}+H\kappa^j\big).
\]
 At an ordinary discrepancy with \(k\ne0\) these are precisely \(\omega^{jr}\). For nonzero \(r\) the two possibilities are \(-k\) when the two-torsion trace is even, and \(k\) otherwise. At odd nonsplit supersingular places the same conclusion holds by Lemma 10.2. Use 
\[
(1-\kappa)Z_j(U)=(1-\kappa)\sigma^j
                           (F_j z^j+F_{-j}z^{-j})
\]
 on the discrepancy, reading the formula also for negative subscripts of \(F\). At two use the degree-one test of the difference for \(j=1\) times each \(R_i\) as for (11.15), clearing nine. It gives pointwise equality. To justify using it for all \(j\), note that the reduction at three of the normalized finite binary action at two is signed unipotent, and every element after removing the sign has order one or three by injection. In the first case both \(a\) and \(c\) vanish. In the latter the normalized eigenvalues are distinct cubic roots and the discriminant has valuation one, so \(R=1\) (normalization changes it by a square unit). Also \(H\) is zero or one by definition. Thus \(F_j=F_1^j\), \(F_{-j}=F_1^{-j}\), and the first trace fixes all the power traces since the substituted pair has determinant one. This proves the displayed substitution at two as well. The same recurrence and analytic projection as above give the ninth power, since all coefficients after multiplication by nine are integral sums of tower line inductions.

\textbf{The quaternion case and the sign of the two-torsion permutation.}

Now suppose the three-image is contained in \(Q_8\). At a good absolute degree-one discrepancy the residual matrix at three is scalar because the two eigenvalues coincide and the image is of order prime to three. Its discriminant is divisible by nine. Therefore \(r=0\), and the two arithmetic roots are the primary generator and its conjugate times a common sign. The trace on two-torsion is odd if \(\kappa\ne1\). Write \(J=1+\delta-V\) for the character \(H_*\) of (11.13). In the full local parameter groups we have 
\begin{equation*}
(3-J)(1-\kappa)(S_m-P_m)=0 .
\tag{11.16}
\end{equation*}
 Indeed use the support argument of Lemma 9.3 for the joint record of \(\kappa\) and \(A[2]\), a subgroup of the product of an abelian group and \(S_3\). The two conditions \(\kappa\ne1\), \(J\ne3\) persist under generator powers. Hence a discrepancy in this set would require a good degree-one discrepancy there, impossible. At infinity the discrepancy is zero. This proof is valid for arbitrary odd solvable \(M\).

It suffices to supply \(J(1-\kappa)P_m\) to odd power. Indeed the complementary term in (11.16) uses the actual candidate, available against the test after cyclic change. Pass to the field of \(\delta\) when nontrivial. The weight \(J\) over the initial field is the induction of \(1-\beta\) from there, for a nontrivial cubic character of the alternating three restricted to the actual image. This is the identity \(1+\mathrm{sgn}-V=\operatorname{Ind}_{A_3}^{S_3}(1-\beta)\). When the sign is already trivial use \(J=2-\beta-\beta^{-1}\) directly. We thus have only to supply the product supported on simultaneous nontriviality of the mod-two permutation and \(\kappa\), with the indicated line differences. The sign step does not introduce any factor two.

\textbf{The finite fields for the remaining trace.}

Rename the sign field \(X\). Take \(P\) for the joint field of the matrix on four-torsion and the primary generator and its conjugate modulo four. Its group \(G\) has a normal two-group with quotient a subgroup of \(C_3\times C_3\), from the two-torsion and the primary generator modulo two. In particular every three-element has order dividing three. We may write an odd multiple of \(1_G\) as an integral combination of inductions of lines from subgroups of the form 
\[
J'=D\times Q
\]
 with \(D\) a two-group and \(Q\) cyclic of order one or three. In fact apply integral Brauer. For a three-elementary term its three-group embeds in the elementary abelian quotient and is abelian. If noncyclic use (11.2) in this factor, multiplying by its order and keeping the cyclic two-factor. This costs at most nine. The other elementary terms are already of the desired form.

Multiply by the required weights from (11.16). A contributing \(Q\) maps nontrivially to both cyclic threes. Let \(Y=P^{J'}\). Both binary and native ternary change to \(Y\) by alternating quartics and cyclic steps. To verify this particular use, use a normal series in \(G\) through the normal two-kernel with elementary factors. Pass down by successive intersections with the stabilizer times the normal layers as in \S{}4.1. On the binary layers the normal two-part \(D\) acts trivially on simple factors, leaving \(Q\). An effective nontrivial action is exactly the irreducible plane giving an alternating quartic. Above the binary layers the quotient is abelian. This argument also applies to every component after a further tower.

There are fresh self-dual candidates over \(Y\). Indeed \(D\) is subnormal in the normal two-kernel, so \(P^D\) is a tower over \(X\). The field \(M P^D\) has the true family by cyclic changes from \(M\) and is odd solvable Galois over \(Y\) by restriction to the two factors. This requires no change of a high candidate through a nonnormal quartic.

\textbf{Reading the scalar sign.}

Choose a generator of \(Q\). Its matrix on four-torsion satisfies \(T^2+T+1=0\) since \(T-I\) is invertible modulo two. A vector reducing to a nonzero vector together with its translate gives a basis. Thus the centralizer ring is the unramified quadratic ring \(\mathcal O_C/4\) acting by multiplication. Every matrix in \(J'\) belongs to this ring since \(D\) commutes with \(Q\). The two embeddings give two conjugate multiplicative eigenvalue characters modulo four. Choose the embedding giving a character \(b\) reducing to \(\kappa\) on \(Q\), possible by nontriviality on both cyclic threes. Then \(b\bmod 2=\kappa\) throughout \(J'\) since the other factor is a two-group.

Choose a complex character \(e\) of \((\mathcal O_C/4)^\times\) taking \(-1\) to \(-1\) by extension in a finite abelian group. On \(Y\) put 
\begin{equation*}
\nu=e(b/\lambda_4),\qquad W=\nu z+(\nu z)^{-1},
\tag{11.17}
\end{equation*}
 where \(\lambda_4\) is the generator modulo four. Here \(\nu\) has order at most two since the quotient is one modulo two. At every good degree-one discrepancy of a fresh candidate with \(\kappa\ne1\) we still have \(r=0\) by the quaternion hypothesis. The roots \(s\lambda,s\bar\lambda\) of the true matrix have distinct residues modulo two and so their reductions modulo four are determined individually by their residues and the polynomial. Hence \(b=s\lambda_4\) and \(\nu=s\).

We justify this same linear agreement locally under the weight. At any odd residue characteristic use the support principle with the abelian record \(b,\lambda_4,\bar\lambda_4,\kappa\). A generator power retains both the matching residue and the recorded sign. At an ordinary element we can also argue directly with its actual prime-to-\(p\) four- and three-torsion matrices since a discrepancy forces split \(p\). At split supersingular places there is no error. At odd nonsplit supersingular places the arithmetic trace is congruent to the proposed one modulo four by the powered record and local reciprocity as in Lemma 10.2. The image on two-torsion is a three-cycle, so the trace is odd. For even absolute exponent \(h\) the two possibilities are \(\pm p^{h/2}\) and for odd exponent at three they are \(\pm3^{(h+1)/2}\). Modulo four distinguishes the signs. The proposed trace also belongs to this list whenever it is odd, by the primary generator values. This also handles the possible empty sets of such elements.

At two apply the line tests of \S{}5.2 to \((1-\kappa)(U-W)R_i\) on \(Y\) with its fresh candidates. The normalized binary image injects at three into a quaternion group by the even absolute exponent. Thus the joint image with the abelian characters and the tame odd comparison is metabelian. The tests give literal equality. Monodromy and infinity agree already. This proves the linear substitution on every element as in (10.9), after multiplication by \(1-\kappa\).

Use (10.9) with the weights from (11.16) and the inducing line, pairing with the changed test. Project back by the Brauer formula and then by the permutation sign step. Together with (11.16) this supplies the desired odd power, at most \(3\cdot9=27\). Every change of a native test takes place only on the low-degree paths. Rank-one or binary summands are allowed by \S\S{}5.6--5.8. For arbitrary towers one can simply begin the entire argument anew over \(T\), with its genuine binary, odd top and restricted characters.

\textbf{General image.}

Use (10.15) of \S{}10.5 on the actual projective image, with all components. The four-letter components have signed unipotent image, the Klein components quaternion image. Supply the upper fields as in \S{}10.4. All component results permit an additional native line, in particular the weight in (10.15). Use the common power 27 and project. The direct boundary comparison of Theorem H gives the claimed orders. Thus 27 works uniformly and no character or field choices introduce an even multiplier.

\subsection{Combining the directions and recovering an individual power}

With \(C\) present the quotient for \(1-\kappa\) to powers four and twenty-seven is supplied by \S{}11.6. Take seven copies of the fourth power divided by one copy of the twenty-seventh power, also on the dual side. The exponent is one. Every Euler factor and epsilon exponent is the intended one, and finite meromorphic order is preserved. This gives a single quotient throughout. Any character of the subgroup of the two rotation groups extends to their direct product by extension of characters of finite abelian groups. Now telescope differences, using arbitrary native lines and \S{}11.5 in the remaining direction.

Without \(C\) the group over \(T\) has odd abelian rotation subgroup and an involution acting by inversion. Its non-linear irreducibles are the inductions of the nontrivial rotation lines, taken up to inversion. Indeed the two weights of any nonidentity orbit have distinct characters and the stabilizer is the rotation group. The dimension-zero lattice is consequently generated by \(1-c\) for the quadratic sign and inductions of differences \(1-\chi\) from the rotation group. Apply Corollary 9.2 and the preceding paragraph over \(TC\) with ordinary quadratic change. This proves the assertion for every \(T\). Theorem H gives the exterior orders of the ratios by comparison with ordinary products on the corresponding field. For the induced terms use the quadratic projection. This proves Theorem K.

\textbf{Corollary 11.3.} Let \(C\subset X\) and suppose 
\begin{equation*}
3\nmid [M:M\cap XB_n].
\tag{11.18}
\end{equation*}
 Then (10.2) has the exact equation to power \(d=[T(M\cap XB_n):T]\), with finite-order meromorphy and the stated exterior orders. In particular, retaining (11.18), the additional hypothesis (10.11) over \(T\) suffices for the single equation.

Over \(M\cap XB_n\) the remaining comparison then gives the \textbf{true} cusps in all degrees. Indeed on this cyclic tower from \(X\) use the restricted candidates. At good absolute degree one and nonzero trace a discrepancy would give a nontrivial odd root of unity of order dividing the remaining comparison degree in a quadratic field. This is impossible. Zero traces are covered by \S{}5.3 since \(C\) is present. The variance \(D_m^2\) has exact equation and zero first traces there. The positive norm argument of Proposition 9.1 with weight one proves equality at every place. Project its genuine Rankin product on \(T(M\cap XB_n)\) with the changed ternary test. The result in the initial right half-plane is the product over all characters of that relative abelian group. Multiply by the individual ratios of the original test to those twists, each just proved. This gives exactly the power in the statement, including all constants by the same projection. Boundary orders throughout follow from Theorem H. Under (11.18) we have the asserted power. Since \(d\) divides the odd degree \([M:X]\), the square assertion of \S{}10.4 gives the last conclusion. Without a coprime second multiplier the argument yields meromorphic continuation of the logarithmic derivative by division by \(d\), with no assertion that the resulting residues are integral.

\section{Other finite characters and the cost of interpolation}

In this section the hypotheses of \S{}5.2 remain in force. Each equation allows an additional unitary line native to the field of the test. We keep the exteriors and the translated Rankin convention of Theorem J for ternary tests, using Theorem H on each tower for individual orders.

\subsection{Ordered and exchanged roots}

\textbf{Proposition 12.1.} Use the field \(X\), the elliptic curve \(A\), genuine \(U\) and odd solvable comparison of \S{}5.2, and put \(X'=XC\) for the Eisenstein field \(C=\mathbb Q(\omega)\). Let \(\ell\ge5\) be \textbf{any} prime and let \(b\) be positive. Fix one prime over \(\ell\) in \(C\) and set \(R_b=\mathcal O_{C,\mathfrak l}/\ell^b\). Both the primary ideal generator \(\lambda\) and its conjugate are reduced at this same prime, giving records \(L,\bar L\) on \(X'\). Suppose the two roots on a finite record of \(A[\ell^b]\) are represented by one of the following.

\begin{itemize}
\item
  \textbf{Two lines.} There are two multiplicative characters \(a_1,a_2\) with values in \(R_b^\times\) giving the characteristic polynomial modulo \(\ell^b\) for every element. In particular a cyclic isogeny of degree \(\ell^b\) defined over \(X'\) gives this hypothesis, with no condition on its generator.
\item
  \textbf{Exchanged lines.} The image is contained in an \'etale quadratic Cartan normalizer modulo \(\ell^b\), split or unramified nonsplit. On the index-two Cartan subgroup take the two eigencharacters in \(R_b^\times\), permuted by the other coset, where the trace is zero. For a nonsplit Cartan take \(\ell\) inert in \(C\). For a split Cartan both kinds of prime are allowed. If the image lies inside the Cartan use the first case. For the exchanged alternative the actual matrix containment is part of the hypothesis.
\end{itemize}

Let \(\psi\) be any complex character of \(R_b^\times\) trivial on the reductions of \(\mu_6\), and set 
\begin{equation*}
\chi=\psi(L/\bar L).
\tag{12.1}
\end{equation*}
 For every positive \(m\), every tower \(Y\) of cyclic extensions from \(X'\), every native unitary ternary cusp \(\Theta\) and every native unitary line \(\xi\) there, the single quotient 
\begin{equation*}
\frac{\Lambda_Y(s,P_m\otimes\Theta\otimes\xi)}
            {\Lambda_Y(s,P_m\otimes\Theta\otimes\xi\chi_Y)}
\tag{12.2}
\end{equation*}
 has finite-order meromorphic continuation, the exact completed equation and both exterior unit properties with the ordinary translated Rankin proviso at \(m=2\). The numerator and denominator separately are not presumed meromorphic. In (12.2) one may also take the symmetric square of a geometrically independent curve with actual binary on \(Y\), with no proviso. There is \textbf{no restriction on either small image}. At an inert prime an isogeny already gives the unweighted theorem by Theorem J. The new scope includes split primes and unordered Cartan data.

The proof below explains why the \textbf{same b} suffices even for a cyclic isogeny, and why no factor two occurs in the exchanged case.

\textbf{Orientation by subtraction.}

The group of units is abelian and the six reductions are distinct. Choose a complex character \(e\) factoring through the residue field and giving inverse reduction on these six units. For a character \(q\) of the unit group let \(B(q)\) be the sum of the two lines \(q(a_i)\) in the first case and the quadratic induction of \(q(a_1)\) in the second. The latter has precisely that sum on the Cartan subgroup and zero trace off it. These are integral representations built by cyclic line induction. Write \(d=1-\chi\) and \(E_i=e(a_i/L)^j\) for any integer \(j\). Use \textbf{different} integral formulas in the two cases, with the ordered one in the first case. 
\begin{equation*}
\begin{aligned}
 H_j^{\mathrm{ord}}&= d E_1+(E_2-E_1)(1-\psi(a_2/\bar L)),\\
 H_j^{\mathrm{sym}}&= e(L)^{-j}
             \left(B(e^j)-\psi(\bar L)^{-1}B(e^j\psi)\right).
\end{aligned}
\tag{12.3}
\end{equation*}
 Write \(H_j\) for the applicable expression. These are integral virtual characters, including for negative \(j\). At good absolute degree-one discrepancies off the fixed omissions the true arithmetic roots are \(u\lambda,u^{-1}\bar\lambda\) for some sixth unit \(u\), by \S{}5.3. We claim 
\begin{equation*}
H_j=d\,u^j .
\tag{12.4}
\end{equation*}
 When the individual roots are known modulo \(\ell^b\), in the ordered formula the last parenthesis is zero if \(a_2=u^{-1}\bar L\), and \(d\) if \(a_2=u L\). It thus selects the correct \(E\). In the symmetric formula the summand for \(u^{-1}\bar L\) vanishes by the condition on \(\psi\), and the summand at \(uL\) gives \(u^j(1-\chi)\). If the zero-trace coset of the Cartan normalizer occurs, then \(L/\bar L=-u^{-2}\) and \(d=0\). The induced terms vanish there too. These calculations include the case \(d=0\) on a diagonal subgroup.

\textbf{Why full precision is valid.}

For two lines giving just the polynomial, one cannot assume individual matching over a nonreduced ring. Write \(x\),\(y\) for the actual integral roots. If they differ in the residue field, each recorded root \(a\) satisfies \((a-x)(a-y)\equiv 0\bmod\ell^b\), with one of the factors a unit. Thus both match individually in some order by the trace. If they coincide in the residue field then \(a_1,a_2\) have this same reduction. Hence \(E_1=E_2=u^j\). The possibly incorrect higher digits enter the ordered formula only multiplied by zero. This proves (12.4) at the exact isogeny depth.

For exchanged lines the matrix modulo \(\ell^b\) on the diagonal subgroup is diagonal over the unramified coefficient ring. Write the actual integral matrix in a lifted basis as 
\[
\begin{pmatrix}\tilde a_1&\ell^b v\\
                        \ell^b w&\tilde a_2\end{pmatrix}.
\]
 Its polynomial at \(\tilde a_1\) is divisible by \(\ell^{2b}\). Thus 
\begin{equation*}
v_\ell(\tilde a_1-x)+v_\ell(\tilde a_1-y)\ge 2b .
\tag{12.5}
\end{equation*}
 One term is at least \(b\), and the trace pairs the other root modulo \(\ell^b\). This proves the individual pairing needed by the symmetric formula. Only the arithmetic lattice matrix at the good place is used. The same argument works if the sum of the two off-diagonal valuations is at least \(2b-1\) and the two diagonal characters are available to depth \(b\). In particular no quadratic projection followed by a square root is required.

\textbf{The recurrence and the single product.}

For \(j>0\) let \(Z_j(t)\) be the determinant-one power trace polynomial, \(Z_0=2\). At discrepancy points (12.4) gives 
\begin{equation*}
d Z_j(U)=H_j z^j+H_{-j}z^{-j},
\tag{12.6}
\end{equation*}
 where \(z\) is the unitary primary line. We prove below that after multiplication by each \(D_i\) this is a full local identity for all \(j\). Since \(R_i=D_i-U D_{i-1}+D_{i-2}\), it also holds against \(R_i\). Thus in 
\begin{equation*}
d P_m=d S_m-\sum_{i=5}^m d C_{m-i}(U) R_i
\tag{12.7}
\end{equation*}
 replace each \(d C_k(U)\) by the sum of the right members of (12.6) for \(j=k,k-2,\ldots>0\), adding \(d\) at zero for even \(k\).

All resulting terms use only a candidate and at most one copy of \(U\) beside the ternary test, with the indicated character coefficients. Use quadratic projection for the \(B(q)\), cyclic changes, the all-place transfer of Kim--Shahidi for binary by ternary, and ordinary Rankin theory, exactly as in \S{}10.3. This also works upon restriction to any \(Y\), with every component and unitary summand included. The completed products, duals, conductors and epsilon factors therefore have precisely the exponents of (12.2). Projection with trace-compatible additive characters has trivial global product of induction constants. Apply Theorem H directly to the two products near one to read boundary orders and reflect. For the independent curve exclude a translated equality by passing to the two independent connected derived images as in \S{}2.3.

\textbf{Local proof.} We must show 
\begin{equation*}
\left(d Z_j(U)-H_j z^j-H_{-j}z^{-j}\right)D_i=0 .
\tag{12.8}
\end{equation*}
 Here \(D_i=S_i-P_i\) uses the actual restricted upper comparison of \S{}5.2. In particular the two root characters in (12.3) at their own residue characteristic are only finite records. The proof does not identify them with the local Weil roots there.

\textbf{What persists by powering.}

In the ordered case work on \(X'\) itself. In the exchanged case first consider elements on the index-two field \(Y\) of the two characters, using both lines individually. In either case write \(Y\) for the field of this calculation. It is reached by cyclic change and the candidates there are the actual restrictions, so (12.4) applies at absolute degree-one discrepancy primes. The records \(a_1,a_2,L,\bar L\) together are abelian on \(Y\). By Lemma 9.3, whenever \(D_i(g)\ne0\) at a finite place, the record of \(g\) is a generator power of a good degree-one record with discrepancy. If the exponent of that power is \(k\) and the corresponding unit is \(u\), put \(v=u^k\). Then for all integers \(j\) 
\begin{equation*}
H_j(g)=d(g)v^j .
\tag{12.9}
\end{equation*}
 Indeed in the ordered case the powered individual roots still match modulo \(\ell^b\) or both eigencharacters have the correct common reduction modulo \(\ell\). The latter is sufficient by (12.3). In the exchanged case the powered pair still matches individually. This proves (12.9) directly, even if the powered pair has now become equal modulo \(\ell\). It does not require that any prescribed \(k\) be prime to six. The same proof applies if additional abelian records, or any additional records satisfying the joint support criterion of Lemma 9.3, are retained.

On the other coset of the exchanged case the induced coefficients vanish. Any good degree-one discrepancy there has \(d=0\) by the zero trace modulo \(\ell^b\). Therefore the same holds on all elements there with \(D_i(g)\ne0\) by support on the abelian record of the quadratic sign and \(\chi\). This proves (12.8) off \(Y\). At a place splitting in \(Y\) one uses the two components of restriction. In general an element with positive quadratic sign belongs to the subgroup of the completion with the chosen prolongation.

\textbf{Ordinary and nonconductor places.}

On \(Y\), (12.8) for \(j=1\) at ordinary places is Lemma 10.1 with \(f=d\) and \(T=H_1 z+H_{-1}z^{-1}\). The good-place condition follows by (12.4). At nonzero discrepancy either \(d\) vanishes, killing all the \(H_j\) by (12.9), or the first trace equality gives the unordered determinant-one pair 
\[
v z(g),\quad v^{-1}z(g)^{-1} .
\]
 Thus (12.9) gives (12.8) for every \(j\). This covers ordinary places over \(\ell\) when \(\ell\) splits. Split supersingular places, infinity and nonzero monodromy already have \(D_i=0\).

At every nonsplit supersingular place away from \(\ell\), the ratio of the two local arithmetic generator characters belongs to \(\mu_6\) on every Weil element. For an inert prime the generator is unramified with a rational prime generator up to sign. At three it is a sixth unit times \((\sqrt{-3})^h\) at exponent \(h\), including the finite unit component. Its ratio to the conjugate has the asserted property. By reciprocity these algebraic values reduce to the recorded values away from \(\ell\). Thus \(d=0\). This argument includes \textbf{two and three}. Now use (12.9).

\textbf{The inert conductor prime.}

Let the residue characteristic be \(\ell\) inert in \(C\). For positive absolute exponent \(h\) on \(Y\), \(h\) is even and \(z\) is a sign. The alleged normalized trace \(v z+v^{-1}z^{-1}\) is in \(\{\pm1,\pm2\}\). The true one lies in this set or is zero.

In fact at a discrepancy the true one cannot be zero. If it were zero the actual projective matrix on \(A[3]\) would have order two, by its trace and nonzero determinant modulo three. This uses \(\ell\ne3\). The projective image over \(Y\) lies in \(A_4\). Pass to the preimage of the Klein four, a cyclic or trivial change containing the element locally. On that field the projective record is abelian. At a good absolute degree-one discrepancy the two residual eigenvalues at three coincide, so the projective order is one or three. In the Klein group it is therefore one. Support of the restricted candidate discrepancy from Lemma 9.3 rules out every nonidentity record. This proves the claim even with full initial three-image.

Consequently the permutation sign on two-torsion is positive. Indeed a nonzero odd arithmetic trace gives a three-cycle, and the two extremal traces give scalar matrices by the finite normalized supersingular image. First pass to this sign field if necessary. On it add the full four-torsion and both primary residues modulo four to the records in (12.9). The joint group is abelian by nilpotent, since the four-torsion kernel modulo two is abelian and the residual permutation image cyclic of order at most three. At the good discrepancy given by support, power the two arithmetic roots using the \textbf{same k} as in (12.9). Their reductions modulo four have the form predicted by \(v\) and the two primary generator records. Thus the arithmetic trace agrees with \(\ell^{h/2}(v z+v^{-1} z^{-1})\) modulo four, by the prime-to-\(\ell\) comparison at two. This distinguishes the signs except for the two extreme values. There the actual four-torsion matrix is scalar, and subtracting the scalar from the powered good matrix before dividing by four gives both root congruences individually as in Lemma 10.2. Thus both signs are determined. This verifies (12.8) on the element by (12.9).

Every positive-exponent argument extends to all exponents by the trace recurrence. This completes the proof of the local lemma and thus of (12.2). If \(X'\ne X\) one may induce the entire weight to \(X\), including any extra line on \(X'\), using the native test from \(X\) or any tower from \(X\) with all components. This assertion does not divide an induction by two.

\subsection{The angular ratio at two}

Assume \(C\subset X\). Write \(\lambda\) for the arithmetic generator character adjusted by \(\kappa^{-1}\) as in \S{}5.3, pulled to \(X\) by ideal norm to \(C\). Its good values are one modulo two, and \(|\lambda(v)|^2=q_v\). The corresponding unitary Hecke character is \(z\). For each \(a\ge3\) take the finite records 
\begin{equation*}
\rho_{A,2^a},\qquad \lambda,\bar\lambda\bmod 2^a,\qquad
                 \eta_a=(\lambda/\bar\lambda)^2\bmod 2^a .
\tag{12.10}
\end{equation*}
 The last takes values in the finite group of residue units, not necessarily in a complex line until composed with a character. They are Galois records by the torsion action and ray class reciprocity. The two generator records have two-power order by adjustment. First assume the permutation sign on the two-torsion is trivial. Write \(P/X\) for the joint record field and \(G\) for its group. It has normal two-kernel and quotient trivial or cyclic three. At the retained primes the two generator residues multiply to the determinant. This holds on \(G\) by Chebotarev.

Take \(g\in G\) with \(\eta_a(g)\ne1\), \(J=\langle g\rangle\), \(Y=P^J\). Let \(I\) be the integral virtual character of \(J\) equal to \(|J|\) on generators and zero elsewhere. It exists by subgroup inclusion-exclusion, since \(|J|\) times each subgroup indicator is a multiple of a permutation character. Over \(Y\) there are genuine self-dual comparison cusps \(S_i\) in every positive degree with \(S_1=U|_Y\), \(S_0=1\). Put \(R_i=S_i-U S_{i-1}+S_{i-2}\) on \(Y\), suppressing restrictions. There is a sum \(W\) of two characters of \(Y\), or the zero virtual representation, such that on every local parameter group 
\begin{equation*}
I(U-W)R_i=0\qquad(i\ge5).
\tag{12.11}
\end{equation*}
 Thus \(I\) times each true symmetric degree has an expression using one candidate against at most \textbf{one copy of U}. Here the placement of \(I\) is essential. No statement on the omitted elements is required.

The Sylow two \(J_2\) of \(J\) lies inside the normal two-kernel and is subnormal in \(G\). The field \(P^{J_2}\) is a cyclic tower over \(X\). All true powers are available after adjoining \(M\) to that tower. The extension \(M P^{J_2}/Y\) is odd Galois, with group embedding into the product of \(\operatorname{Gal}(M/X)\) and a cyclic group of order dividing three. The true binary changes to \(Y\) by \S{}11.6, since the group \(G\) has normal two-kernel with elementary abelian three-quotient. Low rank change applies to an arbitrary native ternary test on \(X\) as well. The odd descent construction of \S{}5.2 now gives the stated comparison cusps, including their true low degrees. These are fresh candidates. A change of the original high candidates through the nonnormal part of \(Y/X\) is unnecessary.

\textbf{Uniqueness of orientation and sign.}

Consider the six possible units \(u\) in the congruence 
\begin{equation*}
u\lambda(g)+u^{-1}\bar\lambda(g)
                                =\operatorname{tr}\rho_{A,2^a}(g)
                              \pmod{2^a\mathcal O_C}.
\tag{12.12}
\end{equation*}
 Two distinct solutions \(u\),\(v\) give 
\[
(u-v)(\lambda(g)-(uv)^{-1}\bar\lambda(g))=0
                                       \pmod {2^a}.
\]
 The first factor has valuation at most one since distinct sixth roots reduce differently modulo two except for an opposite pair. The adjusted generator is a unit. Thus the ratio of the generator residues is congruent to \((uv)^{-1}\) modulo \(2^{a-1}\). Its reduction modulo two is one, so \(uv=\pm1\). Squaring forces \(\eta_a(g)=1\), a contradiction. This works even in the opposite-sign case, by the extra two on squaring.

If a solution exists, it powers to a solution for \(g^j\) by the quadratic trace recurrence and the common determinant. At \(j=|J|\) the congruence becomes \(u^j+u^{-j}=2\) modulo \(2^a\), forcing \(u^j=1\) since the other possible sums are \(-2,1,-1\). Thus \(u\) specifies a genuine complex line \(\nu\) of \(J\) with \(\nu(g)=u\). Every generator has this same powered prescription by uniqueness, since its \(\eta_a\) remains nontrivial. If there is no solution then no generator can have one, by powering back.

In the first case take \(W=\nu z+\nu^{-1}z^{-1}\) on \(Y\). In the second case take \(W=0\). At every good absolute degree-one prime of \(Y\) outside fixed omissions, where the \(J\)-Frobenius generates \(J\), a discrepancy in any symmetric candidate at nonzero elliptic trace forces the Eisenstein field by the simple monomial argument. Its true roots are a sixth unit times the adjusted primary generator and the conjugate, using the orientation given by the norm to \(C\). They therefore give (12.12), so the true trace is precisely \(W\) there. At zero trace the prime splits in \(C\) by absolute degree one, and all candidates are already true there by the split supersingular comparison of \S{}5.3. This proves zero first trace of (12.11) at all the required places.

\textbf{Local identity.}

Apply the phase and subnormal line tests of \S{}5.2 to (12.11) and also to its product by \(U\). The multiplier has degree at most two in \(U\), all other coefficients are lines, and all absolute degree-one traces vanish after every cyclic change. This gives the good power traces and the local line tests.

Ordinary at positive absolute exponent works by exactly the same powering and congruence, using the actual prime-to-\(p\) matrices at ordinary elements. Here \(p\) is split in \(C\) whenever a discrepancy occurs, so is distinct from two and three. The generator character evaluates on the norm of this element by the corresponding power, with the same orientation. Split supersingular places agree as in \S{}5.3 and the multiplicative and infinite cases already agree. Our weights are supported where \(\eta_a\ne1\). At each of the nonsplit odd supersingular places \(\eta_a\) is identically one. Indeed the adjusted arithmetic local generator at an inert prime is rational up to sign. At three it is \((\sqrt{-3})^h\) times a sign, since its reduction at two is one, as in Lemma 10.2. Its ratio to its conjugate thus has square one. All the weighted assertions are automatic there. At two use the two moments and the fibre argument of \S{}5.5 on the even-exponent group. All coefficient records on \(Y\) are now abelian, and the odd comparison is tame there. This proves (12.11).

\textbf{Allow every odd coordinate on a cyclic group.}

Write \(J=J_2\times J_3\) cyclic, with \(|J_3|\) one or three. Suppose \(\eta_a\) is nontrivial on \(J_2\). In place of \(I\) there take 
\[
I_2=|J_2|\mathbf1_{\mathrm{gen}(J_2)}
\]
 inflated along \(J\to J_2\). It is integral by the cyclic two-group formula. A single choice of \(W\) suffices for this enlarged selector. Indeed for any generator \(h\) of \(J_2\), if (12.12) has no solution then none can occur over a generator of \(J\), by taking the odd power projecting to a generator of \(J_2\). If there is a solution above a generator of \(J\), use its character on \(J\) just found. It supplies every required value by taking powers, since the required elements are a generator of \(J\) or a generator of \(J_2\). If solutions occur only for generators of \(J_2\), extend the character found on \(J_2\) trivially through the other factor. Where there is no solution any value works, because at the relevant ordinary elements the symmetric candidates already agree. The proof of (12.11) therefore gives the same assertion with \(I_2\) throughout.

For each \(m\) we can thus use the expression 
\begin{equation*}
I_2 P_m= I_2\left(S_m-\sum_{i=5}^m C_{m-i}(W)R_i\right)
\tag{12.13}
\end{equation*}
 by division by the linear polynomial. Take arbitrary line twists on these cyclic fields. The right side admits the exact analytic comparison against the ternary test because the largest extra factor alongside a candidate is \(U\) times that test, available by Kim--Shahidi. Use the true ternary change over each field by the binary-kernel and cyclic-three case of \S{}11.6, with isobaric summands allowed. The coefficient lines use \(z\), its inverse and ordinary finite characters.

For \(\chi\) through \(\eta_a\) we obtain the product with weight \(2^b(1-\chi)\), where \(2^b\) is the two-part of \(|G|\). Apply \textbf{integral Brauer} to one on \(G\). Each elementary subgroup \(B\) splits as \(P\times Q\) where \(P\) is a two-group and \(Q\) a cyclic subgroup of order one or three, since the three-part of \(G\) has order at most three. Apply (11.2). Multiply by the restricted \(1-\chi\) and the corresponding Brauer line. Terms with \(\chi\) trivial on \(J'\) vanish because \(\chi\) has order a power of two. Every remaining term uses the enlarged selector just constructed on the cyclic group \(J'\times Q\). Clear (11.2) with the common \(2^b\). Inducing back to \(G\) gives precisely \(2^b(1-\chi)\). Apply the parameter identity after restriction to \(T\), using each Mackey component, actual cyclic change of the candidates over the corresponding composita and the rank-three test change via the residual group (which on restriction is a subgroup of \(G\)). The resulting coefficient is one multiple of the entire desired virtual parameter. All global induction constants cancel in the equations.

\textbf{General sign.} Write \(\delta\) for the permutation sign. Twice \((1-\delta)P_m\) has its equation against every ternary. Use (10.13) on the projective three-action. On every component with fresh candidates as in \S{}10.4 the three-image lies in a cyclic six or four. Use the linear polynomial of Lemma 10.3 with the weight \(1-\delta\). In fact the weight retains only transpositions at two, so the even row of the proof applies at degree one and the relevant ordinary elements. At odd supersingular primes use the same row by Lemma 10.2. At two the metabelian tests of Lemma 10.3 still apply with the additional line. Thus the weighted (10.9) and projection prove the claim.

For any \(\alpha\) through \(\eta_a\) we have that \((1+\delta)(1-\alpha)\) is induced from \(1-\alpha\) over the sign quadratic if nontrivial. There the trivial-sign argument gives the desired analytic conclusion for a power of two of this weight, and if the sign was trivial use that argument directly. The preceding paragraph supplies twice \((1-\delta)(1-\alpha)\) by taking a difference of line twists. Adding with common powers gives 
\begin{equation*}
2^u(1-\alpha)P_m
\tag{12.14}
\end{equation*}
 against the test, for some \(u\) independent of \(T\), the additional line and the test. One may take \(u=1+\max(1,b_2)\) where \(2^{b_2}\) is the two-part in the trivial-sign argument over the sign field. For the weight \(1-\delta\) itself one can use \(u=1\). The abelian characters obtained by varying \(a\) have unbounded orders even over any fixed finite extension. Over \(C\) the adjusted primary generator of any fixed split prime distinct from two and three has ratio to its conjugate of infinite order, by the different principal ideals. If the square ratio had bounded orders modulo every \(2^a\), a fixed positive power would be one in all reductions and hence in \(C\), impossible. On any extension take a power coming from a prime above that same prime. Finite character duality supplies the corresponding complex lines. Thus the theorem compares infinitely many distinct twists, while leaving continuation of an individual unpowered product open.

Without a sign hypothesis the single quotient for \(\beta\) through the odd rotations in Theorem K gives, by two applications, the unpowered quotient 
\[
\frac{L(\xi)L(\xi\alpha\beta)}
                           {L(\xi\alpha)L(\xi\beta)}
\]
 for \(\alpha\) through \(\eta_a\) or equal to \(\delta\), where \(L(\xi)\) denotes (10.2). In the setting of Corollary 11.3 even the single ratio for \(\alpha\) follows by combining (12.14) with the odd power of the two products. On a field missing \(C\) use the induced weights from the quadratic as in Proposition 12.1.

\subsection{Removing the two-power}

\textbf{Proposition 12.2.} Take \(X\) containing \(C=\mathbb Q(\omega)\), the true binary \(U\) on \(X\) and genuine powers over an odd solvable comparison \(M\) as in \S{}5.2. Suppose the image on \(A[3]\) over \(X\) \textbf{does not contain \(Q_8\)}. There is no condition on \(A[2]\), on ramification of the native test or on the placement of \(M\). Let \(\lambda_2\) be the primary generator adjusted by \(\kappa^{-1}\) to be one modulo two in the arithmetic normalization. At any \(b\ge3\) take any character \(\chi\) of 
\begin{equation*}
(\lambda_2/\bar\lambda_2)^2\bmod 2^b .
\tag{12.15}
\end{equation*}
 For every positive \(m\) on \(X\) and every cyclic tower, all native unitary ternary cusps and all native unitary lines the single quotient (12.2) for \(\chi\) has the analytic conclusions of Proposition 12.1, including the independent geometric second power. The conclusion here is single-valued meromorphy. No entireness in the strip is inferred. It holds for the subgroup generated by these characters and \textbf{both} odd directions of Theorem K simultaneously. When \(C\) is absent use this result on \(XC\) under the condition there, with the corresponding induced weights.

\textbf{Integral isolation of the two cases.}

Write \(\sigma\) for the sign at three from \S{}10.4. The group is contained in a cyclic six or four. At good absolute degree-one discrepancies, the arithmetic roots are 
\[
u\lambda_2,\quad u^{-1}\bar\lambda_2,\qquad
                       u=\sigma\omega^r .
\]
 Write \(J=1+\delta-V\) on the permutation of the nonzero two-torsion as in \S{}5.4. This is three at the three-cycles and zero elsewhere. We prove the equation for an \textbf{odd} multiple of \((1-\chi)P_m\). For the part with coefficient \(3-J\) use the linear pair \(\sigma z_2,\sigma z_2^{-1}\) with \(z_2\) the unitary adjusted generator. Indeed at a discrepancy where \(3-J\) is nonzero, trace is even in arithmetic units, forcing \(r=0\). This gives the substitution at ordinary places on positive exponents by the same computation with the prime-to-residue-characteristic actions. At odd supersingular places (12.15) is trivial by \S{}12.2, so the desired expression is zero. At two use the line tests of \S{}5.2 for 
\[
(3-J)\big(U-\sigma(z_2+z_2^{-1})\big)R_i.
\]
 Every good first trace vanishes also on cyclic restrictions. The normalized binary dyadic image is abelian by the even exponent and injection into the cyclic residual three-group, as in \S{}5.5. The odd comparison is tame, hence metabelian. The remaining records are abelian or in \(S_3\), and candidates factor through the binary and odd comparison images. The joint group is metabelian, so the subnormal line tests give the identity elementwise. This proves the weighted substitution in (12.7), with \(3-J\) and \(1-\chi\) throughout. \(J\) itself uses only cyclic line projection. All needed changed Rankin arguments are available as in \S{}10.3.

For the \(J\) part pass to the sign field of the two-permutation by 
\[
J=\operatorname{Ind}_{A_3}^{S_3}(1-\beta)
\]
 with \(\beta\) a nontrivial cubic line. If the sign is already trivial write \(J=2-\beta-\beta^{-1}\) directly. Thus on the new field, still denoted \(X\), the weight includes \(1-\beta\) or its inverse version. It vanishes unless the matrix on two-torsion is a three-cycle. This first step avoids requiring a change of high candidates to a nonnormal cubic.

\textbf{Commuting matrices and odd induction cost.}

Take the joint field \(P\) on \(X\) of \(A[2^b]\) and the two adjusted generator records modulo \(2^b\). Its group has a normal two-group with quotient trivial or cyclic three, since the adjusted generators are one modulo two. In integral Brauer induction of its unit, every elementary subgroup is of the form \(D\times Q\) with \(D\) a two-group and \(Q\) cyclic of order one or three. There is \textbf{no} multiplier in this step. After multiplying by the additional weight involving the permutation retain only \(Q\) of order three acting as a three-cycle.

Write \(Y=P^{D\times Q}\). \(U\) and the native ternary have true change to \(Y\) by alternating quartic and cyclic changes, as in \S{}11.6. The field \(P^D\) is a cyclic tower over \(X\) since \(D\) is subnormal in the two-kernel. The compositum \(M P^D\) is odd solvable Galois over \(Y\) by the two restrictions, after the earlier quadratic base change of \(M\) if needed. Thus every required upper power is available and \(Y\) has fresh candidates. The character \(\sigma\) remains valid for ordinary discrepancies of these candidates by the residual argument.

A generator of \(Q\) has matrix \(T\) with \(T^2+T+1=0\bmod2^b\) since \(T-I\) is invertible. A cyclic vector and its translate form a basis over the residue ring. The centralizer is the unramified quadratic ring \(\mathcal O_C/2^b\), by the image of the cyclic vector. Thus all matrices of \(D\times Q\) act by multiplication, with the two eigencharacters \(a_1,a_2\) individually defined over this subgroup. At a good discrepancy the true arithmetic roots reduce individually to the two recorded values, by the diagonal lift and valuation argument (12.5), valid also in this unramified binary ring. On the active classes this follows already from distinctness modulo two.

\textbf{Removing the orientation.}

Write \(\chi=\psi(L/\bar L)\) where \(L,\bar L\) are the adjusted generator residues and \(\psi\) is a character of the ring units trivial on sixth roots. Indeed extend the character on the square-ratio subgroup to the principal units, take its square, and extend trivially across the cubic factor. Let \(e\) be the inverse reduction of the nonzero binary residue to \(\mu_3\). In (12.3) take the \textbf{ordered} expression, using 
\[
E_i=\sigma^j e(a_i/L)^j .
\]
 The sign is inserted because reduction modulo two loses it. The proof of (12.4) gives \(H_j=(1-\chi)u^j\) on every retained good discrepancy with \(\beta\ne1\). It holds for every integer \(j\).

The resulting (12.6) against \(R_i\), with \(z_2\) in place of \(z\) and the weight \(1-\beta\), holds on all local groups. At ordinary positive exponents the same variables are actual prime-to-\(p\) records and the preceding calculation applies directly. At the remaining odd supersingular places \(\chi=1\). In the ordered formula the other term also vanishes on the weighted discrepancy there. By the abelian support argument of (12.9) on \(Y\) the joint records of \(a_i,L,\bar L,\sigma,\beta\) at any error are generator powers of corresponding good records. Thus at each new element with \(\beta\ne1\) one has \(H_j=(1-\chi)v^j\) simultaneously with a single powered unit \(v\). This uses just the records, including the sign, without identifying any same-prime matrices.

At two apply the line tests to the identity for \(j=1\) multiplied by \(R_i(1-\beta)\). As for the complementary part the binary image is abelian, the odd upper group locally tame and all other records abelian on \(Y\). This gives literal equality by metabelianity. Where \(R_i\ne0\) at least one \(D_k\ne0\), so the preceding support argument still gives the simultaneous \(v\). When both weights are active the first trace now determines the entire determinant-one pair and hence every power trace. On inactive elements all weighted terms vanish. This proves the local identities, extending positive exponents by recurrence.

Use (12.7) with the extra weight, the additional inducing lines and the true binary by ternary transfers. Project integrally. Together with the complementary part we obtain the \textbf{third power} of the desired quotient without a nilpotence or sign-field condition. The power of two is supplied independently by \S{}12.2. B\'ezout on the genuine powers gives the single quotient with its actual epsilon factors. All operations can be made anew on each cyclic tower of the original base because the residual hypothesis and upper family persist. The direct boundary comparison is Theorem H. Finally telescope the quotients with extra native lines using Theorem K. For infinite depth the orders of (12.15) are unbounded by the different valuations of the primary generator and conjugate at any fixed split prime, as in \S{}12.2.

\subsection{Level four and a field symmetry}

Assume \(X\) contains \(C\), a primitive fourth root \(i\) and all the two-torsion. The square of (10.2) is already covered by \S{}10.4. We give a more precise formula.

Choose a basis and write 
\[
\rho_{A,4}=1+2\begin{pmatrix}a&b\\c&d\end{pmatrix}
                               \pmod4 .
\]
 Here \(c\) denotes a bit, not the Eisenstein character. The entries are additive binary characters, with \(d=a\) by determinant one modulo four. Write \(\lambda\) for the adjusted primary generator of \S{}12.2. Its reduction modulo four has the form \(1+2e\) with \(e\) in the \textbf{binary prime field}. Indeed the determinant equals \(\lambda\bar\lambda\) and is one modulo four, so \(e\) has trace zero from the field of four elements. It too is an additive binary character.

At a good place of absolute degree one, \(p>3\), where a symmetric candidate differs, the original elliptic roots have the form \(s\lambda,s\bar\lambda\) in arithmetic normalization with \(s=\pm1\) by \S{}5.3. At zero trace there is no discrepancy by the split supersingular comparison. For the corresponding Frobenius matrix \(R\) on the two-adic lattice use the determinant of \((R-1)/2\). The two eigenvalues after this operation reduce to the \textbf{same} bit, \(e\) for positive \(s\) and \(1+e\) for negative \(s\). Thus 
\begin{equation*}
\det((R-1)/2)\bmod2=a+bc,\qquad
                              s=(-1)^{e+a+bc}.
\tag{12.16}
\end{equation*}
 There is no division of a residue matrix known only modulo two. The matrix modulo four determines exactly this determinant modulo two. For ordinary places with discrepancy on an element of positive absolute exponent, the same calculation applies with its prime-to-\(p\) matrix and the generator to that exponent as in \S{}5.3.

Let \(L=(-1)^{e+a}\), \(B=(-1)^b\) and \(D=(-1)^c\) as genuine quadratic or trivial Hecke characters. In notation for traces, 
\begin{equation*}
2s=L(1+B+D-BD).
\tag{12.17}
\end{equation*}
 If \(b\) and \(c\) are linearly dependent on the actual group then \(bc\) is itself additive and \(s\) is one line. The sufficient condition is that such a basis exists. In particular an invariant cyclic subgroup of order four makes one of \(b\),\(c\) identically zero in an adapted basis. Without that condition one can always pass to the kernel of \(B\).

\textbf{Removing high terms integrally.}

Let \(w=z+z^{-1}\) be the adjusted unitary angular pair over \(X\). For any nonnegative integer \(j\), on discrepancy points the quantity \(2(sw)^j\) is represented by \(2w^j\) for even \(j\) and \(L(1+B+D-BD)w^j\) for odd \(j\). For a polynomial \(P\) with integer coefficients denote by \(T(P)\) the corresponding linear combination of these expressions. With the linear condition use single powers instead throughout, including in the definition of \(T\). Write \(n\) for the chosen multiplier, two or one.

We claim, the full local identities 
\begin{equation*}
\big(n C_j(U)-T(C_j)\big)R_i=0\qquad(j\ge0,\ i\ge5).
\tag{12.18}
\end{equation*}
 At ordinary elements, split supersingular primes, infinity and monodromy the proof is already given. For the remaining primes use first only the test 
\[
(n U-T(C_1))R_i
\]
 and its product with \(U\). They have zero absolute degree-one first traces by (12.16), are genuine with all line twists and have degree at most two in the multiplier. Thus all subnormal local line tests hold by \S{}5.2. At two apply the two moments of \S{}5.5 as in \S{}12.2. Here all the two-torsion is already rational and there is a primitive fourth root of unity. At an odd supersingular place in question \(h\) is even, since the inert residue degree is even and at three the norm is one modulo four. Trace zero is excluded by the determinant congruence for a matrix equal to identity modulo two. Odd trace is impossible. The actual matrix is therefore scalar with eigenvalue \(\pm p^{h/2}\) and the adjusted arithmetic generator is also \(\pm p^{h/2}\). The determinant calculation (12.16) gives exactly their relative sign. This part uses no residual hypothesis at three.

Consequently at every element where \(R_i\) has nonzero trace one has \(x=(-1)^{e+a+bc}w\), since the right side of (12.17) evaluates to twice that sign irrespective of whether the element has ordinary slopes. This proves (12.18) by evaluating the polynomial, without invoking a high-degree test. The binary recurrence gives 
\begin{equation*}
n P_m=n S_m-\sum_{i=5}^m T(C_{m-i})R_i .
\tag{12.19}
\end{equation*}
 The right side admits ordinary Rankin products with any ternary test, since alongside a single candidate the only extra binary required is \(U\). The coefficients split as integral sums of lines. The boundary orders follow by Theorem H, and the independent curve assertion by the endomorphism test of \S{}2.3.

For a character \(B_0\) among \(B,D,BD\), both \((1+B_0)s\) and \((1-B_0)s\) are integral sums of lines. Indeed multiply (12.17) by \(1\pm B_0\) and collect terms before dividing by two. Thus (12.19) with \(n\) replaced by either \(1\pm B_0\) holds with integral coefficients. This gives the \textbf{single} ratio and the product for twists differing by any of these three characters. When the two bits are independent the four coefficients of the sign function on their plane are \(1/2,1/2,1/2,-1/2\). This explains the denominator in this particular interpolation, without claiming it is necessary for continuation.

For an arbitrary starting field adjoin the two-torsion field by cyclic steps (degree at most six), then \(C\) and \(i\), and finally the quadratic for \(B\) if needed. True binary change is by cyclic steps, and upper comparison by compositum with the original \(M\). This proves a degree bound of 48 for obtaining single products on a tower. Nothing here justifies extraction of a root downstairs.

\textbf{Symmetry.} Retain the assumptions that \(X\) contains \(C\), a primitive fourth root \(i\) and the full two-torsion of \(A\). Assume the odd comparison \(M/X\) is abelian, and let a finite group \(J\) of field automorphisms of \(M\) preserve \(X\). Assume \(A\) and the unitary ternary test \(\Theta\) on \(X\) have local families invariant under \(J\), allowing transport of places. It suffices that \(A\) be preserved up to isogeny and \(\Theta\) be invariant up to isomorphism. Suppose every nontrivial character of \(\operatorname{Gal}(M/X)\) has even orbit size under \(J\). Then in every positive degree the \textbf{single} completed product for \(P_m\otimes\Theta\) is meromorphic of finite order, with the exact equation and the two exterior unit properties except for the ordinary rank-three possible poles for \(m=2\). The test may include any invariant native line. In particular one may take an involution acting by inversion on the odd comparison group. There is no requirement that the off-diagonal bits in (12.16) be dependent, or any hypothesis at three.

One can also take the true second symmetric power of an independent non-CM curve with binary modularity on \(X\) whose adjoint data are preserved by the symmetry. In that case there are no exterior exceptions. The theorem applies afresh after cyclic changes when the test remains a cusp and the symmetry and orbit hypotheses hold on the resulting compositum. For a reducible change use the same argument for the invariant isobaric sum, with the boundary conclusion checked on the summands.

\textbf{The entire divisor.}

For each character \(\alpha\) write \(L_\alpha\) for the corresponding completed product with the additional twist by \(\alpha\) and no other change. This initially denotes a function on a common right half-plane. Then by the ordinary induction formula 
\begin{equation*}
L_M(P_m|_M\otimes\Theta|_M)
                   = L_1\ \prod_{\mathcal O\ne\{1\}}
                                  (L_{\alpha_{\mathcal O}}^2)^{|\mathcal O|/2}.
\tag{12.20}
\end{equation*}
 Indeed transport by a field automorphism reindexes the actual local factors and preserves the norms and infinite factors. Thus every entry of an orbit is the same \textbf{holomorphic function} there. For the left side use the genuine symmetric power on \(M\) and cyclic change of the test. Each square on the right has the meromorphic equation of (12.19). Division now gives \(L_1\) meromorphically without any branch choice. The same analysis applies to the dual products. With additive characters pulled by absolute trace, transport also preserves the local epsilon factors, and global induction constants multiply to one. Therefore division gives precisely the desired equation. Finite meromorphic order is preserved. For the exteriors compare with the actual cusp \(S_m\) by Theorem H, which avoids any use of cuspidality of the upper test after restriction.

\textbf{Removing an invariant subfamily of classes.}

More generally, with no even-orbit hypothesis, the same division proves the meromorphic equation for the product of \(L_{\alpha_{\mathcal O}}\) over \textbf{one representative of each odd-sized orbit}, including the trivial character. This follows on stripping the largest even part of every exponent on the right. In particular for an involution the product is exactly the one over its fixed character group. By projection it is the standard problem on the subfield of \(M\) fixed by the subgroup of differences \(j(g)g^{-1}\) of this involution \(j\). Apply the same boundary comparison as for individual products, retaining any ordinary equal-rank exceptions.

\textbf{A quartic setting for (12.20).}

Take a totally real \(F\) containing \(\sqrt3\) and a non-CM modular elliptic input \(A\) over \(F\) with \(A[2]\) rational over \(F(i)\). Use a Galois extension \(L/F\) of group \(S_4\) with sign field \(F(i)\). Write \(Y=L^{S_3}\) for a quartic point field and \(X=YF(i)=L^{C_3}\). Use \(M=L\). The true binary on \(X\) is supplied by the alternating quartic over \(F(i)\) of Theorem 5.1. All positive powers on \(L\) are genuine by solvable Galois change from \(F\). A transposition in the point group induces the required inversion on the cubic group, while preserving \(X\) and fixing \(Y\). Thus every unitary ternary cusp over \(Y\) changed to \(X\) gives the assertions of (12.20). In rank three a quadratic change stays cuspidal by the divisibility criterion. One may include every native unitary line from \(Y\). In particular a second geometrically independent modular elliptic binary from \(F\) gives a true degree-two factor on \(X\) with all these twists. The index-two change in the line of origin is part of this conclusion.

The sign field is totally imaginary. Hence \(X\) itself is totally imaginary. It is not CM. If it were CM, its normal closure over \(F\) would be contained in a CM normal closure over the rationals and would have central real conjugations. Its closure over \(F\) is \(L\) by core-freeness of the order-three subgroup, and the conjugations are transpositions since their sign is negative. This is impossible. No prescribed high symmetric cusp on \(X\) is used in this calculation.

For existence of the indicated extensions first realize an \(S_3\) extension by a cyclic cubic over \(F(i)\) with inversion by conjugation. Take many fresh pairs of split primes of \(F\) with residue norm one modulo three, use both primes of each pair in the ray modulus of \(F(i)\) and project the ray class group modulo cubes to its minus part. Each pair contributes one dimension from the residue units. The losses are bounded by the dimensions of units modulo cubes and of class group three-torsion by the ray exact sequence. This gives a nonzero cubic quotient with inversion. The extension splits as a group by the coprime orders. Then take the regular binary module over this extension by a fresh split-prime valuation as in \S{}4.2, and project to the two-dimensional natural module of \(S_3=\mathrm{GL}_2(2)\) generated by any nonzero vector. Its semidirect product is \(S_4\). Every involution outside \(A_4\) is a transposition. Varying the split prime gives infinitely many choices. For example one may begin with \(F=\mathbb Q(\sqrt3)\) and a rational non-CM modular elliptic curve with full rational two-torsion.

\subsection{Growing division fields and arbitrary ranks}

\textbf{Proposition 12.3.} Take \(X\) containing \(C=\mathbb Q(\omega)\) with the two analytic hypotheses of \S{}5.2 for \(A\), and let \(p\) be any rational prime at which the image of \(A[p]\) is solvable. In particular \textbf{two and three always work}. The fields 
\begin{equation*}
X_b=X(A[p^b]),\qquad
         \alpha_b=(\lambda/\bar\lambda)^6\bmod p^b
\tag{12.21}
\end{equation*}
 use the unadjusted primary generator and its conjugate at the same fixed prime of \(C\) over \(p\). Use the full ring of local integers modulo \(p^b\), and at three the modulus is the \(2b\)-th power of the local prime. View \(\alpha_b\) as a finite abelian record. Its order on \(X_b\) tends to infinity. More precisely the \(p\)-primary order on that field is at least \(p^{b-c}\) for one constant \(c\) independent of \(b\).

On every cyclic tower \(T\) above \(X_b\), \textbf{every positive m, every unitary cusp of every rank native to T}, every native unitary line and every complex character \(\chi\) through \(\alpha_b\) give the single quotient (12.2) on \(T\) with the exact completed equation, meromorphy of finite order and both exterior unit assertions subject to ordinary translated Rankin orders. The same holds for any dimension-zero virtual character through this abelian record. In fact the quotient is exactly the corresponding signed quotient for the \textbf{actual} candidate \(S_m\), at every local parameter. This includes pairs of independent true symmetric degrees, both arbitrary, when both curves have the division hypothesis, replacing \(X_b\) by the compositum of their two division fields throughout. No qualification on the rank of the second degree is needed. Both curves should have their analytic hypotheses on \(X\).

The moving base is important. No one finite field is claimed to trivialize all the division records. For a fixed \(b\) one can use any cyclic tower from \(X\) where the matrix on \(A[p^b]\) is scalar, with the same weight. At \(p\ge5\) this includes the field cut out by the projective action on \(A[p^b]\) if it is a tower. The field of the projective action on \(A[p]\) alone supplies this condition only at \(b=1\). The unboundedness statement already holds on the full division field.

\textbf{All ranks by support.}

The field \(X_b/X\) is a tower because the higher congruence kernel is a \(p\)-group. On \(X_b\) at any good absolute degree-one discrepancy off fixed omissions the roots in arithmetic units are \(u\lambda,u^{-1}\bar\lambda\) with \(u^6=1\). If the matrix is scalar modulo \(p^b\) both eigenvalues are congruent to that scalar modulo \(p^b\) even over the integral algebraic closure. Subtract the scalar and divide the actual integral matrix by \(p^b\). Consequently \(\alpha_b=1\) at every such discrepancy. The abelian support argument of Lemma 9.3 now gives 
\begin{equation*}
(1-\chi)P_m=(1-\chi)S_m
\tag{12.22}
\end{equation*}
 as full local parameters, even at \(p\) and with any further restriction. No local computation of the \(p\)-adic matrix at \(p\) is needed. Inserting a native cusp of arbitrary rank is now ordinary Rankin theory, using the strong cyclic changes of \(S_m\). For a pair with the same support statement, at each local element where \(1-\chi\) is nonzero \textbf{both} candidates agree, so the replacement is still valid. Independence rules out translated equivalence of the two candidates by passing to a common genuine top. There is no analytic multiplication of virtual identities here. The support identity is proved before forming the products.

\textbf{Persistence even over all division points.}

Write \(\alpha_\infty\) for the inverse limit of the angular records on \(C\), and project to its principal \(p\)-direction, killing finite torsion if needed by a fixed power. The image is infinite. At a prime of \(C\) of split rational norm away from \(3p\) the two generator ideals differ, so no positive power of their ratio is one, also in the completion. On a sufficiently deep unit subgroup the \(p\)-adic logarithm identifies the image with a nonzero closed additive subgroup in a one-dimensional rational \(p\)-adic line, since the ratio is of norm one (at a split \(p\) use the one chosen coordinate). Thus the image is open in that line's unit lattice after a fixed power, and its mod-\(p^b\) orders grow as stated. This uses the power-series logarithm only at arbitrarily deep principal units, including at two and three.

Let \(X_\infty\) be the compositum of all the \(p\)-power division fields for the selected curve or the two independent curves. The image of the corresponding joint \(p\)-adic representations of \(G_X\) has open derived closure in the product of special linear groups. Here is the argument for a fixed \(p\). Serre's open image theorem {[}Se72{]} gives the projections. In the two-curve case one can use a Lie algebra argument. The derived Lie algebra projects onto the two simple special linear algebras. A proper subdirect product would give a graph of an inner automorphism after scalar extension. The projective actions would then agree on an open subgroup by passing to sufficiently small matrix logarithms and exponentials. The scalar discrepancy has square one by the common determinant. This would give a geometric isogeny by Faltings {[}Fa{]}. Thus the derived Lie algebra is full. Equivalently one may start with the two independent algebraic special linear factors, observe that the Lie algebra of the compact image is invariant under its Zariski closure, and use the surjective projections. To see openness concretely, after taking the determinant kernel one obtains the full special linear Lie algebra (traces of brackets vanish). Logarithms of small elements span it. Products of their \(p\)-adic one-parameter powers contain an open neighborhood by the inverse function theorem. The commutator closure is open there too by commuting diagonal units close to one with elementary unipotents in both directions. For one curve the same argument follows directly from open image.

All determinants in this product are equal, the inverse cyclotomic character in the cohomological convention. Therefore any additive continuous \(p\)-adic character factoring through this joint image kills the determinant kernel, because it kills the open commutator subgroup and the residual finite quotient has no nonzero map to the additive field. If the angular character had finite image on \(G_{X_\infty}\), its logarithm after the fixed power would be such a character and equal to a constant multiple of the cyclotomic logarithm on \(G_X\). Restrict to the normal closure of \(X\) over the rationals. Conjugation by a lift of the nontrivial element on \(C\) preserves this subgroup, negates the angular logarithm by construction, and fixes the cyclotomic one. The equality forces the angular logarithm to vanish there, impossible on a finite-index subgroup. Hence its image on \(G_{X_\infty}\) already contains a nonzero open additive lattice, proving the lower bound uniformly on \(X_b\). For an explicit growth argument take one element there with nonzero sufficiently deep logarithm. The valuation increases by exactly one per \(p\)-power on that depth, so it gives order at least \(p^{b-c}\) modulo \(p^b\).

For the two-curve version only the two specified independent non-CM systems enter this argument. An arbitrary further infinite extension could kill the angular character. For finite further towers the equations persist even if the resulting character becomes trivial.

\textbf{Example 12.4.} Prescribe any nonempty finite set \(S\) of rational primes at least five. There exist a CM field \(k\) containing \(C=\mathbb Q(\sqrt{-3})\), a nonnormal, non-CM quartic field \(X\) over \(k\) with alternating closure \(M\), and two geometrically nonisogenous non-CM elliptic curves \(A\) and \(B\) defined over \(k\) such that for \textbf{each} \(p\in S\) and \textbf{all} \(b\) on 
\[
X_b=X(A[p^b],B[p^b])
\]
 both curves have the all-rank single quotient and their joint tensor has the arbitrary-pair single quotient of Proposition 12.3, with some twists of orders at least \(p^{b-c_p}\). The relative cubic \(MX_b/X_b\) stays cubic even after adjoining every angular field of (12.21) for \(p\). No \(X_b\) is a cyclic tower over \(k\). One can also include two and three in the conclusion by the same construction. A particular such tower is not claimed to consist of fields of minimal possible degree. In particular it grows with \(b\).

\textbf{A totally real parameter.}

Put \(N=\prod_{p\in S}p\). We need a totally real field carrying a non-CM curve with a cyclic \(N\)-isogeny. We include details to avoid supposing that such curves exist over the rationals for large \(N\). Use the smooth compact modular curve \(Y=X_0(N)\), with rational cusp \(O\) at infinity and the usual \(j\)-map. We use the elementary fact that there are totally real closed points on this curve, arbitrarily close on \textbf{one} rational \(q\)-adic branch to \(O\), for any chosen rational prime \(q\) of good reduction away from \(N\). Here is a proof.

Write \(g\) for its genus. There is a degree \(d\) for which the complete linear system \(|dO|\) has a real section with \(d\) distinct real zeros. For positive genus take \(g\) distinct points on the connected component of the real curve containing \(O\), mapped by subtraction of \(O\) into the identity component of its Jacobian, at which evaluation of the holomorphic differentials is nonsingular. Choose successively since a nonzero differential has finitely many zeros. The map adding their Abel images has open image there by the differential formula. Thus the set of sums of \(g\) real points in that component contains an open ball in the compact connected real torus of the Jacobian. For sufficiently large \(l\), sums of \(l\) copies of that ball cover the torus, by lifting to the real vector space. Choose \(l\ge3\) sufficiently large from the start that \(lg>2g+1\), and take \(l\) such balls from the same open chart with sum zero in the torus, using interior points. This yields \(d=lg\) real points summing to zero after subtraction of \(dO\). The points can be made distinct. The chart is a product of disjoint intervals for the original \(g\) points. In a collision between two blocks perturb one independently and compensate using a third open block. Thus each possible cross-block equality has empty interior on the smooth fibre in these charts. Avoid their finite union. The resulting effective divisor is in \(|dO|\) over the reals by linear equivalence and the real structure (a conjugation-stable complex section line has a real generator). For genus zero simply use the rational coordinate coming from \(O\) and choose \(d>2g+1\).

Simple real zeros persist on an open neighborhood of this section. At \(q\) choose a rational local point sufficiently near the cusp, distinct from it and with \(j\) of negative valuation. Such points exist in a uniformizing coordinate since the \(j\)-map has a pole. Within \(|dO|\) over \(\mathbb Q_q\) choose a section having a simple zero there, possible by Riemann--Roch applied to the first two jet conditions. The existence of a nearby zero with negative \(j\)-valuation is open by Hensel. Weak approximation in the section space over the rationals gives both properties together, also avoiding zeros at the finitely many cusps and elliptic exceptions. The closed point corresponding to the local zero has all its conjugates real because every complex zero is real. Its residue field is totally real and the negative valuation excludes CM.

Choose an elliptic model with this \(j\) over the residue field. Its cyclic subgroup descends since scalar signs fix it. Repeat, choosing a fresh \(q\) of potential good reduction at every prolongation for the first curve, so the two are geometrically nonisogenous. Pass to the totally real compositum and use Theorem A for that compositum. Thus on some totally real extension both have genuine cusps in all positive degrees. Adjoin \(C\) by quadratic change to get \(k\), a CM field. The rational cyclic subgroups persist on \(k\). For \(p\in S\) the residual images lie in Borels. At two and three they are automatically solvable.

\textbf{A cubic independent at every level.}

Over \(k\) take a cyclic cubic \(D/k\) ramified at a prime over a fresh rational prime outside \(S\cup\{2,3\}\), unramified in \(k\) and of good reduction for both curves. One can use the cubic in a rational prime cyclotomic extension with the prime one modulo three. All selected full division towers and all their primary angular records are unramified there, so their compositum has trivial intersection with \(D\) over \(k\).

Choose an odd rational prime split completely in the normal closure of \(D\) over the rationals, away from all this ramification, and a place \(w\) over it on \(k\). Choose an element \(a\) of \(D\) having valuation one at a single place above \(w\) and zero at the other two, and valuation zero at all three above the complex conjugate of \(w\). This uses weak approximation. The three cyclic translates of \(a\) have independent square classes by these valuations. In their binary span take the plane of even coordinate sum. Adjoining the square roots for that plane to \(D\) gives a Galois field \(M\) over \(k\) with group \(V_4\rtimes C_3=A_4\). Indeed the plane has the natural irreducible cubic action and an element of order three gives the splitting. The field is ramified over \(w\) but unramified at its conjugate since the latter has odd residue characteristic and the chosen elements are units there. Hence \(M\) cannot be CM, as complex conjugation on a CM field would restrict to the unique conjugation on \(k\) and preserve ramification. Its quartic point field \(X=M^{C_3}\) cannot be CM either, since the normal closure over \(k\) of a CM extension is contained in a compositum of CM fields, and all its subfields containing \(k\) are CM.

Let \(Z\) be any finite Galois piece of the selected division and angular compositum over \(k\). A nontrivial common quotient of \(M/k\) and \(Z/k\) would have a nontrivial cyclic cubic quotient since every nontrivial quotient of \(A_4\) has one. This would give \(D\subset Z\), impossible. Thus the joint group is the direct product, even in the limit. In particular the stabilizer over \(X Z\) projects to the non-subnormal \(C_3\) in \(A_4\), so \(XZ/k\) cannot be a cyclic tower even in a larger closure. Indeed a subnormal subgroup projects to a subnormal subgroup under a surjection. The compositum with \(M\) remains cubic over \(XZ\).

\textbf{Application.}

The binary changes to \(X\) by the alternating quartic proof of Theorem 5.1. The true powers on \(M\) come by solvable cyclic changes from \(k\). All selected division extensions over \(X\) are solvable Galois. Apply Proposition 12.3 to the two curves at any one selected \(p\). Its logarithmic argument applies to all \(b\) for that fixed \(p\) and the same two curves. The bound may depend on \(p\). Taking the division fields alone for \(Z\) gives the stated \(X_b\), and adjoining further angular records gives the independence assertion. The argument shows an actual infinite rotation direction at every selected prime in a setting where the original cyclic cubic comparison has survived intact.

\subsection{A limitation of integral interpolation}

This is a restriction on the finite interpolation method used in \S{}11. It is \textbf{not} a counterexample to automorphy or an analytic obstruction to meromorphy itself. Even when the comparison is a single active step of the three-ray tower, and the three-image has already been restricted to signed unipotent reduction, no combination of arbitrary integral finite character probes and Laurent powers of the angular line can universally read a prime-to-three multiple of the true binary trace on the formal ordinary discrepancy locus. The assertion permits arbitrarily high but fixed precision, and arbitrary additional prime-to-three matrix and angular congruences. It explains a distinction between the hypotheses in \S{}10.5 and the unrestricted numerical input of \S{}11.

\textbf{The representation-theoretic test.}

Let a finite group contain an element \(R\) of order three. Let \(h_1,h_2\) commute with \(R\) and let \(f\) be a virtual character. Put \(\pi=\omega-\omega^{-1}\) and choose a prime over three in a cyclotomic field containing the character values and operator eigenvalues. If the \(h_i\) have three-power order then 
\begin{equation*}
\frac{f(h_1 R)-f(h_1 R^{-1})}{\pi}
         \equiv
     \frac{f(h_2 R)-f(h_2 R^{-1})}{\pi}
                                               \pmod{\mathfrak p}.
\tag{12.23}
\end{equation*}
 These quotients are algebraic integers. Indeed on the \(R\)-eigenspaces for \(\omega,\omega^{-1}\) the quotient is the difference of the traces of the two actions of \(h_i\). Both reduce to the respective dimensions. More generally the conclusion holds if the prime-to-three parts of \(h_1,h_2\) are identical. In that case the common operator on each space replaces the identity on reduction of traces. We can allow cyclotomic integer coefficients and denominators prime to three throughout.

\textbf{A pair of opposite charts.}

Fix \(n\ge2\). Use any finite matrix accuracy \(3^b\) with \(b\ge n\) at three, and any integer \(D\) coprime to three away from it. Take an Eisenstein primary generator \(\lambda\) subject to 
\[
\lambda\equiv 1+3^{n-1}\sqrt{-3}\pmod{3^b},\qquad
      \lambda\equiv 1\pmod{D}.
\]
 There are infinitely many choices with norm a split rational prime \(p\). Apply prime ideal distribution in that ray class in the Eisenstein field. The chosen congruences are unit congruences and select the primary generator by uniqueness modulo three. Primes of absolute degree larger than one have density zero. The angular values \(z=\lambda/\sqrt p\) are infinitely many distinct values after choosing distinct underlying primes, as the ratio \(\lambda/\bar\lambda\) remembers the prime-ideal valuations. The ray field \(K_{n-1}\) splits at the chosen prime, while \(K_n\) does not.

On the ring of integers at three use the basis \(1,\sqrt{-3}\). Let \(R\) in the matrix coordinate be multiplication by \(\omega\), identity on all other records. Its matrix has unipotent lower triangular reduction with both diagonal entries one. Let \(h_1,h_2\) have matrices given by multiplication by \(\lambda,\bar\lambda\) respectively, both congruent to the identity modulo three. Give them \textbf{identical} angular records of \(\lambda\) and its conjugate, in the same order for both. At every other specified matrix precision use multiplication by \(\omega\) on the Eisenstein ring in a free integral basis over the rational residue ring. Its determinant is one there, equal to the given norm residue. At three the common determinant is the recorded norm, also for the two products with \(R\). All these matrices are taken in the full congruence group with signed unipotent matrix reduction at three, the determinant equalities and the indicated ray restriction. Thus \(h_1,h_2\) commute with \(R\) and have equal prime-to-three parts. In fact the three-matrices have three-power order by principal congruence, and the other records agree.

For the two signs consider 
\[
g_{1,\pm}=h_1 R^{\pm1},\qquad
                        g_{2,\pm}=h_2 R^{\mp1}.
\]
 In each chart the characteristic polynomial is the prescribed one for roots \(\omega^{\pm1}\lambda,\omega^{\mp1}\bar\lambda\) at every requested precision. At three the second chart writes the same two roots in reverse order. At the other primes both polynomials reduce to the polynomial of \(\omega\). These are ordinary unequal-valuation pairs with integral trace. In particular all good-prime algebraic conditions used to force the primary unit in \S\S{}11.2--11.5 hold. At the level of formal candidate lists one can take a nontrivial cubic rotation of the two extremal monomials in symmetric degree five, with inverse multipliers on the pair. The rotated polynomials are rational, remain reciprocal after normalization, have the same cubes and change the trace because the two valuations differ. Thus the numerical candidate conditions do not make the test vacuous.

\textbf{Divisibility.}

Suppose a Laurent polynomial \(\sum_j f_j z^j\) with the indicated integral virtual character coefficients supplied 
\[
d(\omega^{\pm1}z+\omega^{\mp1}z^{-1})
\]
 on these data for an integer \(d\). Fixing the four records and varying the prime proves \(f_1(g_{i,\pm})=d\omega^{\pm1}\) by polynomial uniqueness. In (12.23) the two quotients are then \(d\) and \(-d\). Hence \(3\mid d\). This applies also to a sum of induced probes with integral coefficients and to any proposed identity for \(d C_1(U)\) in the recurrence. The common residue of the first derivative, rather than mere integrality of trace values, is decisive.

This comparison is universal only on the stipulated formal data. In particular it does not assume that a fixed curve realizes these traces on actual exceptional primes, or that the new high candidates on nonnormal components are restrictions of the old ones. It does not exclude identities using additional analytic structure of the candidates. Over the tied fields in \S{}10.5 the two-torsion and the angular record cannot have the values used here simultaneously on an active element. This is why the linear formula there does not contradict (12.23).

\section{Finite twists above real and CM fields}

\subsection{Two tests on a series of elementary layers}

\textbf{Theorem L.} Let \(F\) be totally real or CM. Take two geometrically nonisogenous non-CM elliptic curves over \(F\), or just one for the one-variable assertions. Let \(L/F\) be finite Galois with a totally real or CM Galois intermediate \(R/F\). The group of \(R/F\) is arbitrary. Write \(N=\operatorname{Gal}(L/R)\) and assume only that \(N\) is solvable. Take \(E=L^H\) and any subgroup 
\[
K\triangleleft H,\qquad K\le N,\qquad K
                              \text{ subnormal in }N .
\]
 The trivial subgroup is allowed. Require the following tests for \textbf{some} increasing series \((N_j)\) from 1 to \(N\) normal in \(NH\), with elementary abelian factors \(A_j=N_j/N_{j-1}\) of characteristics \(p_j\). Such elementary series exist by refining the derived series and taking characteristic power filtrations. On each factor use the \(H\)-module 
\[
W_j=N_j/\big(N_{j-1}(N_j\cap K)\big).
\]
 Impose the following conditions \textbf{only on simple H-composition factors of these modules}.

\begin{enumerate}
\item
  On layers of odd characteristic every two-element of \(H\) acts trivially.
\item
  On layers of characteristic greater than three every three-element of \(H\) acts trivially. On layers of characteristic two the cube of every three-element acts trivially.
\end{enumerate}

It suffices to test actions on the indicated modules themselves. Since \(K\) is subnormal its elements act trivially on the composition factors of these quotients, as proved below.

Take a tower \(T/E\), \(Y=TL^K\), any finite Galois \(P/T\) containing \(Y\) with \(P/Y\) abelian, and any unitary Hecke character on \(T\). Then the following conclusions hold.

\begin{enumerate}
\item
  The products on \(T\) for all positive symmetric degrees of either curve, and for each such power times the other curve's first power, have the exact equation, finite-order meromorphy and units on both closed exteriors, including the given line and \textbf{every} finite twist through \(P/T\).
\item
  In the pair with the other curve's second power these individual assertions hold if the first curve admits a character satisfying (10.1) on \(EC\) at all good ordinary absolute degree-one primes with Eisenstein root field, outside fixed omissions. This condition is independent of any choice of comparison. In particular an isogeny as in Theorem J over \(EC\) suffices.
\item
  Even without the character, take \(B_n\) as in Theorem K and put 
\[
G=\operatorname{Gal}(P B_n/T),\qquad
      N_0=\operatorname{Gal}(P B_n/TB_n).
\]
 Write \(A\) and \(D\) for the curves. For every \(m\ge1\), every native unitary Hecke character \(\xi\) on \(T\) and every integral virtual character \(f\) of \(G\) such that \(f|_{N_0}=0\), the \textbf{single} completed product 
\begin{equation*}
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes
                  \operatorname{Sym}^2 D_T\otimes\xi\otimes f)
\tag{13.1}
\end{equation*}
 has its exact predicted functional equation, finite-order meromorphy and is a unit on both closed exteriors. The normalization is unitary. There is no torsion, modularity, exceptional \(j\) or field-disjointness assumption.
\end{enumerate}

In particular the ratio of products with \textbf{any two finite twists that become isomorphic over the angular field} has this conclusion. The twist need not be a product of separate twists over \(P\) and the ray. For a conjugacy class of \(G\) outside \(N_0\), the indicator times its centralizer order is integral if the class is rational. For instance every rational union of classes outside \(N_0\) can be used with multiplier \(|G|\), by the cyclic induction calculation of Lemma 9.3. These are assertions on all Euler powers with their specified weights. For fixed \(T\) the permitted first powers have density tending to one.

\begin{enumerate}
\setcounter{enumi}{3}
\item
  With the first layer condition alone, the signed joint distribution of the two traces is the product distribution of Corollary D in every conjugacy class of \(P/T\).
\end{enumerate}

\textbf{A variant of part 3.} If \(C\subset F\) one may use for \(TB_n\) any compositum \(W\) over \(T\) of the directions in Theorem K, the directions of (12.15) under the no-quaternion hypothesis on \(A\) over \(E\), and the directions (12.1) at any eligible primes and depths for \(A\) over \(E\). The kernel condition then uses restriction to \(\operatorname{Gal}(PW/W)\), including for \(P\) and \(W\) with common subfields.

\subsection{Reduction to a field with an odd comparison}

We first explain how the abelian extension at the top is used. Temporarily denote \(T\) by \(U\) and \(Y\) by \(B\).

Write \(B=UL^K\), \(G=\operatorname{Gal}(B/U)\le H/K\). Let \(\sigma\) be a unitary representation of \(W_U\) splitting into lines over \(B\), in particular any finite twist through \(P\). The integral decomposition is 
\begin{equation*}
\sigma=\sum_i n_i\operatorname{Ind}_{W_{B^{D_i}}}^{W_U}
                                  \theta_i,\quad
                 D_i\le G\ \text{elementary},\quad n_i\in\mathbb Z,
\tag{13.2}
\end{equation*}
 where the \(\theta_i\) are genuine unitary lines. We include the multiplier argument since ordinary induction applied only on \(G\) would not suffice.

Take an irreducible summand. Its weights on \(W_B\) form one \(G\)-orbit. The space of a chosen weight is irreducible for the preimage of its stabilizer \(J\) and induces to the given summand. On this space \(W_B\) acts by scalars. Thus its projective action factors through \(J\). The inverse image of this finite projective action in the special linear group, pulled back to \(J\), is a finite central lift \(\widetilde J\) with cyclic scalar kernel \(Z\). Its ordinary module has a prescribed central character. More explicitly take the fibre product of \(J\) and the special linear group over the projective group. On the corresponding fibre product with the Weil preimage of \(J\) the original matrices equal the lifted matrices times one continuous unitary character, by the common projective action.

Apply integral Brauer induction to the module of \(\widetilde J\), using elementary subgroups. Project onto its central character. A line on \(D\) in that formula gives zero if its character on \(D\cap Z\) disagrees. Otherwise extend it to \(DZ\) using the prescribed character on \(Z\) and induce from \(DZ\). This is exactly the central projection of the original term by induction in stages, with coefficient one. The image of \(DZ\) in \(J\) is the image of \(D\), still elementary. Restore the common scalar character on the Weil fibre product. It cancels the action on \(Z\), giving an ordinary line on the Weil preimage of that image. The ordinary induction, direct sum and scalar projection identities all descend as asserted. Induce in stages again to get (13.2). In rank one the lift can simply be omitted.

The corresponding fields are \(T L^{H_1}\), \(K\le H_1\le H\), by preimages under restriction, and are towers over \(L^{H_1}\). The layer hypotheses are inherited because the individual operators of order prime to the characteristic are semisimple. Thus for the unweighted assertions it suffices to treat lines, replacing \(H\) by \(H_1\) as needed. The following proof also permits any finite twist through \(TL^K/T\) directly.

Suppose \(N_0 J\) is solvable with \(N_0\) normal and let \(K_0\triangleleft J\) lie in \(N_0\) and be subnormal there. On an elementary layer \(A_i/A_{i-1}\) of an \(N_0J\)-normal series for \(N_0\), set 
\[
W_i=A_i/\big(A_{i-1}(A_i\cap K_0)\big).
\]
 The subgroup \(K_0\) acts trivially on every simple \(J\)-factor of \(W_i\). Indeed iterated commutation of \(A_i\) with \(K_0\) eventually enters \(A_i\cap K_0\) by subnormality. The commutator filtration is \(J\)-stable by normality in \(J\).

We use the affine filtration proved in \S{}4.1, recalling its effect on a single layer. Between the two subgroups \(A_iJ\) and \(A_{i-1}J\), quotient first by \(A_{i-1}\) and then by the intersection of the translation layer with the image of \(J\). This intersection is normal since the layer is abelian. The quotient is split. Refining the remaining translation module by a composition series gives steps with effective closure \(V\rtimes D\), where \(D\) is the image of \(J\) on the corresponding simple factor \(V\). The kernel of that action is normal in the split group and fixes the point field. In particular the factors in use are subquotients of \(W_i\).

Let \(J/K_0\) be nilpotent and write \(J_2\) for the full preimage of its Sylow two. Under just the two-element hypothesis of Theorem L, \(J_2\) is subnormal in \(N_0J\). Indeed \(N_0J_2\) is subnormal since \(N_0J/N_0\) is nilpotent. In this smaller group apply the filtration with point group \(J_2\). Its effective actions factor through \(J_2/K_0\). In characteristic two a two-group has only the trivial simple module. In odd characteristic each two-element acts trivially on the whole module \(W_i\), by semisimplicity of this single operator and the assumption on the original simple factors. Elements of two-power order lift to such elements by taking primary parts. All effective actions are trivial, giving cyclic steps. This also explains why restricting to smaller acting groups causes no problem for the cross-characteristic tests.

\textbf{Common field.} For totally real \(F\) take \(B\) by Lemma 2.2. For CM \(F\) use {[}ACC, Theorem 7.1.11{]} with lower field \(F\), upper \(R\), avoidance \(L\), empty prescribed set and a finite list of positive indices including the binaries. For the angular argument in degree \(m\) take all indices through \(2m+4\) on the first curve and through four on the second. For the distribution take each desired finite pair separately. In the CM case the field may depend on this finite degree list. The rank-two systems restricted to \(R\) are very weakly compatible with labelled Hodge--Tate weights zero and one and are strongly irreducible by {[}Se72{]}. The resulting sufficient field \(B\) is CM Galois over \(F\) and itself allowed as the further extension in that theorem, being disjoint from the enlarged avoidance over \(R\). Thus \(B\cap L=R\) and the selected powers are simultaneously automorphic there. The shift in degree \(j\) is \(-j/2\) in the convention of \S{}2.3, using the weight-zero realization {[}ACC, proof of Theorem 7.1.11 and Corollary 7.1.13{]}. At complex infinity the regular exponent list in unitary notation is \(j/2-i\), \(0\le i\le j\). At finite places the semisimple support by {[}Va, Theorem 1, p.~2{]} determines the blocks. Indeed an endpoint of a length-\(a\) string with real center \(b\) has exponent \(b+(a-1)/2\), necessarily half-integral by the elliptic prescription. Thus \(|b|<1/2\) forces zero. Peel off longest strings as in \S{}2.3. At infinity a nonzero center in the same interval would by unitary pairing give two exponents at positive distance less than one. On the fixed field of any solvable subgroup of \(\operatorname{Gal}(B/F)\) use corrected cyclic descent as in \S{}2.3. All these fields are CM, and the Galois systems are defined over \(F\).

Use \(P\) now for the potential compositum, independently of the abelian extension in the statement. Use \(N_0\) locally for its group over \(B\).

Set \(P=BL\) and use \(u\) for restriction to \(L\). The subgroup \(N_0=\operatorname{Gal}(P/B)\) identifies with \(N\) and \(K_0=N_0\cap u^{-1}(K)\) with \(K\). Transport the particular series witnessing the hypotheses of Theorem L to \(N_0\) by this identification. It is stable under the preimage of \(H\), hence under every \(J\) used below. The intersections with \(K_0\) correspond term by term to those with \(K\). The subgroup \(K_0\) is normal in \(\operatorname{Gal}(P/E)\) and subnormal in \(N_0\). For a tower \(T/E\) write \(\Gamma=\operatorname{Gal}(TP/T)\), regarded by restriction as a subgroup of \(\operatorname{Gal}(P/E)\). Inflate the finite twist through \(TL^K/T\). It is trivial on \(\Gamma\cap K_0\). Apply integral Brauer induction on \(\Gamma/(\Gamma\cap K_0)\). For each preimage \(I\) of an elementary inducing subgroup put \(J=IK_0\). Then 
\begin{equation*}
\Gamma\cap J=I,\qquad (TP)^I=TP^J,\qquad
                J/K_0\simeq I/(\Gamma\cap K_0) .
\tag{13.3}
\end{equation*}
 The middle field on the right is the compositum of \(T\) and \(P^J\), hence a tower over \(P^J\). All inducing characters combine with the pulled native line on that field. Under \(u\) the modules in \S{}13.2 are precisely the prescribed \(K\)-removed modules, restricted through \(J\).

Write \(\bar J\) for restriction to \(B\). The starting field \(P^{N_0J}=B^{\bar J}\) has both true families, since \(\bar J\) is a quotient of \(J/K_0\). The field \(P^{J_2}\) is a tower over it by \S{}13.2, and 
\[
P^{J_2}/P^J
\]
 is odd nilpotent Galois. In particular the two-element test alone gives the signed pair assertion with all indicated finite twists. Indeed Lemma 2.4 supplies density-one candidates, and \S{}2.4 applies to their pair products with the inducing lines, by geometric independence over a common genuine field. Projecting first-prime coefficients and dividing by Chebotarev density gives part 4 as in \S{}6.7.

\subsection{Obtaining the binary on the comparison field}

Let \(J_{23}\) be the full preimage of the product of the Sylows at two and three in \(J/K_0\). Start at \(P^{N_0J_{23}}\). On the effective simple modules for the point group \(J_{23}\) the action factors through that nilpotent group on two primes. On odd layers the two-part is trivial. The three-part acts trivially in characteristic three by normality and the invariant-vector lemma, and trivially in larger characteristics by the hypothesis. On binary layers the normal two-part acts trivially, leaving a three-group of exponent dividing three.

We justify binary transfer in this last case. In an extension with normal two-group and three-group quotient of exponent dividing three, a binary cusp remaining cuspidal at the top has strong change to every intermediate. Induct on the order of the closure, breaking the path into primitive steps. The group property passes to sections. In a nonnormal faithful primitive action of a solvable group the minimal normal translations form an elementary abelian regular group \(V\). The normal two-group has nontrivial image since a three-group has only cyclic prime primitive actions. Its image contains the translations by transitivity and equals them since the faithful irreducible complement has trivial normal two-core. The complement \(D\) is a three-group of exponent three. When cyclic and nontrivial its faithful simple binary module is a plane, by the factorization of the cubic roots over the binary field. Section 5.1 gives the transfer.

For noncyclic \(D\), every proper \(D_1<D\) already has the prescribed cusp on its field. First go to the field of \(VD_1\), then take the smaller relative group \(VD_1\). From the field of a normal subgroup of index three in \(D\) descend to the point field, choosing the unique prescribed determinant. Invariance follows from the upper good lists. The changes of this candidate to the fields of all cyclic subgroups of \(D\) are available by induction inside \(D\). There they agree with the known cusps over the common top. The relative character on a cyclic subgroup has square one by determinants, so is trivial. Each local Weil element maps into a cyclic subgroup. At the corresponding prolongation the local restriction contains that element with its full special linear coordinate. Thus the comparison is strong. Cuspidality persists in these arguments since a splitting would persist on further change to the top.

This proves both true binaries over \(P^{J_{23}}\). The remaining Galois degree to \(P^J\) is prime to six. At a descending prime cyclic step of order \(r\ge5\) take the determinant-normalized descent of the elliptic binary. Its arithmetic support is rational by the argument of \S{}5.2. At any finite Weil element with zero monodromy the entries have the prescribed \(r\)-th powers. Ratios of paired entries belong to a compositum of two fields of degree at most two over the rationals. Its Galois group has exponent at most two, excluding any nontrivial \(r\)-th root of unity. At a monodromy place the determinant and the odd restriction determine the special line. Infinity splits. Iterating gives the true binaries on \(P^J\).

Apply \S{}5 there with the odd comparison \(P^{J_2}\), using the binary of the second curve where required. An equal-rank pole would give projective equivalence by \S{}2.3. Project the equations using (13.3). The signed integral multiplicities preserve finite meromorphic order and the exterior units. The induction constants cancel globally. This proves part 1. For part 2 use Theorem J with the true second symmetric power. At a retained absolute degree-one prime the original character hypothesis still applies, since both the prime and the underlying prime have the same norm and roots and the norm pullback preserves the orientation. The upper lists are sufficient by (5.3) and \S{}9.1. The auxiliary four-letter terms use fresh candidates from the same list by \S{}10.4. Suppose \(N\) is supported on two and three, \(H/K\) has odd order and every three-element of \(H/K\) has order at most three. Then every two-element of \(H\) belongs to \(K\), and \(t^3\in K\) for every three-element \(t\) of \(H\). Both operators therefore act trivially on all the indicated simple factors by \S{}13.2. There are no layers of larger characteristic. For \(N\) a two-group and \(K=1\) only the cubes on binary layers remain to test. For example, if every three-element of \(\operatorname{Gal}(R/F)\) has order at most three then the cube of every three-element upstairs lies in the two-group \(N\) and is therefore the identity.

The binary argument also gives a nonnormal version of Corollary 10.5. Take a Galois extension \(P/T\) with normal two-group \(V\) and quotient of exponent three, a field \(Y=P^H\), and write \(G=\operatorname{Gal}(P/T)\). The field \(P^{H\cap V}\) is a tower over \(T\) since \(H\cap V\) is subnormal in the normal two-group. It is odd Galois over \(Y\). Its compositum with \(TM\) is therefore an odd solvable Galois comparison over \(Y\) and carries all true powers since it is reached by cyclic changes over \(TM\). The binary over \(T\) has true change to \(Y\) by the preceding proof. Use the line and binary equations on \(Y\). With the inert isogeny over \(TC\) one may include native ternaries on \(Y\) as well. Project any such inducing data to \(T\). This proves the equation for the formal induced test, with exterior orders computed on \(Y\). If a cusp on \(T\) realizes the induction its orders can also be read on \(T\) by Theorem H.

\subsection{The relative character lattice}

Return to the notation of the statement. We use this integral observation.

Let \(\Gamma\) be a finite group, \(N\) normal, with quotient \(A\) abelian of odd order or the generalized dihedral group of \(A\). Write \(\Gamma^+\) for the inverse image of \(A\). Then the kernel of restriction of the integral character ring to \(N\) is generated by 
\begin{equation*}
(1-c)u,\qquad
         \operatorname{Ind}_{\Gamma^+}^\Gamma((1-\chi)v),
\tag{13.4}
\end{equation*}
 for virtual characters \(u,v\) of the respective groups and characters \(\chi\) of \(A\). Omit the first term in the abelian case. This is useful because the intertwining cocycle of a type over a noncyclic abelian group need not split.

For \(\Gamma^+\), two irreducibles with a common \(N\)-constituent differ by an A-line. Indeed \(A\) acts on the nonzero space of \(N\)-intertwiners and has an eigenline there. Any nonzero eigenvector intertwines one irreducible with the other twisted, hence is an isomorphism. Consequently each packet with common \(N\)-support is a transitive set for the odd character group \(\widehat A\), and all its members have the identical restriction to \(N\) including multiplicities. This proves the abelian case by subtracting a representative.

For index two, outside conjugation permutes these packets. Two exchanged packets give irreducibles induced from either one, with common \(N\)-restriction, and their differences are supplied by (13.4). Within an invariant packet the action in torsor coordinates of the quotient of \(\widehat A\) by the twist stabilizer has form \(x\mapsto b-x\) by inversion. Since its size is odd there is precisely one fixed irreducible. It extends by the index-two intertwiner argument and has two extensions exchanged by sign. All other orbits induce irreducibles with twice the common \(N\)-restriction. Subtract the induction of the fixed member from each such induction, then use the difference of the two extensions. These are precisely terms in (13.4). Distinct orbits of packets are disjoint on \(N\), completing the integral proof.

\textbf{Projection of the finite twists.}

Apply (13.4) with \(\Gamma=G\), \(\Gamma^+=G^+\), quotient \(Q=\operatorname{Gal}(TB_n/T)\) and \(N=N_0\). First consider the sign term, so \(C\not\subset T\). Writing \(h=u\) and \(h_+=v\), one may take \(h\) through \(PC/T\). Indeed \(\operatorname{Gal}(PB_n/PC)\) embeds in the odd rotation group. In any irreducible with nontrivial weights there, a reflection exchanges each weight with its distinct inverse. Thus the character vanishes outside \(G^+\) and the sign term is identically zero. The remaining irreducibles are inflated from \(PC/T\). Since \(PC/Y\) is abelian, Corollary 9.2 on the final elementary fields gives the sign difference in (13.1), using the extra abelian layer.

For the second term of (13.4), pass to \(TC\), or keep \(T\) when \(C\) is already present. Now \(PB_n/YC\) is abelian by restriction to the two abelian extensions over \(YC\). Consequently \(h_+\) splits into lines over \(YC\). Apply (13.2) with this splitting field. The resulting signed line inductions come from intermediates \(U\) of \(YC/TC\). They have the form \(U=TC L^{H_1}\) for \(K\le H_1\le H\), by restriction. The extra twist \(1-\chi\) is just restricted to each \(U\). The line there is native. On going from \(E\) to \(L^{H_1}\), both action tests persist by restriction and semisimplicity of individual operators of order prime to the layer characteristic.

Apply the finite Brauer construction of \S{}13.2 over \(U\), a cyclic tower from \(L^{H_1}\), with both curves. On each resulting component field after the tower, both binaries have true cusps and the degree \(m\) family of \(A\) has its true odd nilpotent comparison. The curves remain geometrically independent. This field contains \(C\), and the restriction of \(\chi\) is a line in exactly the angular tower of Theorem K, possibly trivial. Use (11.1) with the true second power of \(D\) and all the accumulated line twists. Projection gives (13.1) with each of (13.4), hence with \(f\). All local constants are those of projection, and the products of the induction constants are one. This proof uses no change of a native ternary through an arbitrary nonnormal intermediate. In the sign term the same elementary fields are used for \(PC/Y\), which is abelian, and Corollary 9.2 requires no angular hypothesis. These arguments prove part 3. In its variant \(\Gamma^+=\Gamma\), so only the abelian part of the lattice observation is needed. Extend each character to the product of the groups of the individual directions, and telescope its difference from the trivial character. The extra twists are lines. On each final elementary field the conditions of Propositions 12.1 and 12.2 persist by restriction. In the exchanged case a restriction inside the Cartan gives the ordered case. Theorem K and these propositions apply to the true second power as before. All induction constants cancel globally. No change of an arbitrary ternary test along the potential extension was used.

\subsection{A moving abelian three-extension}

\textbf{Theorem M.} Let \(F\) be a CM field containing \(C=\mathbb Q(\omega)\). Take one non-CM elliptic curve \(A\) over \(F\) or two such curves \(A\) and \(B\), geometrically nonisogenous. Let \(D/F\) be an abelian three-extension with this property for \textbf{each} curve, outside finitely many primes.

\begin{quote}
At absolute degree-one good primes moving \(D\) and having nonzero trace the quadratic elliptic root field is different from \(C\).
\end{quote}

One may use the common cubic of \S{}8.1 when each curve has projective images at three and five of order prime to three, by the calculation below.

Let \(L/F\) be finite Galois containing \(D\) and a CM Galois extension \(R/F\) with \(N=\operatorname{Gal}(L/R)\) solvable. There is no restriction on \(\operatorname{Gal}(R/F)\). Use \(E=L^H\) and \(K\triangleleft H\), with \(K\) contained and subnormal in \(N\). Require the tests below for some series with elementary abelian factors from 1 to \(N\), normal in \(NH\) and passing through \(N\cap\operatorname{Gal}(L/D)\). Consider simple \(H\)-factors of 
\begin{equation*}
N_j/(N_{j-1}(K\cap N_j)).
\tag{13.5}
\end{equation*}
 Assume

\begin{itemize}
\item
  every two-element of \(H\) acts trivially in odd characteristic,
\item
  every three-element of \(H\cap\operatorname{Gal}(L/D)\) acts trivially in characteristic different from three.
\end{itemize}

Then on \textbf{every cyclic tower T from E}, every pair \((m,n)\) of nonnegative symmetric degrees with \(m+n>0\) (take \(n=0\) for one curve), every finite representation \(\tau\) through \(TL^K/T\) and every native unitary Hecke character \(\xi\) on \(T\), one has 
\begin{equation*}
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes
              \operatorname{Sym}^n B_T\otimes\tau\otimes\xi)
\tag{13.6}
\end{equation*}
 meromorphic of finite order, with exact completed equation including all prescribed factors and units on both closed exteriors. Omit the second curve for the one-curve assertion. The joint signed Sato--Tate law holds in every relative class. No modularity, descent to the real subfield or torsion assumption other than a means to verify the stated moving-prime property is used. The theorem permits actual cubic actions on \textbf{arbitrarily large characteristic layers}. The inputs for each degree are finite. This conclusion has no assertion of an actual cusp on the final field. The finite extension used for twists may be enlarged as in Theorem L to any abelian extension of \(TL^K\) Galois over \(T\).

Here is the promised criterion for the moving-prime property. Take auxiliary primes different from three with projective orders prime to three. Use \(\theta_\ell\) for the three-primary ratio record in (10.12). At each ordinary good absolute degree-one prime with root field \(C\) their \(\theta_\ell\) must all be a \textbf{single common diagonal cubic value}, trivial under the prime-to-three order hypothesis at three. To compare the values use inverse reduction on the subgroup of cube roots, with embeddings consistent with \(\omega\). Let \(D\) be the field over \(F\) defined by the combined record modulo its intersection with this allowed diagonal subgroup. Use the trivial diagonal if the projective order at three is prime to three. In particular two auxiliary primes can replace the requirement at three by the difference of their two angular coordinates. In taking this quotient, view each record in its full three-primary residue group, even if the image is smaller than that group.

\textbf{The exclusion.}

At every good absolute degree-one ordinary prime with root field \(C\) away from the fixed finite omissions the arithmetic roots are a sixth unit \(u=s\omega^r\) times the primary generator and the conjugate pair, by unique factorization. By (10.12) each auxiliary projection is the reduction of \(\omega^r\). At three the two eigenvalues have the same residue since \(\lambda\equiv 1\bmod3\). If projective order is prime to three the matrix is scalar modulo three. Its integral discriminant is divisible by nine. For \(r\ne0\) the difference of the two roots has valuation exactly one half since \(\omega-\bar\omega=\sqrt{-3}\). This proves the stronger conclusion \(r=0\) when stipulated. Thus each such prime fixes \(D\). The same calculation on a base as in \S{}5.2 containing \(C\) with \(3\nmid[M:M\cap D]\) gives all genuine powers on that base. Indeed such ordinary discrepancies require three in the Frobenius order in \(M\) and simultaneously force restriction to \(M\cap D\) to be trivial. Apply \S{}5.3 at zero and the variance argument with weight one as in Corollary 11.3.

\textbf{Proof of Theorem M.} Use (13.2) for the top abelian field, then \S{}13.2 including the CM potential theorem for the selected degrees and the two binaries. In (13.3) the field \(P^J\) is now reached as follows.

Use the affine filtration of \S{}4.1 between the starting field and \(P^J\), with the lift of the same series witnessing (13.5). After removing the lower layer and the intersections with \(J\), each refined step has effective group \(V\rtimes Q\) with \(V\) elementary abelian, \(Q\) the faithful image of \(J\) on a simple section. The subnormal \(K_0\) acts trivially there since iterated commutators enter \(K_0\) by subnormality inside \(N_0\), giving a filtration with trivial factors stable under \(J\). Thus \(Q\) is nilpotent. Cross-characteristic triviality in (13.5) passes to the whole pertinent module for each primary operator by semisimplicity, then to restrictions and subquotients. Primary elements of quotients have primary lifts.

Every \(Q\) has odd order. In odd characteristic use the first test, and in characteristic two the normal two-group acts trivially by irreducibility. In characteristic three the normal three-group likewise acts trivially. On all steps before entering the kernel on \(D\), the translation module comes from the abelian quotient acting on \(D\) itself, so the action is trivial. On all other steps, every element in the original group of the step is a product of translations fixing \(D\) and a member of \(J\). If such an element fixes \(D\), that \(J\)-member acts with order prime to three on \(V\) by the second test, using the three-primary part of this member. Consequently each element projecting to \(Q\) with order there divisible by three \textbf{moves D}. This argument is applied before quotient by the action kernel, so there is no presumption that \(D\) lies inside the effective closure.

At an absolute degree-one unramified prime of the step base, take a Frobenius lift in \(P\). Its projection on \(D\) is the original one at the underlying prime of \(F\) since the relative residue degree is one. If the order on \(Q\) is divisible by three, the moving-prime hypothesis therefore excludes the Eisenstein field at nonzero trace. For all other odd prime divisors the primitive roots are automatically absent from a quadratic field.

\textbf{Strong change on each step.}

Apply the proof of Proposition 4.2 on the effective closure, with normal subgroup \(V\). Above the field of \(V\) all inputs are genuine by cyclic towers first through the solvable quotient \(Q\) and then inside \(V\). For every intermediate the comparison by adjoining that field is odd. Descent yields self-dual candidates, tempered and rational in arithmetic normalization by uniqueness and coefficient conjugation. At nonzero-trace absolute degree one, powering gives simple labels and the only possible wrong multipliers would require the excluded roots of unity. At zero trace the two binary roots square to minus the rational prime in arithmetic units. Their common odd-powered list has distinct entries and gives the prescribed binary by rationality, away from finitely many primes.

For clarity the comparison now works simultaneously on all intermediates of this one step. The signed phase test in Proposition 2.6 first identifies the good binary lists, and Proposition 2.7 recovers all its places. Compare each chosen higher degree tensored with that binary. At a vanishing binary trace the tensor first traces are automatically zero. Equality of good tensor lists follows by the same phase argument. At any power of vanishing binary trace first recover the squared lists from even multiples where binary trace is nonzero, and then the multiplicities of the two possible roots by the common odd power. Proposition 2.7 applies to the original symmetric power parameter, whose possible local basic types have the same binary and induced probes on all number fields. These arguments use only the binary and the chosen powers on the step base, rational elliptic polynomials and regular infinity. There is no totally real origin needed because the starting cusps were supplied in \S{}13.2, and all archimedean places here are complex. This proves the strong comparisons for the next step, even when a three-element acts on a layer of characteristic greater than three. Change the resulting true cusps cyclically to \(TP^J\). Apply ordinary Rankin or standard theory with the inducing line times the pullback of \(\xi\). A translated match between positive powers of the independent curves would give equal endomorphism characters after finite restriction, impossible for the two independent connected special linear factors by Faltings and the projective graph argument of \S{}2.3. Thus each term has exterior units. Project the local tensors and duals at each completion. The product of the induction constants is one for trace-compatible additive characters. Signed integral powers give the claimed finite-order meromorphic product. The prime cancellation and relative classes follow from the boundary theorem and the first-prime argument of \S{}2.4. Arbitrary finite overlap with the CM quotient has been included in the use of \(\Gamma\).

If the displayed moving-prime condition is known separately for two different abelian three-fields, one may use them separately in the group test for each curve, refining the series through each kernel by intersections or using separate filtrations from the same starting field. The final genuine pairs are still on the same elementary fields. The argument makes no claim that movement on the compositum forces movement on both factors.

\section{Examples at every height}

\subsection{A common half-plane and small exceptional sets}

We give two refinements of Theorem L for arbitrary pairs of degrees. The first widens the domain of the Euler product. The second gives the full equation after inserting suitable finite weights.

\textbf{A strip.} Start with a totally real ground field \(F\) and use Theorem L with both layer hypotheses. Thus the real or CM quotient may be arbitrary, the solvable kernel has no height bound, and \(K\) lies inside the kernel and stabilizer \(H\), normal in \(H\) and subnormal in the kernel. For every pair of nonnegative symmetric degrees \((m,n)\) with at least one positive, the \textbf{single true completed product} over every cyclic tower \(T\) on \(E\) has meromorphic continuation to 
\[
\Re s>b_{m,n}\qquad(b_{m,n}<1)
\]
 and is a unit on \(\Re s\ge1\). The two curves are non-CM elliptic curves over the original totally real \(F\), geometrically nonisogenous. One may take \textbf{all} native unitary lines on \(T\) and every finite twist through \(TL^K/T\). The width is fixed before choosing \(T\) or the twists, with no torsion assumption on either curve. If one family already has genuine cusps in every degree on the finitely many fields of the following calculation, the width may be taken \textbf{uniform in its entire degree}. There is no functional equation asserted here for the unrestricted pair.

One may even take a further abelian extension of \(TL^K\) Galois as a whole over \(T\), allowing every finite twist through that group. This last assertion retains \(T\) and its native line. After projection from a new intermediate above \(T\) the line must still come from \(T\), unless the line-splitting argument below applies.

\textbf{The comparisons.}

Use the totally real start of \S{}13.2 to choose the common field \(B\) for both systems once. It is this start that makes all powers available on a common upper field for the width refinement. The CM result of {[}ACC, Theorem 7.1.11{]} supplies only a specified finite list at a time. In \(P=BL\) take the finite list of \(J\) in \S{}13.2 containing the given \(K_0\) with elementary quotient. Over every \(P^J\) both curves have the true binary cusp, and both have their full true families over \(P^{J_2}\) of odd nilpotent degree over \(P^J\). These are exactly the two local inputs of Theorem H. Use (9.2) for the two designated degrees on each such field. There are only finitely many choices, so choose a common \(a<1\) above one half. All the estimates persist on towers with the same exponent. Degree zero requires no variance.

On any final tower field let the good power traces of the two candidates be \(u\) and \(v\), and \(d\) and \(e\) their respective errors (true minus candidate). The error of the pair is 
\[
dv+ue+de .
\]
 For the first two terms use (9.2) against a bounded list, and for the last one (9.2) twice. This proves absolute convergence of the correcting logarithm to the right of \((1+a)/2\), including unitary character twists. The individual bound for each true or candidate factor uses just its degree. If one family is genuine, its error vanishes and its size bound may vary with the degree without changing the abscissa. Finite omitted ratios are units there by temperedness and infinity agrees. The ordinary Rankin pair has no translated pole by the independent two-factor comparison over the odd top in \S{}2.3. Thus on each of these fields we have \textbf{holomorphic} continuation in this half-plane and units on the right exterior. The integral projection of \S{}13.2 gives the stated meromorphic result over \(T\).

\textbf{The extra abelian extension.}

Write \(M=TL^K\). For any finite-dimensional unitary Weil twist on \(T\) splitting into lines on \(M\) use the weight-stabilizer and central-lift argument of (13.2). The twist is a signed integral sum of inductions of lines on \(U=T(L^K)^I\), with \(I\) a subgroup of the restriction image in \(H/K\). This applies to all the stated finite extensions. Let \(H_1\) be the preimage of \(I\) in \(H\). The hypotheses on \(K\) and the two actions hold for \(H_1\), since each individual cross-characteristic operator in the layer tests is semisimple and acts trivially where required, also after restriction. The field \(U\) is a cyclic tower from \(L^{H_1}\). Thus the same argument applies with its additional native line. We may fix a single width by taking the maximum of the bounds over these finitely many subgroups before choosing \(T\). This proof also allows induction of a line from a new intermediate when its induction together with the other twist splits on \(M\). It assumes no such splitting for a general native character upstairs.

For \(k\) pairwise geometrically nonisogenous non-CM curves with the same common inputs and arbitrary fixed degrees, one has an unconditional analytic statement on each final field for the \textbf{ratio} of the true tensor product to the tensor of the candidates. Here tensor product denotes the Euler product of the tensor of local parameters. It is defined at first on the right of one. The logarithm of the good ratio converges absolutely on \(\Re s>(1+a)/2\) with a common \(a\) as above. Indeed telescope the traces using one error at a time. Every other factor is bounded by its dimension on every power. The same holds with an additional arbitrary unitary cuspidal test of any rank by the positive self-pairing in Theorem H. Finite omitted ratios are units there. This comparison is preserved under the finite list of projections whenever the test changes to the fields in use.

\textbf{Small exceptional sets.} Use the field hypotheses and the two curves of Theorem L. Before choosing any cyclic tower from \(E\), adjoin to \(E\) just the quadratic or trivial sign fields on the two sets of nonzero two-torsion points. Call the result \(E_0\). Its degree over \(E\) is at most four. For every cyclic tower \(T\) from \(E_0\), including \(E_0\) itself, there are explicit finite Galois records \(Q_a/T\) with decreasing exceptional sets \(B_a\) under pullback and 
\[
|B_a|/|\operatorname{Gal}(Q_a/T)|\longrightarrow0.
\]
 For \textbf{all pairs of positive symmetric degrees \((m,n)\)} and every integral virtual character \(f\) of the record group vanishing on \(B_a\), the single completed product 
\begin{equation*}
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes
                \operatorname{Sym}^n D_T\otimes f\otimes\tau\otimes\xi)
\tag{14.1}
\end{equation*}
 is meromorphic of finite order with its exact functional equation and units on both closed exteriors. Here \(\tau\) is any finite twist through the \(P\) of Theorem L, even with the extra abelian extension, and \(\xi\) is any native unitary line. The same records work simultaneously for all degrees. With one positive degree and one zero the result also holds. Over the initial fields without the sign enlargement one can use inductions of these weights, with all components included.

In particular take the high mixed examples of \S{}14.2 and any two geometrically independent non-CM curves over the given real quadratic. If both sign fields are trivial on the given \(E\), even with nontrivial cubic point fields, the assertion applies directly on \(E\) and all its cyclic towers. More generally the theorem works over arbitrary real or CM quotients satisfying the two layer tests. For fixed \(T\) and a fixed class of any further finite Galois extension of \(T\), the proportion excluded inside that class tends to zero by the same estimate and finite Chebotarev. This last density observation does not add arbitrary twists to (14.1).

\textbf{The records and their exceptional sets.}

Use on \(T\) the matrices modulo \(2^a\) of both curves and the finite normal record of the adjusted arithmetic Eisenstein generator \(\lambda_2\) from \S{}12.2 and its conjugate modulo \(2^a\), including \(C=\mathbb Q(\sqrt{-3})\). In detail take the record field of the two angular residues over \(C\) and its compositum with \(T\) and the matrix fields. The field over \(C\) is invariant by conjugation, and its group over the rationals is a two-group, since the adjusted generators are one modulo two. The group \(G\) of \(Q_a/T\) has a normal two-group with elementary abelian three-quotient since both residual permutations have positive sign.

Write \(c\) for the sign of \(C\). Put \(g\) in \(B_a\) if either curve meets the following test, writing \(t\) for its arithmetic matrix trace. 
\begin{equation*}
\begin{array}{ll}
  c(g)=-1:& t\equiv 0\pmod{2^a},\\
  c(g)= 1:& t\equiv u\lambda_2(g)+u^{-1}\bar\lambda_2(g)
                      \pmod {2^a}\quad\text{for some }u\in\mu_6 .
 \end{array}
\tag{14.2}
\end{equation*}
 The positive row is independent of orientation since all units are used. The negative row is invariant under generator powers since the exponent must be odd. In the positive row the common determinant and trace recurrence give the same invariance by powering the unit as well as the two records, and then using an inverse exponent. Thus the test is constant on all generators of conjugate cyclic subgroups.

By \S\S{}5.3 and 9.3 at absolute degree one on every field of the calculation, a discrepancy at any degree forces this test. For inert \(p\) the nonzero trace case is impossible by the odd-power argument. At split \(p\) a zero trace is already settled, and a discrepancy at nonzero trace has the indicated two angular roots. Each test has limiting Haar measure zero by the open projection and two unipotent variations as follows. The projection on each individual two-adic image contains an open subgroup by {[}Se72{]}. Its commutator closure contains an open subgroup of the special linear group as in \S{}12.5. Even after adjoining \(C\) these commutators preserve the angular data. For a fixed matrix with first row \((a,b)\) and second row \((c,d)\), left multiplication by an upper then a lower elementary matrix of sufficiently small parameters \(x\) and \(y\) changes the trace to \(a+d+xc+yb+xyd\). This is nonconstant by invertibility, so each specified trace occurs on a set of Haar measure zero by integration in \(x\) and \(y\). Average translates by these two unipotents and use invariance of Haar measure. Indeed after passing to \(TC\) the angular records are abelian, so those variations exist in the kernel of the angular records for each individual curve. They operate on either coset by left multiplication, even the negative coset. Projecting to one curve and the angular data at a time suffices. There are only finitely many choices of the unit. Compactness and continuity from above prove the density assertion.

\textbf{A comparison over a field with both true binaries.}

Suppose first \(T\) itself has both true binaries and an odd solvable Galois comparison \(M\) with true families. Brauer-induce \textbf{one} on \(G\) from elementary subgroups \(J\) with the corresponding line weights. Multiply the formula by \(f\), retaining its full restriction in each term. Let \(U=Q_a^J\). Both binaries change strongly to \(U\) by \S{}13.3. The Sylow two of \(J\) is inside the normal two-group, hence subnormal in \(G\), so \(Q_a^{J_2}\) is reached by cyclic steps. Its compositum with \(M\) has both symmetric families. It is Galois of odd solvable degree over \(U\), by restriction into the product of the original odd group and \(J/J_2\). Thus the candidates on \(U\) exist afresh, independently of any high-degree nonnormal change.

Use Lemma 9.3 on \(U\) with record \(J\), which is nilpotent. Every local trace discrepancy there forces (14.2), because the good degree-one test on \(U\) has this property and the set is stable under generator powers. Therefore with the weight \(f|_J\) both true parameters can be replaced simultaneously by their candidates on the whole local groups, as in (12.22). Tensoring the two identities is legitimate on the support, even though we use only one copy of the weight. The resulting product is a signed product of Rankin pairs on cyclic towers over \(U\), since \(J\) is nilpotent and monomial. The exterior unit assertion follows by projective independence on the common true field. This proves (14.1) without \(\tau\) in this relative case.

\textbf{Putting back the mixed fields.}

First decompose the extra twist \(\tau\) by the line formula (13.2) over \(Y=TL^K\). Each inducing field is a tower from the corresponding intermediate \(L^{H_1}\) by adjoining \(T\), and both action tests persist. In the projection argument of \S{}13.2 on each such field, again Brauer-induce one, keeping \(f\) as an extra restriction. The component fields after adjoining the tower have the hypotheses of the preceding comparison. Their restricted record groups are subgroups of \(G\) with the same normal two-group property, and (14.2) uses exactly the restricted records. Every field still contains the two sign fields from \(E_0\). Apply that comparison and project. This proves (14.1) even if the record fields overlap any of the preceding fields.

Finally if a cyclic tower \(T\) on \(E\) does not yet contain \(E_0\), use the result on \(TE_0\) and project, giving the indicated induced weights. The density statement refers to the field \textbf{after} adjoining the two signs. No limit of completed products has been used. In the special case of \S{}5.2, after adjoining \(C\) and all the two-torsion, the record is a two-group. Lemma 9.3 applies directly, so an arbitrary native cusp of any rank can be paired with a single power on the complement, by using the actual candidate and changing the test along towers inducing the finite characters. The usual translated pole proviso applies on each constituent. The same proof applies simultaneously to any finite list of elliptic systems for which the binary and odd comparisons hold, taking the union of their exceptional sets.

One can also use three or four pairwise geometrically nonisogenous curves in the preceding finite-weight assertion over a totally real ground field. Include in the joint record and the union of exceptional sets every curve for which a discrepancy is replaced. Allow one unrestricted degree and one pair of degrees \((1,1)\) or \((1,2)\), or two such pairs. For a pair of these small degrees the tensor is genuinely cuspidal on the component fields by \S{}2.7. Pair the two blocks by Rankin theory, using the candidate for the unrestricted degree on the support of the weight. Over a common genuine field the connected derived image is a product of the special linear groups. Indeed it projects fully onto every pair by \S{}2.3, and a subdirect Lie algebra of the sum of the simple factors is then the full sum. Induct on their number, since a graph identifying the final factor with a simple quotient of the preceding sum identifies it with one of its summands. Thus disjoint nonempty blocks have inequivalent endomorphism actions even after further restriction, excluding translated poles. The strip assertion follows as well, by the one-error comparison above.

\subsection{The high mixed fields}

We now give fields used throughout the examples. Begin with \(N_1=C_q\) and an independent \(C_r=\langle s\rangle\) for an odd prime \(r\ne q\), acting trivially on \(N_1\). Here \(q\) is prime and may be two. Let \(k\) be generated over the binary field by a primitive \(r\)-th root of unity. Set 
\[
V_2=k[N_1],\quad N_2=V_2\rtimes N_1,\quad
                  K_2=V_2,\quad B_2=k e_1 .
\]
 Use the additive group of the group algebra. The action of \(N_1\) is left translation, \(s\) acts by the primitive scalar, and \(e_1\) denotes the identity coordinate. The orbit of this vector spans the module over the binary prime field. The point subgroup \(B_2\) has trivial core in \(N_2\) and is normal in \(K_2\).

For \(i\ge3\) take \(A=N_{i-1}\), \(B=B_{i-1}\) and \(D_0=V_{i-1}\). Let \(k_i\) be the prime field of characteristic three for odd \(i\) and two for even \(i\). Use 
\begin{equation*}
\begin{aligned}
 U_i&=k_i[A]/k_i[A]^{D_0},&
 V_i&=U_i\big/\bigcap_{a\in A}a[U_i,B],\\
 N_i&=V_i\rtimes A,& K_i&=V_i\rtimes K_{i-1},&
 B_i&=[V_i,B]\rtimes B .
 \end{aligned}
\tag{14.3}
\end{equation*}
 Here \([U_i,B]\) is the span of the differences under \(B\). The automorphism \(s\) permutes the basis through its action on \(A\) with no scalar on these layers. Both quotients are stable under it. Averaging over \(D_0\) alone gives \([V_i,D_0]=V_i\). It is important that no averaging over the whole of \(A\) or over \(s\) is required.

For the induction assume \(B\) core-free in \(A\) and \(D_0\cap B<D_0\). For \(v\in D_0\setminus B\) use the linear functional given by 
\[
\mathbf1_B-\mathbf1_{Bv}.
\]
 It is left \(B\)-invariant and has zero sum over every \(D_0\)-orbit, since right translation by \(v\) preserves each such orbit by normality. Thus it descends to \(V_i\) and kills \([V_i,B]\). It detects the identity coordinate. In particular \([V_i,B]\) is proper. In odd characteristic the positive support forces a member of the kernel of the \(A\)-action to lie in \(B\). In characteristic two intersect the supports \(B\cup Bv\) for two distinct nonidentity right cosets in \(BD_0\), possible because \([D_0:D_0\cap B]\) is then a nontrivial power of three. The kernel again lies in \(B\), hence is trivial by normality. The last quotient in (14.3) gives trivial intersection of the translates of \([V_i,B]\). Projection to \(A\) followed by intersection with \(V_i\) proves core-freeness of \(B_i\) in \(N_i\). Its subnormality in \(N_i\) and \(K_i\) follows by induction since \(B_i\) is normal in \(V_i\rtimes B\) by the coinvariant quotient.

The Fitting subgroup of each \(N_i\) for \(i\ge3\) is \(V_i\). The preceding group has trivial normal core at the new prime, by induction from the binary Fitting subgroup at level two. A normal subgroup at any other prime centralizes \(V_i\) and is trivial by faithfulness. The same proof works for \(K_i\) with the restricted faithful action. For \(q=2\) the group \(N_2\) is itself a two-group. For odd \(q\) its Fitting subgroup is \(V_2\) by faithfulness. Consequently \(K_h\) has Fitting height \(h-1\) for either choice.

Use Lemma 4.1 at each step with the identity vector, which generates all the required quotients under translation. At the first binary layer over the totally real starting field arrange one flip above each real place of the ground field. Its image is conjugate to \(e_1\). At later layers retain that section involution by the odd-kernel and paired-coordinate arguments of \S{}4.2. The latter is applied to the regular module before taking the quotient.

The resulting \(G_1=N_h\rtimes C_r\) has derived group \(K_h\), generated first by commutation with \(s\) on \(V_2\) and then with each preceding kernel. In fact \([G_1,K_h]=K_h\). The normal closure of the chosen real flip is \(K_h\) by translation, scalar multiplication and the same commutators. At the third layer the image of the identity coordinate in \(V_3/[V_3,B_2]\) is nonzero by the functional above, and its representative is fixed by \(s\). This remains true for \(r=3\), even though the cubic cannot be averaged in characteristic three. At the last step varying the new inertia prime outside all earlier ramification sets gives distinct normal closures.

\textbf{An arbitrary fixed real quadratic base.}

Fix any real quadratic \(X\) and any cyclic cubic field over the rationals. Use them for \(N_1=C_2\) and \(C_r=C_3\) respectively, with the notation meaning that their compositum has these two Galois factors. Let \(h\ge4\), let \(L\) realize \(G_1\) over the rationals and put 
\[
H=B_h\rtimes\langle s\rangle,\quad
             E=L^H,\quad M=L^{B_h},\quad R=L^{K_h}.
\]
 Then \(R\) is the initial compositum and the maximal totally real field of \(L\), and \(E\cap R=X\). Some conjugates of the flip belong to \(H\) and others do not, giving mixed signature. The largest subnormal subgroup in \(H\) is \(B_h\) over either base. Indeed an element projecting nontrivially onto the cubic would, by repeated commutation on \(V_2\) in the level-two quotient, force all of \(V_2\) into the projection of that subgroup, contradicting \(B_2<V_2\). The core over the rationals is trivial by core-freeness in \(N_h\). By \S{}4.1 the common smallest tower is \(M=ER\), cubic over \(E\).

The group above the maximal real subfield of the minimal closure over \(X\) still has height \(h-1\). If \(I\) is the core of \(H\) in \(K_h H\), the intersection of all its \(G_1\)-conjugates is trivial. Thus \(K_h\) embeds in the product of its images modulo those conjugates. The images are isomorphic, and height is monotone on subgroups and quotients and takes the maximum on products. The image in the closure \(L^I\) is precisely the group over \(R\cap L^I\), its maximal real subfield.

For the permutation obstruction over \(X\), the stable closure of \(s\) contains \(K_h\) in its derived subgroup by successive commutation. Its fixed points include the identity coset and the coset given by the third-layer vector above. The average number of fixed points on \(K_hs\) is one by transitivity of \(K_h\). Over the rationals both base cosets modulo \(K_hH\) lift to fixed points since \(N_1\) commutes with \(s\), and the identity coset again lifts at least twice. The average there is two. Thus the permutation varies on a coset of the derived group of the stable closure. Every element of that coset normally generates the closure. Any subnormal subgroup containing one contains the closure, and every line on it is constant on that coset. This applies after conjugation as well, excluding even a complex span of such inductions. Auxiliary towers do not alter the obstruction by the invariants argument of \S{}4.1.

Every non-CM elliptic curve over \(X\) is modular {[}FLHS, Theorem 1{]}. Thus \(M\) has the genuine family by {[}NT, Theorem A{]} and cyclic changes. On the path from \(X\) to \(E\) the effective complements are quotients of the cubic by \S{}13.2. In characteristic three the action on each simple module is trivial. In characteristic two the only nontrivial step is an alternating quartic. Thus the binary over \(E\) is true by \S{}5.1. Apply \S{}5 to every native binary on every tower over \(E\). All simultaneous twists through the remaining relative cubic are sums of lines. For an independent second curve the rank-two coincidence is excluded by \S{}2.3. For all pairs of degrees the odd descent of Lemma 2.4 over \(E\) gives the signed prime law by \S{}2.4 with each relative cubic character, also after a tower.

Take Theorem L, part 3, with \(R\) the real subfield just constructed, \(K=B_h\) and \(L\) as above. On these examples with \(Y=TM\) one may even use a native ternary on \(T\) in place of the second power. Indeed (13.2) only requires inducing fields reached by cyclic changes since \(Y/T\) is cyclic of order dividing three. Thus we can apply Corollary 9.2 and Theorem K directly on the components over \(T\) or \(TC\). For \(m=2\) keep the ordinary orders. For \(m=1\) cyclic cubic change of the test keeps it cuspidal or splits it into three lines. A quadratic change of a ternary cusp stays cuspidal, so no binary match arises. For \(m>2\) all ranks are too small.

\subsection{Diagonal fields at all depths}

\textbf{Proposition 14.1.} Fix any real quadratic field \(F\), any \(h\ge4\) and any \(n\ge2\). Use \(K_j\) of Theorem K and \(K_1=C=\mathbb Q(\sqrt{-3})\). There are infinitely many totally imaginary non-CM fields \(Z\) containing \(F K_{n-1}\), with the following properties.

\begin{enumerate}
\item
  Their smallest cyclic tower from either \(F\) or the rationals is \(Z K_n\), of degree \textbf{three} over \(Z\). The minimal normal closure over the rationals has Fitting height \(h-1\) over its maximal totally real subfield. The permutation over each of \(F\) and the rationals is outside even the complex span of inductions of lines from cyclic towers.
\item
  For \textbf{every} non-CM elliptic curve over \(F\), every positive symmetric degree \(m\), every cyclic tower \(T\) on \(Z\), every unitary ternary cusp native to \(T\) and any native unitary line, the \textbf{cube} of the full unweighted completed product has finite-order meromorphy and the exact cubed functional equation, with both closed exterior unit properties apart from the ordinary translated equal-rank possibilities. In particular its unpowered logarithmic derivative is globally meromorphic with the reflected identity. No torsion hypothesis is imposed. If the curve has a two-point on \(T\) one has the \textbf{single product} itself with its exact equation. All finite twists through \(TK_n/T\) are allowed too.
\item
  In these assertions the ternary factor may be the true symmetric square of any geometrically independent non-CM curve over \(F\), without exterior exceptions. All the lower ray fields through \(K_{n-1}\) already lie in \(Z\). Thus for \(n>2\) the first cubic ratio of \S{}11.5 alone is vacuous here.
\end{enumerate}

Take the high mixed field \(E\) of \S{}14.2 for this \(F\) and \(h\). Use \(L\) for its minimal normal closure over the rationals and \(M/E\) for the intrinsic cubic there. In the notation of \S{}14.2 write \(G=N_h\rtimes\langle s\rangle\), \(H=B_h\rtimes\langle s\rangle\), \(E=L^H\) and \(M=L^{B_h}\). The fields \(L\) and \(K_n\) are disjoint over the rationals. Indeed the only quadratic subfield of \(L\) is \(F\). At level two the binary module is generated by commutators with \(s\), and at every subsequent level the newest module is generated by commutators with the preceding kernel by (14.3). Thus any quadratic quotient factors through the initial \(C_2\times C_3\). Every nontrivial Galois subfield of the odd-rotation dihedral field \(K_n\) contains \(C\), since killing a reflection in a quotient kills the entire group.

Let \(t\) generate \(\operatorname{Gal}(K_n/K_{n-1})\) and take in the direct product over the rationals 
\[
H'=(B_h\times1)\rtimes\langle(s,t)\rangle,\qquad
                          Z=(L K_n)^{H'} .
\]
 Then \(E K_{n-1}\subset Z\), and 
\[
Z K_n=Z M=M K_n .
\]
 This field is cubic over \(Z\) by the displayed subgroup. Further \(Z\) is reached by cyclic steps from \(E\). First adjoin \(K_{n-1}\) in a solvable Galois extension, then take the cyclic cubic given by the diagonal in \(C_3\times C_3\). Since \(Z\) contains \(C\) and the mixed field \(E\), it is totally imaginary and cannot be CM, whose subfields are all totally real or CM.

The largest subnormal subgroup in \(H'\) for either ground field is \(B_h\times1\). Indeed its projection lies in \(B_h\) by \S{}14.2 and the graph property then forces the second coordinate to be one. Conversely \(B_h\times1\) is subnormal. This proves the minimal tower assertion by (4.1). Taking invariants of the permutation under the entire second factor gives exactly the permutation on \(E\). For an induction of a line from a subnormal subgroup, taking such invariants gives zero or an induction of a line from the projected subnormal subgroup, by the kernel-orbit calculation of \S{}6.3. Thus the obstruction of \S{}14.2 passes to \(Z\) on both bases, also with auxiliary solvable fields.

\textbf{The closure and products.}

The core of \(H'\) over the rationals is trivial since its projection is in the core of \(H\) and projection is injective on \(H'\). The minimal normal closure is therefore \(L K_n\). Its subgroup generated by all conjugations is the product of the corresponding subgroup of \(L\) with the entire dihedral group. In fact conjugating the second component of one complex conjugation by rotations gives all rotations by taking differences, since two is invertible on the rotation group. Conjugating the first component independently gives differences generating the full subgroup \(J\) generated by real conjugations in that coordinate (the subgroup denoted by \(K_h\) in \S{}14.2, distinct from the ray fields here). For the last statement the quotient of \(J\) by the normal subgroup generated by those differences is cyclic of order at most two and central under \(G\), whereas \([G,J]=J\) by the same layer commutators as above. The remaining paired conjugation now gives the reflection itself. The height is therefore the maximum of \(h-1\) and two. Varying the fresh primes in \S{}14.2 outside the fixed ramification set gives infinitely many distinct closures.

The binary cusp on \(E\) is given by \S{}14.2 and passes to \(Z\) by cyclic changes. The full symmetric family on \(M\) passes to \(M K_n\) in the same way. Apply Corollary 11.3 to the cubic \(Z K_n/Z\). Finite twists there are sums of lines. The second curve has its true binary already on \(E\), and independence excludes the translated equal-rank poles. This proves Proposition 14.1. Here \(B_h\) with a subscript denoting a layer is a subgroup of the mixed Galois group. The angular fields of Theorem K will be written as composita when both notations occur.

Let \(Z_1\) be the field over \(Z\) fixed by the intersection of the projective three-image with the normal Klein group. This is a cyclic cubic or trivial extension. On \(Z_1\) the single equation always holds. In fact on this field the projective image lies in the Klein four. In (10.13) the preimages on the four- and six-letter components then have cyclic linear image of order dividing four. Scalar reduction at a discrepancy forces the primary unit to be its sign, so Theorem J works on each component. Projection gives the square, and Proposition 14.1 gives the cube. The same argument works on \(Z\) itself whenever (10.1) holds for the fresh candidates on each four-letter component of (10.13). There is no compatibility requirement on those characters across components.

\subsection{Single products without a two-point}

Here \(F\) denotes the fixed real quadratic, \(E\) the mixed field and \(Z\) its angular extension of \S{}14.3. Fix \textbf{any} of the mixed fields \(E\) in \S{}14.2, or \textbf{any} of the totally imaginary fields \(Z\) of \S{}14.3, at any height and any ray depth there. There are infinitely many pairwise geometrically nonisogenous non-CM elliptic curves, already over the rationals, for which on that field and every cyclic tower above it the \textbf{single unweighted} completed equations of Theorem J hold in every positive symmetric degree against \textbf{every} native ternary cusp, with the native line and relative cubic twists there. On the fixed field the curves can simultaneously have

\begin{enumerate}
\item
  full image \(\mathrm{GL}_2(\mathbb F_2)\) on two-torsion,
\item
  image containing \(\mathrm{SL}_2(\mathbb F_3)\) on three-torsion, with the whole determinant image allowed by the field,
\item
  no rational point of order five.
\end{enumerate}

In particular the linear case in Lemma 10.3 and the two-point hypothesis of Proposition 14.1 both fail already at the bottom. This is a family of single products for general native tests. It does not assert that the isogeny in Theorem J can be dispensed with for an arbitrary curve.

\textbf{A family with explicit local data.}

Write \(Y\) for the chosen field. Take the rational curve 
\[
y^2+(1-t)xy-ty=x^3-tx^2,\qquad P=(0,0)
\]
 with integral \(t\equiv 1\bmod6\). Its discriminant is \(t^5(t^2-11t-1)\) and \(c_4=t^4-12t^3+14t^2+12t+1\) by the Weierstrass formulas. The tangent at \(P\) is \(y=0\), giving \(2P=(t,t^2)\). The line \(y=tx\) through \(P\) and \(2P\) gives \(x(x-t)^2=0\), whence \(P+2(2P)=0\). Thus \(P\) has order five. At both two and three there is good reduction with order divisible by five by prime-to-residue-characteristic injectivity. The Hasse bound forces order five at both. The traces are \(-2,-1\) respectively.

Take a prime \(p>5\) unramified in the normal closure of \(Y\) and of good reduction for all earlier curves. Impose \(t\equiv p\bmod p^2\) by the Chinese remainder theorem. The discriminant has valuation five and \(c_4\) is a unit there, giving multiplicative reduction with Tate parameter valuation five over the unramified splitting field. This excludes CM. Potential multiplicative reduction at \(p\) also excludes geometric isogeny to the earlier curves, by invariance of potential good reduction under isogeny or by the inertia action. The Tate-curve description gives a transvection on the torsion at two and one at three, since neither prime divides five. Indeed adjoining an \(n\)-th root of the Tate parameter over the maximal unramified extension for \(n=2,3\) has ramification index \(n\) by the valuation.

\textbf{Images and twists.}

The Frobenius at three has odd trace on the binary field, so acts by a three-cycle on the nonzero two-torsion. Together with the transposition at \(p\) this gives the full symmetric group on three letters. At two the trace squared divided by determinant is \(2\) modulo three. Thus the eigenvalue ratio \(u\) has \(u+u^{-1}=0\) there, giving projective order four. Its action on the four lines is a four-cycle. Together with the three-cycle from \(p\) the projective group is \(S_4\), since its order is divisible by twelve and it contains an odd permutation. A transvection and a conjugate with distinct fixed line give the upper and lower elementary unipotents in a suitable basis and generate \(\mathrm{SL}_2(\mathbb F_3)\). The determinant supplies the full linear group over the rationals.

The absolute group of the normal closure of \(Y\) contains inertia at \(p\), and therefore its entire normal closure in these images. This gives the whole two-image and at least the special linear three-image. Even the product of these two groups occurs jointly. Powers of a common inertia generator separate the transvections of the two prime orders, then conjugation gives the assertion. The determinant at three is the cyclotomic character. Thus the two stated images over \(Y\) follow, also when \(Y\) contains \(C\).

Finally twist by a quadratic character ramified at another fresh prime unramified in the closure of \(Y\) and away from five and the earlier curves' bad primes. Both diagonal characters at five are now nontrivial over \(Y\) since the original ones were the trivial and cyclotomic characters. Thus there is no \(Y\)-rational five-point. The isogeny is preserved, the mod-two image is unchanged, and the projective three-image and the inertia transvection at \(p\) are unchanged. The preceding normal-closure argument still applies. One may choose the new prime of good reduction also for the present untwisted curve. At each new iteration take \(p\) away from all preceding bad primes. The quadratic twists do not alter the geometric isogeny classes.

The two analytic inputs are those of \S\S{}14.2--14.3, using the binary change and the genuine symmetric family over their relative cubics. Apply Theorem J with \(\ell=5\). This establishes the claim, including the exact equation at the auxiliary place and every native character, with the ordinary degree-two proviso.

\textbf{An isogeny only after adjoining C.} For infinitely many real quadratic fields \(F\) there are infinitely many pairwise geometrically nonisogenous non-CM curves over \(F\) with this property. On \textbf{every} mixed field \(E\) of \S{}14.2 from \(F\) and any cyclic cubic over the rationals, \textbf{every} curve of this family has all the unweighted single equations of Theorem J on \(E\) and all its cyclic towers. Every positive symmetric degree, every native unitary ternary cusp, every native line and all finite twists through the relative cubic are allowed. There is no cyclic isogeny over \(E\) of degree two, three or five. The two- and three-images are full linear groups. The two five-isogeny lines become individually rational over \(EC\), where \(C=\mathbb Q(\sqrt{-3})\). No exceptions depending on \(E\) are required. As in Theorem J, the only possible exterior poles occur in the ordinary degree-two translated match.

\textbf{The ordered lines.}

We use the classical modular curves and Fricke involution in Diamond--Shurman, \emph{A First Course in Modular Forms}. The ordered pair of distinct cyclic subgroups of order five on a middle curve is parametrized by \(X_0(25)\). In fact from a chain of two five-isogenies the kernel of the second and the dual kernel of the first are distinct precisely when the composite kernel is cyclic of order 25. Reconstruct the chain from the pair by quotienting the middle curve by the two lines and dualizing one quotient. All these operations are rational on the moduli problem and reversal of the chain is \(w_{25}\).

Here is the genus count. The index is 30 by counting the projective line modulo 25. The parabolic translation has one orbit of length 25 and five fixed points (the second chart has first coordinate divisible by five). There are two elliptic fixed points of order two by the two roots of minus one modulo 25, and none of order three. Thus \(g=1+30/12-6/2-2/4=0\). The two rational cusps zero and infinity are exchanged by \(w_{25}\). Choose a rational coordinate \(x\) placing them at zero and infinity. The involution has form \(x\mapsto d/x\) for a positive rational \(d\). Positivity follows from its real fixed point represented on the upper half-plane by \(i/5\), fixed under \(\tau\mapsto-\bar\tau\) as well. We may take \(d=5\) explicitly. Normalize \(x\) to have its pole at infinity and leading Fourier coefficient one. Let \(\Delta_{\mathrm{mod}}\) be the normalized weight-twelve modular discriminant. The modular function \(\Delta_{\mathrm{mod}}(\tau)/\Delta_{\mathrm{mod}}(25\tau)\) has pole order \(24\) at infinity, zero order \(24\) at zero by the Fricke transformation, and no other zeros or poles. Indeed at a cusp of denominator five, represented by \(a/5\), take a matrix of determinant one with first column \((a,5)^t\) and lower right entry \(e\). After this change the second argument is \(5a-1/(\tau+e/5)\), so periodicity and inversion give order one for each discriminant after removal of the weight factor. Thus the quotient is \(x^{24}\) by normalization. Inversion \(\tau\mapsto-1/(25\tau)\) sends it to \(25^{12}\) divided by itself. Hence \(d^{24}=25^{12}\) and positivity gives \(d=5\).

The middle \(j\)-map is nonconstant with finite fibres since a nonspecial elliptic curve has only finitely many ordered pairs of five-lines.

\textbf{Quadratic fields and the descent of the pair.}

For a real quadratic \(F\) the twist interchanging the two lines by \(FC/F\) has affine chart 
\begin{equation*}
x=u+\sqrt{-3}\,v,\qquad u^2+3v^2=d=5 .
\tag{14.4}
\end{equation*}
 This is because \(\bar x=d/x\) is exactly the descent relation. Infinitely many such \(F\) give a rational point over \(F\). Pick rational \(v\) in a small interval about zero, impose valuation one of \(d-3v^2\) at a fresh large prime splitting in the splitting field of that polynomial, and put \(F=\mathbb Q(\sqrt{d-3v^2})\). At a prime with a simple root the valuation is imposed modulo the square of the prime. Weak approximation and choosing unramified primes in the preceding fields give infinitely many different real quadratics. Omit \(\mathbb Q(\sqrt5)\). Now fix \(F\). The conic is rational over \(F\) by the chosen point.

At an \(F\)-point away from cusps, branch points and exceptional \(j\)-values the middle \(j\) lies in \(F\). Choose an elliptic model over \(F\) with this \(j\). Its two lines are fixed individually over \(FC\) and exchanged by the other coset. Indeed the moduli isomorphisms are unique up to the two scalar signs, so the ordered and unordered Galois actions on subgroups are independent of the chosen model. The image over \(FC\) is diagonal in this basis and contains a nonscalar because its determinant is cyclotomic modulo five and has a nonsquare value since \(FC\) does not contain \(\mathbb Q(\sqrt5)\). Only the two given lines could be invariant for the whole \(F\)-action, and they are exchanged. This proves absence of an \(F\)-isogeny of degree five. The full five-image lies in the split Cartan normalizer of order 32.

\textbf{Other torsion images.}

For completeness one can simultaneously retain full projective actions at two and three. Apply the ordinary Hilbert irreducibility theorem over the number field \(F\) to the finite Galois extension of the rational function field of (14.4) cut out by these \textbf{projective} actions on the generic middle curve. This is a single finite specialization problem as in Serre, \emph{Topics in Galois Theory}. A model over the function field is obtained from the rational \(j\)-function off 0 and 1728. The projective actions do not depend on its quadratic twist.

Over the complex numbers the twist (14.4) is just the ordered-line curve. The middle modular group is the subgroup of \(\mathrm{SL}_2(\mathbb Z)\) diagonal modulo five, by choosing the two distinguished lines as coordinate axes. Its action on projective torsion is reduction in the uniformizing lattice, up to basis or duality. More explicitly lift loops away from the cusps and elliptic points to paths from a point of the upper half-plane to its translates by these matrices. Transport of the lattice torsion along a path gives the indicated projective action, since the model is locally the lattice family up to sign and the signs disappear. Pulling back the ordered-line chart removes only finitely many points, which the paths can avoid. The group contains the upper and lower elementary matrices of step five. Their reductions generate the special linear groups at two and three. Thus the geometric projective images contain \(S_3\) and \(A_4\) respectively. Over \(F\) the determinant sign at three is also present since \(F\) is real. Hilbert irreducibility therefore gives infinitely many specializations with projective images \(S_3,S_4\). At three the preimage of \(A_4\) must be the whole \(\mathrm{SL}_2(3)\), since the only involution there is scalar. Hence the two linear images are full.

These specializations give non-CM curves. Indeed in the CM case over a subgroup of index at most two the three-image would centralize the endomorphism ring modulo three, which contains a nonscalar matrix. The reduction of the endomorphism ring modulo three injects into the endomorphisms of the torsion by factoring maps killing the torsion through multiplication by three. The centralizer of a nonscalar two by two matrix is commutative. This is incompatible with the full linear group whose derived group is nonabelian. Finite fibres of \(j\) and Faltings finiteness up to quadratic twist as in \S{}7.1 give the independent family.

\textbf{Uniformity on every mixed target.}

In \S{}14.2 the group of the closure \(L\) over \(F\) is \(K_h\rtimes C_3\) with abelianization exactly the cyclic three, by the scalar commutation on the first mixed layer and commutation with the preceding kernel on every later layer. Thus \(L\) contains no quadratic extension of \(F\). Each of the two- and three-division fields has group with cyclic-two abelianization, and the five-image is a two-group. A nontrivial common quotient with any one of these solvable groups would give a common prime cyclic quotient. This is impossible, so each image is preserved over \(L\), hence also over \(E\). In particular there are still no small isogenies over \(E\).

The true binary over \(E\) and the true symmetric powers over the specified relative cubic hold by \S{}14.2 for each of the curves over \(F\). The hypotheses of Theorem J hold over \(E\) by the two lines on \(EC\). Apply that result, with all cyclic towers and all the indicated tests and twists. By Proposition 10.4 this example also permits the mixed product with an additional actual candidate cusp of unrestricted degree from the same curve.

\subsection{A single rational family for all the original diagonal fields}

\textbf{Proposition 14.2.} Fix \textbf{any} real quadratic field \(F\). There is one infinite family of pairwise geometrically nonisogenous non-CM elliptic curves over the rationals with the following simultaneous properties on \textbf{every original Z} of \S{}14.3 constructed from \(F\), with every height, every ray depth and every choice of the initial cyclic cubic.

\begin{enumerate}
\item
  On \(Z\) the image on two-torsion is \(S_3\), that on three-torsion is \(\mathrm{SL}_2(3)\), and there is \textbf{no rational cyclic isogeny of any prime degree}. In degree five the image permutes an unordered pair of lines and fixes no line. For each prime greater than five the image contains the full special linear group.
\item
  On \(Z\) and every tower of cyclic extensions above \(Z\), all positive symmetric degrees have \textbf{single unweighted completed functional equations against every native unitary ternary cusp}, with any native unitary Hecke twist and any relative cubic twist. They have meromorphy of finite order and units on both closed exteriors subject only to the usual rank match in degree two. In particular the true second symmetric power of any geometrically independent non-CM curve over \(F\) is allowed without the exception.
\item
  The fields need no further change, even to a cubic independent of the comparison. The two-torsion field is nonabelian and the distinguished projective three-cubic is independent of the comparison cubic over \(Z\).
\end{enumerate}

Thus the curve need not be adapted to the individual fields. The field construction itself still uses the ray comparison in \S{}14.3. This does not assert the unweighted theorem for all curves on those fields.

\textbf{A rational parameter and two local conditions.}

Use the genus-zero ordered-line curve \(X_0(25)\) of \S{}14.4, with the middle elliptic curve and its pair of order-five subgroups. Reversal is the Fricke involution. The quotient \(Y\) parametrizes the unordered pair, has genus zero and has a rational point from the cusp pair. In the coordinate of \S{}14.4 it has parameter \(x+d/x\). The middle \(j\)-invariant is a nonconstant rational function with finite fibres. Away from 0 and 1728 the pair on the middle curve for a rational value of the parameter is Galois-stable on any model over the rationals, since the scalar automorphisms preserve both lines. We always avoid the branch and exceptional points. The following are nonempty open local conditions on \(Y\).

\begin{itemize}
\item
  At seven take the curve 
\[
y^2=x^3+7x+7^2 .
\]
 Its discriminant has valuation three, and adjoining \(t=7^{1/4}\) and scaling by \(t\) gives \(y^2=x^3+x+t^2\), of good reduction. Over the maximal unramified field the generator changing \(t\) to \(it\) induces an order-four automorphism on the good special fibre with square minus one. Indeed it scales the two reduced coordinates by \(i^{-2},i^{-3}\) or the inverse pair, and the square is negation. On every odd prime torsion away from seven the inertia operator \(J\) has \(J^2=-1\) and determinant one. Hence it has two distinct opposite eigenvalues and Frobenius interchanges the eigenlines since \(7=-1\bmod4\). At five both lines are defined over the residue coefficient field \(\mathbb F_5\). This gives the required \textbf{unordered} local pair and a point of \(Y\) over \(\mathbb Q_7\). The same argument works throughout a neighborhood, simultaneously for every odd torsion prime different from seven. In fact the coefficient valuations \(1,\ge2\) in the short model suffice. They persist on an open neighborhood of the indicated \(j\)-value by varying the nonzero constant coefficient, where the derivative of \(j\) is nonzero. Quadratic twisting changes no projective actions.
\item
  At a fresh rational prime \(q>7\) take a Tate curve with Tate parameter \(q^5\). Its roots of unity line and the line generated by \(q\) give a stable pair on five-torsion, hence a point of \(Y\). The condition \(v_q(j)=-5\) is open there. On every curve with this \(j\)-valuation, after at most a quadratic twist the Tate parameter has valuation five. This rules out CM and gives a nontrivial inertia transvection on every prime torsion of order \(\ell\ne5\). For \(\ell\ne q\) use ramification of the radical over the maximal unramified field. For \(\ell=q\) first adjoin the \(q\)-th roots of unity, of ramification degree \(q-1\), leaving the valuation prime to \(q\). In odd characteristic an extra quadratic scalar can be killed by squaring, and on two-torsion the scalar has no effect.
\end{itemize}

These local arguments use the Tate curve and good reduction comparisons of Silverman, {[}Sil{]}, {[}SilA{]}. They work with the usual dual conventions too. The odd-prime inertia at seven in particular gives \textbf{absolute irreducibility} over the rational ground field for every odd \(\ell\ne7\), since a stable line over the algebraic closure would have to be one of the two interchanged lines.

\textbf{A single finite Hilbert specialization.}

Put \(C=\mathbb Q(\omega)\) and take the fixed finite field \(F K_2\) using the first cubic of Theorem K. Apply Hilbert irreducibility over the rationals with the preceding local opens, to the compositum of this constant extension and the projective torsion fields at \(2,3,5,7\) over the parameter line \(Y\). Use the usual weak approximation form of Hilbert irreducibility over number fields (Serre, \emph{Topics in Galois Theory}). We require the full generic finite group on specialization. In particular over \(F K_2\) the specialized images contain the geometric images. One may choose a model over the function field from the nonconstant \(j\)-map. All projective actions are independent of its scalar twist.

For clarity, over the complex numbers the relevant modular group on the middle lattice is the subgroup of \(\mathrm{SL}_2(\mathbb Z)\) preserving the \textbf{unordered} pair of coordinate lines modulo five. This follows by the moduli description, or by quotienting the ordered cover by interchange. The geometric projective actions contain its reductions. Indeed lift the loops by paths from an ordinary point in the upper half-plane to its matrix translates, avoiding the deleted or branched points. The lattice family describes the middle curve locally up to sign, disappearing in projective action, as in \S{}14.4. At two, three and seven the upper and lower elementary matrices of step five generate the corresponding projective special linear groups. At five take the reductions of 
\begin{equation*}
\begin{pmatrix}2&0\\0&3\end{pmatrix},
             \qquad\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\tag{14.5}
\end{equation*}
 They have determinant one and lift by elementary generation. Projectively they give a Klein four with no common fixed line since the first fixes only the coordinate lines and the second exchanges them. The entire projective five-image lies in the split normalizer, a two-group. At three the projective group over \(F K_2\) is exactly \(A_4\) by determinant, and at two the whole \(S_3\) is present.

For every \(\ell>5\) the rational image is irreducible, by the first local condition or the seven-specialization, and contains a transvection by the second local condition. Conjugating to a distinct fixed line supplies both elementary directions, generating \(\mathrm{SL}_2(\mathbb F_\ell)\). This perfect group survives on every field with solvable normal closure, since restriction to the closure already retains it. Taking \(q\) of good reduction for all the earlier curves at each repetition gives an infinite family, since potential good reduction is invariant under geometric isogeny and the new curve has negative \(j\)-valuation at \(q\).

\textbf{All the fields at once.}

Let \(L\) be the mixed normal closure of \S{}14.2 and use \(K_n\) of \S{}14.3 with \(n\ge2\). The group of \(L K_n/FC\) is 
\[
\operatorname{Gal}(L/F)\times C_{3^{n-1}}
\]
 by the disjointness of \S{}14.3. The first factor has abelianization cyclic three by \S{}14.4. In particular the product has no quadratic quotient. Thus the two-image over \(FC\) survives on \(L K_n\), since a nontrivial quotient of \(S_3\) has a quadratic quotient. The five-image over \(FC\) likewise survives since it is a two-group. Both therefore survive on \(Z\).

The projective three-field over \(C\) has group \(A_4\) and its unique cubic quotient field \(D\) over \(C\) is the sign-resolvent cubic of an \(S_4\) over the rationals. Conjugation over the rationals acts by inversion on this cubic. Over \(FC\) the projective image is still \(A_4\) by specialization, and \(FD\ne F K_2\) since the full image survives even there. Every cubic quotient of \(\operatorname{Gal}(L K_n/FC)\) factors through the product of the original \textbf{rational cyclic cubic} with the angular direction \(K_2/C\). Conjugation fixing \(F\) and nontrivial on \(C\) acts trivially on the former and by inversion on the latter. Hence its only inversion-stable quotient on which it acts as minus one is the latter. This excludes \(FD\) from \(L K_n\). Every nontrivial quotient of \(A_4\) has a cubic quotient, so the projective three-image stays full on \(L K_n\). The linear image over \(Z\) is then all of \(\mathrm{SL}_2(3)\) since a projective involution cannot lift to a noncentral involution. In particular the projective cubic stays independent even after adjoining the relative ray cubic. This proves all the residual claims.

Finally the analytic inputs are the genuine binary on \(Z\) and the true upper powers on \(ZK_n\) of \S{}14.3. The rational curves are also curves over \(F\). Their five-image satisfies (10.11), and (11.18) holds by construction. Apply Corollary 11.3. The relative cubic twists on each further tower are sums of lines. The independent curve has its true binary by \S{}14.2 and cyclic restriction. The maximal heights, minimal towers and failure of the permutation span test are the original ones of \S{}14.3 without alteration.

\subsection{A common cubic over infinitely many real quadratics}

\textbf{Proposition 14.3.} There are infinitely many real quadratic \(F\) such that over each \(F\) there are infinitely many distinct geometric invariants of non-CM elliptic curves \(A\) with the following properties. Write \(C=\mathbb Q(\omega)\) and \(D_\kappa\) as in Theorem K. Then 
\[
F(A[2])=F D_\kappa,\qquad
          \operatorname{Gal}(F(A[3])^{\mathrm{proj}}/F)=S_4,
\]
 where the projective field denotes the field cut out by the action on the four three-torsion lines. Its normal Klein fixed field is also \(F D_\kappa\). The curves can be chosen pairwise geometrically nonisogenous. This permits a \textbf{fixed field}, independent of all the members, in the following construction.

\textbf{The angular field is \(C(\sqrt[3]{2})\).}

As seen in \S{}11.1, \(D_\kappa/C\) is cyclic cubic with inversion by conjugation. By Kummer theory its defining class in \(C^\times/C^{\times3}\) is conjugation invariant because the inversions on the Galois group and on the cubic roots of unity cancel. Equivalently if an eigenvector has eigenvalue \(\omega\) for a rotation then so does its conjugate. Thus the class squared is represented by the rational norm, and we may use a rational radicand. Since the ray character is unramified away from two and three, its class is represented by \(2^i3^j\) by valuations. At 31 a prime generator is \(2+3\sqrt{-3}\) up to sign. Its primary choice is one modulo two, so that prime splits completely. Two is a cube there (\(4^3\equiv 2\)), but three is not (\(3^{10}\equiv 25\bmod31\)). Hence \(j=0\bmod3\). Nontriviality gives the assertion.

\textbf{Two division fields.}

Consider the smooth projective plane cubic with affine equation 
\[
a^3=2(b^3+1)
\]
 and origin \((0,-1)\). At an affine point over \(F\) take 
\begin{equation*}
A_{a,b}:\quad y^2=x^3-6abx-2(a^3+2b^3).
\tag{14.6}
\end{equation*}
 Its roots are \(a r+b r^2\) for the three roots of \(r^3=2\). Direct substitution gives the equation, and the elliptic discriminant is 
\[
-16\cdot108(a^3-2b^3)^2=-6912 .
\]
 Thus the three roots are distinct and the permutation action on them is precisely the one on the cube roots. The field over \(F\) is \(FD_\kappa\) since \(F\) is a real quadratic. By the resolvent calculation of \S{}7.1 the three partitions of the four cyclic order-three subgroups are permuted like the cube roots of \(-\Delta/27=256\). Indeed for a short equation with coefficients \(A_0,B_0\) the four abscissae have polynomial 
\[
x^4+2A_0x^2+4B_0x-A_0^2/3.
\]
 The three values \(x_1x_2+x_3x_4\) and its two analogues have polynomial \((z-2A_0/3)^3+\Delta/27\). The splitting field of that resolvent is again \(FD_\kappa\).

We impose on the point a reduction \((a,b)=(16,1)\) at a degree-one place over 31. The coefficients then reduce to \(A_0=-3,B_0=-12\) and \(\Delta=1\). The three resolvent values all lie in the residue field, so Frobenius on the four lines belongs to the Klein group. It is nontrivial. Indeed the squares of the three pair sums with one fixed root are \(z-2A_0\), since the sum of all roots is zero. Their residues are \(4+\{10,19,2\}\), from the three cube roots of \(-1/27\). Of the three values \(6,14,23\) only \(14\equiv 13^2\bmod31\) is a square, by quadratic reciprocity. This is the pattern of a nonidentity Klein element acting on the three pairs of opposite sums. Thus not all four roots are rational there. The projective group maps onto \(S_3\) and contains a nontrivial Klein element. The conjugation action on the three such elements is the full \(S_3\), hence the group is \(S_4\).

\textbf{Infinitely many parameters.}

Intersect the parameter cubic with the line \(b=ta-1\) through its origin, for rational \(t\). The residual quadratic and discriminant are 
\[
(1-2t^3)a^2+6t^2a-6t=0,\qquad 12t(2-t^3).
\]
 Require \(0<t<1\), \(t\equiv 4\bmod31^2\) and \(t\equiv 2\bmod25\). At 31 the discriminant has valuation one, the leading coefficient is a unit, and the repeated residue root is \(16\), giving \(b=1\). At five the leading coefficient has valuation one and the linear and constant coefficients are units. There are two distinct five-adic roots by the two slopes, or Hensel applied also in the reciprocal coordinate. One has valuation minus one. Use the place for this root. Then \(b\) also has valuation minus one. The elliptic discriminant is a unit there and \(c_4=288ab\) has valuation minus two, so \(j\) has valuation minus six. This gives non-CM and a fixed finite place of potential multiplicative reduction.

At a further odd prime away from \(2,3,5,31\) unramified in all preceding fields require valuation one of \(t\). Weak approximation meets the conditions and the new discriminant has valuation one there. This gives infinitely many distinct real quadratic fields \(F\) and points of degree two on the parameter cubic. All but finitely many of these points are nontorsion. To see this, bound the prime-to-residue-characteristic torsion at two separate good primes of the parameter cubic, using reduction degrees at most two.

Fix such a field and a nontorsion point. Multiples approaching the given point simultaneously at the indicated places above five and 31 exist by compactness of the product of the local elliptic groups, taking differences of multiples and translating back. The open residue and valuation conditions persist. The nonconstant \(j\)-function has finite fibres, giving infinitely many distinct invariants. Finally a fixed non-CM curve has only finitely many geometric invariants in its geometric isogeny class represented over \(F\). The homomorphism lattice has a sign action, so twisting by that sign realizes an isogeny over \(F\), and Faltings finiteness applies. Thus we can choose pairwise geometrically independent members.

\textbf{Consequence.} For each of the infinitely many real quadratic fields \(F\) just found fix its entire elliptic family and choose any cyclic cubic over the rationals. For any \(h\ge4,n\ge2\) there are infinitely many totally imaginary non-CM fields \(X\) containing \(F K_{n-1}\), with smallest tower from either \(F\) or the rationals equal to \(XK_n\) of degree three over \(X\). Their minimal normal closure over the rationals has Fitting height \(h-1\) above its maximal real field. The permutation is outside the complex span of tower-line inductions over either base.

For \textbf{every curve of the same infinite family}, every positive symmetric degree, every tower \(T\) from \(X\), every unitary ternary cusp native to \(T\), every unitary line there and every finite twist through \(TK_n/T\), the actual single completed product is meromorphic of finite order with the exact equation and both closed exterior unit properties, allowing the ordinary degree-two dual poles. The ternary can be the true second symmetric power of any geometrically independent non-CM curve over \(F\) with no such poles. At \(X\) the first curve has \textbf{no two-point, no cyclic three-isogeny}, and its three-image is the full \(\mathrm{SL}_2(3)\). Thus the degree-two point condition on the original single-product assertion of Proposition 14.1 has not been imposed, even collectively. We use an alignment with a fixed angular field, not a claim for arbitrary curves.

\textbf{The field.}

Use \S{}14.2 with \(F\) in place of its \(X\). Write \(L/\mathbb Q\) for its mixed closure with group \(N_h\rtimes\langle s\rangle\), \(E=L^{B_h\rtimes\langle s\rangle}\). Put \(D=D_\kappa K_n\). This is generalized dihedral with odd rotations by Theorem K. Every nontrivial Galois subfield contains \(C\) since killing one reflection in a quotient kills all rotations by squaring. Thus \(L\cap D=\mathbb Q\) since the only quadratic in \(L\) is \(F\). Use \(d_\kappa,d_n\) generating the two order-three subgroups of the indicated factors over \(C\). In the direct product put 
\begin{equation*}
H=(B_h\times1)\rtimes\langle(s,d_\kappa,d_n)\rangle,
       \qquad X=(LD)^H,\qquad M=(LD)^{B_h\times1}.
\tag{14.7}
\end{equation*}
 Then \(XK_n=XD_\kappa=M\). The largest subnormal subgroup inside \(H\) over either base is \(B_h\times1\) by projecting to \(L\) as in \S{}14.2. The same projection on the core gives triviality over the rationals. Taking invariants under the full \(D\)-factor carries the permutation to the one of \(E\) and preserves membership in the line span by the kernel calculation in \S{}14.3, proving the obstruction. Vary \(L\) as in \S{}14.2 to get infinitely many \(X\). The real conjugation subgroup projects onto the corresponding group of \(L\) with height \(h-1\), and lies in the product of that group with the height-two dihedral group. Thus its height is exactly \(h-1\). The field \(X\) contains \(C\) and the mixed field \(E\), so cannot be CM.

The field \(X\) is also obtained from the diagonal field \(Z\) of \S{}14.3 by a cyclic cubic. Indeed in the group defining \(Z\) with the extra factor \(D_\kappa\) the two order-three directions over \(B_h\times1\) are independent, and \(H\) is the inverse image of their diagonal. In particular the binary of any of the curves over \(F\) has genuine change to \(X\) by \S{}14.2. The true upper family is available on \(M\) by modularity over the real quadratic \(F\), Newton--Thorne and cyclic change.

\textbf{No field exclusions for the family.}

Fix any member \(A\). Let \(P\) be its projective three-field over \(F\). We have 
\[
P\cap LD=F D_\kappa .
\]
 Indeed the intersection contains this \(S_3\) resolvent by (14.6) and the resolvent calculation, and the only remaining possibility is \(P\) itself since the normal Klein subgroup is minimal normal in \(S_4\). If \(P\) were contained, we would have a surjection from \(\operatorname{Gal}(L/F)\times\operatorname{Gal}(D/\mathbb Q)\) onto \(S_4\), with the \(S_3\) quotient supplied by the second factor alone. The first factor would map inside the Klein group and centralize a subgroup acting on its three nonidentity elements by all permutations. Thus its image would be trivial. A generalized dihedral group cannot surject onto \(S_4\) since it is metabelian. This proves the claim without avoiding even one field of the varying family.

It follows that the projective image over \(X\) contains the Klein group because even over \(LD\) that group survives. Its image on the resolvent is the full rotation group of order three by (14.7). Thus it is \(A_4\), its cubic is \(M\), and \(X(A[2])=M\) by (14.6) and the resolvent calculation. All hypotheses of \S{}10.5 hold. This proves the single assertion including all further towers and relative cubic twists. The second-curve case uses the true binary change of \S{}14.2 for that other curve, followed by the ordinary adjoint transfer. Independence excludes the translated poles by \S{}2.3.

\subsection{An explicit curve without prime isogenies}

\textbf{Example 14.4.} For every \(h\ge4\) and \(n\ge2\) there are infinitely many totally imaginary non-CM fields \(X\), lying on cyclic towers over examples of Proposition 14.1 at height parameter \(h\) and ray depth \(n\), with the following simultaneous properties.

\begin{enumerate}
\item
  \(X\) contains \(K_{n-1}\), and \(XK_n\) is its smallest cyclic tower from the rationals or from the initial real quadratic \(F\), of degree three over \(X\). Its permutation is outside the complex span of line inductions on cyclic towers over either base. The Fitting height of the minimal normal closure above its maximal real field is \(h-1\).
\item
  The fixed rational curve 
\[
A:\ y^2+y=x^3-x
\]
 over \(X\) has \textbf{no rational cyclic isogeny of prime degree}, even allowing the prime to vary. Its two-image is cyclic three, its three-image the full special linear group, and its image at every larger prime contains the full special linear group.
\item
  Nevertheless all conclusions of \S{}10.5 hold, in particular the \textbf{single} unweighted equation against every native ternary cusp on every cyclic tower from \(X\), in every positive symmetric degree, including all native unitary lines and all twists through the remaining cyclic cubic. There is no qualification on the test at any prime. The same holds for quadratic twists over \(X\) that retain binary and upper modularity, in particular every quadratic twist of this curve over \(X\) by the ordinary twisting operation.
\end{enumerate}

This removes the point assumption on this family without replacing it by any rational cyclic isogeny. There is a field relation in the construction. The result does not cover every original field of Proposition 14.1 or every elliptic curve on the new fields.

\textbf{The curve.}

The invariants are \(\Delta=37\), \(c_4=48\). Thus the curve is semistable with multiplicative reduction at 37 and non-CM. The numbers of points over the fields of orders two and three are five and seven respectively. In both cases the right side vanishes everywhere and the left has exactly two zeros, and one adds the point at infinity. At 37 the Tate parameter over the unramified splitting field has valuation one. Inertia has a transvection on every prime torsion group. For primes different from 37 use the full ramification of the radical of the Tate parameter over the maximal unramified field. At 37 first adjoin the 37th roots of unity, of ramification index 36. The valuation there is still prime to 37, giving the nontrivial unipotent action over this field too. These facts use the Tate-curve description of multiplicative reduction.

The order-three permutation at the prime three on the nonzero two-torsion and the order-four projective element at two on the three-torsion follow from the odd trace and the trace-square ratio two respectively, as in \S{}14.4. With the transvections this gives the full images. The two-field \(D_2\) has group \(S_3\) and quadratic field \(\mathbb Q(\sqrt{37})\) by the discriminant of the cubic giving the two-torsion. The projective three-field \(D_3\) has group \(S_4\) and sign field \(C=\mathbb Q(\sqrt{-3})\) by determinant.

For clarity here is the elementary large-prime check. For \(\ell\ge5\) a stable line over the rationals would give two diagonal characters unramified away from \(\ell\) since multiplicative inertia away from \(\ell\) acts unipotently. Their restrictions to inertia at \(\ell\) are the trivial and cyclotomic characters in some order. For multiplicative reduction use the Tate curve. At good reduction one can see this directly from the formal group. If the stable line has nonzero reduction, inertia fixes its reductions injectively, hence the line pointwise. If it lies in the formal group, a nonzero point has parameter of valuation \(1/(\ell^d-1)\) with \(d=1\) or \(2\) the height. Indeed in \([\ell](t)/t\) the constant term is \(\ell\), all coefficients before degree \(\ell^d-1\) vanish modulo \(\ell\), and the coefficient at that degree is a unit by the ordinary or supersingular formal group law over \(\mathbb Z_\ell\) (Silverman, \emph{The Arithmetic of Elliptic Curves}, Chapters IV--V). The extension over the maximal unramified field generated by this point has degree at most \(\ell-1\) from the line action. The valuation excludes \(d=2\). For \(d=1\) divide its parameter by \(\zeta_\ell-1\) and reduce the unit. Inertia acts trivially on the residue, so the linear coefficient of multiplication on the parameter identifies the character with the cyclotomic character. The other character follows by determinant.

There is no nontrivial finite character of the rationals unramified at all finite primes, by the discriminant bound. Thus the two characters would be globally one and cyclotomic, forcing \(\ell\) to divide both five and seven. This proves irreducibility. The transvection and one of its conjugates with a different fixed line generate \(\mathrm{SL}_2(\mathbb F_\ell)\) by elementary matrices. This perfect subgroup survives restriction to every field with solvable normal closure.

\textbf{Independent finite fields.}

Let \(D_\kappa\) be the cubic extension of \(C\) cut out by the mod-two primary generator in \S{}5.3 before norm pullback. It is Galois over the rationals with inversion action of conjugation. It ramifies at two with full inertia there. Indeed the generator chosen to be one modulo three, applied to principal ideals of elements one modulo three, takes all nonzero residues modulo two by the Chinese remainder theorem. Equivalently its ray character on the local units at two is the nontrivial reduction character, up to inversion. The ray field \(K_n\) of Theorem K is unramified away from three. Thus they are disjoint over \(C\).

Set \(D=D_2D_3D_\kappa K_n\). Over \(C\) its group is 
\begin{equation*}
S_3\times A_4\times C_3\times C_{3^{n-1}} .
\tag{14.8}
\end{equation*}
 To check this, the \(A_4\) field has inertia of order three at 37, whose normal closure in \(A_4\) is the whole group. It is disjoint over \(C\) from the two angular fields. The \(S_3\) field is still full over \(C\) by its distinct quadratic and has no nontrivial common quotient with the other factors over \(C\) since their abelianizations are odd. In particular the only quadratic subfields of \(D\) lie in \(C(\sqrt{37})\). Indeed every quadratic character restricts over \(C\) to one through the \(S_3\) sign, which already extends to the rationals.

Use \(F=\mathbb Q(\sqrt5)\) and the mixed example \(E\) with closure \(L\) of \S{}14.2, writing \(G_1=N_h\rtimes\langle s\rangle\) and \(E=L^{B_h\rtimes\langle s\rangle}\). The abelianization of \(G_1\) is \(C_2\times C_3\). The fields \(L\) and \(D\) are disjoint. To verify also the cubic part, any homomorphism \(\operatorname{Gal}(D/\mathbb Q)\to C_3\) restricts trivially on the symmetric three-factor and is inverted by conjugation on every remaining abelian cubic coordinate. For \(A_4\) this is the action of an odd permutation on \(A_4/V_4\). Thus \(D\) has no cyclic cubic subfield over the rationals. A nontrivial solvable common quotient would have a prime cyclic quotient, impossible by the quadratic and cubic checks.

\textbf{Tying the cubic fields.}

In (14.8) choose a three-cycle \(d_2\) of the first factor, a three-cycle \(d_3\) of the second, a generator \(d_\kappa\) of the third and a generator \(d_n\) of the order-three subgroup of the last. Write \(V\) for the normal Klein in \(A_4\). In the direct product over the rationals let 
\begin{equation*}
B=B_h\times V,\qquad
      H=B\rtimes\langle(s,d_2,d_3,d_\kappa,d_n)\rangle,\qquad
                       X=(LD)^H,\quad M=(LD)^B .
\tag{14.9}
\end{equation*}
 The missing coordinates in \(B\) are identities. This field \(X\) contains the diagonal field \(Z\) of Proposition 14.1 attached to \(s,d_n\). It is reached by a tower from \(Z\). Indeed inside the subgroup for \(Z\) first impose the alternating condition in the first factor of (14.8). Modulo \(B\) the resulting group is abelian since the \(L\) and last coordinates are already tied. The subgroup \(H\) is the inverse image of a subgroup of this abelian group. All steps can be refined to prime cyclic ones. In particular \(X\) has the true binary by \S{}14.2 and cyclic changes.

The largest subnormal subgroup inside \(H\) over either initial base is \(B\). Its projection on \(G_1\) must be inside \(B_h\) by \S{}14.2, forcing inclusion in \(B\). Conversely the Klein is normal and \(B_h\) subnormal. Thus \(M\) is the smallest cyclic tower. Its true powers come from the rational curve by modularity, Newton--Thorne over the rationals and cyclic changes. The projection of \(H\) to \(G_1\) gives the original point subgroup. Taking invariants by the full \(D\)-factor carries the permutation to that of \(E\) and any induction along towers to zero or another such induction as in \S{}14.3. This proves nonmembership for both bases. \(X\) is totally imaginary since it contains \(C\), and cannot be CM since it contains \(E\).

The core of \(H\) projects trivially to \(G_1\) and hence equals \(V\). The subgroup generated by real conjugations in the normal closure projects onto the corresponding group of \(L\) and embeds into its product with \(\operatorname{Gal}(D/\mathbb Q)/V\). This latter group has height at most two since over \(C\) the only nonabelian factor left in (14.8) is \(S_3\), and the commutator of the full group projects into \(A_3\) in that factor and into the abelian factors elsewhere. Thus the height over the maximal real field is \(h-1\). Varying \(L\) through infinitely many normal closures gives infinitely many \(X\), since a single finite normal closure contains only finitely many subfields.

Finally \(M=XK_n=X D_\kappa=X D_2\) by (14.9), and \(X D_3/X\) has group \(A_4\) with cubic subfield \(M\). Thus \S{}10.5 applies. The two and three actions have no invariant line, and the large-prime calculation excludes all higher prime isogenies. For a quadratic twist the even residual and all projective images persist, and the symmetric powers on \(M\) are twisted by the corresponding powers of the quadratic character. This proves all the assertions. For the independent cubic assertion of \S{}14.3 take this same curve over an original \(Z\) of Proposition 14.1 with \(F=\mathbb Q(\sqrt5)\). The projective three-field over the rationals has group \(S_4\). Its sign field is \(C\) and its extension over \(C\) has inertia of order three at 37 with normal closure \(A_4\). The ray field \(K_n\) is unramified there. Thus the projective field intersects \(K_n\) exactly in \(C\). The product of the projective field and \(K_n\) has no quadratic subfield except \(C\), since both groups over \(C\) have odd abelianizations. The product has no cyclic cubic subfield over the rationals since conjugation inverts both cubic coordinates. As above it is therefore disjoint from \(L\) of \S{}14.2 with this \(F\). Here use \(M=L^{B_h}\) as in \S{}14.3. Over \(ZK_n=M K_n\) in the notation of \S{}14.3, the projective three-image remains full alternating. It is full alternating already over \(Z\), so its distinguished cubic \(Z_1/Z\) is cubic and independent of \(ZK_n/Z\).

On \(Z_1\) the relative ray degree is still three. The original two-field is independent as well. It has the quadratic subfield \(\mathbb Q(\sqrt{37})\), absent from the product of \(L\), the projective field and \(K_n\), whose only quadratic characters come from \(F\) and \(C\). Its symmetric-three image therefore survives in full. Thus the single unweighted conclusion at \(Z_1\) is not obtained by trivializing the comparison or by creating a rational two-point.

\section{A fixed cubic at five and nonsolvable finite twists}

\subsection{The untwisted modular curve}

\textbf{Lemma 15.1.} Fix in advance any finite extension \(D\) of the rationals containing \(C=\mathbb Q(\sqrt{-3})\). For infinitely many real quadratic fields \(F\) there are infinitely many pairwise geometrically nonisogenous non-CM curves \(A\) over \(F\) satisfying the following simultaneously.

\begin{itemize}
\item
  The \(j\)-invariant is a cube in \(F\). Over \(FD\) the projective three-image is exactly the Klein four.
\item
  Over \(F\) the five-image preserves an unordered pair of distinct lines. Over \(FD\) its projective image contains the Klein four (14.5), with no common fixed line.
\item
  The two-image over \(FD\) is \(S_3\). For every prime \(\ell>5\) the image over \(F\) contains \(\mathrm{SL}_2(\mathbb F_\ell)\).
\end{itemize}

In particular if \(D\) is solvable Galois over the rationals, these curves have no rational isogeny of prime degree even over \(FD\). We will take \(D\) to be a single prescribed angular field ramified at five. It does not depend on the chosen \(F\) or on the curves.

\textbf{The parameter curve.}

Let \(Y\) be the unordered parameter line of \S{}14.5. Let \(J\) denote the middle \(j\)-invariant on \(Y\). Take the smooth projective normalization \(B\) of 
\begin{equation*}
v^3=J .
\tag{15.1}
\end{equation*}
 This is a geometrically connected genus-one curve over the rationals with rational origin. Here are the ramification and group checks.

Geometrically \(Y\) has degree fifteen over the \(j\)-line. The sheets are the unordered pairs from the six lines of a two-dimensional space over \(\mathbb F_5\). The projective special linear group acts transitively on these pairs. For instance it is transitive on the lines and the point stabilizer has the translations on the remaining five. The stabilizer of an unordered pair is the normalizer of the diagonal in this projective group, of order four. Thus the order-three elliptic generator has no fixed sheet. The parabolic of order five has none either, since it permutes the six lines as a single fixed line and a five-cycle. Using the usual modular uniformization (Diamond--Shurman), \(J\) therefore has five geometric zeros of order three and three geometric poles of order five. This also follows by pulling the cusp count on the ordered-line curve through reversal. The image of the cusp pair zero and infinity is a rational pole.

The cover (15.1) is consequently of degree three, totally ramified exactly at the three geometric poles. Riemann--Hurwitz gives \(2g-2=-6+3\cdot2=0\). The unique point over the rational pole is rational. Take it as origin. For a model \(y^2=x^3+a x+b\) the three-line resolvent on the four projective three-torsion points has equation 
\[
(Z-2a/3)^3+\Delta/27=0
\]
 by the pairing sums in \S{}14.6. Since \(J=c_4^3/\Delta\), its splitting field over \(C\) with the parameter adjoined is exactly that of a cube root of \(J\). Thus geometrically the cover is the fixed cover of the Klein group in the projective three-action. It kills the three-cycle quotient while retaining the involutions.

\textbf{Geometric actions.}

For the middle model over the rational function field of \(B\), the projective images on the geometric group contain 
\begin{equation*}
S_3,\qquad V_4,\qquad V_4,\qquad
                    \mathrm{PSL}_2(\mathbb F_7)
\tag{15.2}
\end{equation*}
 at \(2,3,5,7\), respectively. Here the five-group indicated is the group of (14.5). Indeed over \(Y\) the varying lattice has the subgroup of the integral special linear group preserving the unordered pair modulo five. The loop calculation of \S\S{}14.4--14.5 gives its simultaneous projective reductions. By the Chinese remainder theorem and elementary generation one can prescribe these reductions independently, since each special linear group over a prime field is generated by elementary matrices which lift to the corresponding matrices trivial at every other indicated prime. The three-action over \(Y\) is projective special linear, hence alternating four, and the kernel of its cubic quotient gives precisely the geometric subgroup for (15.1). This proves (15.2) on \(B\). Lifting loops around the parameters where the elliptic curve is defined only up to scalar sign causes no issue for projective actions. One can remove all those parameters before using the ordinary unbranched covering spaces. The other containment at three over any field containing \(C\) follows directly from the displayed resolvent.

\textbf{Local opens on this particular cover.}

Use the local conditions of \S{}14.5 with seven and one fixed \(q>7\). At seven the middle invariant for \(y^2=x^3+7x+7^2\) reduces to \(1728\) and is a seven-adic cube by Hensel's lemma. The inertia of order four and the line exchange by Frobenius provide the local point of \(Y\), hence a point of \(B\). The same open coefficient conditions as in \S{}14.5 apply. At \(q\) take a Tate parameter \(q^{15}\), giving two stable five-lines and a \(j\)-invariant equal to \(q^{-15}\) times a principal unit, hence a cube. This supplies a second open on \(B\) with \(v_q(J)=-15\). We allow perturbation inside each open. Neither consists of finitely many points.

At these opens over local fields of degree one, every odd \(\ell\ne7\) has absolute irreducibility by the order-four inertia and Frobenius exchange at seven. For all \(\ell>5\) the \(q\)-adic Tate argument supplies a transvection since \(\ell\) does not divide 15, including at \(\ell=q\) after adjoining \(\mu_q\) first. This gives the full special linear subgroup for every \(\ell>5\) once irreducibility at seven-torsion is known. The \(q\)-condition also gives non-CM. These statements concern the middle elliptic curves, not the parameter curve \(B\).

\textbf{Quadratic specialization followed by infinitely many curves in each field.}

Use the degree-two rational map \(B\to B/\{\pm1\}=\mathbb P^1\) given by the chosen origin. Remove its finite branch locus. The real elliptic curve supplies a nonempty real open where a fibre has two real points. The two finite-place opens just constructed map to nonempty opens by local invertibility after shrinking. On the rational line use Hilbert irreducibility with these three local opens. For the finite specialization take the Galois closure over that line of the extension of the function field of \(B\) obtained by adjoining the Galois closure of \(D\) as constants and the four projective torsion fields. The generic full group is retained. Thus a chosen point in the fibre has real quadratic residue field \(F\) with degree-one completions at the two indicated primes, and over \(FD\) its projective images contain (15.2). More explicitly, the subgroup fixing the function field of \(B\) and the constants specializes to the corresponding subgroup fixing the point field and the constants. It contains the geometric images of (15.2). One can also include all preceding quadratic fields in the constants to require a new \(F\) each time. This use of Hilbert irreducibility is the finite-cover weak approximation form as in \S{}14.5. It requires no rank hypothesis on \(B\) over the rationals.

All but finitely many of the selected degree-two points of \(B\) are nontorsion. Bound the prime-to-residue-characteristic torsion by reduction at two distinct good primes of \(B\), allowing residue degrees at most two. The two bounds together bound the order. Fix one such point \(P\) and \(F\). Choose finitely many additional places of \(FD\) by Chebotarev, outside the primes of bad reduction and ramification. Impose the following Frobenius conditions in their local neighborhoods. They apply to the specialized actions of the Galois group over \(FD\).

At two retain a transposition and a three-cycle. At three independent local conjugacies in the full permutation group would lose the distinction among double transpositions. Over \(FD\) the geometric problem at three is the full Klein group with its three nonidentity elements naturally distinguished by the three roots of the resolvent. On \(B\) use the ordering given by \(-c_4/(3v)\) and its two multiples by the cube roots of unity, after translating by \(2a/3\). These labels are rational functions over \(C\) on the open and identify the three nontrivial permutations by the pairing they preserve termwise. Retain one Frobenius of each of the three double-transposition types, distinguished in this labelled finite \'etale cover.

At five a fixed unordered pair gives a canonical distinction between permutations preserving each of the two lines and those interchanging them. Require a nontrivial diagonal projective element and an interchanging element. These suffice for absence of any rational line. To retain the full group (14.5), require also the diagonal \textbf{involution} and an interchanging \textbf{involution with square determinant class}, as supplied by (15.2). In the split normalizer over five the diagonal involution is unique. An interchanging element of square determinant class together with it gives the full projective special-linear intersection in that normalizer. At seven retain an element with no invariant line over \(\mathbb F_7\), available in the projective special linear group, for example the class of the determinant-one rotation with square minus one. This ensures irreducibility, and \(q\) already supplies the transvection.

The finitely many conditions persist in neighborhoods of \(P\) in the corresponding completions, by the finite \'etale description or by separability and Hensel lifting on the good reductions. Shrink at the two places above seven and \(q\) as well. The multiples of \(P\) approaching \(P\) simultaneously there form an infinite set, by compactness of the product of the local elliptic groups and taking differences of multiples. They retain all conditions over \(F\) and \(FD\). The nonconstant \(J\) has finite fibres. As in \S{}14.6 the homomorphism lattice of two geometrically isogenous non-CM curves gives a sign twist realizing an isogeny over \(F\), and Faltings finiteness gives only finitely many \(j\)-values in that geometric isogeny class over \(F\). Select an infinite independent subfamily. This proves the claim.

\subsection{A CM family without real descent}

\textbf{Proposition 15.2.} There exist CM fields \(F\) containing \(C=\mathbb Q(\sqrt{-3})\) with an infinite family of pairwise geometrically nonisogenous non-CM elliptic curves \(A\), each geometrically nonisogenous to its complex conjugate, such that the following holds. Fix any prime \(p>3\). There are infinitely many nonnormal extensions \(E/F\) of degree \(p\) if \(p\equiv 1\bmod3\), of degree \(p^2\) otherwise, with the same prescribed cubic in all their normal closures. For every two different curves in the family, all pairs of symmetric degrees, not both zero, have the single meromorphic completed equations of (13.6) on \(E\) and on every cyclic tower \(T\) above \(E\), with every native unitary line. One may include \textbf{every finite twist through the compositum of the closure and any CM Galois extension of F}, on \(T\). The products have finite order and exterior units. This includes the signed joint law in all these classes. The same \(F\) and family work for every \(p\). The complement acts faithfully on the full odd layer. The cubic is the one defined by the generator ratio modulo five, independent of \(p\).

\textbf{A family not isogenous to its conjugate.}

Take the parameter curve \(B\) with origin \(O\) and \(j\)-map \(J\) in Lemma 15.1. Its proof supplies a real quadratic field \(k\) on which \(B\) has a nontorsion point. Take a multiple \(Q\) with \(2Q\) away from the cusps, elliptic exceptions and all poles of \(J\). This is possible since the excluded set is finite. Use the involution 
\begin{equation*}
P\longmapsto2Q-P
\tag{15.3}
\end{equation*}
 on \(B\) over \(k\). Its quotient is a projective line, via a Weierstrass \(x\)-coordinate of \(P-Q\). At every real place choose an open interval of the affine \(x\)-line below all real roots of the monic real cubic in a short equation for \(B\). There are no real points in the corresponding fibres.

At a finite place of \(k\) choose \(P\) sufficiently near \(O\) but different from \(O\) and with \(J(P)\) of negative valuation. At the conjugate parameter \(2Q-P\) require \(J(2Q-P)\) integral. Choose the place away from denominators of \(J(2Q)\) and use continuity at \(2Q\) and the pole at \(O\). Both requirements hold on an open. The map is locally invertible here after shrinking, because \(O\) is not fixed by (15.3). Thus the corresponding open on the quotient has two distinct local lifts with the indicated valuations.

By weak approximation choose a \(k\)-rational parameter satisfying the real and finite conditions. Its two lifts define a totally imaginary quadratic extension \(F_1/k\), hence a CM field. Let \(F=F_1 C\), still CM. The fibre point \(P\) is nontorsion for all but finitely many choices by bounded degree and the two-prime reduction argument of Lemma 15.1. Fix such a choice and a finite place of \(F\) giving the selected lift. The involution (15.3) is conjugation on this fibre. The curves with invariants \(J(P)\) and its conjugate cannot be geometrically isogenous, since one has potentially multiplicative and the other potentially good reduction there.

For an infinite family over this \textbf{fixed} \(F\), take multiples of \(P\) approaching \(P\) simultaneously at this place and its conjugate. Compactness of both local elliptic groups supplies infinitely many, and the two strict local reduction conditions persist. Their conjugates are the corresponding multiples of \(2Q-P\) under field conjugation. We do not require the same fibre relation (15.3) for the new points. Omit the finitely many exceptional parameters and take models of the middle curves over \(F\). Their \(j\)-values are cubes by (15.1) and their two five-lines form a stable unordered pair. By the three-line resolvent of Lemma 15.1 and \(C\subset F\) the projective three-image has order dividing four. The projective five-image is a two-group. Negative valuation excludes CM. Finite fibres and Faltings finiteness up to the scalar sign twist as in Lemma 15.1 give the independent subfamily. A curve isogenous to the restriction of one over a totally real field would be isogenous to its conjugate. Thus the examples do not merely change a family of real curves to CM fields.

\textbf{A common cubic and a translation module.}

Write \(D_0\) for the fixed \(S_3\) field of \S{}8.1 and \(D=FD_0\). No CM field can contain \(D_0\) since the subfields of a CM field are totally real or CM, and the conjugations in \(S_3\) here are noncentral reflections. Thus \(D/F\) is cyclic cubic and remains so after adjoining \textbf{any} CM field containing \(F\). It has the moving-prime property of Theorem M by the two projective groups.

Let \(V\) be a nontrivial simple \(\mathbb F_p[C_3]\)-module. Its dimension \(d\) is one or two according as \(p=1\) or \(-1\bmod3\), by factorization of the cubic roots. In the first case choose either nontrivial character. The action is faithful and fixed-point-free away from the identity. Construct a Galois extension \(W/F\) with \(W^V=D\) and group \(V\rtimes C_3\) as follows.

Take arbitrarily many distinct primes of \(F\) splitting completely in \(D(\mu_p)\), outside \(p\) and any previous ramification, using Chebotarev. Use all three primes over each in the ray modulus of \(D\) with exponent one. Modulo \(p\)-th powers their residue unit groups give one regular module per chosen prime of \(F\), since each residue field has cyclic unit group of order divisible by \(p\) and the three factors are permuted freely. The total dimension lost on mapping this direct sum to the ray class group modulo \(p\) is bounded by the dimension of the global unit group modulo \(p\) and the \(p\)-rank of the ordinary class group of \(D\). Indeed in the ray exact sequence the first loss is the image of units, and the kernel in reducing the image subgroup modulo \(p\) is a quotient of the \(p\)-torsion in the ordinary class group. Both bounds are independent of the modulus. By semisimplicity in characteristic \(p\), for sufficiently many primes there is a quotient \(V\) of the ray group modulo \(p\) nonzero on at least one fresh inertia group. Use reciprocity on \(D\) with that invariant kernel. The resulting extension is Galois over \(F\) and the extension of \(C_3\) by \(V\) splits, for instance because a lift of a generator has cube fixed in the fixed-point-free module. Changing the fresh primes gives infinitely many such \(W\).

Put \(E=W^{C_3}\). Its degree is \(p^d\) and its normal closure is \(W\) by faithfulness. It is not a tower over \(F\) because the complement is not subnormal since repeated commutators with \(V\) give \(V\). Even after allowing a CM starting extension the affine obstruction persists in the following form.

\textbf{Keeping an arbitrary CM quotient.}

Given any finite Galois CM extension \(R/F\), one has \(R\cap W=F\). Indeed a nontrivial common quotient of \(V\rtimes C_3\) would retain the cubic quotient, as \(V\) is irreducible and the complement normally generates the group. This would put \(D\) inside \(R\), impossible. Apply Theorem M to \(L=WR\) with \(K=1\) and \(H=C_3\times\operatorname{Gal}(R/F)\). On \(N=\operatorname{Gal}(L/R)=V\rtimes C_3\) take the series through \(V\). The CM factor acts trivially, the action on \(V\) of the complement has kernel one, and that complement is detected precisely by \(D\). Thus the two tests of (13.5) hold, even though the three-action on the layer of characteristic \(p\) is nontrivial. This proves all assertions including arbitrary overlap with \(T\). The finite-twist assertion means all representations of \(\operatorname{Gal}(TWR/T)\) with this \(T\). No change of a native high-rank cusp from \(T\) through a nonsolvable field was used.

\subsection{Strong change over a real quadratic base}

\textbf{Proposition 15.3.} There are infinitely many real quadratic fields \(F\) with this property. Over each \(F\) fix one infinite collection of pairwise geometrically nonisogenous non-CM elliptic curves \(A\), and fix one extension \(D/\mathbb Q\) of group \(S_3\), independent even of \(F\). For every \(h\ge4\) one obtains infinitely many totally imaginary non-CM fields \(X\) containing \(F\), satisfying all of the following simultaneously.

\begin{enumerate}
\item
  The smallest cyclic tower over \(F\) containing \(X\), and also the smallest over the rationals, is \(XD\). Its relative degree over \(X\) is three. The normal closure over the rationals has Fitting height \(h-1\) above its maximal real field. The permutation of \(X\) over each ground field is outside even the complex span of line inductions along cyclic towers, including when larger solvable closures are allowed.
\item
  On \(X\), each \(A\) has \textbf{no rational cyclic isogeny of any prime degree}. The two-image is full, the three-image is quaternion of order eight, the five-image permutes an unordered pair of lines without fixing either one, and all larger images contain the special linear groups.
\item
  \textbf{Every positive symmetric power of every \(A\) is strongly cuspidal on X}, and stays so on every cyclic tower \(T\) from \(X\). In particular on \(T\) its single completed product against \textbf{every native unitary cuspidal test of every rank}, including any native unitary line twist, is an ordinary Rankin product, entire apart from the ordinary translated dual coincidences, with the exact equation and exterior units subject to these coincidences.
\item
  Every two distinct members give entire completed products for \textbf{every pair of positive symmetric degrees} on these towers, with arbitrary native Hecke twist, strip bounds and both exterior unit assertions. One may further insert every finite representation through \(TD/T\) throughout. These pairs also have the signed joint Sato--Tate law in each of the relative classes.
\end{enumerate}

The field \(X\) does not depend on a particular curve in the family or on a degree. The field construction uses a fixed ray at five. The curves have specific residual images.

\textbf{A fixed ray cubic.}

Use \(C=\mathbb Q(\omega)\) and put \(D/C\) equal to the field of the three-part of the primary generator ratio modulo five, in the notation of (10.12). The residue field has 25 elements. The ratio of a unit to its conjugate has image the norm-one group of order six. Its three-part thus has order three. Each residue occurs for a primary principal ideal by the Chinese remainder theorem modulo three and five. This gives a cyclic cubic \(D\) over \(C\), ramified at five. Conjugation inverts the ratio, so \(D\) has group \(S_3\) over the rationals. In particular it has no nontrivial Galois subfield over the rationals missing \(C\).

Apply Lemma 15.1 with this \(D\) and select one of its \(F\) and its whole infinite family. None of the following choices changes that family.

\textbf{Fields.}

Use \textbf{any} of the mixed constructions of \S{}14.2 for \(F\) and \(h\). Denote the closure by \(L\), its group by \(N_h\rtimes\langle s\rangle\), the point subgroup by \(B_h\rtimes\langle s\rangle\), and its fixed field by \(E\). The smallest tower there is \(M=L^{B_h}\), cubic over \(E\). The fields \(L\) and \(D\) are disjoint since the only quadratic subfield of \(L\) is \(F\). For either generator \(t\) of \(\operatorname{Gal}(D/C)\) take 
\begin{equation*}
X=(LD)^{(B_h\times 1)\rtimes\langle(s,t)\rangle}.
\tag{15.4}
\end{equation*}
 Then \(EC\subset X\), \(XD=MD\) and \([XD:X]=3\). From \(E\) one reaches \(X\) by adjoining \(C\) and then taking a cubic subfield of the compositum of the two cyclic cubics, hence by cyclic steps. Since \(X\) contains \(E\) with mixed signature and also \(C\), it is totally imaginary and cannot be CM.

For completeness the group checks agree with \S{}14.3. The largest subnormal subgroup inside the displayed stabilizer for either base projects into \(B_h\) on the first factor by \S{}14.2. Thus it is \(B_h\times1\) by the graph and subnormality of this subgroup. A field obtained by a cyclic tower in any larger closure gives a subnormal subgroup upon projection to this one. This proves the minimal assertion. The core over the rationals projects trivially on \(L\) and is trivial by the graph. Invariants under the whole second factor of the permutation yield the permutation on \(E\). For a line induced from a subnormal subgroup the invariants are zero or are induced from the projected subnormal subgroup, by transitivity on each kernel orbit and the fixed-line test. The same reasoning first takes invariants from any larger closure. Thus the nonmembership over both bases follows from \S{}14.2. The conjugations in the product project onto the original conjugation subgroup on \(L\) and lie in its product with \(S_3\). This alone gives height precisely \(h-1\), by the lower quotient bound and the upper bound for a subgroup of this product. Vary the infinitely many original closures. A fixed finite compositum contains only finitely many subfields, so the resulting normal closures vary infinitely as well.

\textbf{No prime isogeny over X.}

Restriction to \(LD\) over \(FD\) has group \(\operatorname{Gal}(L/F)\), with abelianization cyclic three by \S{}14.4. None of the following images over \(FD\) can have any nontrivial common quotient with it, namely \(S_3\) on two-torsion, the Klein projective three-image, or the projective five-image contained in a two-group. Indeed any nontrivial quotient of one of these has a quadratic quotient. Thus all these images persist on \(LD\), hence remain present over \(X\). At five this includes the two elements of (14.5) in a common basis, excluding a common fixed line. At three, (15.1) makes the projective image lie in the Klein already over \(FC\). The lift over \(X\) has determinant one and is the full quaternion, since the only possible involution is central. There is no invariant line. At larger primes special linear groups persist because the closure is solvable and these groups are perfect. This proves the second assertion.

\textbf{Discrepancies and analytic consequences.}

The true binary on \(E\) and true symmetric family on \(M\) hold for \textbf{every} member of the family over \(F\) by \S{}14.2, using Freitas--Le Hung--Siksek over \(F\), the Hilbert symmetric powers, and cyclic and alternating quartic changes as there. Hence \(U\) is true on \(X\) by the cyclic steps from \(E\), and every positive power is true on \(XD=MD\) by cyclic changes from \(M\). In particular the upper comparison is odd. The projective groups at three and five have order prime to three. The field \(D\) supplies precisely the auxiliary coordinate at five in \S{}13.5, with field \(XD\) over \(X\). Thus \(D\) detects the whole comparison. On the non-CM field \(X\) we use only the moving-prime exclusion and the stepwise strong comparison from \S{}13.5. We do not apply Theorem M with \(X\) as its CM ground field. At a discrepancy the projective three-test requires a sign only, while the movement on \(D\) forces a nontrivial cubic unit by the projective five-test. This contradiction, followed by the positive local norm argument of \S{}13.5, proves the claimed all-place cuspidality.

Rankin theory and restriction now give the remaining assertions. The relative group on \(T\) is cyclic of order one or three, so its representations are sums of native lines. For independent curves the connected derived image stays a product after all finite restrictions by Faltings and the projective graph argument of \S{}2.3. A translated dual equality is impossible by passing to endomorphisms. Thus each nonconstant two-variable symmetric moment, including one zero index, has the usual prime cancellation with every relative character. Expanding each class indicator and approximating continuous functions by symmetric characters gives the joint law as in \S{}6.7. No restriction on either positive exponent is used.

\subsection{Central extensions of the alternating group}

For the global applications let \(K/F\) have group \(A_5\) over the real quadratic field of \S{}15.3 with every real conjugation acting by a double transposition.

Let \(Q\) be a finite central extension of \(A_5\). We give the binary construction and the character calculation for an arbitrary finite central kernel. The even permutations act by rotations on the real four-space of coordinate sum zero. On the two summands of its exterior square cut out by the Hodge star they give maps to \(\mathrm{SO}_3=\mathrm{PU}_2\). For a rotation with plane angles \(\alpha,\beta\) the two new angles are \(\alpha+\beta,\alpha-\beta\) by taking wedges. At a five-cycle the plane angles may be taken as \(2\pi/5,4\pi/5\). Thus the two maps are faithful by simplicity and the two traces on the five-cycle classes are interchanged.

Take the fibre product \(J\) of \(Q\) and the two pulled-back special unitary double covers over \(A_5\). Write \(Z\) for the central kernel of \(J\to A_5\), \(U,V\) for its two binary representations, and \(\kappa\) for the commutator of lifts of a Klein basis. It has square one since the squares of the lifts are central. In each binary cover it maps to minus identity. Otherwise the two commuting lifts would lie in a common torus, whose rotation image has only one half-turn. A character \(\chi\) of \(Z\) extends to \(J\) precisely when it kills \(\kappa\). Indeed it then extends over the Klein preimage by abelian extension after killing its commutator, and over the cyclic three and five preimages. Determinants of the induced characters extend \(\chi^{15},\chi^{20},\chi^{12}\). The exponents have greatest common divisor one.

The two rows of types, up to lines, are 
\begin{equation*}
\begin{array}{c|l}
       \kappa & \text{types}\\ \hline
       +1 & 1,\ \operatorname{Ad}U,\ \operatorname{Ad}V,\
                    U\otimes V,\ \operatorname{Sym}^4 U\\
       -1 & U,\ V,\ \operatorname{Sym}^3 U,\ U\otimes\operatorname{Ad}V .
 \end{array}
\tag{15.5}
\end{equation*}
 Indeed put \(a=\operatorname{tr}\operatorname{Ad}U\) and \(b=\operatorname{tr}\operatorname{Ad}V\). At orders one, two and three both give \(3,-1,0\). At the two five-cycle classes their values are the roots of \(t^2-t-1\) in opposite order. The squared absolute traces in the two rows are respectively 
\[
\begin{aligned}
     &1,\ a^2,\ b^2,\ (1+a)(1+b),\ (a^2-a-1)^2,\\
     &1+a,\ 1+b,\ (1+a)(a-1)^2,\ (1+a)b^2 .
 \end{aligned}
\]
 Each has average one with class sizes \(1,15,20,12,12\). These are irreducibles and the repeated dimensions within a row are distinguished even after scalar twists. For a fixed central character choose its row and correct each entry by a line using the extension test. The squared dimensions sum to \(60=[J:Z]\) in each row, exhausting the central character by reciprocity. This includes all irreducibles pulled back from \(Q\).

Lift the two projective Galois actions by Tate {[}Se77, Theorem 4{]}, {[}Pat, \S{}1.1 and Theorem 2.1.1{]}. The lifts are finite, irreducible and totally odd, since each real conjugation lifts to a nonscalar involution. The weight-one theorem of Pilloni and Stroh {[}PS, Th\'eor\`eme 0.3{]} gives weak cuspidal matches. The character-converse argument of \S{}2.7 with these weak matches in place of the solvable ones gives all places. For the adjoints use {[}GJ, Theorem 9.3{]}, since no nontrivial line stabilizes an icosahedral binary. Such a self twist would be quadratic by determinants and would make the binary dihedral. Use {[}Ram, Theorem M{]} with {[}Ki, Proposition 5.1.5{]} for the binary product, {[}KS, Theorems A and 5.1{]} for the binary by ternary product and {[}KS, Theorem B and Theorem 6.1{]} for the cube. Restore the determinant twists in the adjoints and fourth power as in \S{}2.7. In particular the degree-six entry uses the binary times the other adjoint. At each step a fixed projective identification leaves only a finite scalar character, because both actions are linear. Correct by that character. For a finite irreducible any unitary isobaric match is cuspidal. Indeed the pole order at one of its incomplete endomorphism product is one by Brauer induction, Hecke nonvanishing and reciprocity on the finite side. On the automorphic side it is the sum of the squares of the multiplicities. This proves cuspidality of the adjoints and the cube before using the transfers requiring them, in particular {[}Ki, Theorem 7.3.2{]} for the fourth power. Thus no general symmetric fifth-power theorem for weight one enters.

These \textbf{binary} matches change to every tower \(T\) over \(X\) in Proposition 15.3. Indeed \S{}14.2 moves from \(F\) to \(E\) by cyclic steps and alternating quartic steps. For either kind the actual binary transfer is available, in the second case by Theorem 5.1. From \(E\) to \(X\) and from \(X\) to \(T\) the steps are cyclic. The finite restrictions remain irreducible by their projective images. A unitary isobaric match of an irreducible finite type is cuspidal by the endomorphism pole test, using Brauer and Hecke nonvanishing. Any other binary lift \(S\) of the same projective representation on \(T\) differs from the chosen one by a finite line, so it too has the exact cuspidal match. These changes require no assertion about a general high cusp changing to the intermediate nonnormal fields.

\subsection{A binary icosahedral twist in every degree}

\textbf{Theorem N.} Let \(A\) and \(X\) be a curve and field as in Proposition 15.3 with initial real quadratic \(F\). Let \(K/F\) be Galois of group \(A_5\) with real conjugations double transpositions. Let \(T\) be \textbf{any} cyclic tower over \(X\). Let \(S\) be a finite binary Artin representation on \(T\) with projective field \(TK\) and either faithful projective icosahedral action. Use any native unitary line \(\xi\) on \(T\). For every \(m>0\) and \textbf{every native unitary ternary cusp} \(\Theta\) on \(T\) the single completed product 
\begin{equation*}
\Lambda_T(s,P_m(A_T)\otimes\Theta\otimes S\otimes\xi)
\tag{15.6}
\end{equation*}
 is entire of finite order, bounded in vertical strips and a unit on both closed exteriors, with the prescribed all-place equation. There are \textbf{no rank exceptions}, including at \(m\) equal to two or five. This is a nonsolvable finite twist through a central cover. \(S\) itself does not factor through \(A_5\). Ordinary \(A_5\) types are treated separately in \S{}15.6.

For the same \(m,T,\xi\), the following are also entire with both exterior unit properties and the same analytic conclusions, subject in item 3 to the possible pole of the degree-zero factor when \(m=k\) (in particular \(m=2\) for the second power).

\begin{enumerate}
\item
  \(P_m\) with any finite twist through \(TK/T\), without \(\Theta\).
\item
  \(P_m\) with a native ternary cusp \(\Theta\) and any finite twist through \(TK/T\) when \(\Theta\) is induced from a unitary character of a cyclic cubic. The positive-degree restriction excludes line coincidences after change of field. One can use cyclic-tower inductions of lines of unbounded rank.
\item
  \(P_m\) with the genuine second power \(P_2\) of \textbf{the same \(A\)} and any such twist when \(m\ne2\). For \(m=2\) include the finite degree-zero factor from Clebsch--Gordan, with its ordinary possible pole. One can use any actual power \(P_k\) of the same \(A\) with the analogous proviso.
\end{enumerate}

Write \(U_3,U'_3,V_4,W_5\) for the four nontrivial irreducible ordinary types of \(A_5\), with subscripts their ranks. They all have strong matches on \(T\). For the threes use the two binary adjoints, for the four use the binary cross tensor up to a scalar character and for the five the normalized fourth power of either binary lift. The character verification and cusp checks are given in (15.5). In particular the squared trace of the third power has average one, so its cuspidality permits the fourth transfer. The all-place inputs are Gelbart--Jacquet, Ramakrishnan, Kim--Shahidi and Kim as stated there. Hence \(P_m\) against every ordinary type has the ordinary Rankin equation. At a complex place \(P_m\) has \(m+1\) distinct angular characters while a finite type has just one, also after the same character translation on all its entries. This excludes all poles. This proves item 1.

\textbf{Entire even at potential rank matches.}

Absorb \(\xi\) into \(\Theta\). First form the unitary isobaric transfer \(\Theta\boxtimes S\) by Kim--Shahidi, \emph{Annals} 155, {[}KS, Theorems A and 5.1{]}. Theorem A on printed page 838 explicitly gives unitary cuspidal inducing data. The Rankin product with the genuine cusp \(P_m\) supplies the full equation. At any complex place an isobaric constituent of this transfer has at most three distinct angular characters on the complex Weil group, since \(S\) contributes two copies of the identity. A translated dual coincidence with \(P_m\) is impossible for \(m\ge3\). This includes \(m=5\) even when the entire transfer has rank six.

For \(m=1,2\) instead form \(P_m\boxtimes S\) by the binary tensor and binary by ternary transfers. This is cuspidal. Indeed the endomorphism parameter is 
\[
\left(\sum_{j=0}^m P_{2j}\right)(1+U_3)
\quad\text{or}\quad
                         \left(\sum_{j=0}^m P_{2j}\right)(1+U'_3).
\]
 Every positive-degree contribution is a unit at one by item 1. The finite adjoint alone is a unit too. Thus exactly one simple pole occurs and the sum of the squares of multiplicities is one. The resulting rank is four or six, distinct from three. Pair with \(\Theta\) to get entireness and the exterior assertions in these last cases. The regrouping is at the full local parameter level, hence preserves the constants and every Euler factor.

\textbf{Ordinary variants.}

For item 2 project to the cyclic inducing field. Each positive symmetric power remains genuine and every finite type is still available there by \S{}15.4. The native character on that field poses no restriction and the angular argument again excludes translated matches. This works with any finite sum of cyclic-tower inductions, using all components. For item 3 decompose \(P_mP_k\) into \(P_j\) for \(j=|m-k|,|m-k|+2,\ldots,m+k\). Apply item 1. The only extra factor occurs at \(m=k\), with \(j\) zero. It is a product of the finite matches times the line, so the usual possible translated one-dimensional trivial summands account for all exterior exceptions and poles.

When the finite field over \(F\) has group \(S_5\) and real conjugations are double transpositions, the argument applies over the sign quadratic and all its tower composita. A native ternary downstairs can be changed there, and one can project (15.6) with the induced binary lift or items 1--3 with ordinary induced types. This includes genuinely nonsolvable permutation-group twists but does not split a quadratic induction into separate extensions downstairs.

\subsection{Ordinary alternating types in low degrees}

\textbf{Proposition 15.4.} Let \(T\) be a number field with a genuine elliptic binary \(P_1\) for a non-CM curve \(A\), with genuine cuspidal powers through four. Suppose a finite \(A_5\)-extension has both strong projective binary lifts, as in \S{}15.4. These hold for example over \textbf{every} tower from the mixed fields of \S{}14.2 or the fields of \S{}15.3 with the finite factor of Theorem N. In the former case the low powers are genuine by the low transfers and the true top. No isogeny or ray condition at all is needed here.

Use \(U_3,U'_3,V_4,W_5\) for the ordinary finite types of Theorem N. With any native unitary cusp \(\Theta\) of rank \(r\) and any native unitary line, one has the following for 
\begin{equation*}
\Lambda_T(s,P_m\otimes\Theta\otimes\tau).
\tag{15.7}
\end{equation*}
 Absorb the additional line into \(\Theta\).

\begin{itemize}
\item
  For \(m=1,2\) and \(r=3\), either ordinary three or the four is allowed as \(\tau\).
\item
  For \(m=1\) and \(r=2\), \textbf{every nontrivial ordinary irreducible} is allowed, including the five. For \(m=2\) and \(r=2\) the three and four cases hold as well.
\end{itemize}

In all these cases there is finite-order meromorphy with the full equation and \textbf{no exterior exceptions}. For the four-dimensional type the function is entire and bounded in vertical strips. For \(m=1\) and either three it is also entire and bounded in vertical strips. The remaining quotient statements allow interior poles. The ordinary trivial twist may separately be included with its usual rank proviso. The results extend by multiplication. This is a small-degree assertion with an unrestricted native cuspidal argument, complementing the unrestricted degrees with a central binary twist in Theorem N.

\textbf{The analytic estimates on classes.}

Let \(S\) and \(S'\) denote the two finite binary lifts. For \(m=1,2\) the cusps \(P_m\boxtimes S\) and \(P_m\boxtimes S'\) are genuine and irreducible by \S{}15.5, which uses only the powers through \(2m\) here. Also \(P_1\boxtimes U_3\) and \(P_1\boxtimes U'_3\) are genuine cusps. The finite endomorphism factors are \(1+U_3+W_5\) and \(1+U'_3+W_5\) by the alternating table, and \(1+P_2\) gives the other factor. Angular characters at any archimedean place, restricted to \(\mathbb C^\times\), exclude every positive elliptic versus finite comparison. Thus only the constant term contributes a pole at one.

Use a common good set and normalize the positive weights \(q_v^{-\sigma}\) by \(\log(1/(\sigma-1))\) as real \(\sigma\downarrow1\). We write mass for the corresponding limiting sums. For any union \(C\) of finite classes the squared absolute first trace of \(P_m\) on \(C\) has mass 
\begin{equation*}
|C|/60.
\tag{15.8}
\end{equation*}
 Indeed expand the indicator in finite irreducible characters, use \(\operatorname{End}(P_m)=\sum_{j=0}^m P_{2j}\) and take logarithms of the actual Rankin products with finite types from \S{}15.4. All but the constant term have order zero at one, and higher powers cost a bounded sum by temperedness. For a general unitary cusp \(B\) the limsup of the total squared first-trace mass is \textbf{at most one}, by the good self-Rankin logarithm with nonnegative terms and its simple pole. This uses neither a pointwise Ramanujan bound on \(B\) nor a density theorem for \(B\).

Two elementary consequences will be useful. Suppose \(B H=P_m H'\) in good spectra, with \(H\) and \(H'\) honest isobaric finite matches of the same positive rank. Then \(B\) is tempered at these places since the right side is and every eigenvalue of \(H\) has modulus one. If \(H=H'=S\) the traces of \(B\) and \(P_m\) agree off the double transpositions, as the binary trace is nonzero there. On that complement \(P_m\) has squared mass \(45/60=3/4\). The possible remaining mass of \(B\) is at most \(1/4\). Thus the real part of the mean product of the trace of \(B\) with the conjugate trace of \(P_m\) has liminf at least 
\begin{equation*}
3/4-\sqrt{(1/4)(1/4)}=1/2 .
\tag{15.9}
\end{equation*}
 The higher powers in their ordinary Rankin logarithm are summable by the tempered good comparison. If the cusps were distinct the mean would be zero by nonvanishing and regularity at one. Hence \(B=P_m\). The same argument works for the other binary lift and their duals.

If instead \(H\) and \(H'\) are the two different projective binaries up to finite lines or the two different ordinary threes, no such equality is possible. On one of the two five-cycle classes the ratio \(|\operatorname{tr}H'/\operatorname{tr}H|\) is \(\phi^2\), where \(\phi=(1+\sqrt5)/2\). Indeed the three-traces are \(\phi,-1/\phi\) in the two orders and the squared absolute binary traces are one plus the corresponding three-traces. Thus the squared trace of \(B\) on this class alone has mass \(\phi^4/5>1\) by (15.8). This contradicts the upper bound. These arguments allow imaginary norm translations and unitary lines absorbed in \(B\).

\textbf{The ordinary threes and four.}

The adjoint case uses the full local parameter identity 
\begin{equation*}
\Lambda(P_m\Theta U_3)=
       \Lambda((P_m\boxtimes S)\times(\Theta\boxtimes S^\vee))
                      /\Lambda(P_m\times\Theta),
\tag{15.10}
\end{equation*}
 with the common field and \(s\) suppressed. All indicated transfers exist by Ramakrishnan and Kim--Shahidi. The four case uses just the numerator with the other projective lift instead of \(S^\vee\), and an additional finite line making the tensor precisely \(V_4\). This follows from the ordinary and projective tables (15.5), since the product of the two different projective binaries has the four as its linear type up to scalar.

For \(m=1\) one may pair \(P_1\boxtimes U_3\) with \(\Theta\) directly. These ranks differ, proving the entire three assertion. For the four in this degree with \(r=3\), the transfer \(\Theta\boxtimes S'\) has rank six and might split. The row argument below excludes a rank-four constituent matching the twisted dual of \(P_1\boxtimes S\).

For \(m=2\) and \(r=2\) the left cusp in the numerator has rank six while the right sum has rank four, and the denominator in (15.10) has unequal ranks. For \(r=m+1\), any translated match in the numerator uses the entire second argument since ranks agree. Dualizing and absorbing a unitary twist puts it exactly in the comparison of (15.8)--(15.9). For the four the different projective actions exclude it. For the threes the common lift forces the same translated match already in the denominator. Conversely the latter match gives the former directly by tensoring, and both orders are simple. Thus all exterior orders in (15.10) cancel, also by reflection. This reasoning applies to either three.

\textbf{The remaining unequal ranks and the five.}

To exclude a rank-four constituent for \(m=1,r=3\) in the four product, suppose it occurs. Twist and dualize to write the corresponding inclusion in good spectra as 
\[
P_1 S\ \subset\ B S'
\]
 where \(B\) is a unitary ternary cusp. At good primes over a five-cycle, the two eigenvalues of \(S'\) have ratio of order five. In each of the two rows of \(P_1 S\) (one per binary root of \(P_1\)), the two entries have ratio equal to neither this ratio nor its inverse, since the projective types are different. Whenever the ratio of the two elliptic roots is nontorsion the two rows also have no cross-ratio of finite order. Thus four specified entries would need four different rows of \(B S'\), whereas there are only three. Such primes exist because the five-cycle class has positive density by Chebotarev and the torsion-ratio exceptions have density zero by open image, or by (15.8) together with the elementary nonzero absolute degree-one trace observation off finitely many primes. This proves entireness in the outstanding four case. For \(m=1,r=2\) a four comparison was already excluded by the equal-rank argument.

Finally for \(m=1,r=2\) use \(U_3 U'_3=V_4+W_5\). The five product is 
\begin{equation*}
\Lambda((P_1\boxtimes U_3)\times(\Theta\boxtimes U'_3))
                                 /\Lambda(P_1\Theta V_4).
\tag{15.11}
\end{equation*}
 The numerator has no translated pole by the unequal-three comparison of (15.8)--(15.9), and the denominator is an entire exterior unit by the four case. This proves the five assertion. All these quotient formulas use genuine all-place tensors and ordinary Rankin equations, so the local epsilon product and the dual equation are the prescribed ones. No growth theorem for an unknown Asai quotient is needed.

\subsection{The symmetric six and two separate alternating extensions}

\textbf{Proposition 15.5.} Use the elliptic curve and mixed-field setup of Theorem N, but take \(K/F\) of group \(S_5\) with all real conjugations double transpositions. Put \(D=K^{A_5}\) and \(Y=TD\). Write \(\Sigma_6\) for the irreducible six of \(S_5\), the induction of either ordinary alternating three. Then for \textbf{every native unitary ternary cusp} \(\Theta\) of \(T\) and any native unitary line on \(T\), absorbed below, the ordinary single product 
\begin{equation*}
\Lambda_T(s,P_m\otimes\Theta\otimes\Sigma_6)
\tag{15.12}
\end{equation*}
 has finite-order meromorphy, the exact equation and both exterior unit assertions for \(m=1,2\). At \(m=1\) it is entire with strip bounds. The same holds starting over the original mixed fields of \S{}14.2 with all curves of that result. On the fields of \S{}15.3, for \textbf{every} positive \(m\) instead of \(\Sigma_6\) take the induction of any finite binary lift on \(Y\) of the alternating projective action when \(Y\ne T\). In this case the product with the native ternary is entire with strip bounds and both exterior units. This last twist factors through a finite cover, whereas \(\Sigma_6\) is an ordinary symmetric-group representation.

There is also a family with \textbf{two different nonsolvable fields}. Suppose \(T\) has the two strong projective binary lifts \(S_1,S_2\) of respective fields \(K_1,K_2\) with disjoint \(A_5\) images over \(T\). This holds in Theorem N for two distinct \(A_5\)-fields over \(F\) as there. At \(m=1,2\) the product with an arbitrary native ternary and \(S_1\otimes S_2\) is entire with strip bounds and exterior units.

\textbf{Symmetric case.}

The subgroup over \(T\) in \(S_5\) contains \(A_5\) since the normal closure of \(T\) over \(F\) is solvable. Over the sign field \(D\) the real conjugations are still double transpositions, hence the strong finite binary lifts are available there as in Theorem N. To change them to \(Y\) use \textbf{every} component of the steps leading to \(T\). The alternating quartics after base extension use subgroups of \(A_4\) and their orbits, hence alternating quartic, cyclic, or two-group changes. In particular a proper transitive subgroup is Klein and an orbit of length three has cyclic action. All steps are available for the binary lifts. Thus the threes on \(Y\) have the stated matches. Restriction from a surviving \(S_5\)-image to its alternating subgroup exchanges the two three-types by the other coset. Hence induction gives an irreducible six by the index-two inner product. On a field already containing \(D\) the restricted six is the sum of the two threes.

If \([Y:T]=2\) the native ternary changes to \(Y\) by cyclic change and remains cuspidal by coprimality. The elliptic powers in use are genuine on \(Y\). Project Proposition 15.4 for the ordinary three on \(Y\) to obtain (15.12). For the induced binary apply the proof of Theorem N on \(Y\) using the strong binary lifts just obtained over \(Y\) from \(D\). The proof uses the strong binary lifts, the genuine elliptic powers and the native ternary test on \(Y\). The sign field \(D\) need not be real quadratic over the rationals. When \(Y=T\), apply Proposition 15.4 twice for the six. Projection uses all local factors, the full monodromy and global cancellation of induction constants. If one further induces the ordinary four of \(A_5\) one gets the two extensions of this four downstairs \textbf{together}. Formula (15.7) in Proposition 15.4 gives the product of their two functions. This statement leaves their separation in this native ternary problem open. The same method does not supply the two individual fives.

\textbf{Two unrelated binary lifts.}

Pair \(P_m\boxtimes S_1\) with \(\Theta\boxtimes S_2\). The former is cuspidal by Theorem N, using the adjoint and the requisite powers through four. If there were a translated dual coincidence, write the resulting inclusion in good spectra in the form 
\[
P_m S_1^\vee\subset B S_2
\]
 with \(B\) a unitary ternary after the scalar translation. Choose a prime with first projective action a five-cycle and second projective action trivial, with nontorsion elliptic ratio. Such primes have positive density by the product assumption, Chebotarev and open image. The left side has \(2(m+1)\) distinct roots. Inside each row of \(P_m\) the ratio is a primitive fifth root, and between rows the nontorsion ratio persists. The right side has at most three distinct roots since \(S_2\) is scalar there. This is impossible. Ordinary Rankin theory proves the assertion. Two distinct \(A_5\)-fields over \(F\) are disjoint by simplicity, and the product is perfect, so this disjointness persists over \(T\) in Theorem N.

This argument is solely in the stated ranks. In particular the two ordinary alternating threes in a degree-six induction are not used as if they were tensor factors in an available ternary by ternary transfer.

\subsection{Explicit quintics and unbounded induction rank}

The hypotheses on the finite actions of Theorem N and Propositions 15.4--15.5 can be realized with infinitely many mutually independent alternating fields after a single fixed quadratic change, and infinitely many full symmetric fields already over the original \(F\). The induced versions give nonsolvable twists against native cusps on the high fields in ranks tending to infinity with no symmetric degree bound.

\textbf{A common real sign extension.}

Take 
\begin{equation*}
f(x)=x^5-\frac{10}{3}x^3+5x,\qquad f(x)-t=0 .
\tag{15.13}
\end{equation*}
 The derivative is \(5(x^2-1)^2\), and the finite critical values \(\pm8/3\) are distinct. The discriminant is \(5^5((t-8/3)(t+8/3))^2\) by the resultant. The cover over the complex parameter has a cycle of length five at infinity and one three-cycle about each finite critical value. All local monodromies are even and the geometric group is \(A_5\). For example its order divides sixty and is divisible by fifteen. An order-fifteen subgroup would normalize a five-Sylow, whose normalizer has order ten in \(A_5\). Order thirty is impossible by simplicity. This proves the claim. Over any field of characteristic zero containing \(\sqrt5\) these geometric and arithmetic groups agree.

Choose \(F\) in \S{}15.3 distinct from \(\mathbb Q(\sqrt5)\), as allowed there. Over \(F'=F(\sqrt5)\), Hilbert irreducibility with arbitrary previous finite constants gives an infinite sequence of linearly disjoint specializations of full group \(A_5\). The polynomial is strictly increasing on the real axis, so at every real embedding it has exactly one real root away from the excluded branch values. Complex conjugation acts by a double transposition. One may choose rational parameters by applying Hilbert irreducibility over the rationals with \(F'\) and all earlier extensions in the constants. The geometric subgroup then survives over those constants at every specialization. For these rational parameters the splitting field over \(F\) contains \(F'\) by the discriminant. Its group contains \(A_5\) and also an odd permutation, so it is \(S_5\) with sign field \(F'\).

In the fields of \S{}15.3 take \(T_0=XF'\), a cyclic or trivial change. For an alternating action over \(F'\) the finite binary match moves to \(T_0\) by the same components of cyclic steps and alternating quartics as in \S{}15.4 after adjoining \(F'\) at the start. On every further tower \(T\) the product of any finite collection of these alternating images remains full by perfection and solvability of the tower closure over \(F'\). These are therefore examples of the \textbf{symmetric-group variant} at the end of \S{}15.5. Formula (15.6) on \(T_0\) and its towers uses the alternating group over \(F'\) after the sign change, not an alternating quintic splitting field over \(F\). With two specializations the independent alternating factors on \(T_0\) give the two-field assertion of Proposition 15.5. In constructing the family of \S{}15.3 from Lemma 15.1 one can include \(\mathbb Q(\sqrt5)\) in the constants in advance, so \(F\ne\mathbb Q(\sqrt5)\) and the projective torsion assertions can also be retained after this quadratic change. Indeed the arguments of \S{}15.3 use the same absence of quadratic quotients for \(LD/FD\) before making that extra change, or its subgroup over the larger constants, which is the same since \(L\) has just the quadratic subfield \(F\) and the additional \(D\) contributes only \(C\).

\textbf{Full symmetric examples.}

For an arbitrary initial real quadratic \(F\) of \S{}15.3 take the general monic polynomial of degree five with coefficients in \(F\). Its geometric Galois group is \(S_5\), by the elementary symmetric functions on five independent variables. At each real embedding impose the open condition of one real root and two nonreal pairs with every root simple. For instance take distinct imaginary pairs and one simple real zero. Hilbert irreducibility with weak approximation and any prescribed earlier finite fields in the constants supplies full symmetric fields \(K\) disjoint from those fields. The sign quadratic is totally real. On \(X\), or any preassigned tower \(T\) from \(X\), include the normal closure in the constants. Then the full symmetric group survives, and the native ternary product with the ordinary six of (15.12) is genuine in both stated degrees. A single \(K\) need not stay symmetric on towers containing its sign field. The corresponding alternating result then applies.

\textbf{No rank bound in a positive induction family.}

Use one of the alternating fields of (15.13) and any tower \(T\) from \(T_0\). Let \(Y/T\) be cyclic of prime degree \(l\). Take a unitary ternary cusp \(B\) native to \(Y\) with its \(l\) conjugates distinct, so that cyclic induction to \(T\) is cuspidal of rank \(3l\). One concrete choice is \(P_2(A_Y)\chi\) with a finite quadratic character \(\chi\) ramified at just one of the primes over a completely split odd prime among those \(l\) primes. Prescribe the local square classes at the \(l\) places by weak approximation and take the quadratic extension by a square root. Its conjugates are distinct even after multiplying by \(P_2\) by comparing central characters, which involve \(\chi^3=\chi\). Cyclic extensions of arbitrarily large prime degree are obtained from rational cyclotomic fields of prime conductor outside the ramification of \(T\) and conductor congruent to one modulo \(l\). A prime-degree subfield remains of degree \(l\) after this change of base by ramification.

For \textbf{any} such \(B\) the single product on \(T\) of the induced cusp times \(P_m\) with a binary icosahedral twist as in (15.6) and any additional native line is entire with its exact equation, both exterior unit properties and strip bounds. Project (15.6) from \(Y\). This works at every \(m\). For the concrete choice of \(B\) the same conclusion with the ordinary \(A_5\) types follows by Theorem N item 3 after projection, with its possible degree-zero terms when \(m=2\). An analogous arbitrary-B assertion at \(m=1,2\) with the ordinary six is (15.12) projected from \(Y\). If \(l\) is odd the full symmetric group remains full over \(Y\) whenever it was so on \(T\).

This supplies actual high-rank tests and finite actions. It does not assert a general transfer of the product of a native ternary with an arbitrary ordinary alternating five.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{BLGGT}

\bibitem[AC]{AC}
J. Arthur and L. Clozel, \emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula}, Annals of Mathematics Studies 120, Princeton University Press, 1989.

\bibitem[ACC]{ACC}
P. B. Allen, F. Calegari, A. Caraiani, T. Gee, D. Helm, B. V. Le Hung, J. Newton, P. Scholze, R. Taylor and J. A. Thorne, Potential automorphy over CM fields, \emph{Annals of Mathematics} 197 (2023), 897--1113.

\bibitem[AT]{AT}
E. Artin and J. Tate, \emph{Class Field Theory}, AMS Chelsea Publishing, 2009.

\bibitem[BB]{BB}
V. Blomer and F. Brumley, On the Ramanujan conjecture over number fields, \emph{Annals of Mathematics} 174 (2011), 581--605.

\bibitem[BCDT]{BCDT}
C. Breuil, B. Conrad, F. Diamond and R. Taylor, On the modularity of elliptic curves over \(\mathbb Q\) --- wild 3-adic exercises, \emph{Journal of the American Mathematical Society} 14 (2001), 843--939.

\bibitem[BH]{BH}
A. I. Badulescu and G. Henniart, Shintani relation for base change: unitary and elliptic representations, in \emph{Advances in the Theory of Automorphic Forms and Their L-Functions}, Contemporary Mathematics 664, American Mathematical Society, 2016, 23--67.

\bibitem[BLGGT]{BLGGT}
T. Barnet-Lamb, T. Gee, D. Geraghty and R. Taylor, Potential automorphy and change of weight, \emph{Annals of Mathematics} 179 (2014), 501--609.

\bibitem[BTZ]{BTZ}
F. Brumley, J. Thorner and A. Zaman, Zeros of Rankin--Selberg \(L\)-functions at the edge of the critical strip, with an appendix by C. J. Bushnell and G. Henniart, \emph{Journal of the European Mathematical Society} 24 (2022), 1471--1541.

\bibitem[Cl]{Cl}
L. Clozel, Motifs et formes automorphes: applications du principe de fonctorialit\'e, in \emph{Automorphic Forms, Shimura Varieties, and L-Functions}, vol.~I, Perspectives in Mathematics 10, Academic Press, 1990, 77--159.

\bibitem[Co]{Co}
J. W. Cogdell, \(L\)-functions and converse theorems for \(\mathrm{GL}_n\), in \emph{Automorphic Forms and Applications}, IAS/Park City Mathematics Series 12, American Mathematical Society, 2007, 95--177.

\bibitem[Col]{Col}
M. J. Collins, On Jordan's theorem for complex linear groups, \emph{J. Group Theory} 10 (2007), 411--423.

\bibitem[CPS]{CPS}
J. W. Cogdell and I. I. Piatetski-Shapiro, Converse theorems, functoriality, and applications to number theory, in \emph{Proceedings of the International Congress of Mathematicians}, Beijing 2002, vol.~II, Higher Education Press, 2002, 119--128.

\bibitem[CPSII]{CPSII}
J. W. Cogdell and I. I. Piatetski-Shapiro, Converse theorems for \(\mathrm{GL}_n\), II, \emph{Journal f\"ur die reine und angewandte Mathematik} 507 (1999), 165--188.

\bibitem[CR]{CR}
L. Clozel and C. S. Rajan, Solvable base change, \emph{Journal f\"ur die reine und angewandte Mathematik} 772 (2021), 147--174.

\bibitem[CT]{CT}
L. Clozel and J. A. Thorne, Level-raising and symmetric power functoriality, I, \emph{Compositio Mathematica} 150 (2014), 729--748.

\bibitem[Del]{Del}
P. Deligne, Les constantes des \'equations fonctionnelles des fonctions \(L\), in \emph{Modular Functions of One Variable II}, Lecture Notes in Mathematics 349, Springer, 1973, 501--597.

\bibitem[DS]{DS}
F. Diamond and J. Shurman, \emph{A First Course in Modular Forms}, Graduate Texts in Mathematics 228, Springer, 2005.

\bibitem[Fa]{Fa}
G. Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern, \emph{Invent. Math.} 73 (1983), 349--366. Erratum, 75 (1984), 381.

\bibitem[FLHS]{FLHS}
N. Freitas, B. V. Le Hung and S. Siksek, Elliptic curves over real quadratic fields are modular, \emph{Invent. Math.} 201 (2015), 159--206.

\bibitem[GJ]{GJ}
S. Gelbart and H. Jacquet, A relation between automorphic representations of \(\mathrm{GL}(2)\) and \(\mathrm{GL}(3)\), \emph{Annales scientifiques de l'\'Ecole Normale Sup\'erieure} 11 (1978), 471--542.

\bibitem[GS]{GS}
S. Gelbart and F. Shahidi, Boundedness of automorphic \(L\)-functions in vertical strips, \emph{Journal of the American Mathematical Society} 14 (2001), 79--107.

\bibitem[He]{He}
G. Henniart, Une preuve simple des conjectures de Langlands pour \(\mathrm{GL}(n)\) sur un corps p-adique, \emph{Inventiones Mathematicae} 139 (2000), 439--455.

\bibitem[Hen]{Hen}
G. Henniart, Sur la fonctorialit\'e, pour \(\mathrm{GL}(4)\), donn\'ee par le carr\'e ext\'erieur, \emph{Mosc. Math. J.} 9 (2009), 33--45.

\bibitem[HLTT]{HLTT}
M. Harris, K.-W. Lan, R. Taylor and J. Thorne, On the rigid cohomology of certain Shimura varieties, \emph{Research in the Mathematical Sciences} 3 (2016), article 37.

\bibitem[HT]{HT}
M. Harris and R. Taylor, \emph{The Geometry and Cohomology of Some Simple Shimura Varieties}, Annals of Mathematics Studies 151, Princeton University Press, 2001.

\bibitem[Is]{Is}
I. M. Isaacs, \emph{Finite Group Theory}, Graduate Studies in Mathematics 92, American Mathematical Society, 2008.

\bibitem[JL]{JL}
H. Jacquet and R. P. Langlands, \emph{Automorphic Forms on GL(2)}, Lecture Notes in Mathematics 114, Springer, 1970.

\bibitem[JPS]{JPS}
H. Jacquet, I. I. Piatetski-Shapiro and J. A. Shalika, Rankin--Selberg convolutions, \emph{Amer. J. Math.} 105 (1983), 367--464.

\bibitem[JPSS]{JPSS}
H. Jacquet, I. I. Piatetski-Shapiro and J. A. Shalika, Rel\`evement cubique non normal, \emph{Comptes Rendus de l'Acad\'emie des Sciences de Paris}, S\'erie I 292 (1981), 567--571.

\bibitem[JS]{JS}
H. Jacquet and J. A. Shalika, On Euler products and the classification of automorphic representations I, \emph{American Journal of Mathematics} 103 (1981), 499--558, and On Euler products and the classification of automorphic forms II, \emph{ibid.}, 777--815.

\bibitem[Ki]{Ki}
H. H. Kim, Functoriality for the exterior square of \(\mathrm{GL}_4\) and the symmetric fourth of \(\mathrm{GL}_2\), with appendices by D. Ramakrishnan and by H. H. Kim and P. Sarnak, \emph{Journal of the American Mathematical Society} 16 (2003), 139--183.

\bibitem[Ko]{Ko}
J. Korevaar, \emph{Tauberian Theory. A Century of Developments}, Grundlehren der mathematischen Wissenschaften 329, Springer, 2004.

\bibitem[KS]{KS}
H. H. Kim and F. Shahidi, Functorial products for \(\mathrm{GL}_2\times\mathrm{GL}_3\) and the symmetric cube for \(\mathrm{GL}_2\), with an appendix by C. J. Bushnell and G. Henniart, \emph{Annals of Mathematics} 155 (2002), 837--893.

\bibitem[La]{La}
R. P. Langlands, \emph{Base Change for GL(2)}, Annals of Mathematics Studies 96, Princeton University Press, 1980.

\bibitem[Neu]{Neu}
J. Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften 322, Springer, 1999.

\bibitem[NSW]{NSW}
J. Neukirch, A. Schmidt and K. Wingberg, \emph{Cohomology of Number Fields}, second edition, Grundlehren der mathematischen Wissenschaften 323, Springer, 2008.

\bibitem[NT]{NT}
J. Newton and J. A. Thorne, Symmetric power functoriality for Hilbert modular forms, \emph{Annals of Mathematics} 203 (2026), 283--347.

\bibitem[Pat]{Pat}
S. Patrikis, \emph{Variations on a theorem of Tate}, Memoirs of the American Mathematical Society 258 (2019), no. 1238.

\bibitem[PS]{PS}
V. Pilloni and B. Stroh, Surconvergence, ramification et modularit\'e, \emph{Ast\'erisque} 382 (2016), 195--266.

\bibitem[RaJ]{RaJ}
C. S. Rajan, On strong multiplicity one for \(\ell\)-adic representations, \emph{Int. Math. Res. Not.} 1998, no. 3, 161--172.

\bibitem[Ram]{Ram}
D. Ramakrishnan, Modularity of the Rankin--Selberg \(L\)-series, and multiplicity one for \(\mathrm{SL}(2)\), \emph{Annals of Mathematics} 152 (2000), 45--111.

\bibitem[Ro]{Ro}
D. E. Rohrlich, Elliptic curves and the Weil--Deligne group, in \emph{Elliptic Curves and Related Topics}, CRM Proceedings and Lecture Notes 4, American Mathematical Society, 1994, 125--157, \S\S{}14--15.

\bibitem[Sch]{Sch}
P. Scholze, On torsion in the cohomology of locally symmetric varieties, \emph{Annals of Mathematics} 182 (2015), 945--1066.

\bibitem[Se72]{Se72}
J.-P. Serre, Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques, \emph{Inventiones Mathematicae} 15 (1972), 259--331.

\bibitem[Se77]{Se77}
J.-P. Serre, Modular forms of weight one and Galois representations, in \emph{Algebraic Number Fields: L-Functions and Galois Properties} (Durham, 1975), Academic Press, 1977, 193--268.

\bibitem[SeA]{SeA}
J.-P. Serre, \emph{Abelian \(\ell\)-Adic Representations and Elliptic Curves}, W. A. Benjamin, 1968.

\bibitem[SeR]{SeR}
J.-P. Serre, \emph{Linear Representations of Finite Groups}, Graduate Texts in Mathematics 42, Springer, 1977.

\bibitem[SeT]{SeT}
J.-P. Serre, \emph{Topics in Galois Theory}, second edition, Research Notes in Mathematics 1, A K Peters, 2008.

\bibitem[Sil]{Sil}
J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition, Graduate Texts in Mathematics 106, Springer, 2009.

\bibitem[SilA]{SilA}
J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics 151, Springer, 1994.

\bibitem[Ta]{Ta}
J. Tate, Number theoretic background, in \emph{Automorphic Forms, Representations and L-Functions}, part 2, Proceedings of Symposia in Pure Mathematics 33, American Mathematical Society, 1979, 3--26.

\bibitem[Tad]{Tad}
M. Tadi\'c, Classification of unitary representations in irreducible representations of general linear group (non-Archimedean case), \emph{Annales scientifiques de l'\'Ecole Normale Sup\'erieure}, fourth series 19 (1986), 335--382.

\bibitem[Tu]{Tu}
J. B. Tunnell, Artin's conjecture for representations of octahedral type, \emph{Bulletin of the American Mathematical Society} 5 (1981), 173--175.

\bibitem[Va]{Va}
I. Varma, Local-global compatibility for regular algebraic cuspidal automorphic representations when \(\ell\ne p\), \emph{Forum of Mathematics, Sigma} 12 (2024), e21.

\bibitem[Wa]{Wa}
J. Wang, \emph{Strong Artin Conjecture for Generalized Octahedral Representations in} \(\mathrm{GL}_3\), manuscript 2609.38231, version 2, 31 October 2026, \S{}3, pp.~11--13. Historical attribution only.

\end{thebibliography}
\end{document}